\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Integral Poincaré duality and change of coefficients for groups},
  pdfauthor={Kefeng Liu and Aifa Wang},
  pdfsubject={Group cohomology and finiteness properties, revision 15},
  pdfkeywords={Poincaré duality, finiteness properties, integral group ring, Kourovka 21.70}
}
\calclayout
\newtheorem{theorem}{Theorem}

\newtheorem{ringthm}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{result}[lemma]{Theorem}
\newcommand{\F}{\mathbb F_p}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\FP}{\mathrm{FP}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\DOI}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\begin{document}

\title[Integral Poincar\'e duality for groups]
  {Integral Poincar\'e duality and change\\
   of coefficients for groups}
\author[K. Liu]{Kefeng Liu}
\address[K.~Liu]{Mathematical Sciences Research Center,\newline
  \hspace*{\parindent}Chongqing University of Technology, Chongqing 400054, China}
\email{\href{mailto:kefengliu@cqut.edu.cn}{kefengliu@cqut.edu.cn}}
\author[A. Wang]{Aifa Wang}
\address[A.~Wang]{School of Mathematical Sciences,\newline
  \hspace*{\parindent}Chongqing University of Technology, Chongqing 400054, China}
\email{\href{mailto:wangaf@cqut.edu.cn}{wangaf@cqut.edu.cn}}
\date{}

\begin{abstract}
Let $G$ be an orientable Poincar\'e duality group of dimension
$n\ge1$ over every field. Integral duality is equivalent to type
$\FP_{\lceil n/2\rceil}(\Z)$. We characterize the nonzero
commutative rings over which $G$ has orientable duality of
dimension $n$. If $n=2r+1\ge3$ and $G$ is of type $\FP_r(\Z)$,
duality holds over every $\Z_{(p)}$. Integral duality then amounts
to uniform generation of the $r$th cycle module modulo primes.
If it fails, the kernel of $H^{r+2}(G;\Z G)\to H^{r+2}(G;\Q G)$
contains a free right $\Q G$-module of rank continuum.
Under these odd-dimensional hypotheses we prove integral duality
for virtually locally indicable groups. By comparing two primes
on the same finite quotient we also prove it for linear groups
in characteristic zero and in positive characteristic over
fields of transcendence degree at most one over the prime field.
In dimension three we prove integral duality for left-orderable
groups which are two-generated or contain no nonabelian free
subgroup. For a generating tuple of $d$ nonidentity elements we construct
a ring extension of $\Z G$ and a fixed $2d$ by $d$ matrix.
Integral duality is equivalent to injectivity of this matrix
modulo almost every prime. For infinite simple groups with locally cyclic proper
subgroups, we construct a pair in a localization of $\Z G$
whose common right annihilator vanishes modulo almost every
prime if and only if integral duality holds.
Failure of duality yields a nonzero harmonic cocycle in a unitary representation. We also give
criteria using finite subgroups in sofic approximating groups
and in congruence closures in positive characteristic.
The general question in dimension three remains open.
\end{abstract}

\maketitle

\section{Introduction}

Let $A$ be a commutative ring with identity. A group $G$ is of type
$\FP_s(A)$ if the trivial $AG$-module $A$ has a projective resolution
whose terms in degrees $0,\ldots,s$ are finitely generated. We write
$\FP(A)$ if there is a finite resolution by finitely generated
projectives. Following \cite{BE,Br}, we call $G$ an \emph{orientable
$\PD_n(A)$-group} if it is of type $\FP(A)$ and
\[
 H^i(G;AG)=0\quad(i\ne n),\qquad H^n(G;AG)\cong A
\]
as right $AG$-modules, with trivial action on $A$.
For a module over a ring $B$ we use $\FP_s(B)$ with the same
convention on degrees. Thus $\FP_0(B)$ means finite generation
and $\FP_1(B)$ means finite presentation.

In Problem~21.70 of the Kourovka Notebook~\cite[p.~195]{KN},
Kielak asks whether an orientable $\PD_n$-group over every field
is an orientable $\PD_n$-group over $\Z$. Finite presentability is
not assumed. It suffices to consider the fields $\Q$ and $\F$ for
all primes $p$, since extension of scalars to a larger field commutes
with taking the dual of a finitely generated projective module.

Our companion paper \cite[Theorem~A, p.~1, and Corollary~5.4, p.~17]{LW}
gives residually finite counterexamples for every $n\ge4$.
We prove the implication for $n\le2$. The remaining question is
whether it holds for every group in dimension three. We give
several criteria for this implication and verify it for specific
classes of groups.

We begin with the integral criterion, retaining the theorem
letters used in the companion paper and earlier versions.

\smallskip
\setcounter{theorem}{3}
\noindent\textit{Integral cohomology.} Write
\[
 D^j=H^j(G;\Z G),\qquad
 \rho_j:D^j\longrightarrow H^j(G;\Q G)
\]
for the integral cohomology groups and the maps induced by inclusion
of coefficients. Countability refers to the underlying set.

\begin{theorem}\label{main}
Let $G$ be an orientable $\PD_n$-group over every field, where $n\ge1$.
Put $h=\lceil n/2\rceil$. The following conditions are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ is an orientable $\PD_n(\Z)$-group.
\item $G$ is of type $\FP_h(\Z)$.
\item $D^j$ is countable for $h<j\le n$.
\item $\rho_j$ is injective for $h<j\le n$.
\end{enumerate}
More generally, if $1\le s<h$ and $G$ is of type $\FP_s(\Z)$,
one may replace the range in \textup{(iii)} and \textup{(iv)} by
$h<j\le n-s+1$.
\end{theorem}

For $n\ge2$, the companion paper \cite[Theorem~J, p.~42]{LW}
extends the equivalence of
\textup{(i)} and \textup{(ii)} to the case of varying dimensions
and orientations over the finite prime fields, with dimensions
$n_p\ge\lfloor n/2\rfloor$.
It uses the syzygy argument of an earlier version of Section~\ref{v:syzygy}.
The proof here is independent of that extension. Proposition~\ref{lift}
also treats the steps below $h$ needed for the cohomological
criteria \textup{(iii)} and \textup{(iv)}. The induction starts with
$s=1$, since type $\FP_1$ over a field implies finite generation.

\begin{corollary}\label{small}
Under the hypotheses of Theorem~\ref{main}, the answer to
Problem~21.70 is affirmative for $n\le2$, and for $n\le4$ if $G$
is finitely presented. For $n=5$ and $G$ finitely presented,
integral duality is equivalent to the countability of $D^4$.
\end{corollary}

\begin{corollary}\label{obstruction}
Suppose that $G$ satisfies the hypotheses of Theorem~\ref{main}
and is not an orientable $\PD_n(\Z)$-group. Let $r$ be the largest
integer for which $G$ is of type $\FP_r(\Z)$. Then $1\le r<h$ and
\[
 \operatorname{rank}_{\Z}\ker\rho_j=2^{\aleph_0}
 \quad\text{for some }j\in\{n-r,n-r+1\}\text{ with }j>h.
\]
In particular, if $n=3$, then $\ker\rho_3$ has rank $2^{\aleph_0}$.
\end{corollary}

\smallskip
\noindent\textit{A common denominator.}
Put $R=\Z G$. For a prime $p$ let
\[
 \widehat R_p=\varprojlim_m R/p^mR,\qquad
 \mathcal A=\prod_p\widehat R_p,\qquad
 \mathcal E=\Q\otimes_{\Z}\mathcal A .
\]
An element of $\mathcal E$ has a common integer denominator at all
primes. We use the right action for homology and the left action for
cohomology. The involution of the group ring extends to these rings.

\setcounter{theorem}{0}
\begin{theorem}\label{adele}
Let $G$ be an orientable $\PD_n$-group over every field, where $n\ge1$.
Then $G$ is an orientable $\PD_n(\Z)$-group if and only if
\[
 H_i(G;\mathcal E)=0\qquad(1\le i\le\lfloor n/2\rfloor).
\]
For a single prime $p$ the same assertion holds with $\Z$ replaced
by $\Z_{(p)}$ and $\mathcal E$ by $\widehat R_p[1/p]$.
\end{theorem}

\smallskip
\noindent\textit{Uniform generation in odd dimensions.}
In this case the local assertions follow from finiteness through
degree $\lfloor n/2\rfloor$. The issue is to choose generators
independent of the prime.

\begin{theorem}\label{odd}
Let $n=2r+1$, where $r\ge1$. Suppose that $G$ is an orientable
$\PD_n$-group over every field and is of type $\FP_r(\Z)$.
Let $P$ be a free $\Z G$-resolution of $\Z$ with $P_0,\ldots,P_r$
finitely generated, and put $K=\ker(\partial_r:P_r\to P_{r-1})$.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ is an orientable $\PD_n(\Z_{(p)})$-group for every prime $p$.
\item $G$ is an orientable $\PD_n(\Z)$-group if and only if some
finite subset of $K$ generates $K/pK$ over $\F G$ for all but
finitely many primes $p$.
\item If $G$ has a locally indicable subgroup of finite index,
then $G$ is an orientable $\PD_n(\Z)$-group.
\item Let $A$ be any nonzero commutative ring. Then $G$ is an
orientable $\PD_n(A)$-group if and only if $G$ is of type
$\FP_{r+1}(A)$, equivalently if a finite subset of $K$ generates
$K/pK$ over $\F G$ for almost all primes $p$ which are not units in $A$.
\end{enumerate}
\end{theorem}

Recall that a group is locally indicable if every nontrivial
finitely generated subgroup maps onto $\Z$. Examples include
bi-orderable groups, since a bi-order is Conradian, and groups
residually (amenable and locally indicable), called RALI
in \cite[Definition~4.6]{AL}. Indeed any nontrivial finitely
generated subgroup has a nontrivial image in a locally indicable
quotient. This also applies to finitely generated RFRS groups by
\cite[Theorem~2.9]{Kie}.

\begin{corollary}\label{three}
Let $G$ be an orientable $\PD_3$-group over every field. Then
$G$ is an orientable $\PD_3(\Z_{(p)})$-group for every prime $p$.
It is an orientable $\PD_3(\Z)$-group if it is virtually locally
indicable or has Kazhdan's property \textup{(T)}.
In general, fix a finite generating set of $G$.
Integral duality holds if and only if there is an integer $l$ such
that, for almost all primes $p$, the finite support cycle space of
the Cayley graph over $\F$ is spanned by circuits of length at most $l$.
\end{corollary}

For each $p$ separately such a bound exists. We do not know whether
it can always be chosen independently of $p$. In dimension five,
Theorem~\ref{odd} applies to finitely presented groups.
In dimension three a left order suffices for two-generated
groups and for groups without nonabelian free subgroups
(Theorem~\ref{pd15:graph}).

\smallskip
\setcounter{theorem}{6}
\noindent\textit{Arbitrary coefficient rings.}
Return to arbitrary $n\ge1$ and let $A$ be a nonzero commutative
ring. Write $\Z_p$ for the $p$-adic integers. Put
$q=\lfloor n/2\rfloor$ and write
\[
 \Pi(A)=\{p:pA\ne A\},\qquad
 \mathcal L(G)=\{p:G\text{ is not an orientable }
                          \PD_n(\Z_{(p)})\text{-group}\}.
\]
For a set $\Pi$ of primes put
\[
 S_\Pi=\bigoplus_{p\in\Pi}\F G,\qquad
 V_\Pi=\left(\prod_{p\in\Pi}\F G\right)/S_\Pi .
\]
For $p\in\Pi(A)$ let $m_p(A)$ be the least $m\ge1$ such that
$p^mA=p^{m+1}A$, and set $m_p(A)=\infty$ if none exists.

\begin{ringthm}\label{allrings}
Suppose $G$ is an orientable $\PD_n$-group over every field,
$n\ge1$. Let $\Pi=\Pi(A)$. Then $G$ is of type $\FP(A)$
if and only if it is of type $\FP_{q+1}(A)$, equivalently if
both of the following hold.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $H_i(G;V_\Pi)=0$ for $1\le i\le q$.
\item $m_p(A)<\infty$ for every $p\in\Pi\cap\mathcal L(G)$.
\end{enumerate}
Under \textup{(i)} the set $\Pi\cap\mathcal L(G)$ is finite.
Under \textup{(i)} and \textup{(ii)}, $G$ is an orientable
$\PD_n(A)$-group if and only if, for each prime in this finite
set, the reduction
\[
 H_n(G;\Z/p^{m_p(A)}\Z)\longrightarrow H_n(G;\F)
\]
is onto. In \textup{(i)} one may equivalently require
$H^j(G;S_\Pi)$ to be countable for $n-q<j\le n$.
\end{ringthm}

In particular duality over $\prod_p\F$ is equivalent to duality
over $\Z[1/m]$ for some $m\ge1$. Duality over $\prod_p\Z_p$
is equivalent to integral duality. One cannot in general
take $m=1$ in the first assertion. For example, the
groups $J_p$ of \cite[Theorem~C, p.~17]{LW} have duality over the
product of the prime fields but fail integral duality.
Under the hypotheses of Theorem~\ref{odd}, $\mathcal L(G)$ is
empty and both products give the same answer. In even dimensions
$q+1=\lceil n/2\rceil+1$. Theorem~\ref{allrings} does not assert
that $q+1$ is the least possible finiteness bound for every ring.

\smallskip
\noindent\textit{The primary obstruction.}
In Theorem~\ref{odd}, fix a finitely generated submodule $L$ of
$K$ spanning $\Q\otimes_\Z K$ rationally. The quotient $W=K/L$
is torsion. Its $p$-primary component $W_p$ is a finitely generated
$\Z G$-module of bounded exponent, and $W_p=0$ precisely when
$L+pK=K$ (Proposition~\ref{primary}). Thus duality over $A$ is
equivalent to
\[
                  W_p=0\quad\text{for almost all }p\in\Pi(A)
\]
by \eqref{ringtest}. The finite exceptional set may depend on $L$.
In particular, local duality at every prime leaves open whether
one finite set of generators suffices at almost all primes.

\smallskip
\noindent\textit{The action on the obstruction.}
In the odd-dimensional case of Theorem~\ref{odd} we obtain more
than a rank bound. If integral duality fails, then
\[
             (\Q G)^{(2^{\aleph_0})}\ \hookrightarrow\
                          \ker\rho_{r+2}
\]
as right modules (Proposition~\ref{v:free}). Every class in this
kernel vanishes over each $\Z_{(p)}G$. In particular, in dimension
three it suffices for integral duality that every element of
$\ker\rho_3$ have a nonzero right annihilator in $\Z G$.

\smallskip
\noindent\textit{Linear groups and two primes.}
Under the hypotheses of Theorem~\ref{odd}, integral duality holds
if $G$ is linear in characteristic zero, or in positive characteristic
over a field of transcendence degree at most one over its prime
field (Corollary~\ref{linear}). Here is the comparison behind this
result. After passage to the finite-index subgroup of
Theorem~\ref{localmodels}, suppose infinitely many $W_p$ are
nonzero. Omit the finitely many exceptional primes of
Section~\ref{sec:two} and fix $p_0$ and its comparison data. For each further prime $p$
in this set, the proof of Theorem~\ref{localmodels} uses one partial
embedding and a single finite quotient $Q$ of the target group
for both primes. The normalized lengths in \eqref{commonb} have
a common factor $b_Q$. The support bound at $p_0$ and the
determinant bound at $p$ give
\[
        0<\frac{1}{s_{p_0}a_{p_0}}\ \le\ b_Q\
                           \le\frac{a\log C_0}{\log p}.
\]
Here $s_{p_0}$ measures the support of a detecting product,
$a_{p_0}$ is the valuation of the comparison scalar and $a,C_0$
depend only on the common matrix. The quotient may vary with
$p$, whereas the left side is fixed.
For the linear case one can pass directly from the local
comparison in Section~\ref{sec:compare} to Section~\ref{sec:two}.

\smallskip

\noindent\textit{One coefficient module.}
For a group $G$ put
\[
       U_G=\left(\prod_p\F G\right)\Big/
                      \left(\bigoplus_p\F G\right).
\]
Every nonzero integer acts invertibly on $U_G$, which carries
the coordinatewise left regular action. Under the
hypotheses of Theorem~\ref{odd}, Proposition~\ref{prd:fixed} gives
\[
 \dim_\Q H^r(G;U_G)=
 \begin{cases}
  0 &\text{if $G$ is an orientable $\PD_n(\Z)$-group},\\
  2^{\aleph_0}&\text{otherwise}.
 \end{cases}
\]
In particular the three-dimensional question asks whether every
affine action on $U_G$ with the prescribed linear part has a fixed
point. For residually finite groups in this dimension we can
also use the connecting map $\beta:H^1(G;U_G)\to H^2(G;U_G)$
arising from reduction modulo $p$ of the regular modules over
$\Z/p^2\Z$. Injectivity or surjectivity suffices
(Proposition~\ref{bockcriterion}). In fact, \eqref{bockgroups}
alone gives $pW_p=0$ for almost all $p$ in either case.
Residual finiteness enters in ruling out infinitely many
nonzero $W_p$ of exponent $p$.

\smallskip
\noindent\textit{Dimension three.}
Each row assumes orientable $\PD_3$ over every field. The
column RF records whether the test assumes residual finiteness
of $G$ or uses a residual chain. Here $F_2$ is the free group of rank
two, $\beta$ denotes the connecting map above and $\Delta_1$
is defined in Proposition~\ref{pd18:gap}.
In the last row fix any strictly descending chain of finite-index
subgroups $H_i$ with trivial intersection and put
$V=\bigoplus_i\Z[G/H_i]$. Injectivity is required for some
$0\ne c\in H_3(G;\Z)$.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcll@{}}
\hline
Additional hypothesis & RF & Conclusion & Reference\\
\hline
None & No & Local duality at all $p$ & Theorem~\ref{odd}\\
$H_3(G;\Z)$ cyclic & No & $\operatorname{cd}_{\Z}G=3$ & Proposition~\ref{cdform}\\
$D^3$ countable & No & $\PD_3(\Z)$ & Theorem~\ref{main}\\
$(D^3)^G\ne0$ & No & $\PD_3(\Z)$ & Proposition~\ref{fx:fixed}\\
$H^1(G;U_G)=0$ & No & $\PD_3(\Z)$ & Proposition~\ref{prd:fixed}\\
Virtually locally indicable & No & $\PD_3(\Z)$ & Theorem~\ref{odd}\\
Left-orderable, two-generated & No & $\PD_3(\Z)$ & Theorem~\ref{pd15:graph}\\
Left-orderable, no $F_2$ & No & $\PD_3(\Z)$ & Theorem~\ref{pd15:graph}\\
Property A and $\Delta_1\ge\gamma I$, $\gamma>0$ & No & $\PD_3(\Z)$ & Proposition~\ref{pd18:gap}\\
Filling bound of \S\ref{geo:section} & No & $\PD_3(\Z)$ & Proposition~\ref{geo:filling}\\
No $F_2$ and a nonzero real & No & $\PD_3(\Z)$ & Proposition~\ref{ap:quasi}\\
\quad homogeneous quasimorphism & & & \\
Property \textup{(T)} & No & $\PD_3(\Z)$ & Proposition~\ref{fw}\\
Linear in characteristic zero & No & $\PD_3(\Z)$ & Corollary~\ref{linear}\\
Linear over $k$, $\operatorname{char} k=\ell>0$, & No & $\PD_3(\Z)$ & Corollary~\ref{linear}\\
\quad $\operatorname{trdeg}_{\mathbb F_\ell} k\le1$ & & &\\
$\beta$ injective or surjective & Yes & $\PD_3(\Z)$ & Proposition~\ref{bockcriterion}\\
$\F G$ left coherent for almost all $p$ & Yes & $\PD_3(\Z)$ & Theorem~\ref{coherent}\\
$c\frown-:H^3(G;V)\to H_0(G;V)$ injective & Yes & $\PD_3(\Z)$ & Proposition~\ref{lcp:covers}\\
\hline
\end{tabular*}
\end{center}

\smallskip
\noindent\textit{Finite quotients and sofic approximations.}
Theorem~\ref{resp} treats groups residually $p$ for infinitely
many primes $p$. For residually finite groups Theorem~\ref{rf}
uses two finite rank conditions on algebraic $K$-groups. In
Theorem~\ref{localmodels} the conditions \eqref{modelK} concern
the groups into which finite subsets embed. The countable
subgroup argument following \eqref{modelK} and the quotient
category of Section~\ref{sec:sof} give the sofic extensions
in Theorem~\ref{sof}. Theorem~\ref{product} gives a product
formula for the indices. Corollary~\ref{archK1} uses only
the antisymmetric part in degree zero and the symmetric part
in degree one. For amenable groups satisfying the hypotheses
of Theorem~\ref{odd}, integral duality follows if $\F G$ has
no zero divisors for almost all $p$
(Proposition~\ref{spc:amenable}).

For residually finite groups the trace argument in
Section~\ref{sec:layers} gives a different test. In dimension
three it is enough that certain layers of $W_p$ be finitely
presented over $\F G$ (Theorem~\ref{layers}). The two layers
in part \textup{(ii)} have consecutive finiteness lengths,
though their indices need not be consecutive.
The proof uses the fact that an infinite order element of an
orientable $\PD_3(\Q)$-group cannot be conjugate to a proper
positive power of itself. For higher odd dimensions the condition
on conjugacy is stated in \eqref{nocong}. The quantitative
estimate in Proposition~\ref{primesep} allows the approximation
to vary with the prime (Proposition~\ref{localpowresult}).

\smallskip
\noindent\textit{Applications to subgroups and extensions.}
Section~\ref{sec:groups} is independent of the proof of
Corollary~\ref{linear}. In dimension three Propositions~\ref{comm}
and~\ref{adjoin} give criteria using commensurated and one-ended
subgroups. For an epimorphism $\Gamma\to G$ from a finitely
presented group, Proposition~\ref{covercriterion} gives an ends
criterion. This accounts for the assertion on property \textup{(T)}
by Shalom's theorem. Proposition~\ref{geo:filling} gives a
geometric test on one shortest circuit detecting $W_p$ at
each sufficiently large prime with $W_p\ne0$.

If integral duality fails, every epimorphism $\pi:\Gamma\to G$
with $\Gamma$ of type $\FP_2(\Z[1/m])$ factors through
$\operatorname{Alt}(p)\wr G$ by epimorphisms for infinitely
many $p$ (Proposition~\ref{wreathiff}). If $G$ is locally
embeddable into finite groups, every finitely presented group
mapping onto it is then large (Proposition~\ref{modelcor}).
Proposition~\ref{v:ideals} detects failure by extensions by
left ideals. For a finitely presented source with
$(\ker\pi)_{\rm ab}$ torsion, Proposition~\ref{ip:classes}
describes splitting for the corresponding abelian extensions.
When $G$ is infinite simple, Proposition~\ref{ip:frattini} gives
two mutually exclusive alternatives in the absence of integral
duality.

If $G$ has no nontrivial finite quotient, at almost every
prime with $W_p\ne0$ for which $\F G$ admits a faithful
Sylvester matrix rank function satisfying \eqref{im:rank},
some layer $S_j(p)$ strictly below the top is not perfect or
has infinite-dimensional second Ext into $\F G$
(Proposition~\ref{im:obstruction}). The third Ext of every
perfect module is finite-dimensional independently of the
rank assumption (Lemma~\ref{im:top}).

\smallskip

\noindent\textit{Top homology and cap products.}
Under the field hypotheses alone one has
$\operatorname{cd}_{\Z}G\in\{n,n+1\}$. The smaller value occurs
precisely when $D=H_n(G;\Z)$ is cyclic, or equivalently when
some class in $H^n(G;\Z G)$ has nonzero image in $H^n(G;\Q G)$
(Proposition~\ref{cdform}). Under the hypotheses of
Theorem~\ref{odd}, Proposition~\ref{lcp:cap} treats cap products
with all elements of $D$ simultaneously. For a fixed nonzero
class, Proposition~\ref{cap:defect} separates the torsion of the
cohomology of its cone from the rational quotient. This gives
a criterion for cohomology to commute with any prescribed
direct sum (Proposition~\ref{sum:defect}).
If $D$ is cyclic, cap product with a generator is an
isomorphism on finite sums of permutation modules of finite
quotients (Proposition~\ref{lcp:bounded}). For residually finite
$G$ we can test integral duality on a direct sum along any
residual chain, even when cyclicity is unknown. The test is
injectivity of cap product with some nonzero top class in degree
$r+2$ (Proposition~\ref{lcp:covers}).

For $n=3$, $H_2(H;\Z)$ is a direct sum of copies of $D$ for
every $H\le G$ (Proposition~\ref{cup3}). If
$\operatorname{cd}_{\Z}G=4$, the representation schemes of
every finitely generated subgroup are smooth in characteristic
zero and its pro-$p$ completions are free pro-$p$ for all primes
not dividing the order of the torsion in its abelianization
(Propositions~\ref{repjump} and~\ref{prf:free}). Every subgroup
of type $\FP_2(\Z[1/m])$ is then free
(Proposition~\ref{subfree}).

\smallskip
\noindent\textit{The diagonal class.}
For $n\ge3$, Proposition~\ref{survival} tests whether a
$G$-invariant class in $D^n$ with nonzero rational image survives
to $E^{0,n}_{\lfloor n/2\rfloor+1}$ in the spectral sequence
for the direct product. In dimension three integral duality is
equivalent simply to $(D^3)^G\ne0$.

\smallskip

\noindent\textit{Fixed classes and the remaining lifting problem.}
In dimension three, fix a generating tuple and a nonempty set
$I$ of indices of nonidentity entries. Let $H$ be the subgroup
they generate. Then $(D^3)^H\ne0$ if and only if $H_3(G;\Z)$
is cyclic and the following condition holds at almost every
prime with $W_p\ne0$. For each solution column $h$ of the cycle
equations modulo the exponent of $W_p$, a single coboundary
must cancel all coordinates in $I$. It may depend on $p$ and
$h$ (Propositions~\ref{fx:columns} and~\ref{fx:fixed}).

For an infinite simple group with locally cyclic proper subgroups
one may adjoin inverses to all primitive group ring elements from
proper subgroups. Write $U$ for the resulting ring. The orders of
individual relations at almost all primes are preserved
(Proposition~\ref{inv:main}). Integral duality holds if and only if some nonzero
integer multiple of a generator of the cyclic right module
$H^2(G;\Q\otimes_\Z U)$ lifts to $H^2(G;U)$
(Proposition~\ref{inv:scalar}). The obstruction is a cyclic
right $U$-module $D_c$ obtained from $H_1(G;U)$.
For every $m\ge1$ each endomorphism of $D_c[1/m]$
factoring through a finitely presented right $U[1/m]$-module
is zero. Hence integral duality is equivalent to finite
presentability of $D_c[1/m]$ for some $m$
(Propositions~\ref{v:unified} and~\ref{inv:factor}).
Whether the lift always exists remains open.
Theorems~\ref{pd16:ann} and~\ref{pd16:pair} express the same
condition by the vanishing of a common right annihilator of
two fixed elements of $U$ modulo almost all primes.

\smallskip
\noindent\textit{A fixed matrix in dimension three.}
For arbitrary $G$ under the field hypotheses in dimension three,
let $X=(x_1,\ldots,x_d)$ generate $G$, with each $x_i\ne1$.
Write $\delta=(x_i-1)_i$ as a column. Adjoin to $R=\Z G$ a row
$u$ with $u\delta=1$ and its adjoint, and denote the resulting
ring by $B$. The inclusion $R\to B$ splits over $\Z$.
For one matrix $D$ with $2d$ rows and $d$ columns over $B$,
the kernel over $\Q\otimes_\Z B$ is zero and
\[
 \ker(D\bmod p^k)\cong
       \big((B\otimes_R W_p)[p^k]\big)^{\rm op}
 \qquad(k\ge1)
\]
for all but finitely many $p$ (Theorem~\ref{pd17:matrix}).
For the same primes $W_p\to B\otimes_R W_p$ is injective. Thus it
suffices to test injectivity of $D$ modulo almost all primes.
The ring $B$ has right projective dimension one over $R$.
Propositions~\ref{pd17:witness} and~\ref{pd18:support} relate
solutions linear in $u$ to the size of rational fillings.

\smallskip
\noindent\textit{Consequences of failure in dimension three.}
If $G$ is left-orderable and integral duality fails, the
nonidentity elements are partitioned among proper malnormal
subgroups. Any two distinct members generate their free
product (Theorem~\ref{pd15:affine}). Without the order
assumption, failure gives a nonzero harmonic cocycle for a
unitary representation which, for groups with property~A,
is weakly contained in the regular representation
(Theorem~\ref{pd18:harmonic}).

Suppose finite subsets of $G$ embed locally into countable
sofic groups satisfying the assembly hypotheses of
Theorem~\ref{pd19:height}, with a common bound on the orders
of their finite subgroups. A counterexample would have
irrational first $L^2$-Betti number and unbounded heights of
every nonzero integral top class. For a linear representation
in positive characteristic, Theorem~\ref{pd20:linear} obtains
the same restrictions from a bound on finite subgroups in a
congruence closure. It gives integral duality if that closure
has a torsion-free open subgroup.

\smallskip
\noindent\textit{Related work.}
The question also occurs in virtual fibring. Fisher, Italiano and
Kielak~\cite[Theorem~B]{FIK} obtain kernels which are orientable
Poincar\'e duality groups over every field. See also
\cite[\S4]{Kie}. For an epimorphism from an orientable
$\PD_{n+1}(\Z)$-group onto $\Z$, the hypothesis $\FP_h(\Z)$ on
the kernel suffices for integral duality of the kernel. See
\cite[Theorem~5.6]{FIK} and the discussion there of
\cite[Corollary~6.1]{HK}. Theorem~\ref{main} requires no ambient
duality group. The finiteness condition alone does not pass from
fields to $\Z$ in general. For the Bieri--Strebel example
using a group of Abels see \cite[\S4]{Kie}.
Kropholler~\cite[Theorem~1.3]{Kro}
constructed groups of type $\FP_2$ over every field which are not
of type $\FP_2(\Z)$. Proposition~\ref{texample} gives such
an example which is torsion-free, linear in characteristic zero
and has property \textup{(T)}, using a group of de Cornulier.

Margolis~\cite[Theorem~12.16]{Mar} proves a coarse duality theorem
for countable groups under hypotheses on $D^j$ through degree
$n+1$. Over $\Z$ these are vanishing below $n$, finite generation
and nonvanishing in degree $n$, and countability in degree $n+1$.
Here we assume duality over fields and use only the degrees
$h<j\le n$ of integral cohomology.

To prove Theorem~\ref{adele} we use the exact sequence
$0\to R\to\Q G\oplus\mathcal A\to\mathcal E\to0$.
In a degree in which the resolution is finite free, a cycle over
$\mathcal A$ may be prescribed independently at each prime.
A chain bounding it over $\mathcal E$ uses only finitely many
basis elements and has one common denominator. Under the
hypotheses of Theorem~\ref{odd} the remaining obstruction has the form $\prod_p W_p/\bigoplus_p W_p$
for certain bounded $p$-primary modules $W_p$
(Proposition~\ref{prodf}). A pairing with values in $(\Q/\Z)G$
detects these modules for almost all primes and leads to
Theorem~\ref{odd}(iii). For this application, uniform
divisibility for all integral rows in a rational row space
follows from local constancy of leading terms as the left
order varies (Proposition~\ref{LI} and Lemma~\ref{firstord}).
The operators can be specialized to any commutative
$\Z[1/N]$-algebra for a suitable $N$ (Proposition~\ref{opform}).
For comparisons over RALI groups see
\cite[Theorems~4.7 and 4.26]{AL}.

Proposition~\ref{prd:primary} computes
all degrees for reduced products of regular modules with arbitrary
primary coefficients. In degree $r$ the choice $\Q/\Z_{(p)}$
at each $p$ recovers $\ker\rho_{r+2}$. The prime fields suffice
to detect its vanishing.

For Theorem~\ref{main} we show that an integral syzygy $K$ has a
finitely generated submodule containing $mK$ for a fixed integer
$m>0$. Rational duality supplies a chain map in each direction
between a resolution and its reversed dual. One of these maps can be
chosen to depend in each degree on only finitely many values of a
cochain. Countability allows us to prescribe these values when
solving a coboundary equation. Proposition~\ref{prd:finite}
detects the first failure of integral finiteness on a single
rationalized product, without a duality assumption.
In Section~\ref{v:direct} we give a further
criterion in terms of a single cohomology class on $G\times G$.
The field hypotheses alone do not imply the countability in
Theorem~\ref{main}. For the four-dimensional groups $J_p$ of
\cite[Theorem~A, p.~1]{LW}, the description of $D^3$ in
\cite[Theorem~F, p.~27]{LW} contains a copy of the $p$-adic field
$\Q_p$, already from the identity coordinate in the completed
group ring.

\smallskip
\noindent\textit{Guide to the proofs.}
Theorem~\ref{allrings} is proved in Section~\ref{sec:allrings}
without the geometric constructions of \cite{LW}.
For the three-dimensional question, start with the prime
criterion of Proposition~\ref{primary} and the matrix test in
Proposition~\ref{matrix}. For Corollary~\ref{linear} use
Sections~7.1--7.2 and~7.4--7.5, then Section~\ref{sec:two}.
None of the results on infinite simple groups requires residual
finiteness.

The proofs in Sections~\ref{pd15:section}--\ref{pd18:section}
start with a single finite list of integral cycles. If $W_p\ne0$,
a column modulo $p$ annihilates the list but misses some cycle,
for all but finitely many such primes. Each fixed cycle is
annihilated eventually. Thus a finite set of relations may be
imposed before choosing the prime. In Section~\ref{pd15:section}
we impose one relation for each edge of a connected graph of
generators. In Section~\ref{pd18:section} we impose the relations
of bounded length in order to remove the phases on every ball
of a given radius.

For the matrix calculation, first use the local duality complex
of Section~\ref{v:compare} in Proposition~\ref{pd16:compression}.
The construction in Section~\ref{pd17:section} then applies to
all groups under the three-dimensional field hypotheses. It
does not use the assumption on proper subgroups in
Section~\ref{inv:section}.

The last two sections use the length calculation of
Lemma~\ref{length} and its version in Section~\ref{sec:sof}.
Lemma~\ref{pd19:generate} reduces the calculation of possible
denominators to virtually cyclic groups. For a sofic
approximation one counts independent rows and columns. For a
finite quotient one computes coinvariants. These two calculations
give the same arithmetic restriction by Lemma~\ref{pd19:limit}.

\begin{center}
\small
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll r@{}}
\hline
Subject & Section & Result & Page\\
\hline
Countability and finiteness & \ref{v:proof} & Theorem~\ref{main} & \pageref{v:proof}\\
The primary modules $W_p$ & \ref{v:local} & Proposition~\ref{primary} & \pageref{primary}\\
Change of coefficient ring & \ref{sec:allrings} & Theorem~\ref{allrings} & \pageref{sec:allrings}\\
The integral top homology & \ref{v:top} & Proposition~\ref{cdform} & \pageref{cdform}\\
Detecting a relation & \ref{v:torsion} & Proposition~\ref{matrix} & \pageref{matrix}\\
Local duals of $W_p$ & \ref{v:compare} & Proposition~\ref{extcone} & \pageref{extcone}\\
Cap product and covers & \ref{sec:permutation} & Proposition~\ref{lcp:covers} & \pageref{lcp:covers}\\
Free submodules & \ref{v:section} & Proposition~\ref{v:free} & \pageref{v:free}\\
Schreier graphs and ends & \ref{sec:ends} & Proposition~\ref{covercriterion} & \pageref{covercriterion}\\
Homogeneous quasimorphisms & \ref{v:height} & Proposition~\ref{ap:quasi} & \pageref{ap:quasi}\\
Rational fillings & \ref{geo:section} & Proposition~\ref{geo:filling} & \pageref{geo:filling}\\
Locally free subgroups & \ref{v:loc} & Proposition~\ref{v:locsub} & \pageref{v:locsub}\\
Abelian extensions & \ref{ip:section} & Proposition~\ref{ip:classes} & \pageref{ip:classes}\\
Comparison at two primes & \ref{sec:two} & Theorem~\ref{localmodels} & \pageref{localmodels}\\
Linear groups & \ref{v14:linear} & Corollary~\ref{linear} & \pageref{v14:linear}\\
Sofic approximation & \ref{sec:sof} & Theorem~\ref{sof} & \pageref{sof}\\
The layers of $W_p$ & \ref{sec:layers} & Theorem~\ref{layers} & \pageref{layers}\\
Groups without finite quotients & \ref{im:section} & Proposition~\ref{im:obstruction} & \pageref{im:obstruction}\\
Top Ext of perfect modules & \ref{im:section} & Lemma~\ref{im:top} & \pageref{im:top}\\
Product formula & \ref{sec:volume} & Theorem~\ref{product} & \pageref{product}\\
Classes on $G\times G$ & \ref{v:direct} & Theorem~\ref{oneclass} & \pageref{oneclass}\\
Classes fixed by a subgroup & \ref{fx:section} & Proposition~\ref{fx:fixed} & \pageref{fx:fixed}\\
Inversion and integral lifts & \ref{inv:section} & Proposition~\ref{inv:scalar} & \pageref{inv:scalar}\\
The quotient $D_c$ & \ref{inv:section} & Proposition~\ref{v:unified} & \pageref{v:unified}\\
Finite presentation of $D_c[1/m]$ & \ref{inv:section} & Proposition~\ref{inv:factor} & \pageref{inv:factor}\\
Orders on pairs of generators & \ref{pd15:section} & Theorem~\ref{pd15:graph} & \pageref{pd15:graph}\\
Common right annihilators & \ref{pd16:section} & Theorem~\ref{pd16:pair} & \pageref{pd16:pair}\\
A matrix independent of the prime & \ref{pd17:section} & Theorem~\ref{pd17:matrix} & \pageref{pd17:matrix}\\
Harmonic cocycles & \ref{pd18:section} & Theorem~\ref{pd18:harmonic} & \pageref{pd18:harmonic}\\
Finite subgroups and heights & \ref{pd19:section} & Theorem~\ref{pd19:height} & \pageref{pd19:height}\\
Congruence quotients & \ref{pd20:section} & Theorem~\ref{pd20:linear} & \pageref{pd20:linear}\\
\hline
\end{tabular*}
\end{center}

\section{Cocycles on a countable resolution}

We assume that $G$ is an orientable $\PD_n(\Q)$-group, $n\ge1$.
In the proofs of Theorems~\ref{main} and~\ref{adele} and
Theorem~\ref{odd}\textup{(i), (ii)}, the positive characteristic
hypotheses may be replaced by the following conditions for every
prime $p$.
\begin{equation}\label{modp}
\begin{gathered}
 \F \text{ has a resolution of length }n\text{ by finitely
 generated projective }\F G\text{-modules},\\
 H^i(G;\F G)=0\quad(0\le i<n).
\end{gathered}
\end{equation}
Indeed, over any field $A$ for which $G$ is an orientable
$\PD_n(A)$-group, a finite projective resolution with finitely
generated terms can be shortened to length $n$. If its last nonzero
term is in degree $l>n$, the last differential of the dual complex
is onto and splits. By reflexivity the original differential in
degree $l$ is a split injection. Cancelling these two isomorphic
summands and repeating gives the assertion.
When we use duality with arbitrary coefficients over a field,
we retain the full field hypotheses. In the odd-dimensional
case of Theorem~\ref{odd}, we explain after the local argument
how to recover duality over $\F$ from \eqref{modp}.

As before, put $R=\Z G$. Write $S=\Q G$ and $T=S/R$. We use left resolutions.
The involution $g\mapsto g^{-1}$ converts right modules into left
modules when required. The augmentation ideal of $S$ is finitely
generated by Schanuel's lemma. Its generators involve only finitely
many elements of $G$. If $H$ is the subgroup generated by these
elements, the ideal is generated as a left ideal by the $h-1$ with
$h\in H$. The quotient is both $\Q[G/H]$ and $\Q$, whence $G=H$.
In particular, $G$ is countable and is of type $\FP_1(\Z)$.

Let $P\to\Z$ be a free $R$-resolution with countable bases $X_i$,
where $P_0=R$ with its usual augmentation. If $G$ is of type $\FP_r(\Z)$, we may take $X_i$
finite for $i\le r$. Indeed, by the generalized Schanuel lemma the
successive kernels of any such partial finite free resolution are
finitely generated up to the kernel in degree $r-1$. Thereafter
each kernel is countable. As abelian groups these kernels are free,
so the augmented resolution splits over $\Z$. Thus $A\otimes_{\Z}P$
is a resolution over $AG$ for every field $A$. Write
\[
 C^i(U)=\Hom_R(P_i,U),\qquad
 \delta b=b\partial,\qquad Z^i(U)=\ker(\delta:C^i(U)\to C^{i+1}(U)).
\]
In the unaugmented complex all terms of negative degree are zero.

\begin{lemma}\label{torsion}
The group $D^i$ is torsion-free for $0\le i\le n$. For $0\le i<n$
there is a natural isomorphism
\begin{equation}\label{connecting}
 H^i(G;T)\cong\ker\rho_{i+1}.
\end{equation}
If $X_i$ is finite and $i<n$, then $H^i(G;T)=0$.
\end{lemma}

\begin{proof}
Apply cohomology to multiplication by $p$ on $R$. Since
$R/pR=\F G$, condition~\eqref{modp} gives injectivity of
multiplication by $p$ on $D^i$ for $i\le n$. The exact sequence
$0\to R\to S\to T\to0$ gives \eqref{connecting}, since
$H^i(G;S)=0$ for $i<n$.

For $d>0$, the module $R/dR$ has a finite filtration with factors
$\F G$ for primes dividing $d$. Hence $H^i(G;R/dR)=0$ for $i<n$.
If $X_i$ is finite, the values of any $a\in Z^i(T)$ on $X_i$ lie
in $d^{-1}R/R\cong R/dR$ for some $d$. The same cochain is a
cocycle with values in this submodule, so its class is zero.
\end{proof}

We shall need a consequence of countability in a single degree.
For related results on inverse systems of cohomology groups see
Margolis~\cite[Corollary~A.9]{Mar}.

\begin{lemma}\label{open}
Let $U$ be a countable $R$-module and let $i\ge0$. If
$H^{i+1}(G;U)$ is countable, then for each finite $E\subseteq X_i$
there is a finite $E'\subseteq X_{i+1}$ with the following property.
Every $a\in Z^{i+1}(U)$ vanishing on $E'$ is of the form $\delta b$
with $b|_E=0$. If $H^{i+1}(G;U)$ is uncountable, it has cardinality
$2^{\aleph_0}$.
\end{lemma}

\begin{proof}
Give $C^j(U)=U^{X_j}$ the product topology, with $U$ discrete.
These groups admit complete metrics. Each coordinate of $\delta b$
depends on finitely many coordinates of $b$. Thus $\delta$ is
continuous and $Y=Z^{i+1}(U)$ is closed.

Choose increasing finite subsets $E_l$ exhausting $X_i$, with
$E_0=E$, and put $V_l=\{b\in C^i(U)\mid b|_{E_l}=0\}$. If the
cohomology is countable, each $\delta V_l$ has countable index
in $Y$, since $C^i(U)/V_l$ is countable. By the Baire category
theorem $W_l=\overline{\delta V_l}$ has interior in $Y$. Being a
subgroup, it is open.

Whenever all $W_l$ are open, we have $W_0=\delta V_0$. To see this,
let $a_0\in W_0$ and let $N_l$ be a decreasing neighbourhood basis
of zero in $Y$ consisting of open subgroups. If $a_l\in W_l$, choose
$b_l\in V_l$ by density so that
\[
 a_{l+1}=a_l-\delta b_l\in W_{l+1}\cap N_l .
\]
Each coordinate of $\sum_l b_l$ is a finite sum. Its sum $b$ belongs
to $V_0$ and $\delta b=a_0$ by continuity. Hence $\delta V_0$ is
open in $Y$, which proves the first assertion.

If the cohomology is uncountable, some $W_l$ fails to be open.
Otherwise $\delta V_0=W_0$ would be an open subgroup of $Y$, and
hence of countable index by second countability. The closed subgroup $W_l$ then has empty interior.
The quotient $Y/W_l$ has cardinality $2^{\aleph_0}$. Indeed, in
any nonempty open set choose two points in distinct cosets. By
closedness of $W_l$ they have open neighbourhoods with closures
inside the given set such that no coset meets both closures.
Iterating, with diameters at most $2^{-m}$ at level $m$ in a
complete metric, gives a distinct coset for each infinite binary
sequence. The reverse inequality follows from $|Y|\le2^{\aleph_0}$.
Each coset of $\delta C^i(U)$ meets only countably many cosets of
$W_l$, since $C^i(U)/V_l$ is countable. The assertion follows.
\end{proof}

\begin{proposition}\label{rank}
For $1\le j\le n$, either $\rho_j$ is injective and $D^j$ is
countable, or $\ker\rho_j$ has rank $2^{\aleph_0}$.
\end{proposition}

\begin{proof}
Suppose first that $D^j$ is countable and take $a\in Z^j(R)$ with
$[a]\in\ker\rho_j$. Write $a=\delta b$ with $b\in C^{j-1}(S)$.
Apply Lemma~\ref{open} to $U=R$, $i=j-1$ and $E=\varnothing$.
Only finitely many members of $X_{j-1}$ occur in the boundaries
of the elements of $E'$. Choose $d>0$ so that $db$ takes integral
values on these members. Let $c\in C^{j-1}(R)$ agree there with
$db$ and vanish on the other basis elements. Then $da-\delta c$
vanishes on $E'$ and hence is a coboundary. Thus $d[a]=0$, and
Lemma~\ref{torsion} gives $[a]=0$.

Conversely, the target of $\rho_j$ is zero or $\Q$, so injectivity
implies countability. If $D^j$ is uncountable, Lemma~\ref{open}
gives $|D^j|=2^{\aleph_0}$. The kernel has the same cardinality
since the image is countable. An uncountable torsion-free abelian
group has rank equal to its cardinality, as is seen by tensoring
with $\Q$.
\end{proof}

\section{Finite generation of the next syzygy}\label{v:syzygy}

Set $B=S\otimes_R P$. For a complex $L$ of left $S$-modules put
\[
 L^\vee_i=\Hom_S(L_{n-i},S),\qquad
 (g\lambda)(x)=\lambda(x)g^{-1}\quad(g\in G).
\]
The differential of $L^\vee$ is precomposition with the differential
of $L$. We take the dual in all degrees, including negative degrees.
By adjunction $B^\vee_i=C^{n-i}(S)$. This identification does not
require $P_{n-i}$ to be finitely generated.

\begin{lemma}\label{compare}
There is a chain map $F:B\to B^\vee$ inducing an isomorphism on
$H_0$. Let $1\le r<n$. If $F$ is any chain map defined through
degree $r+1$ and inducing an isomorphism on $H_0$, there are a chain map $J:B^\vee\to B$ and an $S$-homotopy
satisfying
\begin{equation}\label{homotopy}
 1-JF=\partial u+u\partial\qquad\text{in degrees }0,\ldots,r.
\end{equation}
For each $i$, the value of $J_i$ on a cochain is determined by its
values on a finite subset of $X_{n-i}$, where $X_j=\varnothing$ for
$j<0$.
\end{lemma}

\begin{proof}
Let $C$ be a length $n$ resolution of $\Q$ by finitely generated
projective $S$-modules. Rational orientable duality makes $C^\vee$
another such resolution, with augmentation given by the isomorphism
$H^n(G;S)\cong\Q$. Take comparison maps $a:B\to C$ and $b:C\to B$
lifting the identity of $\Q$. They are homotopy inverses. Dualizing
their homotopies shows that $a^\vee$ and $b^\vee$ are also homotopy
inverses. If $f:C\to C^\vee$ lifts the identity, then $a^\vee f a$
gives the required map $F$.

Now let $F$ be any map as in the statement. The map $b^\vee F$
induces an isomorphism $\Q\to\Q$ on $H_0$. Choose a comparison map
$g:C^\vee\to C$ lifting its inverse, and put
\[
 J=b g b^\vee .
\]
Then $JF$ and the identity lift the same map on $\Q$. The usual
comparison homotopy, constructed successively on the projective
modules $B_0,\ldots,B_r$, gives \eqref{homotopy}. Finally,
$(b^\vee)_i$ is restriction along $b_{n-i}:C_{n-i}\to B_{n-i}$.
The images of a finite generating set of $C_{n-i}$ involve only
finitely many basis elements of $B_{n-i}$. This proves the last
assertion.
\end{proof}

\begin{proposition}\label{lift}
Suppose that $G$ is of type $\FP_r(\Z)$, where $1\le r<n$, and
put $k=n-r-1$. Assume that
\begin{equation}\label{criterion}
 H^k(G;T)=0\qquad\text{and}\qquad H^{k+1}(G;T)
 \text{ is countable}.
\end{equation}
Then $G$ is of type $\FP_{r+1}(\Z)$.
\end{proposition}

\begin{proof}
Choose $P$ with $X_0,\ldots,X_r$ finite. Write
$K=\ker(\partial_r:P_r\to P_{r-1})$. Take $F,J,u$ as in
Lemma~\ref{compare}. Choose a finite subset $E$ of $X_k$ determining
$J_{r+1}$, and let $E'\subseteq X_{k+1}$ be given by
Lemma~\ref{open} for $U=T$. Since $X_r$ and $E'$ are finite, there
is a positive integer $d$ such that
\begin{equation}\label{clear}
 (dF_r(x))(y)\in R\qquad(x\in P_r,\ y\in E').
\end{equation}
It suffices to clear denominators for $x\in X_r$, since $R$
is stable under the involution.

Let $z\in K$. Choose $t\in P_{r+1}$ with $\partial t=z$ and put
$w=dF_{r+1}(t)\in C^k(S)$. Then $\delta w=dF_r(z)$. Denote reduction
modulo $R$ by a bar. By \eqref{clear}, $\delta\bar w$ is a
$T$-valued $(k+1)$-cocycle vanishing on $E'$. Hence there exists
$b\in C^k(T)$ such that
\[
 \delta b=\delta\bar w,\qquad b|_E=0.
\]
The vanishing in \eqref{criterion} gives $\bar w-b=\delta c$
for some $c\in C^{k-1}(T)$. When $k=0$ this means $\bar w=b$.
Lift $b$ and $c$ on the free bases to $S$-valued cochains $\beta$
and $\gamma$, choosing $\beta|_E=0$. Thus
\[
 w=v+\beta+\delta\gamma,\qquad v\in C^k(R).
\]
Now $J_{r+1}\beta=0$, and $\partial J_{r+1}\delta\gamma=0$ since
$J$ is a chain map. Applying \eqref{homotopy} to $dz$ gives
\begin{equation}\label{bound}
 dz=\partial J_{r+1}w+d\partial u_r(z)
    =\partial J_{r+1}v+d\partial u_r(z).
\end{equation}

Let $C^k_E(R)$ be the submodule of $C^k(R)$ consisting of cochains
supported on $E$. We may replace $v$ in \eqref{bound} by its
restriction to $E$ extended by zero. In particular
\[
 dK\subseteq L_0=\partial J_{r+1}(C^k_E(R))+d\partial u_r(P_r)
       \subseteq \Q\otimes_{\Z}K.
\]
Both $C^k_E(R)$ and $P_r$ are finitely generated over $R$. Clearing
denominators of the images of their generators gives $e>0$ such
that $L=eL_0$ is a finitely generated $R$-submodule of $K$. Thus
\[
 mK\subseteq L\subseteq K,\qquad m=ed.
\]

The exactness of $P$ after reduction modulo $p$ identifies $K/pK$
with the kernel in degree $r$ of the reduced resolution. The terms
through degree $r$ are finitely generated, so \eqref{modp} and the
generalized Schanuel lemma give finite generation of $K/pK$ over
$\F G$. Write $m=p_1\cdots p_a$ and set $m_0=1$,
$m_i=p_1\cdots p_i$. Multiplication by $m_{i-1}$ maps $K/p_iK$
onto $m_{i-1}K/m_iK$. Thus $K/mK$ and its quotient $K/L$ are
finitely generated. So is $K$, proving the assertion.
\end{proof}

\begin{lemma}\label{end}
If $G$ is of type $\FP_n(\Z)$, then $G$ is an orientable
$\PD_n(\Z)$-group.
\end{lemma}

\begin{proof}
Take $P$ finitely generated through degree $n$ and let $M=\partial_n(P_n)$,
the $n$th syzygy of $\Z$. It is finitely generated over $R$ and
free over $\Z$. Since the projective dimensions of the trivial
modules over $S$ and $\F G$ are at most $n$, both
$\Q\otimes_{\Z}M$ and $M/pM$ are projective over the respective
group rings.

Take an exact sequence $0\to N\to R^a\xrightarrow{q}M\to0$ with
$a$ finite. A rational section of $q$ can be multiplied by an
integer $e>0$ to give an $R$-map $s:M\to R^a$ with $qs=e\,1_M$.
Indeed, we need only clear denominators on a finite generating
set of $M$. Since $e\,1_M$ factors through a projective module,
multiplication by $e$ kills $\Ext_R^1(M,N)$.

On the other hand, a free resolution of $M$ splits over $\Z$ as an
augmented complex. Reducing it modulo $p$ and using adjunction gives
\[
 \Ext_R^1(M,N/pN)\cong
 \Ext_{\F G}^1(M/pM,N/pN)=0 .
\]
Since $N$ is torsion-free over $\Z$, the exact sequence for
multiplication by $p$ on $N$ shows that multiplication by $p$
on $\Ext_R^1(M,N)$ is onto. This holds for every prime $p$, so
multiplication by $e$ is both onto and zero. Hence $q$ splits and
$M$ is projective.

We now have a length $n$ resolution over $R$ by finitely generated
projectives. Dualizing it and tensoring with $\Q$ gives
$\Q\otimes_{\Z}D^i\cong H^i(G;S)$. Lemma~\ref{torsion} yields
$D^i=0$ for $i<n$ and embeds $D^n$ in the trivial right $S$-module
$\Q$. Thus $D^n$ has rank one and trivial $G$-action. It is a
quotient of $\Hom_R(M,R)$, hence finitely generated over $R$.
The action being trivial, it is finitely generated over $\Z$.
Therefore $D^n\cong\Z$ with trivial action, as required.
\end{proof}

\section{Proof of Theorem~\ref{main} and its corollaries}\label{v:proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Proposition~\ref{rank} the two cohomological conditions are
equivalent on any of the indicated ranges. Integral duality implies
all the other conditions. Let $G$ be of type $\FP_s(\Z)$, where
$1\le s\le h$. Only when $s<h$ do we assume in addition that
\begin{equation}\label{joint}
 \ker\rho_j=0\quad(h<j\le n-s+1).
\end{equation}
We prove integral duality. Taking $s=h$ gives the implication
\textup{(ii)}$\Rightarrow$\textup{(i)}, and taking $s=1$ gives
\textup{(iv)}$\Rightarrow$\textup{(i)}.

Suppose inductively that $G$ is of type $\FP_r(\Z)$ with
$s\le r<n$. Put $k=n-r-1$. If $r\ge h$, then $k<k+1\le r$.
Lemma~\ref{torsion} gives $H^k(G;T)=H^{k+1}(G;T)=0$.

Now suppose $r<h$. Then $s<h$ and
\[
 h<k+2=n-r+1\le n-s+1.
\]
Thus $H^{k+1}(G;T)=0$ by \eqref{connecting} and \eqref{joint}.
If $k+1>h$, the same argument gives $H^k(G;T)=0$. Otherwise
$n=2h-1$ and $r=h-1$, so $k=r$ and Lemma~\ref{torsion} gives
$H^k(G;T)=0$ again. Proposition~\ref{lift} now gives
$\FP_{r+1}(\Z)$ in either case. Induction yields $\FP_n(\Z)$,
and Lemma~\ref{end} completes the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{small}]
If $n\le2$, then $h=1$. A finite presentation gives
$\FP_2(\Z)$ by the cellular chain complex of the universal cover of
the presentation complex. This suffices for $n=3,4$. For $n=5$
take $s=2$ in Theorem~\ref{main}. The range reduces to $j=4$.
\end{proof}

For completeness, in dimension zero the augmentation over every
field splits. The image of $1$ under a splitting is an invariant
element of finite support with augmentation $1$. Hence $G$ is finite
and its order is invertible in every field. Thus $G=1$.

\begin{proof}[Proof of Corollary~\ref{obstruction}]
Theorem~\ref{main} gives $1\le r<h$. In the induction step from
$r$ to $r+1$ the only maps used are $\rho_{n-r+1}$ and, when
$n-r>h$, $\rho_{n-r}$. If all the maps so used were injective,
Proposition~\ref{lift} would contradict the maximality of $r$.
The assertion follows from Proposition~\ref{rank}.
\end{proof}

\subsection{A product criterion for integral finiteness}

We give a version of the Bieri--Eckmann product criterion
for finiteness (see \cite{Br}). The assumptions over the prime
fields allow us to rationalize the product and to compute the
dimension at the first failure of finiteness.

Here we do not assume duality until Proposition~\ref{prd:criterion}.
Put $R=\Z G$, $S=\Q G$, $T=S/R$ and
$\mathfrak c=2^{\aleph_0}$. For a module $X$ write
$\Pi_{\mathbb N} X=\prod_{i\ge1}X$. One may instead
take $\Pi_{\mathbb N} X$ to be the ultrapower on the positive integers
for any fixed nonprincipal ultrafilter. Set
\[
        U=\Q\otimes_\Z\Pi_{\mathbb N} R,\qquad V=\Q\otimes_\Z\Pi_{\mathbb N} T .
\]
We use the right action in homology and the left action in
cohomology. Rationalization takes place after forming the
product, so a single denominator must suffice for all coordinates.

\begin{proposition}\label{prd:finite}
Let $G$ be finitely generated and $s\ge1$. Suppose that $G$ is
of type $\FP_{s+1}(\F)$ for every prime $p$. Then $G$ is of type
$\FP_{s+1}(\Z)$ if and only if $H_i(G;U)=0$ for $1\le i\le s$.
More precisely, if $1\le t\le s$ and $G$ is of type $\FP_t(\Z)$
but fails $\FP_{t+1}(\Z)$, then
\[
 H_i(G;U)=0\quad(1\le i<t),\qquad
 \dim_\Q H_t(G;U)=\mathfrak c .
\]
\end{proposition}

\begin{proof}
Take a free left $R$-resolution $P$ of $\Z$. If its terms
through degree $i+1$ are finite free, tensoring them with
$\Pi_{\mathbb N} R$ gives the corresponding terms of $\Pi_{\mathbb N} P$. The functor
$\Pi_{\mathbb N}$ is exact, since preimages can be chosen coordinatewise,
and rationalization is exact. This gives vanishing in degree
$i>0$ whenever $G$ is of type $\FP_{i+1}(\Z)$.

Now choose $P$ finite free through degree $t$ at the first
failure of finiteness. Then $K=\ker\partial_t$ is not finitely
generated over $R$. The resolution splits over $\Z$ after
augmentation, so $K/pK$ is the kernel in degree $t$ after
reduction. It is finitely generated by Schanuel's lemma.
Factoring $d\ge1$ into primes and filtering $K/dK$ gives
successive quotients which are images of the corresponding
$K/pK$. Thus $K/dK$ is finitely generated. It follows that
$dK$ is contained in no finitely generated submodule of $K$,
since the quotient by such a submodule would then be finitely
generated.

Exhaust the countable module $K$ by an increasing sequence
of finitely generated submodules $L_i$. For each $i\ge1$
choose successively $z_{i,1},\ldots,z_{i,i}\in K$ with
\[
         i!\,z_{i,j}\notin L_i+\sum_{k<j}Rz_{i,k}.
\]
For $0<x<1$ put $j_i(x)=1+\lfloor ix\rfloor$. The sequence
$(z_{i,j_i(x)})_i$ defines a cycle in $U\otimes_R P_t$.

Suppose that a combination of these cycles for
$x_1<\cdots<x_m$ bounds. Clearing denominators, take its
coefficients to be integers $a_\nu$ with $a_m\ne0$. A bounding
chain uses finitely many basis elements of $P_{t+1}$, whose
boundaries lie in some $L_b$. Clearing a common denominator
$d>0$ of its coefficients gives
\[
           d\sum_{\nu=1}^m a_\nu z_{i,j_i(x_\nu)}\in L_b
\]
for all $i$, or on a set in the ultrafilter, since $\Pi_{\mathbb N} R$
is torsion-free over $\Z$. Take such an $i\ge b$ large enough
that the $j_i(x_\nu)$ are strictly increasing and $d|a_m|$
divides $i!$. Multiplication by $i!/(da_m)$ contradicts the
choice of the last vector. Thus the classes are independent.
The cardinality of $U\otimes_R P_t$ is at most $\mathfrak c$,
giving equality. The criterion follows since $G$ is of type
$\FP_1(\Z)$.
\end{proof}

\begin{proposition}\label{prd:criterion}
Let $G$ be an orientable $\PD_n$-group over every field,
$n\ge3$, and put $h=\lceil n/2\rceil$. The following
conditions are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ is an orientable $\PD_n(\Z)$-group.
\item $H_i(G;U)=0$ for $1\le i<h$.
\item $H^j(G;V)=0$ for $n-h\le j\le n-2$.
\end{enumerate}
In either test one may replace vanishing by countability.
\end{proposition}

\begin{proof}
Apply Theorem~\ref{main} and Proposition~\ref{prd:finite}
with $s=h-1$. There is an exact sequence
$0\to U\to\Pi_{\mathbb N} S\to V\to0$, since $\Pi_{\mathbb N} S$ is already rational.
A finite resolution by finitely generated projectives over
$S$ shows that $H^j(G;\Pi_{\mathbb N} S)=\Pi_{\mathbb N} H^j(G;S)=0$ for $j<n$.
The coefficient sequence and rational duality give
\[
       H^{n-i-1}(G;V)\cong H^{n-i}(G;U)\cong H_i(G;U)
                         \qquad(1\le i<h),
\]
using coordinatewise inversion to change sides. The dimension
assertion of Proposition~\ref{prd:finite} proves the last claim.
\end{proof}

\section{Passage from fields to localizations of the integers}\label{v:local}

We first prove Theorem~\ref{adele}. It is convenient to allow any
nonempty set $\Pi$ of primes. Write
\[
 A=\bigcap_{p\in\Pi}\Z_{(p)},\quad R_A=AG,\quad
 U=\prod_{p\in\Pi}\widehat R_p,\quad V=\Q\otimes_{\Z} U .
\]
Thus $A=\Z$ for the set of all primes. We regard $R_A$, $S$ and $U$
as subrings of $V$. Each $\widehat R_p$ consists of functions
$G\to\Z_p$ with finite support modulo every power of $p$. In
particular, $\widehat R_p$ is $p$-torsion-free and complete, with
$\widehat R_p/p^m\widehat R_p=R/p^mR$. These assertions follow by
taking coefficients in the inverse limit.

\begin{lemma}\label{square}
There is a short exact sequence of $R_A$-bimodules
\begin{equation}\label{aseq}
 0\longrightarrow R_A\longrightarrow S\oplus U
 \xrightarrow{(s,u)\mapsto s-u} V\longrightarrow0 ,
\end{equation}
where the first map is diagonal. Moreover, $H^j(G;U)=0$ for $j<n$.
If $G$ is of type $\FP_s(A)$, then
\[
 H_i(G;V)=0\qquad (0\le n-i\le s,\ i>0).
\]
\end{lemma}

\begin{proof}
The equality $S\cap U=R_A$ follows by looking at coefficients.
For any positive integer $d$, the map $R\to U/dU$ is onto by the
Chinese remainder theorem applied to the primes in $\Pi$ dividing
$d$. Given $u/d\in V$, take $a\in R$ with $u-a\in dU$. Then
$u/d=a/d+(u-a)/d$, proving exactness.

Let $P^A$ be a free $R_A$-resolution of $A$. Its augmentation splits
over the principal ideal domain $A$, so reduction modulo any $p\in\Pi$
gives a resolution. Fix $p$ and a $j$-cocycle $a_0$ with values in
$\widehat R_p$, where $j<n$. By \eqref{modp} its reduction is a
coboundary. Lift a primitive on the free basis to obtain
$a_0=\delta b_0+p a_1$. Since $\widehat R_p$ has no $p$-torsion,
$a_1$ is a cocycle. Repetition gives $a_i=\delta b_i+p a_{i+1}$
for all $i\ge0$. The sum $\sum_{i\ge0}p^ib_i$ converges on each
basis element and has coboundary $a_0$. For $j=0$ this argument
says that $a_0$ is divisible coefficientwise by every power of $p$
and hence is zero. Taking products proves the assertion for $U$.

If $j\le s$ and $j<n$, take $P^A_j$ finite free. Multiplying any
$V$-valued $j$-cocycle by a common denominator gives a $U$-valued
cocycle. Thus $H^j(G;V)=0$. Rational orientable duality gives
\begin{equation}\label{Vdual}
 H_i(G;V)\cong H^{n-i}(G;V).
\end{equation}
Indeed, if $C$ is a length $n$ resolution of $\Q$ by finitely
generated projective $S$-modules, then $C^\vee$ is another such
resolution. Tensoring $C^\vee$ with $V$ gives the reversed cochain
complex with coefficients in $V$, using the involution to change
sides. This proves the lemma.
\end{proof}

\begin{lemma}\label{glue}
Let $1\le r<n$ and suppose that $G$ is of type $\FP_r(A)$.
Choose $P^A$ finite free through degree $r$ and put
$K_A=\ker\partial_r$. Suppose $H_{r+1}(G;V)=0$. If a finitely
generated submodule $L\subseteq K_A$ satisfies
\begin{equation}\label{gencond}
 \Q\otimes_A L=\Q\otimes_A K_A,\qquad
 L+pK_A=K_A\quad(p\in\Pi),
\end{equation}
then $L=K_A$. Such an $L$ exists if $\Pi$ is finite or if
$H_r(G;V)=0$.
\end{lemma}

\begin{proof}
Keep $P^A$ through degree $r$ and replace the next differential
by a map $D:R_A^a\to P^A_r$ with image $L$, where $a$ is finite.
Continue by a free resolution of $\ker D$ and call the resulting
complex $Y$. Thus $H_r(Y)=K_A/L$ and $S\otimes_{R_A}Y$ is a
resolution of $\Q$. In particular
\[
 H_{r+1}(V\otimes_{R_A}Y)=H_{r+1}(G;V)=0 .
\]
Tensor \eqref{aseq} with $Y$ degreewise. Exactness and the homology
sequence give an injection
\[
 K_A/L\longrightarrow H_r(U\otimes_{R_A}Y).
\]
For $z\in K_A$ and fixed $p\in\Pi$, write $z_0=z$ and successively
$z_i=D x_i+p z_{i+1}$ with $x_i\in R_A^a$ and $z_{i+1}\in K_A$.
Then $z=D(\sum_{i\ge0}p^ix_i)$ over $\widehat R_p$. Since $a$ is
finite, these primitives together give one element of $U^a$.
The injection is therefore zero.

By Schanuel's lemma, $\Q\otimes_A K_A$ and each $K_A/pK_A$ are
finitely generated over their respective group rings. This proves
existence for finite $\Pi$. For infinite $\Pi$ suppose no $L$
satisfies \eqref{gencond}. Exhaust $K_A$ by an increasing sequence
of finitely generated submodules $L_m$ starting with one which
spans rationally. Each $L_m$ fails to generate modulo infinitely
many primes, since finitely many failures could be repaired by
adjoining finitely many elements. Choose distinct $p_m\in\Pi$ and
$z_m\in K_A\setminus(L_m+p_mK_A)$.

As $P^A_r$ is finite free, the family with component $z_m$ at $p_m$
and zero elsewhere is a cycle in $U\otimes_{R_A}P^A$. If
$H_r(G;V)=0$, it bounds over $V$. Clear one integer denominator
$d>0$ in a bounding chain. The boundaries of the finitely many
basis elements occurring in this chain all belong to some $L_b$.
For $m\ge b$ with $p_m\nmid d$, reduction of the $p_m$-component
modulo $p_m$ shows that $z_m$ lies in $L_m+p_m K_A$. Here we use
the injection $K_A/p_m K_A\to P^A_r/p_mP^A_r$ furnished by the
splitting over $A$. This contradiction proves existence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{adele}]
We prove the assertion for $A$ and $V$ as above. Write
$q=\lfloor n/2\rfloor$. If $G$ is an orientable $\PD_n(A)$-group,
apply Lemma~\ref{square} with $s=n$.

Conversely, suppose $H_i(G;V)=0$ for $1\le i\le q$. Start with
$\FP_1(A)$, which holds since $G$ is finitely generated. Given
$\FP_r(A)$, where $1\le r<n$, we claim that both $H_r(G;V)$ and
$H_{r+1}(G;V)$ vanish. Up to degree $q$ this is the hypothesis.
If $r+1>q$, then $n-r-1\le r$, and if $r>q$, then $n-r\le r$.
In either case Lemma~\ref{square} supplies the required vanishing
above $q$. Lemma~\ref{glue} now gives finite generation of $K_A$,
and hence $\FP_{r+1}(A)$.

This proves $\FP_n(A)$. Lemma~\ref{end} holds with $\Z$ replaced
by $A$. Indeed, all the augmented resolutions in that proof split
over $A$, and the primes outside $\Pi$ already act invertibly.
For $p\in\Pi$, \eqref{modp} gives injectivity of multiplication by
$p$ on $H^i(G;R_A)$ for $i\le n$ as in Lemma~\ref{torsion}.
The resulting top cohomology is a finitely generated torsion-free
$A$-module of rank one with trivial action, hence isomorphic to $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{odd}\textup{(i), (ii)}]
Take $n=2r+1$. For any $\Pi$ the given resolution localized at $A$
is finite free through degree $r$. Since $n-(r+1)=r$,
Lemma~\ref{square} gives $H_{r+1}(G;V)=0$.
When $\Pi$ is finite, Lemma~\ref{glue} yields $\FP_{r+1}(A)$.
If $r+1\le t<n$ and
$\FP_t(A)$ holds, then $n-t-1\le t$, so the same two lemmas give
$\FP_{t+1}(A)$. Thus $\FP_n(A)$ holds and the last paragraph of the
proof of Theorem~\ref{adele} gives orientable duality. This proves
\textup{(i)}, even for simultaneous localization at finitely many
primes. To recover the full assertion over $\F$, take the
finite projective resolution over $\Z_{(p)}G$ just obtained
and its reversed dual, both augmented to $\Z_{(p)}$. Both
augmented complexes split over $\Z_{(p)}$. Reduction modulo
$p$ preserves exactness and commutes with taking duals on
finitely generated projectives. This gives orientable
$\PD_n(\F)$.

For \textup{(ii)} use all primes. Enlarge the proposed finite subset
by rational generators chosen in $K$ and by lifts of generators at
the finitely many omitted primes. Its span is $K$ by
Lemma~\ref{glue}, so $G$ is of type $\FP_{r+1}(\Z)$. Apply
Theorem~\ref{main}. Conversely, integral duality implies that $K$
is finitely generated by Schanuel's lemma.
\end{proof}

\begin{proposition}\label{primary}
In the notation of Theorem~\ref{odd}, let $L$ be any finitely
generated submodule of $K$ spanning $\Q\otimes_{\Z}K$ rationally.
Put $W=K/L$. Each $p$-primary component $W_p$ is a finitely
generated $R$-module of bounded exponent. Moreover,
\[
 W_p\ne0 \quad\Longleftrightarrow\quad L+pK\ne K.
\]
If integral duality fails, infinitely many $W_p$ are nonzero for
every such $L$.
\end{proposition}

\begin{proof}
The abelian group $W$ is torsion. Its localization at $p$ is $W_p$,
a finitely generated $\Z_{(p)}G$-module by Theorem~\ref{odd}(i).
A common power of $p$ kills a finite generating set and hence all
of $W_p$. Scalars in $\Z_{(p)}$ then act by integers, proving finite
generation over $R$. Now $W/pW=W_p/pW_p$, and a bounded $p$-group
equal to its own multiple by $p$ is zero. The last assertion follows
from Theorem~\ref{odd}(ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{odd}\textup{(iv)}]
Put $\Pi(A)=\{p:pA\ne A\}$ and fix $L$ as in
Proposition~\ref{primary}. We claim that all three conditions
are equivalent to
\begin{equation}\label{ringtest}
             \#\{p\in\Pi(A):W_p\ne0\}<\infty .
\end{equation}
Suppose first that $G$ is of type $\FP_{r+1}(A)$. The augmented
resolution $P$ splits over $\Z$, so $A\otimes_\Z K$ is the kernel
in degree $r$ after change of coefficients. By Schanuel's lemma
it is finitely generated over $AG$. Its quotient
\[
        A\otimes_\Z W=\bigoplus_p(A\otimes_\Z W_p)
\]
has only finitely many nonzero summands. Such a summand is
zero if $p$ is invertible in $A$. If $p\in\Pi(A)$ and $W_p\ne0$,
it maps onto the nonzero vector space
$(A/pA)\otimes_{\F}(W_p/pW_p)$, by Proposition~\ref{primary}.
This proves \eqref{ringtest} and hence the assertion about
generators, using any finite generating set of $L$.

Conversely, given such a finite subset, adjoin its elements to
the generators of $L$, obtaining a submodule $L'$. Then $K/L'$
has only finitely many nonzero primary components at primes in
$\Pi(A)$. Set $B=\Z[p^{-1}:p\notin\Pi(A)]$. By
Proposition~\ref{primary} applied to $L'$, $B\otimes_\Z(K/L')$
is finitely generated over $BG$, and so is $B\otimes_\Z K$.
Thus $G$ is of type $\FP_{r+1}(B)$. If $\Pi(A)$ is nonempty,
use the module $V$ of Lemma~\ref{square} for this set of primes
and the ring $B$. Suppose that $r+1\le t<n$ and that $G$ is of
type $\FP_t(B)$. Since $0\le n-t-1<n-t\le t$, that lemma gives
\[
                 H_t(G;V)=H_{t+1}(G;V)=0 .
\]
Thus Lemma~\ref{glue} gives $\FP_{t+1}(B)$ even when $\Pi(A)$
is infinite. Induction gives $\FP_n(B)$, and the last paragraph
of the proof of Theorem~\ref{adele} gives orientable duality
over $B$. If $\Pi(A)$ is empty, $B=\Q$ and this duality is given.
A finite projective resolution of $B$ with finitely generated
terms and its reversed dual both split over $B$ after augmentation.
Tensoring them with $A$ over $B$ therefore gives orientable
duality over $A$, with no flatness assumption. Duality implies
$\FP_{r+1}(A)$ by definition.
\end{proof}

Still assuming $n=2r+1\ge3$ and type $\FP_r(\Z)$ as in
Theorem~\ref{odd}, let $E$ be any nonempty set of primes.
The three rings
\[
       \prod_{p\in E}\F,\qquad
       \prod_{p\in E}\Z_p,\qquad
       \prod_{p\in E}\Z_{(p)}
\]
give the same answer, since $\Pi(A)=E$ in each case.
In particular duality over $\prod_p\F$ is equivalent to integral
duality. Each factor gives duality separately.
The examples $J_p\times\Z^{2r-3}$ for $r\ge2$ in
\cite[Corollary~5.4, p.~17]{LW} fail $\FP_2(\Z)$, hence also $\FP_r(\Z)$.
For the coefficient criterion for $J_p$ in dimension four see
\cite[Theorem~C, p.~17]{LW}.

\begin{proposition}\label{prodf}
With the hypotheses and notation of Proposition~\ref{primary},
there are isomorphisms of abelian groups
\[
 \ker\rho_{r+2}\ \cong\ H_r(G;\mathcal E)\
 \cong\ \left(\prod_p W_p\right)\Big/\left(\bigoplus_p W_p\right).
\]
In particular, for $n=3$ this describes the kernel of the map on
top cohomology.
\end{proposition}

\begin{proof}
Use the complex $Y$ in Lemma~\ref{glue} with $A=\Z$ and the given
$L$. Its rationalization resolves $\Q$ even though we no longer
assume the second equality in \eqref{gencond}. Since $Y$ is finite
free through degree $r+1$, we have
\[
 H_r(G;\mathcal E)
 \cong\Q\otimes_{\Z}\prod_p H_r(\widehat R_p\otimes_R Y).
\]
Fix a prime $p$ and put $R'=\Z_{(p)}G$, $K'=\Z_{(p)}\otimes_{\Z}K$.
By Theorem~\ref{odd}(i) and Schanuel's lemma, the localization of
$P$ through degree $r$ extends to a free $R'$-resolution $P'$
with finite terms in all degrees. The complex
$\widehat R_p\otimes_{R'}P'$ is exact in positive degrees. Indeed,
given a cycle, lift a primitive modulo $p$, subtract its boundary
and divide by $p$. Repeat and sum as in Lemma~\ref{square}. The
sums are in the completed chain modules since each term is finite
free. Exactness in degrees $r+1$ and $r$, applied to
$P'_{r+2}\to P'_{r+1}\to K'\to0$, identifies
$\widehat R_p\otimes_{R'}K'$ with the cycles in degree $r$.
Consequently
\[
 H_r(\widehat R_p\otimes_R Y)
 \cong\widehat R_p\otimes_{R'} W_p\cong W_p .
\]
The last isomorphism follows from $p^mW_p=0$ for some $m$ and
$R'/p^mR'\cong\widehat R_p/p^m\widehat R_p$. The torsion subgroup
of $\prod_p W_p$ is $\bigoplus_p W_p$. The quotient is divisible,
since any nonzero integer acts invertibly away from its prime
divisors. This proves the second isomorphism.

By \eqref{aseq}, $\mathcal E/\mathcal A\cong S/R=T$. In the
cohomology sequence of this quotient, $H^{r+1}(G;\mathcal A)=0$
by Lemma~\ref{square}. Also
\[
 H^{r+2}(G;\mathcal A)\longrightarrow H^{r+2}(G;\mathcal E)
\]
is injective. For $r>1$ its source vanishes. For $r=1$ project to
each prime. The resulting map
$H^3(G;\widehat R_p)\to H^3(G;\widehat R_p[1/p])$
is localization, as may be seen using $P'$. Its source has no
$p$-torsion by $H^2(G;\F G)=0$. This gives injectivity since
cohomology commutes with products. We obtain
\[
 H_r(G;\mathcal E)\cong H^{r+1}(G;\mathcal E)
 \cong H^{r+1}(G;T)\cong\ker\rho_{r+2}
\]
by \eqref{Vdual} and \eqref{connecting}.
\end{proof}

\begin{proof}[Proof of the circuit criterion in Corollary~\ref{three}]
Use the Cayley graph with one oriented edge $(g,x)$ from $g$ to
$gx$ for each generator $x$. Edges may be traversed backwards.
Here a circuit is a simple closed edge path, allowing loops and
pairs of parallel edges. The boundary $P_1\to P_0$ of this connected
graph starts a free resolution.
Its kernel $K$ consists of finite integral cycles, and $K/pK$ is
the space of finite cycles modulo $p$.

There are only finitely many circuits of bounded length up to
translation, and each gives an integral cycle. Conversely, every
finite integral cycle is an integral sum of circuits in its support,
as follows by taking a spanning forest of the support and using the
fundamental circuits of the remaining edges. Thus the uniform
length bound is equivalent to the finite subset condition in
Theorem~\ref{odd}(ii). A bound at each individual prime follows
from finite generation of $K/pK$. This proves the criterion.
\end{proof}

\subsection{Arbitrary commutative rings}\label{sec:allrings}

Here $n\ge1$ is arbitrary and $q=\lfloor n/2\rfloor$.
We use the notation and hypotheses of Theorem~\ref{allrings}. For a set $E$ of primes put
$B_E=\Z[l^{-1}:l\text{ prime},\ l\notin E]$, so that
$B_\varnothing=\Q$. Two facts about change of rings will be useful.

First, a resolution of the trivial module by projectives splits
over the coefficient ring after augmentation. Thus type $\FP_s$
passes to every commutative algebra over the coefficient ring.
The same is true of orientable duality, by applying this argument
also to the reversed dual of a finite projective resolution.
Here and below one may shorten such a resolution to length $n$
by splitting off the last term of the dual whenever its top
cokernel is zero. Secondly, type $\FP_s$ descends along a
faithfully flat extension. Indeed, proceed inductively with a
partial finite free resolution. The next kernel becomes finitely
generated after extension by flatness and Schanuel's lemma.
Write its generators as finite sums of elementary tensors.
The finitely many original elements occurring in these sums
generate the kernel, since the quotient by their span becomes
zero after extension. For localizations we shall use the implication
\[
  \FP_{q+1}(B_E)\quad\Longrightarrow\quad
                      \text{orientable }\PD_n(B_E).
\]
For $E\ne\varnothing$ this follows by the induction in the
proof of Theorem~\ref{adele} starting at $q+1$, since all
subsequent vanishings follow from Lemma~\ref{square}. For
$E=\varnothing$ use rational duality.

\begin{lemma}\label{uniformset}
Let $E$ be any set of primes. The following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $H_i(G;V_E)=0$ for $1\le i\le q$.
\item $G$ is an orientable $\PD_n(B_{E\setminus F})$-group
for some finite $F\subseteq E$.
\item $H^j(G;S_E)$ is countable for $n-q<j\le n$.
\end{enumerate}
Each nonzero group in \textup{(i)} has rational dimension
$2^{\aleph_0}$. Moreover \textup{(i)} holds if $E\subseteq\Pi(A)$
and $G$ is of type $\FP_{q+1}(A)$.
\end{lemma}

\begin{proof}
Choose a length $n$ resolution over $\Q G$ by finitely generated
projectives with degree zero term $\Q G$. Indeed, start with the
augmentation, use finite free covers through degree $n-1$
and take the $n$th syzygy, which is finitely generated and
projective by Schanuel's lemma. The resolution has a homotopy
equivalence with its reversed dual. Descend the augmented complex,
the equivalence, its inverse and the homotopies to
$A_0G$ for $A_0=\Z[1/N]$ by clearing denominators in the
idempotents and maps. Denote the complex by $C$. Its
augmentation is exact in degree zero even after reduction
modulo $p\nmid N$, on enlarging $N$. Indeed the augmentation
ideal is generated by the differences $g-1$ for a finite
generating set of $G$. Choose rational preimages under the
first differential and clear their denominators.

Omitting finitely many coordinates does not change $V_E$.
It is rational, since every nonzero integer is invertible
outside finitely many coordinates. Write $C_\Q=\Q\otimes_{A_0}C$.
The complex
\[
 V_E\otimes_{A_0G}C\ \cong\ V_E\otimes_{\Q G}C_\Q
\]
therefore computes $H_*(G;V_E)$, since $C_\Q$ resolves $\Q$.
This uses no exactness of $C$ in positive degrees over $A_0G$.
Tensoring with each term of $C$ commutes with products and
sums by finite projectivity.
As the reduced product is exact, for $i>0$ we have
\[
 H_i(G;V_E)\cong
 \frac{\prod_{p\in E,\ p\nmid N} H_i(\F\otimes_{A_0} C)}
      {\bigoplus_{p\in E,\ p\nmid N} H_i(\F\otimes_{A_0} C)} .
\]
This also proves the dimension assertion. The factors are
countable, and if infinitely many are nonzero, choosing one of
two distinct entries in each of these coordinates gives
continuum many sequences modulo finite changes.

Under \textup{(i)} the augmented reductions are therefore
exact through degree $q$ for all $p\in E$ outside a finite
set $F$ containing the primes of $E$ dividing $N$. At such
a prime, write $C'= \F\otimes_{A_0}C$. In degrees $0\le j\le q$
the maps through degree $q+1$ compute
$H^j(G;\F G)$ on dualizing. Indeed one can continue the partial
resolution by resolving the kernel in degree $q+1$, using zero
terms past the end if necessary. These cohomology groups vanish.
The equivalence with the reversed dual gives $H_{n-j}(C')=0$
for these $j$. Together the ranges give exactness in every
positive degree.

The augmented complex over $B_{E\setminus F}$ is now exact.
Its homology is torsion by rational exactness. At each remaining
prime $p$ its subgroup killed by $p$ is zero by the coefficient
sequence for multiplication by $p$ and exactness of the
reduction one degree higher. The equivalence with the reversed
dual proves \textup{(ii)}.

Under \textup{(ii)}, remove the summands in $F$ from $S_E$.
The remaining countable module admits coefficients in
$B_{E\setminus F}$, so a finite resolution with finitely
generated terms gives countable cohomology. Each removed
summand has countable cohomology by field duality.
This proves \textup{(iii)}. Conversely the coefficient
sequence defining $V_E$, rational duality and inversion give
\[
 H_i(G;V_E)\cong H^{n-i}(G;V_E)
                \lhook\joinrel\longrightarrow H^{n-i+1}(G;S_E)
              \qquad(1\le i\le q).
\]
Indeed cohomology of the product vanishes below $n$.
The dimension assertion proves \textup{(i)}.

Finally suppose $E\subseteq\Pi(A)$ and $G$ has type
$\FP_{q+1}(A)$. For each $p\in E$ choose a residue field $k_p$
of $A$ of characteristic $p$. Compute homology up to degree $q$
with coefficients in the reduced product of the $k_pG$ using
a resolution finite free through degree $q+1$ over $AG$.
The resulting homology is the reduced product of the homology
groups with coefficients $k_pG$, hence zero in positive
degrees in this range. Here an $AG$-resolution of $A$ computes
ordinary group homology for right $AG$-modules, by comparison
with the bar resolution. Choosing $\F$-linear retractions
$k_p\to\F$ exhibits $V_E$ as a direct summand over $\Z G$.
\end{proof}

\begin{lemma}\label{primeblock}
Suppose $A$ has characteristic exactly $p^m$, $m\ge1$.
Then $G$ is of type $\FP(A)$. It is an orientable
$\PD_n(A)$-group precisely when
$H_n(G;\Z/p^m\Z)\to H_n(G;\F)$ is onto.
\end{lemma}

\begin{proof}
Write $B=\Z/p^m\Z$. We recall the lifting argument in
\cite[proof of Proposition~8.4, pp.~25--26]{LW}. Build a free resolution
over $BG$ through degree $n-1$, using finite free covers.
Each successive kernel is projective over $B$ by splitting.
Its reduction is finitely generated by Schanuel's lemma,
so lifts of finitely many generators suffice by nilpotence
of $p$. The $n$th syzygy is projective modulo $p$. Lift an
idempotent for it through the nilpotent ideal $pBG$ and map
the resulting finite projective to the syzygy by lifting
the isomorphism modulo $p$. The map is surjective by
nilpotence. It splits over $B$, so its kernel is zero modulo
$p$, and hence zero. This gives a length $n$ resolution $P'$
by finitely generated projectives.

Filter $BG$ by powers of $p$. Field duality gives zero
cohomology off degree $n$ and a top group $L$ of order $p^m$.
The top cokernel commutes with reduction, whence $L/pL\cong\F$.
Thus $L$ is free of rank one over $B$, with a right action
given by a character $\lambda:G\to B^\times$. The dual
complex augmented to $L$ splits over $B$. Extension to $A$
therefore gives top module $A\otimes_B L$ and zero elsewhere.
Since $B\to A$ is injective, the extended character is trivial
exactly when $\lambda$ is trivial.

By finite projectivity there is a natural identification
\[
 H_n(G;B)=\Hom_{(BG)^{\mathrm{op}}}(L,B).
\]
Indeed apply the evaluation isomorphism of each term of $P'$
against its dual and take the kernel of the last boundary.
This commutes with the map to the corresponding calculation
modulo $p$. A homomorphism nonzero on reduction sends a basis
element of $L$ to a unit of $B$, forcing $\lambda=1$.
Conversely when $\lambda=1$ such a homomorphism exists.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{allrings}]
Lemma~\ref{uniformset} gives the equivalence in \textup{(i)}
with the countability test. Under \textup{(i)}, part
\textup{(ii)} of that lemma implies
that $E_0=\Pi\cap\mathcal L(G)$ is finite, by extension of
scalars. Suppose $G$ is of type $\FP_{q+1}(A)$. We have
\textup{(i)}. If $p\in\Pi$ and the powers of $pA$ never
stabilize, set
\[
 B=(\Z_{(p)}\otimes_\Z A)/(\text{additive torsion}).
\]
The torsion is an ideal. The image of $p$ in $B$ is not a unit.
Otherwise clearing the torsion and denominators would give
$s p^k\in p^{k+1}A$ for some $k\ge0$ and $s$ prime to $p$.
B\'ezout's identity gives $p^k A=p^{k+1}A$, a contradiction.
Thus $B$ is faithfully flat over $\Z_{(p)}$, being torsion-free
with $B/pB\ne0$. Type $\FP_{q+1}$ passes from $A$ to $B$ and
descends to $\Z_{(p)}$. The observation preceding
Lemma~\ref{uniformset} gives $p\notin\mathcal L(G)$, proving
\textup{(ii)}.

Conversely, assume \textup{(i)} and \textup{(ii)}.
For $p\in E_0$ put $m=m_p(A)$. Write $p^m=p^{2m}b$ in $A$.
Then $e=p^m b$ is idempotent and $p^m A=eA$. On $eA$ the
prime $p$ is invertible and $(1-e)A\cong A/p^m A$ has
characteristic exactly $p^m$ by minimality of $m$.
The idempotents $1-e$ for distinct primes are orthogonal,
since their product is killed by relatively prime integers.
Splitting off these finitely many factors leaves a factor
$A'$ in which all primes of $E_0$ are invertible. Omit a
zero factor throughout.

Put $E=\Pi\setminus E_0$. Here $V_E=V_\Pi$ up to the canonical
isomorphism obtained by dropping finitely many coordinates.
We claim orientable duality over
$B_E$. By Lemma~\ref{uniformset} it holds over $B_{E\setminus F}$
for some finite $F\subseteq E$, and it holds over $\Z_{(p)}$
at every $p\in F$ by definition. The finite product of these
localizations is faithfully flat over $B_E$, since their
spectra cover its spectrum. Thus $\FP_{q+1}$ descends to
$B_E$, proving the claim. Extension gives duality over $A'$.
On the other factors use Lemma~\ref{primeblock}. Resolutions
and their duals over a finite product are obtained componentwise.
This proves both the finiteness assertion and the orientation
test. Finally $\FP(A)$ implies $\FP_{q+1}(A)$ by definition.
\end{proof}

\smallskip\noindent\emph{An example with two factors.}
Let $A=\Q\times\Z/p^m\Z$, where $m\ge1$. Then
$\Pi(A)=\{p\}$, $V_{\Pi(A)}=0$ and $m_p(A)=m$, since
$p^j A=\Q\times p^j(\Z/p^m\Z)$. Thus $G$ is of type $\FP(A)$.
By Lemma~\ref{primeblock}, orientable duality over $A$ is
equivalent to surjectivity of
\[
              H_n(G;\Z/p^m\Z)\longrightarrow H_n(G;\F).
\]
If $p\notin\mathcal L(G)$, a generator over $\Z_{(p)}$
reduces to a generator over $\F$, so the test is automatic.
For $m=1$ the map is the identity even at an exceptional prime.

For $A=\prod_p\F$ one has $m_p(A)=1$ for every $p$, so
Lemma~\ref{uniformset} gives the assertion following
Theorem~\ref{allrings}. For $A=\prod_p\Z_p$ one has $m_p(A)=\infty$ at every
prime. Thus duality over $A$ forces $\mathcal L(G)$ to be
empty and the proof gives duality over $\Z$.
The same argument applies to the product of the $\Z_{(p)}$.

The orientation test can be expressed in integral homology.
Put $D=H_n(G;\Z)$ and $Y=H_{n-1}(G;\Z)$. By
Proposition~\ref{cdform} below, $D$ is torsion-free of rank one.
Thus $D_{(p)}$ is isomorphic to $\Z_{(p)}$ or $\Q$, according
as the denominators at $p$ are bounded or unbounded after
embedding $D$ in $\Q$. In the first case reduction on top
homology is onto for every $m$, since $D/pD\cong\F$ injects into the one-dimensional
space $H_n(G;\F)$ by universal coefficients and its map
factors through $H_n(G;\Z/p^m\Z)$. In the second case the universal coefficient
sequence identifies reduction with
\[
          p^{m-1}:Y[p^m]\longrightarrow Y[p].
\]
Indeed $D/p^mD=0$, and the reduction of cyclic coefficients
lifts to multiplication by $p^{m-1}$ in degree one of their
two-term resolutions. Here $Y[p]\cong\F$. The $p$-primary
torsion of $Y$ is cyclic of order $p^b$ or a Pr\"ufer group.
To see this, every nonzero finitely generated subgroup of this
torsion is cyclic, since its subgroup killed by $p$ has order
$p$. Thus the cyclic subgroups are nested, with at most one
of each order. The test is $m\le b$ in the finite case and
holds for all $m$ in the Pr\"ufer case.

There is a further simplification if the abelianization of $G$
is finite. The top cokernels in Lemma~\ref{primeblock} commute
with reduction from $p^{m+1}$ to $p^m$. Thus their characters
are reductions of a homomorphism $G\to 1+p\Z_p$. For odd $p$
this group is torsion-free, and for $p=2$ its torsion consists
of $1,-1$. Indeed the binomial theorem gives
$v_p((1+x)^p-1)=v_p(x)+1$ for nonzero $x\in p\Z_p$ when $p$
is odd and for $x\in4\Z_2$ when $p=2$. Taking powers prime
to $p$ preserves the valuation of the difference from $1$.
For $p=2$ multiply a unit by a sign to put it in $1+4\Z_2$.
Hence the only possible further test is reduction from $4$
to $2$ when $2\in\Pi(A)\cap\mathcal L(G)$ and $m_2(A)\ge2$. In particular, if
the abelianization has finite odd order, type $\FP(A)$ alone
implies orientable duality over $A$.

\subsection{The integral cohomological dimension}\label{v:top}

For an abelian group $Y$ write $Y_{(p)}=\Z_{(p)}\otimes Y$ and
$Y_\Q=\Q\otimes Y$. For a left $R$-module $X$ let $X_G$ denote
its coinvariants. The next calculation uses only duality over
fields. In particular there is no finiteness assumption in the
middle dimension.

\begin{proposition}\label{cdform}
Let $G$ be an orientable $\PD_n$-group over every field, $n\ge1$.
Then $D=H_n(G;\Z)$ is torsion-free of rank one. For every left
$R$-module $X$, with $Y=X_G$, there is a natural isomorphism
\[
             H^{n+1}(G;X)\cong\Ext^1_\Z(D,Y).
\]
In higher degrees the cohomology vanishes. Moreover,
\[
 \operatorname{cd}_\Z G=n
   \quad\Longleftrightarrow\quad D\cong\Z
   \quad\Longleftrightarrow\quad \rho_n\ne0.
\]
Otherwise $\operatorname{cd}_\Z G=n+1$.

If in addition $D_{(p)}\cong\Z_{(p)}$ for every $p$, choose
$0\ne c\in D$ and define $h_p$ by $\Z_{(p)}c=p^{h_p}D_{(p)}$.
Then
\begin{equation}\label{cdquot}
 H^{n+1}(G;X)\cong
 \left(\prod_p Y_{(p)}/p^{h_p}Y_{(p)}\right)\Big/\operatorname{im}Y
\end{equation}
with the diagonal map from $Y$. In this case, if $D$ is not cyclic,
augmentation induces the first isomorphism in
\[
 H^{n+1}(G;R)\cong H^{n+1}(G;\Z)
        \cong\Q/\Z\ \oplus\ \Q^{(2^{\aleph_0})}.
\]
\end{proposition}

\begin{proof}
Rational duality gives the rank of $D$. For $i\ge n$, the
vanishing of $H_{i+1}(G;\F)$ gives $H_i(G;\Z)[p]=0$ for every
prime. Thus $D$ is torsion-free and $H_i(G;\Z)=0$ for $i>n$.

First let $X$ be free as an abelian group, possibly of infinite
rank. Write $\widehat X_p=\varprojlim_j X/p^jX$ and
$B(X)=\prod_p\widehat X_p$. Each completion is torsion-free
and reduces modulo $p^j$ to $X/p^jX$, as is seen on a basis
by using $p$-adic coefficients of finite support modulo every
$p^j$. The Chinese remainder theorem gives
$X/dX\cong B(X)/dB(X)$ for every $d>0$. Hence
\[
 0\longrightarrow X\longrightarrow X_\Q\oplus B(X)
      \longrightarrow B(X)_\Q\longrightarrow0
\]
is exact, with the diagonal and difference maps. Indeed the
displayed reduction isomorphism gives both surjectivity of
the difference map and $X_\Q\cap B(X)=X$ inside $B(X)_\Q$.

We have $H^j(G;\widehat X_p)=0$ for $j>n$. Reduce a cocycle
modulo $p$, lift a primitive, subtract its coboundary and
divide by $p$. This is possible since $\operatorname{cd}_{\F}G=n$.
Iteration gives a primitive by summing on each basis element
as in Lemma~\ref{square}. Thus $H^{n+1}(G;X)$ is the cokernel of
\begin{equation}\label{completedcd}
 H^n(G;X_\Q)\oplus\prod_p H^n(G;\widehat X_p)
       \longrightarrow H^n(G;B(X)_\Q),
\end{equation}
and $H^j(G;X)=0$ for $j>n+1$. The last vanishing holds for
arbitrary $X$ by taking a surjection from a free $R$-module,
whose kernel is free over $\Z$.

Now let $F$ be free over $R$, put $Y=F_G$, and write
$I=\ker(F\to Y)$. All three groups are free abelian and the
sequence splits over $\Z$, hence remains exact on completion.
In particular
$H^n(G;\widehat F_p)\to H^n(G;\widehat Y_p)$ is onto, since
$H^{n+1}(G;\widehat I_p)=0$. Also
\[
                   (\widehat F_p)_G\cong\widehat Y_p .
\]
Indeed, if $S_0$ is a finite generating set of $G$, every
element of $I$ is a sum $\sum_{s\in S_0}(s-1)x_s$. Given an
element of $\widehat I_p$, use this formula modulo $p$,
subtract and divide the remainder by $p$ in $\widehat I_p$.
Summing the successive coefficients in $\widehat F_p$ proves
the same formula there. As $S_0$ is finite, coinvariants
commute with products. Rational duality in degree $n$ now
shows that $F\to Y$ induces isomorphisms on the first summand
and the target of \eqref{completedcd}. On cokernels we obtain
\[
                H^{n+1}(G;F)\ \cong\ H^{n+1}(G;F_G).
\]
Both functors $X\mapsto H^{n+1}(G;X)$ and
$X\mapsto H^{n+1}(G;X_G)$ are right exact by the dimension
bound. A free presentation extends the isomorphism induced by
$X\to X_G$ to all $X$. The universal coefficient theorem with
trivial coefficients gives the asserted Ext group.

Since $\operatorname{cd}_\Q G=n$, cyclicity of $D$ now gives
$\operatorname{cd}_\Z G=n$. In the latter case the augmentation
and the universal coefficient theorem give surjections
\[
          D^n\twoheadrightarrow H^n(G;\Z)
              \twoheadrightarrow\Hom_\Z(D,\Z).
\]
Moreover $D$ embeds in the coinvariants of the last term of a
length $n$ projective resolution. Those coinvariants are a
direct summand of a free abelian group. Hence $D\cong\Z$, and
a class evaluating to $1$ on a generator has nonzero rational
image. Conversely rational duality identifies augmentation
$H^n(G;S)\to H^n(G;\Q)$ with the isomorphism on coinvariants.
Thus $\rho_n\ne0$ gives a nonzero homomorphism $D\to\Z$.
It is injective since $D$ is torsion-free of rank one, proving
cyclicity.

Assume now that $D_{(p)}\cong\Z_{(p)}$ at every prime.
This holds under Theorem~\ref{odd} by part \textup{(i)} and
flat base change in homology.
Identify $D$ with a subgroup of $\Q$ by sending $c$ to $1$.
The torsion group $D/\Z c$ has $p$-part cyclic of order $p^{h_p}$
by localization. Its generator can be taken to be the class of
$1/p^{h_p}$, since a subgroup of $\Q/\Z$ of that order is unique.
In the sequence obtained by applying $\Hom_{\Z}(-,Y)$ to
$0\to\Z c\to D\to D/\Z c\to0$, the connecting map sends
$y$ to $(y\bmod p^{h_p}Y)_p$ with these choices. This proves
the other isomorphism, since $Y/p^kY=Y_{(p)}/p^kY_{(p)}$.

If only finitely many $h_p$ are positive, $D/\Z c$ is finite
and $D$ is cyclic. Otherwise this quotient is infinite and $D$
is not cyclic. For $X=R$ and $X=\Z$ augmentation induces the
identity on $Y=\Z$.

In the noncyclic case write $P=\prod_p\Z/p^{h_p}\Z$ and
$E=P/\Z$, the diagonal map being injective. Multiplication by a
prime $q$ gives an exact sequence
\[
 0\to P[q]\to E[q]\to\Z/q\Z\to P/qP\to E/qE\to0.
\]
If $h_q>0$ the map $\Z/q\Z\to P/qP$ is an isomorphism and
$P[q]$ has order $q$. Otherwise $P[q]=P/qP=0$. Thus $E$ is
divisible with $E[q]$ of order $q$ at every prime. Infinitely many
factors of $P$ are nontrivial, so $|E|=|P|=2^{\aleph_0}$.
The structure theorem for divisible abelian groups and this cardinality
give the stated decomposition.
\end{proof}

\begin{proposition}\label{cup3}
Let $G$ be an orientable $\PD_3$-group over every field and put
$D=H_3(G;\Z)$. For every subgroup $H\le G$ there is an isomorphism
\begin{equation}\label{allsub}
 H_2(H;\Z)\ \cong\ D\otimes_{\Z}H^1(G;\Z[G/H]).
\end{equation}
The second factor is free abelian of at most countable rank.
If some $H$ admits a nonzero homomorphism $H_2(H;\Z)\to\Z$,
then $\operatorname{cd}_{\Z}G=3$. This holds, for instance,
if two classes of degree one on a finite-index subgroup have
nonzero cup product over $\Q$.
\end{proposition}

\begin{proof}
For any $R$-module $M$ torsion-free over $\Z$, cap product gives
\[
             D\otimes_{\Z} H^1(G;M)\longrightarrow H_2(G;M).
\]
It is an isomorphism at every localization by Theorem~\ref{odd}(i).
Indeed a derivation into $M_{(p)}$ can be multiplied by one integer
prime to $p$ to take values in $M$, by clearing denominators on
a finite generating set. The same holds for inner derivations,
and $M$ embeds in $M_{(p)}$. Hence $H^1$ here commutes with
localization. This proves the integral isomorphism. Take
$M=\Z[G/H]$ and apply Shapiro's lemma.

Write $\Omega=G/H$. Evaluating a derivation at the coset $H$
on elements of $H$ gives a map
\[
          H^1(G;\Z[\Omega])\longrightarrow\Hom(H,\Z).
\]
Its image is countable, since the values on a finite generating
set of $G$ determine a derivation. Any countable subgroup of
$\prod_H\Z$ is free abelian. Indeed every subgroup of finite
rank embeds under a finite coordinate projection in some $\Z^m$,
by separating a basis of its rational span. In a countable subgroup
take the intersections with the rational spans of the first $j$
elements in an enumeration. These are finitely generated free
abelian groups, and successive quotients are torsion-free, hence
free. Splitting successively proves the assertion.

The kernel consists of the classes of $g\mapsto ga-a$ with $a$
an integer-valued function on $\Omega$ changing along only
finitely many edges of the left Schreier graph. In fact, for a
derivation $b$ mapping to zero put $a(gH)=b(g^{-1})(H)$.
This is well defined and $b(g)=ga-a$. Such functions are taken
modulo the constants and the finitely supported functions. For
finite $\Omega$ the kernel is zero. Otherwise exhaust the graph by
finite vertex sets. At each stage use one integer for each infinite
component of the complement, modulo the constant vectors. This
gives a finite-rank free abelian group. On passing to the next
stage each old component has at least one infinite descendant
by local finiteness. The map repeating its value on its descendants
has a retraction obtained by choosing one descendant for each
old component. The union of these split inclusions is the stated
kernel and is free. Since the image is also free the assertion
follows.

A nonzero map $H_2(H;\Z)\to\Z$ now gives a nonzero map $D\to\Z$.
A torsion-free group of rank one admitting such a map is infinite
cyclic. Apply Proposition~\ref{cdform}. For the last assertion,
the finite-index subgroup is finitely generated, so both
degree-one classes become integral after clearing denominators.
Their product evaluates nontrivially on some integral two-cycle
by the universal coefficient theorem over $\Q$.
\end{proof}

Even when $H_3(G;\Z)$ is cyclic, Proposition~\ref{cdform} does
not settle the question of finite generation of the cycle module.
Proposition~\ref{prodf} concerns a different group, in degree three.

\subsection{Consequences in cohomological dimension four}

In this subsection let $G$ be an orientable $\PD_3$-group over
every field and suppose that $\operatorname{cd}_{\Z}G=4$.
Put $D=H_3(G;\Z)$, and let $k$ be a field of characteristic zero.
We use the restriction on the denominators of an integral
cohomology class, first with a lattice of coefficients and then
with the coefficients of a representation.

\begin{lemma}\label{coefficient}
Let $H\le G$ and let $B\subseteq k$ be a finitely generated
$\Z$-algebra. Let $M$ be a finite free $B$-module with a $B$-linear
action of $H$. Then the coefficient map
\[
             H^2(H;M)\longrightarrow H^2(H;k\otimes_B M)
\]
is zero.
\end{lemma}

\begin{proof}
First $\Hom_{\Z}(D,B)=0$. Otherwise a nonzero element $c$ of $D$
has nonzero image $b$. By Proposition~\ref{cdform}, $c$ is
divisible in $D$ by infinitely many primes. Indeed $c\in pD_{(p)}$
implies $c\in pD$ by reduction modulo $p$. All these primes
would be units in $B[1/b]$. To see that this is impossible, take a
transcendence basis $T$ of $\operatorname{Frac}B$ over $\Q$.
Represent this field by multiplication matrices over $\Q(T)$,
using its finite degree. The entries for finitely many ring
generators of $B[1/b]$ belong to $\Z[T,1/f]$ for a single
nonzero polynomial $f\in\Z[T]$. If $1/p$ belongs to this ring
then $p$ divides every coefficient of $f$, which can hold for
only finitely many primes.

Let $M^*=\Hom_B(M,B)$ with the contragredient action. The cap
product argument of Proposition~\ref{cup3} applied to the
torsion-free induced module and Shapiro's lemma give
\[
 H_2(H;M^*)\cong D\otimes_{\Z}
            H^1(G;\Z G\otimes_{\Z H}M^*).
\]
Here and below we use inversion to pass from left to right
modules in homology. Thus every homomorphism
$H_2(H;M^*)\to B$ is zero. In particular every class in
$H^2(H;M)$ has zero evaluation on these cycles. The field $k$
is flat over $B$, being a field extension of its fraction field.
Consequently these cycles span $H_2(H;k\otimes_B M^*)$ over $k$.
Over $k$ the cochain complex with coefficients in $k\otimes_B M$
is the vector space dual of the chain complex with coefficients
in $k\otimes_B M^*$. Evaluation therefore detects every class,
which proves the assertion.
\end{proof}

The lemma does not say that the target vanishes. In particular
one cannot commute extension of scalars with cohomology in
degree two without further hypotheses.

\begin{proposition}\label{repjump}
Let $H\le G$ be finitely generated. For $d\ge1$ let
$\mathcal R_d(H)$ be the scheme of representations of $H$ in
$\mathrm{GL}_d$ over $k$. Then $\mathcal R_d(H)$ is smooth.
The spaces of derivations $Z^1(H;k^d_\rho)$ form a vector bundle
on this scheme. In particular their dimension is constant on
each connected component. On the component of the trivial
representation it equals $d\,b_1(H)$, where
$b_1(H)=\dim_\Q H_1(H;\Q)$.
\end{proposition}

\begin{proof}
Choose generators $x_1,\ldots,x_s$ of $H$. Impose all their
word relations on $\mathrm{GL}_d^s$. The coordinate ring is
Noetherian, so the resulting scheme is of finite type even if
the group is not finitely presented. We may extend $k$ to its
algebraic closure. The conclusion about the rank at the trivial
representation then descends, as do smoothness and local freeness by faithful
flatness.

Consider a surjection $A'\to A$ of commutative local Artin
$k$-algebras
with residue field $k$ and kernel $I$ killed by the maximal
ideal of $A'$. We require two lifting assertions.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item A representation over $A$ lifts to one over $A'$.
\item Given a representation over $A'$, every derivation with
values in its reduction over $A$ lifts to a derivation over $A'$.
\end{enumerate}

For \textup{(i)}, choose invertible lifts of the generator matrices
and use a fixed word for each $h\in H$ to give matrices $T_h$,
taking $T_1=1$. Then
\[
                T_hT_lT_{hl}^{-1}=1+c(h,l)
\]
with $c(h,l)\in\operatorname{Mat}_d(I)$. As $I^2=0$, associativity
gives the two-cocycle identity with the conjugation action of the
residual representation. Choose a basis of $A'$ over $k$ adapted
to $I$. The structure constants, coordinates of the unit and
entries of the finitely many lifted generators and their inverses
lie in one finitely generated $\Z$-subalgebra $B\subseteq k$.
Include also the residual generator matrices and their inverses.
All values of $c$ therefore lie in the $B$-span of the chosen
basis of $\operatorname{Mat}_d(I)$, which is stable under $H$.
By Lemma~\ref{coefficient}, $c=\delta a$ over $k$. Replacing
$T_h$ by $(1-a(h))T_h$ gives the required representation.

For \textup{(ii)} write $T_h$ for the given representation.
Lift the values of the derivation on the generators and extend
on the free group by the derivation rule. Evaluating at the
chosen words gives lifts $v_h$. Then
\[
             v_h+T_hv_l-v_{hl}\in I^d
\]
is a two-cocycle for the residual action. As above, adjoining
the finitely many coordinates of the lifted values on the
generators to $B$ suffices for all words. Lemma~\ref{coefficient}
again makes this cocycle a coboundary. Subtracting a primitive
proves \textup{(ii)}. To see smoothness from \textup{(i)}, at a closed
point present the completed local ring as a quotient of
$P=k[[t_1,\ldots,t_e]]$ with kernel contained in the square of
the maximal ideal $\mathfrak n$ of $P$, using a basis of the
cotangent space. The map to $P/\mathfrak n^2$ lifts successively
to $P/\mathfrak n^j$ by \textup{(i)} and hence to $P$. The
resulting endomorphism of $P$ is the identity to first order,
so it is invertible by successive substitution. Thus the
presentation has zero kernel. The local ring is regular, proving
smoothness over the algebraically closed field.

For clarity we prove local freeness directly. A derivation on the
free group is given by $sd$ coordinates on the generators. The
condition that it kill each relator is linear in these coordinates,
with coefficients in the coordinate ring of $\mathcal R_d(H)$.
The submodule generated by all the rows is finitely generated,
so one finite matrix $T$ gives these conditions after any base
change. At a closed point let $R_0$ be the local ring with maximal
ideal $\mathfrak m$ and let $a$ be the residual rank of $T$.
Reduce $T$ over $R_0$ by an invertible $a$-rowed minor to a block
identity and a remaining block $T_0$ zero modulo $\mathfrak m$.
By \textup{(ii)} a basis of the residual kernel lifts to kernel
vectors modulo every $\mathfrak m^j$, successively. On the last
$sd-a$ coordinates these vectors form an invertible matrix.
Thus $T_0=0$ modulo every $\mathfrak m^j$, whence $T_0=0$ in
$R_0$ by the Krull intersection theorem. These reductions hold
in a neighbourhood of the point. The neighbourhoods cover the
scheme, since a nonempty closed subset has a closed point.
This proves the assertion on the bundle. At the trivial
representation the derivations are homomorphisms to $k^d$,
which gives the stated rank.
\end{proof}

\begin{proposition}\label{alex}
Let $H\le G$ be finitely generated, $\chi:H\to\Z$ an epimorphism
and $K_\chi=\ker\chi$. Let $t$ act on the homology of $K_\chi$
by conjugation by a lift of $1$. Then
\[
 H_1(K_\chi;\Q)\ \cong\ \Q[t,t^{-1}]^{\,b_1(H)-1}.
\]
In particular, for every $j\ge1$,
\begin{equation}\label{cycgrowth}
          b_1(\chi^{-1}(j\Z))=1+j(b_1(H)-1).
\end{equation}
More generally, if $U$ is the kernel of an epimorphism from
$H$ onto a finite abelian group which factors through the
torsion-free abelianization of $H$, then
$b_1(U)=1+[H:U](b_1(H)-1)$.
\end{proposition}

\begin{proof}
Work first over $\mathbb C$. The characters of $H$ trivial on
the torsion of its abelianization form a connected torus.
For each $\lambda\in\mathbb C^\times$, Proposition~\ref{repjump}
gives
\[
 \dim_{\mathbb C} Z^1(H;\mathbb C_{\lambda^\chi})=b_1(H).
\]
Write $L=\mathbb C[t,t^{-1}]$ and $V=H_1(K_\chi;\mathbb C)$.
Choosing a lift $s$ of $1$ splits $H=K_\chi\rtimes\langle s\rangle$.
A derivation is determined by an arbitrary value on $s$ and an
$L$-linear map $V\to L/(t-\lambda)$. Conversely these data give
a derivation, by the conjugation relation. Thus the dimension of
$\Hom_L(V,L/(t-\lambda))$ is $b_1(H)-1$ at every $\lambda$.
The module $V$ is finitely generated, since after adjoining $s$
to the generators and multiplying each generator by a power of
$s$ we obtain finitely many elements whose conjugates by powers
of $s$ generate $K_\chi$. The structure theorem over the principal
ideal domain $L$ gives the asserted rank and excludes every
torsion factor, since such a factor would increase the dimension
at a root. The same holds over $\Q$ by extension of scalars.

For the last assertion put $F=H/U$. By Shapiro's lemma
$H^1(U;\mathbb C)\cong H^1(H;\mathbb C[F])$. The regular
representation is a sum of the $|F|$ characters in question,
each occurring once. The space of inner derivations has dimension
one on every nontrivial character and zero on the trivial one.
Summing gives $b_1(H)+(|F|-1)(b_1(H)-1)$. This includes
\eqref{cycgrowth}.
\end{proof}

Consequently a singular representation scheme in characteristic
zero, a jump in the dimension of the derivations on a connected
component, or a failure of \eqref{cycgrowth} for a finitely
generated subgroup rules out cohomological dimension four. These
tests alone do not settle integral duality in dimension three.

\subsection{Pro-\texorpdfstring{$p$}{p} completions and torsion in covers}

We continue to assume that $G$ is an orientable $\PD_3$-group
over every field and that $\operatorname{cd}_{\Z}G=4$.
The next result gives the rank formula of
Proposition~\ref{alex} for subgroups arising from finite
$p$-groups, including nonabelian quotients.

\begin{proposition}\label{prf:free}
Let $H\le G$ be finitely generated, $b=b_1(H)$ and
$m=|\operatorname{tors}H_1(H;\Z)|$. For every prime $p\nmid m$
the pro-$p$ completion $\widehat H_p$ is free pro-$p$ of rank $b$.
For each such $p$ and each inverse image $U$ of a subgroup
of a finite $p$-group quotient of $H$, we have
\[
             b_1(U)=1+[H:U](b-1),\qquad H_1(U;\Z)[p]=0 .
\]
\end{proposition}

\begin{proof}
Put $A=\Z[1/m]$. By Propositions~\ref{cdform} and~\ref{cup3},
$H_2(H;\Z)$ is a direct sum of copies of the noncyclic rank-one
group $D=H_3(G;\Z)$. Every nonzero element of $D$ is divisible
by infinitely many primes, so $\Hom_\Z(D,A)=0$. Also
$\Ext^1_\Z(H_1(H;\Z),A)=0$. Universal coefficients give
$H^2(H;A)=0$ for the trivial action.

Choose $h_1,\ldots,h_b$ lifting a basis of the torsion-free
abelianization of $H$. In the ring of noncommutative formal
power series over $A$ in $X_1,\ldots,X_b$, let $I$ be the
ideal of series with zero constant term. Abelianization gives
a map $H\to (1+I)/(1+I^2)$ taking $h_j$ to $1+X_j$ modulo
$I^2$. For $k\ge2$ the projection
\[
      (1+I)/(1+I^{k+1})\longrightarrow(1+I)/(1+I^k)
\]
has central kernel $I^k/I^{k+1}$, finite free over $A$.
Its pullback along the map from $H$ splits by the vanishing
of $H^2(H;A)$. Correct the lift on the $h_j$ by multiplying
it by a homomorphism from the free abelian quotient to this
kernel. Thus $h_j$ maps to $1+X_j$ at every stage. Pass to
the limit and reduce coefficients modulo $p$.

The resulting group of series with constant term one over
$\F$ is pro-$p$, by the degree filtration. Thus the map
extends to $\widehat H_p$. The $h_j$ topologically generate
$\widehat H_p$ since their images span $H_1(H;\F)$.
Indeed, in a finite $p$-group every maximal proper subgroup
is normal of index $p$. Let $F$ be the abstract free group
on $b$ letters. The resulting surjection
$\widehat F_p\to\widehat H_p$ is injective. To see this,
take any finite $p$-group quotient $P$ of $F$, and let $g_j$
be the images of the letters. Substitution $X_j=g_j-1$
in $\F P$ is defined since the augmentation ideal is nilpotent.
For the latter assertion take a central element $z$ of order
$p$ when $P\ne1$. By induction a power of the augmentation
ideal lies in $(z-1)\F P$, whose $p$th power is zero.
The substitution recovers the quotient map to $P$ on the
free generators and hence on $\widehat F_p$ by continuity.
These quotients separate points.

Write $N$ for the kernel of the given quotient of $H$, so
$N\le U$. For $V$ normal of $p$-power index in $U$, each
$H$-conjugate of $V\cap N$ is normal of $p$-power index
in $N$. There are finitely many conjugates, and their
intersection is normal of $p$-power index in $H$ and lies
in $V$. Thus $H$ induces the full pro-$p$ topology on $U$.
Its completion is the closure of $U$ in $\widehat H_p$,
open of index $[H:U]$. Apply the same argument to the
inverse image of this open subgroup in $F$. By the ordinary
Schreier formula this inverse image is free of rank
$1+[H:U](b-1)$, and its completion is the same open subgroup.
The maximal abelian pro-$p$ quotient of $\widehat U_p$ is
therefore free over $\Z_p$ of this rank. It is also the
pro-$p$ completion of the finitely generated abelian group
$H_1(U;\Z)$, proving both assertions.
\end{proof}

For coefficients of fixed rank one can bound the exponent
of the integral torsion uniformly in the representation.

\begin{proposition}\label{prf:exp}
Let $H\le G$ be finitely generated and $d\ge1$. There is an
integer $N(H,d)>0$ such that, for every commutative ring $A$
torsion-free over $\Z$ and every right action of $H$ on
$A^d$ by $A$-linear automorphisms,
\[
               N(H,d)\,\operatorname{tors}_{\Z}H_1(H;A^d)=0 .
\]
\end{proposition}

\begin{proof}
Let $S$ be the coordinate ring over $\Z$ of the scheme of
$d$-dimensional representations of $H$. With row vectors,
the universal representation gives $F=S^d$ a right $H$-action.
Put $I_H=\ker(\Z H\to\Z)$ and
\[
                         B=F\otimes_{\Z H}I_H .
\]
The ring $S$ is Noetherian since $H$ is finitely generated.
The elements $h-1$ for generators $h$ generate $I_H$ as
a left ideal. Thus $B$ is finitely presented over $S$.

At a geometric point in characteristic zero with residue
field $k$ and right module $V$, the dual of the fibre of $B$
is
\[
    \Hom_{kH}(k\otimes_\Z I_H,V^*)\cong Z^1(H;V^*),
    \qquad (h\varphi)(v)=\varphi(vh).
\]
The isomorphism evaluates a map at $h-1$. In row coordinates
the action on $V^*$ is given on columns by the same matrices
that act on $V$ on the right. By
Proposition~\ref{repjump}, $S_\Q=\Q\otimes_\Z S$ is reduced
and the fibre dimensions are locally constant. It follows
that $B_\Q$ is projective over $S_\Q$. Indeed, where a
presentation matrix has constant rank, invert a minor of
that rank and clear its rows and columns. Every entry of
the remaining block vanishes at all geometric points of
this open set and hence is zero.

Take a surjection $q:S^a\to B$ with $a$ finite. Since $B$
is finitely presented, localization commutes with
$\Hom_S(B,-)$. Clearing denominators in a section of $q_\Q$
and then killing the torsion error in its composite with
$q$ gives a map $v:B\to S^a$ with $qv=N(H,d)\,1_B$ for
some positive integer $N(H,d)$. A representation over $A$
gives a map $S\to A$. The augmentation sequence gives
\[
       H_1(H;A^d)\lhook\joinrel\longrightarrow
          A^d\otimes_{\Z H}I_H\cong A\otimes_S B .
\]
Every integral torsion element maps to zero under
$1\otimes v$ since $A^a$ is torsion-free. Applying
$1\otimes q$ gives the assertion.
\end{proof}

In particular, let $U\triangleleft H$ and suppose $Q=H/U$
has an abelian subgroup $L$ of index $j\le d$. The group
$Q$ may be infinite. The right $H$-module $\Z[Q]$ is free
of rank $j$ on the left over the commutative ring $\Z[L]$,
and the actions commute. Shapiro's lemma gives
$H_1(U;\Z)\cong H_1(H;\Z[Q])$. Thus the least common
multiple of the integers $N(H,j)$ for $1\le j\le d$
annihilates the torsion in $H_1(U;\Z)$ for all such $U$.

\subsection{Subgroups of type \texorpdfstring{$\FP_2$}{FP2}}
We retain the three-dimensional field hypotheses and assume
$\operatorname{cd}_{\Z}G=4$.

\begin{proposition}\label{subfree}
Every subgroup $H\le G$ of type $\FP_2(\Z[1/m])$ for some
positive integer $m$ has infinite index and is free.
\end{proposition}

\begin{proof}
Put $A=\Z[1/m]$. If $H$ has finite index, restrict the
Cayley graph resolution of $G$ over $A$ to $H$. Its first
two terms are finite free over $AH$. By Schanuel's lemma
$A\otimes_\Z K$ is finitely generated over $AH$, hence over
$AG$, where $K$ is the cycle module for $G$. Clearing powers
of $m$ gives a finite subset of $K$ generating $K/pK$ for
every $p\nmid m$. Theorem~\ref{odd}\textup{(ii)} contradicts
$\operatorname{cd}_{\Z}G=4$.

Thus $[G:H]$ is infinite. We first show that
$\operatorname{cd}_{\Q}H\le2$. Restriction gives the bound three.
For any $\Q H$-module $V$, Shapiro's lemma and rational duality
identify $H^3(H;V)$ with the coinvariants of
$\operatorname{Coind}_H^G V$. These vanish, as follows.
Write the coinduced module as all sections on $H\backslash G$
with fibre $V$, each generator acting by linear isomorphisms
between fibres. To express a section as a sum of generator
differences is to assign values to the edges of the Schreier
graph so that their signed sums at the vertices give this
section, using the fibre isomorphisms at the opposite endpoints.
Indeed a value in one coordinate of $w$ contributes at the two
ends of the corresponding edge in $(s-1)w$.

Take a rooted spanning tree in this infinite locally finite
graph and set all other edge values to zero. On each finite
descendant subtree, solve from the leaves upwards using the edge
to the parent. Every vertex with infinitely many descendants has
a child with infinitely many descendants. Proceed downwards from
the root on these vertices, using the edge to one such child
to solve the equation and setting the edges to its other such
children to zero. All assignments are allowed since the sections
have unrestricted support. This proves the claimed vanishing.

Suppose that $\operatorname{cd}_{\Q}H=2$. There is a length two
resolution over $\Q H$ by finite projectives, by $\FP_2(\Q)$.
Thus $H^2(H;\Q H)\ne0$, for otherwise the last dual differential
splits onto the top dual projective and dualizing shortens the
resolution. Further,
\[
           \Q\otimes_A H^2(H;AH)\longrightarrow H^2(H;\Q H)
\]
is onto. Use an $AH$-resolution finite through degree two.
A rational cocycle has a common denominator in that degree and
after clearing it remains a cocycle since $AH\to\Q H$ is
injective, even if the next term is infinite.

For $F=\Z,\Q$ put $Y_F=F^H$ with $(h f)(x)=f(xh)$ and
\[
 E_F=\{f:G\to F\mid \operatorname{supp}f
          \text{ lies in finitely many cosets }Hz\},
 \qquad (g f)(z)=f(zg).
\]
Using inversion to change sides, the right module associated
to $Y_F$ pairs with $FH$ by $(f,h)\mapsto f(h^{-1})$. Its
induction is the right module associated to $E_F$, by extension
by zero followed by translation. The finite projective resolution
over $\Q H$ identifies $H_2(H;Y_\Q)$ with the full vector space
dual of $H^2(H;\Q H)$ by evaluation. Indeed the chain complex is
the dual of the cochain complex term by term, first for finite
free modules and then for their summands. Hence
\[
              H^1(G;E_\Q)\cong H_2(G;E_\Q)
                       \cong H_2(H;Y_\Q)\ne0.
\]

Some class in $H^1(G;E_\Z)$ has nonzero image in $H^1(G;E_\Q)$.
To see this, represent a nonzero rational class by a derivation
with values in $E_\Q$. In the coinduced module $\Q^G$ it is
$g\mapsto gf-f$. For a fixed finite generating set its differences
are supported in a fixed neighbourhood of $H$ in the right
Cayley graph. Thus $f$ is constant on each complementary
component. There are finitely many $H$-orbits of components,
since each component meets the next larger neighbourhood.
Hence the components on which distance from $H$ is bounded
lie in one larger neighbourhood. On the other components at
least two different constants occur, since otherwise $f$ would
be constant modulo $E_\Q$. Replace $f$ by the characteristic
function of one of these level sets. Its differences lie in
$E_\Z$ and it is still not constant modulo $E_\Q$.

Cap this integral class with any $0\ne c\in D$. Rationally
this is an isomorphism by duality. Shapiro's lemma therefore
gives a class of $H_2(H;Y_\Z)$ nonzero in $H_2(H;Y_\Q)$.
But the integral cap product isomorphism in the proof of
Proposition~\ref{cup3} gives
\[
                H_2(H;Y_\Z)\cong D\otimes_{\Z}H^1(G;E_\Z).
\]
Every map from this group to $A$ is zero, since
$\Hom_{\Z}(D,A)=0$ by the proof of Lemma~\ref{coefficient}.
In particular the class pairs trivially with $H^2(H;AH)$.
The spanning assertion above and the rational evaluation
isomorphism give a contradiction. Thus $\operatorname{cd}_{\Q}H
\le1$. The group is torsion-free, so it is free by Dunwoody's
theorem \cite{Dun}.
\end{proof}

In particular the presence of a nonfree finitely presented
subgroup forces $\operatorname{cd}_{\Z}G=3$
under the field hypotheses. The use of finite projectives over
$\Q H$ in the proof is important. For an arbitrary subgroup the
dual of an infinite product of cochains cannot be replaced by a
direct sum of duals.

\section{The torsion pairing and locally indicable groups}\label{v:torsion}

For the pairing and its application assume that $n=2r+1$, $r\ge1$,
and that the hypotheses of Theorem~\ref{odd} hold. Take $P$ as in Section~2,
finite free through degree $r$. Fix $L$ and $W$ as in
Proposition~\ref{primary}. Write $a\mapsto a^*$ for the group ring
involution. We use both actions on $T=S/R$.

\begin{lemma}\label{linking}
There is a biadditive pairing
\[
 \lambda:W\times W\longrightarrow T,\qquad
 \lambda(ax,by)=b\lambda(x,y)a^*\quad(a,b\in R),
\]
whose left kernel is killed by a fixed positive integer.
\end{lemma}

\begin{proof}
Choose generators $l_1,\ldots,l_a$ of $L$ and lift them to
$t_1,\ldots,t_a\in P_{r+1}$ with $\partial t_j=l_j$. Take $F,J,u$
as in Lemma~\ref{compare}, with $F$ defined in all degrees.
Since $P_r$ is finite free, we can
choose an integer $d>0$ with
\[
 (dF_r(x))(t_j)\in R,\qquad (dF_{r+1}(t_j))(x)\in R
 \qquad(x\in P_r,\ 1\le j\le a).
\]
For $z,y\in K$, take $t\in P_{r+1}$ with $\partial t=z$ and put
\[
 w=dF_{r+1}(t)\in C^r(S),\qquad
 \lambda(z+L,y+L)=w(y)+R .
\]
Changing $t$ by a cycle changes $w$ by a coboundary, since every
cycle in this degree is a boundary and $F$ is a chain map.
Coboundaries vanish on $K$. Further,
$w(l_j)=(dF_r(z))(t_j)\in R$. Changing $z$ by $l_j$ permits us
to change $t$ by $t_j$, so the second integrality condition gives
independence of the first representative as well. The stated rule
for scalars follows from the involution convention.

Suppose $z+L$ belongs to the left kernel. Then $w$ modulo $R$
vanishes on $K=\partial P_{r+1}$, so it is a cocycle. By
Lemma~\ref{torsion}, $H^r(G;T)=0$. Lifting a primitive gives
$w=v+\delta\gamma$ with $v\in C^r(R)$ and $\gamma\in C^{r-1}(S)$.
By \eqref{homotopy},
\[
 dz=\partial J_{r+1}v+d\partial u_r(z).
\]
Both $\partial J_{r+1}(C^r(R))$ and $d\partial u_r(P_r)$ are
finitely generated $R$-submodules of $\Q\otimes_{\Z}K$. Since
$L$ spans this space over $\Q$, an integer $e>0$ carries both
submodules into $L$. Hence $ed$ kills the left kernel.
\end{proof}

Represent $P_r=R^b$ by rows. Let $M$ be the $a$ by $b$ matrix
whose rows are the $l_j$, and write a bar for reduction modulo $p$.

\begin{proposition}\label{matrix}
For all but finitely many primes $p$, the following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $W_p\ne0$.
\item There exist a column $v\in(\F G)^b$ and a row $y\in K$ such that
\[
 \overline M v=0,\qquad \overline y v\ne0.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Exclude the prime divisors of the integer in Lemma~\ref{linking}.
If $W_p\ne0$, choose $x\in W_p$ of order $p$. Then
$\lambda(x,-)$ gives a nonzero $R$-map
\[
 K\longrightarrow W\longrightarrow T[p]\cong\F G
\]
vanishing on $L$, where $a/p+R$ corresponds to $a+pR$.
Every map $K\to\F G$ extends to $P_r$. Indeed, composition with
$\partial_{r+1}$ gives an $(r+1)$-cocycle which is a coboundary by
\eqref{modp}, since $r+1<n$. Its primitive is the desired extension.
The column of values on the basis of $P_r$ gives \textup{(ii)}.
Conversely, any such column gives a nonzero map $W/pW\to\F G$.
Apply Proposition~\ref{primary}.
\end{proof}

Thus it suffices to rule out \textup{(ii)} for almost all primes
with one fixed matrix $M$. The exceptional set must be independent
of the row $y$.
The same exceptional set works at every prime power. Suppose
$p$ does not divide the integer in Lemma~\ref{linking} and
$W_p$ has exponent $p^{e_p}$ with $e_p>0$. For $1\le k\le e_p$
there are a row $y\in K$ and a column $v\in((\Z/p^k)G)^b$ with
\begin{equation}\label{depth}
 Mv=0\bmod p^k,\qquad yv\ne0\bmod p .
\end{equation}
Indeed, take $x\in W_p$ of order $p^k$. The map
$\lambda(x,-)$ has order exactly $p^k$ since $p^{k-1}x$
does not lie in the left kernel. Identify $T[p^k]$ with
$(\Z/p^k)G$. The resulting map on $K$ kills $L$ and takes
some value nonzero modulo $p$. It extends to $P_r$ as above,
since the filtration with factors $\F G$ gives
$H^{r+1}(G;R/p^kR)=0$. Its column gives \eqref{depth}.

\subsection{A uniform assertion for locally indicable groups}

For a bi-ordered group, a fixed finite sequence of rational
operations starting with elements of $\Q G$ in the
Mal'cev--Neumann division ring~\cite{Neu} can be reduced modulo
almost every prime. Indeed, invert the denominators of the input
coefficients. At each inversion also invert the leading coefficient
of the series to be inverted. After factoring out the leading
term, the geometric series for the inverse has only finitely many
contributions to each coefficient. Thus all coefficients lie in
a single $\Z[1/N]$ and reduction commutes with these operations
for $p\nmid N$. Arbitrary input series need not have this
property, as $\sum_{p\ \mathrm{prime}}t^p/p$ in $\Q((t))$ shows.
For a left order, right translations need not preserve the order.
We shall vary the order and work with operators on series. The
following assertion concerns an arbitrary integral matrix.

\begin{proposition}\label{LI}
Let $G$ have a locally indicable subgroup of finite index and
let $M$ be an $a$ by $b$ matrix over $\Z G$. There is an integer
$N>0$ such that, for every positive integer $d$ prime to $N$,
every row $y\in(\Z G)^b\cap(\Q G)^a M$ and every column
$V\in(\Z G)^b$,
\[
                 MV\in d(\Z G)^a\quad\Longrightarrow\quad yV\in d\Z G .
\]
\end{proposition}

Until the last paragraph of the proof of Proposition~\ref{LI}
we assume that $G$ itself is locally indicable. No duality
hypothesis is needed for the proposition.

We recall the facts about orders and series used in the proof.
Let $\mathcal O$ be the space of Conradian left orders on $G$, with
basic open sets given by finitely many inequalities. This space is
nonempty by \cite[Theorem~2.13]{Gra}. It is compact. In fact the
left order axioms give closed conditions on the signs of the
nonidentity elements, and the Conrad condition is equivalent to
$fg^2>g$ for $f,g>1$ by \cite[Proposition~3.2.1 and Corollary~3.2.2]{DNR}.
The convex subgroups form a chain. A consecutive pair $K<C$
is called a convex jump. For $g\ne1$, the union of the convex
subgroups omitting $g$ and the intersection of those containing
$g$ form the unique jump with $g\in C\setminus K$.
For each jump $K$ is normal in $C$ and the ordered quotient
embeds in the additive group of $\mathbb R$. Denote the composite
$C\to C/K\hookrightarrow\mathbb R$ by $w$.

Fix a Hughes-free division ring of fractions $D$ of $\Q G$.
It exists by Jaikin-Zapirain and L\'opez-\'Alvarez
\cite[Corollary~1.4]{JL}. By Gr\"ater \cite[Corollary~8.3]{Gra}
the same $D$ is free with respect to each order in $\mathcal O$.
For each such order, \cite[Theorem~8.1 and Lemma~8.6(5)]{Gra}
realize $D$ as operators on rational series of well-ordered
support, extending left multiplication by $\Q G$.
The continuity in \cite[Definitions~7.4 and 7.6]{Gra} concerns
one fixed order. We shall also need to vary the order.
Write $x(m)$ for this action and $v_<(m)$ for the least member of
the support, with $v_<(0)=\infty$. Each $x\ne0$ acts by an
automorphism preserving comparisons of least members. In particular
$g\mapsto v_<(x(g))$ is an increasing bijection of $G$ with
inverse given by $x^{-1}$. The first
term of $x(m)$ is obtained by applying $x$ to the first term of
$m$ and taking its first term. This follows by subtracting that
term from $m$ and comparing the two least members.

For $U\le G$ write $D_U$ for the division subring generated by
$\Q U$. Operators in $D_U$ carry series supported on $Ug$ to
series supported there. Indeed the coordinate projections onto
these cosets commute with $\Q U$, hence with inverses and with
$D_U$. In particular $D_U\cap G=U$.

Fix an order and a jump $K<C$. We use the expansion of elements of
$D_C$ over $C/K$ as in \cite[\S6]{Gra}. More explicitly, choose
representatives $t_\gamma$ for $\gamma\in w(C)$. The spaces
$D_K t_\gamma$ are independent, as one sees by evaluation at $1$.
Their sum is a crossed product over a torsion-free abelian group,
hence an Ore domain. Its division ring of fractions is $D_C$.
Thus each $x\in D_C$ has a series expansion
\[
 x=\sum_{\gamma} x_\gamma,\qquad x_\gamma\in D_K t_\gamma.
\]
We call $x_\gamma$ the homogeneous term of degree $\gamma$.
There are only finitely many terms below any real bound. Indeed,
write $x$ as a fraction of finite sums and factor the first term
out of the denominator. The remaining inverse is a geometric
series in finitely many strictly positive real degrees. If these
degrees have minimum $\eta>0$, the $j$th power starts in degree
at least $j\eta$. For a one-term denominator the inverse itself
has just one term. These
expansions take place in the ordered series division ring of the
crossed product. In particular the truncation $x_{\le t}$ is an
element of $D_C$. Put $\nu(x)=\min\{\gamma:x_\gamma\ne0\}$ for
$x\ne0$. At the fixed order, for $g\in C$,
\begin{equation}\label{coarsedeg}
 v_<(x(g))\in C,\qquad w(v_<(x(g)))=\nu(x)+w(g).
\end{equation}
For finite sums this follows from the disjoint ordered cosets.
It passes to products and inverses by the action on least members,
so holds for fractions.

\subsection{Change of order}

Okun and Schreve~\cite[Lemma~4.1(1)]{OS} prove finiteness of the
set of leading coefficients by varying a bi-order on a fixed
amenable orderable quotient. Here we vary the Conradian left
order on $G$ itself. A subgroup convex for one order need not
be convex for a nearby order.
We use a variant of the complexity argument of
\cite[\S\S4, 6]{Gra}. Give a nonzero rational expression a weight
as follows. A monomial $qg$, $q\in\Q^\times$, has weight $1$.
Multiplication on either side by a monomial is allowed at no cost.
For two weights $\alpha,\beta$, give a sum, a product and an
inverse respectively the weights
\[
 \alpha\mathbin{\#}\beta,\qquad
 \omega^{\alpha\mathbin{\#}\beta},\qquad
 \varepsilon_{\alpha+1}.
\]
Here $\#$ is natural sum of ordinals, obtained by adding the
coefficients of equal powers in Cantor normal form, and
$\varepsilon_\xi$ enumerates the fixed points of
$\eta\mapsto\omega^\eta$ in increasing order. We use only the
following rules. Natural sum is strictly increasing in each
argument. A finite natural sum of ordinals below $\omega^\lambda$
is below $\omega^\lambda$ for $\lambda>0$. Below an epsilon
number we may take finite natural sums and powers of $\omega$
and remain below it. The three displayed operations strictly
increase the weights of their inputs. Define $c(x)$ to be the least weight
of an expression for $x$, omitting zero subexpressions. It is
unchanged by multiplication by monomials on either side.

\begin{lemma}\label{splitord}
Fix $<\,\in\mathcal O$. For each nonmonomial $x\in D^\times$
there are $h\in G$ and a jump $K<C$ such that $z=h^{-1}x\in D_C$
has at least two nonzero homogeneous terms, each of complexity
less than $c(x)$. Moreover $z$ is a sum or product of two elements
of $D_C$ of smaller complexity, or the inverse of one such element.
Every nonzero homogeneous term of each of these inputs has
complexity less than $c(x)$. The same holds with $z=xh^{-1}$.
\end{lemma}

\begin{proof}
Induct on $c(x)$, proving the left and right assertions together. In a least
expression take the last operation other than multiplication by
a monomial. Absorb the outside monomials into its inputs by
distributivity, associativity or
$a y^{-1} b=(b^{-1}ya^{-1})^{-1}$. The inputs have minimum
weight by strict monotonicity. For a monomial input we allow the
trivial subgroup in place of its upper convex subgroup.

For a sum $x=u+v$ write $u=h_1u_0$, $v=h_2v_0$ by induction,
taking the normalized part of a monomial to be a scalar. Let $C$
be the largest of three convex subgroups, namely the two upper
subgroups and the least convex subgroup containing $h_1^{-1}h_2$.
It is nontrivial, since otherwise the
sum is a monomial. In
\[
 h_1^{-1}x=u_0+(h_1^{-1}h_2)v_0
\]
both summands belong to $D_C$. An input from a smaller subgroup
has just one degree after translation. An input at this jump has
all terms of strictly smaller complexity than that input.
If both subgroups are smaller, the two degrees are distinct by
the choice of $C$. Thus every nonzero term has complexity less
than $c(u)\mathbin{\#}c(v)$, including when two terms are added.

For a product $x=uv$ first write $v=h_2v_0$ and then
$uh_2=h_1u_0$. Neither input is a monomial by minimality.
Take the larger upper subgroup $C$. In $h_1^{-1}x=u_0v_0$
at least one factor has all terms of strictly smaller complexity
than that factor. Each term of the product is a finite sum of
products of terms. Each such product has weight less than
$\omega^{c(u)\mathbin{\#}c(v)}$, and so does their finite sum.
For the right-hand assertions place the translating elements on
the right, using $h_2h_1^{-1}$ for the relative translation in
the sum. In the product first write $u=u_0h_1$ and then
$h_1v=v_0h_2$.

Finally for $x=u^{-1}$ use $u=u_0h$ from the right-hand
assertion, so $hx=u_0^{-1}$. If $a$ is the first homogeneous
term of $u_0$, then
$c(a^{-1})\le\varepsilon_{c(a)+1}<\varepsilon_{c(u)+1}$.
After factoring out $a$, every term of the geometric expansion
is a finite sum of products of $a^{-1}$ and terms of $u_0$.
Their complexities are below $\varepsilon_{c(u)+1}$. For the
right-hand assertion use $u=hu_0$. In each case a single
surviving degree would express $x$, up to translation, by a
term of smaller complexity. The terms of the inputs in these
constructions either come by translation from the induction
hypothesis or consist of the entire translated input. This also
proves the assertion about the inputs.
\end{proof}

\begin{lemma}\label{firstord}
For each fixed $x\in D^\times$ and $g\in G$, the first term of
$x(g)$, including its coefficient, is locally constant on
$\mathcal O$.
\end{lemma}

\begin{proof}
At a given complexity we first prove local constancy at input
$1$ for all elements of that complexity and all orders. We
then pass to every input by right translation, and finally
prove the truncation estimate \eqref{tail} at each jump of
the original order. Nearby orders need only satisfy finitely
many comparisons. They need not have the same convex jump.

To justify the second step, fix $g\in G$.
Define $a<_g b$ by $ag<bg$. Equivalently,
$g^{-1}ag<g^{-1}bg$. This is a Conradian left order,
depending continuously on $<$ since each inequality pulls back to
one inequality. The map $\sum a_t t\mapsto\sum a_t(tg)$ identifies
the corresponding series space with the original one and intertwines
the actions of $\Q G$, hence of $D$.
More precisely, if $R_g$ denotes this identification, then
$x_<R_g=R_gx_{<_g}$, first for group ring elements and then by
the ring operations and inversion. Thus a first term $q t$ at
$1$ for $<_g$ becomes $q(tg)$ at $g$ for $<$.

Fix $<$ and a jump $K<C$ for it. For $s\in\mathbb R$ let
$\mathcal F_s$ consist of those $u\in D_C$ such that for every
$g\in C$ there is an $h\in C$ with $w(h)\ge w(g)+s$ and
\[
             v_\prec(u(g))\succeq h
 \quad\text{for all orders $\prec$ in a neighbourhood of $<$.}
\]
The neighbourhood may depend on $g$. These are decreasing additive
subgroups. For a sum take the smaller of the two bounds at $<$,
retaining their comparison in a neighbourhood. Moreover
$\mathcal F_s\mathcal F_t\subseteq\mathcal F_{s+t}$. Indeed if $u\in\mathcal F_s$ and
$v\in\mathcal F_t$, take the bound $h$ for $v$ at $g$ and
the bound $k$ for $u$ at $h$. On the intersection of these
two neighbourhoods, for $u,v\ne0$, we have
\[
 v_\prec((uv)(g))\succeq v_\prec(u(h))\succeq k,\qquad
 w(k)\ge w(h)+s\ge w(g)+t+s .
\]
The inequality involving $w$ uses only the original order.
By \eqref{coarsedeg}, if the first term of $u(g)$ is locally
constant at $<$ for every $g\in C$, then $u\in\mathcal F_{\nu(u)}$
for $u\ne0$. Indeed take $h=v_<(u(g))$.

Together with the assertion we prove, for every such jump with
$x\in D_C$, that
\begin{equation}\label{tail}
 x-x_{\le t}\in\mathcal F_{>t}:=\bigcup_{s>t}\mathcal F_s
 \qquad(t\in\mathbb R).
\end{equation}
For clarity, $x_{\le t}$ in \eqref{tail} is a fixed element of
$D_C$, computed at $<$ before passing to any nearby order.
The estimate means that one may choose a single $s>t$ for
all $g\in C$. The lower bound $h$ and the neighbourhood may
then be chosen separately for each $g$. Finite sums in
$\mathcal F_{>t}$ use the minimum of the finitely many $s$'s.
We induct on $c(x)$ simultaneously for all orders. Both statements
hold for monomials. Apply Lemma~\ref{splitord} and write $x=hz$
at its chosen jump. Write $a=\nu(z)$. Every nonzero term $z_\gamma$
has smaller complexity and thus belongs to $\mathcal F_\gamma$.

If $z=u+v$, the two tail estimates for $u,v$ add to give
\eqref{tail} for $z$ at this jump.
Put $k=v_<(z_a(1))$. By \eqref{coarsedeg}, $w(k)=a$.
At $t=a$ we have $z_{\le a}=z_a$. The estimate at $g=1$
supplies a fixed $h_0\in C$ with $w(h_0)>a$ such that
$v_\prec((z-z_a)(1))\succeq h_0$ near $<$. Since $k<h_0$, we can
require $k\prec h_0$ and, by induction, keep the first term
of $z_a(1)$ equal to its value at $<$. It is therefore also the
first term of $z(1)$ throughout this neighbourhood.

If $z=uv$ or $u^{-1}$, the first term of $z(1)$ is locally
constant by composition or inversion of the maps on first terms.
For inversion, choose the fixed monomial taken to first term $1$
by $u$ at $<$. It still has this property nearby.
In all cases this proves the assertion for $x(1)$ by left
translation. At this point we have proved the assertion at $1$
for all elements of this complexity and all orders, using only
the two assertions at lower complexities. Right translation now
gives it for every input, in particular for $z=h^{-1}x$.

We verify \eqref{tail} at the chosen jump in the two remaining
cases. For $z=uv$ put $b=\nu(u)$ and $d=\nu(v)$. We may take
$t\ge b+d$, the other case following from $z\in\mathcal F_{b+d}$.
Replace the factors by $U=u_{\le t-d}$ and $V=v_{\le t-b}$.
The error $(u-U)v+U(v-V)$ belongs to $\mathcal F_{>t}$ by
induction, since $U\in\mathcal F_b$. The terms of $UV$ of degree
greater than $t$ also belong to $\mathcal F_{>t}$. Indeed each
homogeneous term of either input is either the input itself or
has smaller complexity than $x$, by the construction in
Lemma~\ref{splitord}. This proves the product assertion.

For $z=u^{-1}$ put $b=\nu(u)=-a$. For $t\ge a$ let
$P=z_{\le t}$ and $U=u_{\le t+b-a}$. The homogeneous terms
give $P\in\mathcal F_a$. By induction $u-U\in\mathcal F_{>t+b-a}$,
so $(u-U)P\in\mathcal F_{>t+b}$. At the fixed order both
terms of $uz-UP=u(z-P)+(u-U)P$ have degree strictly greater
than $t+b$ whenever nonzero. Thus $UP$ agrees with $1$ through
degree $t+b$. The higher terms of $UP$ belong to
$\mathcal F_{>t+b}$ as above. Hence
$z-P=z(1-uP)\in\mathcal F_{>t}$. For $t<a$ use $z\in\mathcal F_a$.

It remains to consider any jump $K'<C'$ with $x\in D_{C'}$.
If $C'\subsetneq C$, then $h=xz^{-1}\in D_C\cap G=C$ and
$x\in D_{C'}\subseteq D_K$. Then $z=h^{-1}x$ has only one
degree, a contradiction. If $C'=C$,
then $h\in C$ and
\[
   x-x_{\le t}=h\bigl(z-z_{\le t-w(h)}\bigr).
\]
Use $h\in\mathcal F_{w(h)}$ and the estimate for $z$. If $C'\supsetneq C$, then $h\in C'$ and
$z\in D_{K'}$, so $x$ has only one degree there. In this case
\eqref{tail} follows from the assertion on first terms. This
completes the induction.
\end{proof}

In fact, for any fixed positive integer $l$, the first $l$
terms of $x(g)$ are locally constant wherever they exist.
Once a finite initial sum $u$ has been fixed on a neighbourhood,
apply Lemma~\ref{firstord} to $x-ug^{-1}$ at $g$. If this element
is zero the expansion terminates. Otherwise it acts invertibly,
so the next term exists. This argument concerns only finite
initial segments.

\begin{proof}[Proof of Proposition~\ref{LI}]
Suppose first that $G$ is locally indicable.
For fixed $x\in D^\times$, compactness and Lemma~\ref{firstord}
give only finitely many possible first coefficients of $x(1)$ as
the order varies. By right translation these same coefficients
suffice for all $x(g)$, $g\in G$.

For a finite list of elements of $D$ there is consequently an
integer $N>0$ such that they preserve the series with coefficients
in $A=\Z[1/N]$ for every order. To see this, choose finite rational
expressions for the elements and include in $N$ the denominators
of the scalars and the primes dividing the numerators or denominators
of the first coefficients of the nonzero subexpressions. Sums and
products preserve the assertion. Suppose $u$ preserves these
series and $u(m)$ has coefficients in $A$. If a coefficient of $m$
lies outside $A$, take the least such position in its support.
The entire initial segment strictly before this position
has well-ordered support, even if infinite. It is a series over
$A$, so the induction hypothesis applies to it. Subtracting
its image from $u(m)$ leaves a series over $A$. Yet the first
coefficient of this difference is the chosen coefficient
multiplied by a unit of $A$, a contradiction. This proves
the assertion for $u^{-1}$.

Over $D$ choose $X$ with $MXM=M$ by row and column reduction.
Apply the preceding assertion to its entries. Every $y$ in the
statement satisfies $y=yXM$. If $MV=dU$ for an integral column $U$,
apply $yV=d\,yXU$ as an operator identity to the series $1$.
Thus the coefficients of $yV$ belong to $dA\cap\Z=d\Z$. The
integer $N$ was chosen before $d$, $y$ and $V$.

Now let $H\le G$ be locally indicable of index $l<\infty$.
Left multiplication on the free right $\Z H$-module $\Z G$
gives a faithful representation $\pi:\Z G\to M_l(\Z H)$, also
defined rationally. Apply the result over $H$ to the block matrix
$\pi(M)$. If $y=zM$ over $\Q G$, every row of $\pi(y)$ belongs to
the rational group ring row span of $\pi(M)$. Each column of
$\pi(V)$ is taken into $d(\Z H)^{al}$ by $\pi(M)$. Hence all
entries of $\pi(yV)$ are divisible by $d$. Applying this operator
to $1$ proves the assertion over $G$.
\end{proof}

\subsection{Specialization of the operators}

For a commutative ring $B$ and a left order $<$, let
$\mathcal S_<(B)$ be the $B$-module of series on $G$ with
well-ordered support. We do not give it a ring structure.
The following consequence of the proof concerns a single
choice of elimination matrices in all the indicated characteristics.

\begin{proposition}\label{opform}
Let $G$ be locally indicable, let $M$ be an $a$ by $b$ matrix over
$\Z G$, and let $q$ be its rank over $D$. There are an integer
$N>0$ and two matrices of rational expressions over $\Q G$ such
that, for every commutative $\Z[1/N]$-algebra $B$ and every
Conradian left order on $G$, these expressions define invertible
operators $U_B,V_B$ on $\mathcal S_<(B)^a,\mathcal S_<(B)^b$,
respectively, with
\[
             U_B M V_B=\begin{pmatrix} I_q&0\\0&0\end{pmatrix}.
\]
If $B$ is a field and $BG$ has a Hughes-free division ring of
fractions, the rank of $M$ over that division ring is $q$.
\end{proposition}

\begin{proof}
Over $D$ choose $U,V$ with $UMV$ equal to the displayed matrix.
Choose expressions for the entries of $U,V,U^{-1},V^{-1}$.
Apply the proof of Proposition~\ref{LI} to their subexpressions,
including the arguments and values of every inversion. With
$A=\Z[1/N]$ all these operators preserve $\mathcal S_<(A)$
simultaneously for all the orders.

Fix an order. For any one of these operators $T$ write $T(g)$
for its column at $g$. If $S$ is well ordered, the supports of
$T(g)$, $g\in S$, have well-ordered union and each point lies
in only finitely many of them. Moreover $T$ acts by summing
these columns with the input coefficients. This is continuity
in the sense of \cite[Definitions~7.4, 7.6, Proposition~7.7 and
Lemma~8.6(5)]{Gra}. Map the entries of the columns from $A$ to
$B$. Their supports can only shrink, so the same rule defines
a $B$-linear operator on all of $\mathcal S_<(B)$.

This construction preserves products. Indeed, for an input
with support $S$, first take the union of the supports of the
columns of the inner operator at $S$, before changing coefficients.
It is well ordered. Each output coordinate of the outer operator
uses only finitely many positions in this union, each of which
uses only finitely many members of $S$. The coefficient of the
composite is therefore a finite calculation in $A$. Sums and
the identity are preserved as well. In particular every inverse
in the chosen expressions remains a two-sided inverse. This
proves the displayed equality and invertibility. In the field
case \cite[Theorem~8.1 and Corollary~8.3]{Gra} identify the
expressions with elements of the given division ring, which
proves the rank assertion.
\end{proof}

The assertion about ranks alone also follows by Hughes uniqueness.
For a field of characteristic zero, the division subring generated
by $\Q G$ in the given division ring is Hughes-free. Indeed, in
each independence condition the division closure of the rational
group ring of the kernel is contained in the division closure
over the larger field. Uniqueness \cite[Theorem~9.1]{Gra}
therefore gives the same rank as over $D$.
If there were infinitely many exceptional positive characteristics with
such division rings, we could take a nonprincipal ultraproduct over them.
The division subring generated by $\Q G$ is Hughes-free. In the
independence condition for an infinite cyclic quotient, a proposed
relation uses only finitely many rational expressions over the
group ring of the kernel. All their inverses are defined on a set
in the ultrafilter, where independence holds coordinatewise.
Compare the proof of \cite[Lemma~2.2]{Wang} for free groups.
Uniqueness \cite[Theorem~9.1]{Gra} now identifies this subring
with $D$, and finite elimination gives rank $q$ on a set in the
ultrafilter, a contradiction. Neither this conditional rank
comparison nor the existence of division rings in positive
characteristic is needed in Proposition~\ref{LI}.

\begin{proposition}\label{rowtest}
Let $G$ be locally indicable, $D$ the Hughes-free division
ring above and $M$ an $a$ by $b$ matrix over $\Z G$. For an abelian
group $E$ let $S(E)=\mathcal S_<(E)$ denote the group of series
with coefficients in $E$ and well-ordered support. There is an
integer $N_M>0$ with the following property. For an integral row
$y\in(\Z G)^b$ the following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $y\in D^a M$.
\item For every $\Z[1/N_M]$-module $E$ and every Conradian left
order, $y$ vanishes on the kernel of $M:S(E)^b\to S(E)^a$.
\item For infinitely many primes $p$, there is a Conradian left
order for which $y$ vanishes on this kernel with $E=\F$.
\end{enumerate}
If \textup{(i)} fails, then, after inverting finitely many
additional primes depending on $y$, the map
$y:\ker M\to S(E)$ is split surjective for all these modules and
orders. The section is given by a single column of rational
expressions.
\end{proposition}

\begin{proof}
Choose $X$ over $D$ with $MXM=M$ and put $P=I_b-XM$. In the proof
of Proposition~\ref{opform} choose $N_M$ for the entries of $X$.
The same column rule acts on $S(E)$, since each output coefficient
is a finite sum of scalar multiples of input coefficients.
All operator identities used here pass to these modules. In
particular $MP=0$ and $P$ fixes $\ker M$. If $y\in D^aM$, then
$yP=0$ in $D$, hence also on $S(E)^b$. This proves
\textup{(i)}$\Rightarrow$\textup{(ii)} with $N_M$ independent of
$y$. Clearly \textup{(ii)} implies \textup{(iii)}.

Conversely, if $yP=0$, then $y=(yX)M$. Thus, when \textup{(i)}
fails, some $z=yPe_j$ is nonzero, where $e_j$ is a coordinate
column. For $T=Pe_jz^{-1}$ we have
\[
                        MT=0,\qquad yT=1.
\]
Enlarge $N_M$ for the expression $z^{-1}$. These identities now
give the asserted section for every order and module over the
enlarged localization. In particular \textup{(iii)} fails.
\end{proof}

The additional primes cannot be chosen independently of $y$,
as the zero matrix with one column and the row $(p)$ show. In \textup{(iii)} one cannot test only columns of finite support.
Indeed, for the free group on $s,t$ take $M=(s-1,t-1)$ and
$y=(1,0)$. On $E[G]^2$ this matrix is the boundary map of the
tree with edges from $g$ to $sg$ and $tg$. Its kernel is zero
for every $E$, whereas $y\notin D M$ since $t-1$ is invertible
in $D$.

\subsection{Application to duality}

\begin{proof}[Proof of Theorem~\ref{odd}\textup{(iii)} and
Corollary~\ref{three}]
For $M$ as in Proposition~\ref{matrix}, every $y\in K$ belongs
to $(\Q G)^a M$. Lift the column $v$ there to an integral column
$V$. By Proposition~\ref{LI} with $d=p$, the condition
$\overline M v=0$ implies $\overline y v=0$ outside a finite
set of primes independent of $y,v$. Propositions~\ref{matrix}
and~\ref{primary} now give $W_p=0$ for almost all $p$, so
Theorem~\ref{odd}\textup{(ii)} applies. In dimension three
$\FP_1(\Z)$ is automatic. This proves Corollary~\ref{three}
except for the assertion on property \textup{(T)}, which follows
from Proposition~\ref{fw} below.
\end{proof}

We record also how to pass to a finite-index subgroup $H$ in
the other applications of Theorem~\ref{odd}.
Restriction preserves $\FP_r(\Z)$, and over each field
$k$ it preserves orientable duality. Indeed, $kG$ is finite free
over $kH$, and projection onto $kH$ induces
$\Hom_{kG}(P',kG)\cong\Hom_{kH}(P',kH)$ as right $kH$-modules
for any left $kG$-module $P'$. The inverse sends $f$ to
$x\mapsto\sum_t t^{-1}f(tx)$, where $t$ runs over representatives
of $H\backslash G$. If $H$ has integral duality, restricting $P$
to $H$ and applying Schanuel's lemma shows that $K$ is finitely
generated over $\Z H$, hence over $R$. Now Theorem~\ref{main}
gives integral duality for $G$.

\section{The comparison cone and local coefficients}\label{sec:compare}

We use finite quotients and infinite subgroups to test the criterion
of Proposition~\ref{matrix}.
Here $n=2r+1$, $r\ge1$, and $G$ satisfies the hypotheses of
Theorem~\ref{odd}. A group is residually $p$ if each
nonidentity element survives in some finite $p$-group quotient.

\begin{theorem}\label{resp}
Under the hypotheses of Theorem~\ref{odd}, suppose some fixed
finite-index subgroup $H$ of $G$ is residually $p$ for infinitely
many primes $p$. Then $G$ is an orientable $\PD_n(\Z)$-group.
\end{theorem}

\begin{proof}
Let $U$ be a nontrivial finitely generated subgroup of $H$.
For each of the indicated primes, $U$ has a nontrivial finite
$p$-group image, and hence maps onto $\Z/p$. Thus the finitely
generated abelian group $U/[U,U]$ is infinite and maps onto $\Z$.
Apply Theorem~\ref{odd}\textup{(iii)}.
\end{proof}

\begin{theorem}\label{rf}
Under the hypotheses of Theorem~\ref{odd}, suppose that $G$ is
residually finite. If both abelian groups
\begin{equation}\label{kgroups}
 \ker\big(K_0(\Z G)\longrightarrow K_0(\Q G)\big)
 \qquad\text{and}\qquad K_1(\Q G)/\langle\Q^\times,G\rangle
\end{equation}
have finite rational rank, then $G$ is an orientable
$\PD_n(\Z)$-group.
\end{theorem}

Here $K_0$ denotes the Grothendieck group of finitely generated
projectives and $K_1$ the stable general linear group modulo
elementary matrices. The denominator in \eqref{kgroups} is generated
by the classes of scalar units and group elements.
For example, the two groups vanish if $G$ satisfies the
$K$-theoretic Farrell--Jones conjecture with regular coefficients
$\Z$ and $\Q$ in the form of \cite[Conjecture~5.3]{Luc}.
Indeed, $G$ is torsion-free, since restricting an $\F G$-resolution
of finite length excludes elements of order $p$.
In degree zero the assembly isomorphism gives $K_0(\Z G)\cong\Z$
generated by the free module of rank one. In degree one the only
terms of the Atiyah--Hirzebruch spectral sequence contributing to
the filtration are $K_1(\Q)$ and $H_1(G;K_0(\Q))$. The former
comes from the point and the latter is generated by images of
circles. By naturality and the Bass--Heller--Swan decomposition
their assemblies are represented by scalars and by group elements.
The proof of Theorem~\ref{rf} does not assume the assembly
conjecture.

\subsection{Detection in a finite quotient}

Set $R=\Z G$, $S=\Q G$, and choose $P$, $K$, $L$, $M$ and $W$
as in Sections~5 and~6. For a normal subgroup $H$ of finite index
write $Q_H=G/H$, $d_H=[G:H]$, and let $M_H$ denote the integral
matrix on the free abelian groups $\Z[Q_H]^a\to\Z[Q_H]^b$ given
by right multiplication by $M$. Write
\[
 t_{H,p}=\operatorname{rank}_{\Q} M_H
       -\operatorname{rank}_{\F}\overline M_H .
\]

\begin{proposition}\label{sum}
Suppose that $G$ is residually finite. For each $p$ with
$W_p\ne0$, outside the fixed finite exceptional set of
Proposition~\ref{matrix}, let $s_p$ be the least size of the support
of a nonzero $\overline yv$ occurring there. Put
$C_0=\max(1,\max_i\sum_j\|M_{ij}\|_1)$, taking $C_0=1$ if there
are no rows. Then
\[
 \sum_p\frac{\log p}{s_p}\ \le\ a\log C_0 ,
\]
where the sum ranges over these primes.
\end{proposition}

\begin{proof}
Fix finitely many primes in the sum and choose minimizing pairs
$(y,v)$. Take a common finite quotient $Q_H$ in which the support
of each product injects, using residual finiteness on the quotients
of distinct support elements. For each chosen prime, adjoining $y$
to $M$ does not increase the rational rank on this quotient, since
$y$ is in the $S$-span of the rows of $M$. Modulo $p$ the rank
increases by at least the rank of right multiplication by
$\overline yv$ on $\F[Q_H]$. Indeed right multiplication by the
column $v$ kills the old image and maps the added image onto the
image of this multiplication. Its rank is at least $d_H/s_p$.
A basis selected from the translates of the product must cover
$Q_H$ by its supports. Hence $t_{H,p}\ge d_H/s_p$.

Take a nonzero minor of $M_H$ of maximal rational rank. Its
determinant is divisible by $p^{t_{H,p}}$ for each chosen $p$,
by elementary divisors. Each row has Euclidean norm at most $C_0$.
Hadamard's inequality bounds the absolute determinant by
$C_0^{a d_H}$. Taking logarithms and dividing by $d_H$ proves
the assertion for every finite subsum.
\end{proof}

\subsection{The local comparison map}\label{v:compare}

We use one finite complex for all primes outside a fixed finite
set. Neither residual finiteness nor the rank assumptions in
Theorem~\ref{rf} are needed for its construction.

Extend $S\otimes_R P$ through degree $r$ to a length $n$
resolution of $\Q$ by finitely generated projective $S$-modules,
using $S^a\to S^b$ with matrix $M$ in degree $r+1$.
This is possible by Schanuel's lemma since $r+1<n$ and the
rows of $M$ span $\Q\otimes_{\Z}K$ over $S$. Take a chain
homotopy equivalence from its reversed dual to itself. All this
data, except for exactness, is defined over $\Z[1/N]G$ for some
$N>0$. Indeed one need only clear denominators in finitely many
idempotents, differentials, comparison maps and homotopies. The
matrix identities are preserved since $\Z[1/N]G$ embeds in $S$.
Denote the resulting complex by $C$, and the equivalence by
$J:C^\vee\to C$. We keep the prescribed free modules and
differentials through degree $r+1$.

Let $p\nmid N$, $A=\Z_{(p)}$ and $\Lambda=AG$. Let $C_p=A\otimes_{\Z[1/N]}C$.
By Theorem~\ref{odd}(i) choose a length $n$ resolution $P'$ of
$A$ by finitely generated projective $\Lambda$-modules agreeing
with the localization of $P$ through degree $r$. Such an extension
of the prescribed initial segment exists by Schanuel's lemma and
the projective dimension bound. Lift the identity in these
degrees to a chain map
\[
 f:C_p\longrightarrow P',\qquad D_p=\operatorname{Cone}(f).
\]
The lifting uses projectivity of the terms of $C_p$ and exactness
of $P'$. Over $S$ the map $f$ is a comparison of resolutions.
Thus $S\otimes_\Lambda D_p$ is contractible.

Both $(P')^\vee$ and $P'$ resolve $A$. Choose a homotopy
equivalence $J':(P')^\vee\to P'$. By the comparison theorem,
\begin{equation}\label{degreef}
 fJ f^\vee\simeq \delta_p J'\qquad (0\ne\delta_p\in A).
\end{equation}
Indeed the endomorphisms of the trivial module are scalars,
and after rationalization the left side is a homotopy
equivalence. Put $a_p=v_p(\delta_p)$. It is important that we
allow $a_p>0$.

A module is called perfect if it has a finite resolution by
finitely generated projectives. For a module $X$ write $X[j]$ for the complex with $X$ in
homological degree $j$ only.

\begin{lemma}\label{onlyW}
The complex $D_p$ is quasi-isomorphic to $W_p[r+1]$.
In particular $W_p$ is a perfect $\Lambda$-module.
\end{lemma}

\begin{proof}
The homology of $C_p$ below degree $r$ agrees with that of
$P'$, and in degree $r$ it is $A\otimes_{\Z}(K/L)=W_p$.
The map
\[
 H^j(\Hom_\Lambda(P',\Lambda))\longrightarrow
 H^j(\Hom_\Lambda(C_p,\Lambda))
\]
is an isomorphism for $0\le j\le r$. In degree $r$ this follows
because a homomorphism into $\Lambda$ vanishing on $L$ kills
$A\otimes_{\Z}K$, as $W_p$ is torsion over $A$. These cohomology
groups vanish by Theorem~\ref{odd}(i). The equivalence
$J:C_p^\vee\to C_p$ gives $H_{n-j}(C_p)=0$ for $0\le j\le r$.
The homology sequence of $f$ proves the first assertion.
Starting at the bottom of $D_p$, split off the exact terms below
degree $r+1$. Each surjection onto the bottom projective term
splits, leaving a finitely generated projective kernel.
Shifting the remaining complex gives a finite
projective resolution of $W_p$ with finitely generated terms.
\end{proof}

\begin{proposition}\label{extcone}
Under the hypotheses of Lemma~\ref{onlyW}, one has
$\operatorname{pd}_\Lambda W_p\le r+1$. With right modules
regarded as left modules by inversion,
\[
 \Ext^j_\Lambda(W_p,\Lambda)\cong
 \begin{cases}
 W_p & j=1,\\
 A/\delta_p A & j=r+1,\\
 0 & \text{otherwise}.
 \end{cases}
\]
The action on $A/\delta_p A$ is trivial. In particular
$\operatorname{pd}_\Lambda W_p\le r$ if and only if $a_p=0$.
For the fixed class $c$ of Proposition~\ref{cdform} one has
$a_p=h_p$ for all but finitely many primes. If $W_p$ has
exponent $p^{e_p}$, then $a_p\le e_p$. Further, for $B=\F G$,
\[
          W_p[p]\cong\Hom_B(W_p/pW_p,B)
\]
with the same change of sides.
\end{proposition}

\begin{proof}
The resolution in Lemma~\ref{onlyW} has length at most
$(n+1)-(r+1)=r+1$. Reverse the duals about degree $n$, allowing
negative degrees. The triangle
\[
             D_p^\vee\longrightarrow (P')^\vee
                 \xrightarrow{f^\vee} C_p^\vee
                 \longrightarrow D_p^\vee[1]
\]
has $H_i(D_p^\vee)=\Ext^{r-i}_\Lambda(W_p,\Lambda)$.
The middle term has homology $A$ in degree zero only. The third
has $A$ in degree zero and $W_p$ in degree $r$ by $J$ and
Lemma~\ref{onlyW}. In degree zero the map between them is
multiplication by $\delta_p$ under the identifications given
by $J'$ and $fJ$, by \eqref{degreef}. This is injective,
including when $r=1$ and the connecting map out of $W_p$ lands
in degree zero. The homology sequence gives the formula.
Vanishing of the last Ext group allows the top term of the
resolution to be split off. Indeed the last dual differential
is then a surjection onto a finite projective, so splits, and
one dualizes the splitting.

Put $A_0=\Z[1/N]$. The module
$H_n(A_0\otimes_{A_0G} C)$ is free of rank one, being torsion-free
in top degree with rational rank one. Under rational comparison
a generator maps to $u c$ for some $u\in\Q^\times$ independent
of $p$, since all rational comparison maps lifting the identity
are homotopic. Tensor \eqref{degreef} with the trivial right
module $A$ and take homology in degree $n$. Both $J$ and $J'$
induce isomorphisms. The map induced by $f^\vee$ identifies with
$f^*$ in degree zero and is an isomorphism since $f$ preserves
the augmentation. Thus the image of $f_*$ has index of length
$a_p$ in $H_n(G;A)$. Its image is $Auc$ inside $D_\Q$, so
$a_p=h_p+v_p(u)$. This equals $h_p$ outside the finite support
of the divisor of $u$. The bound follows since $p^{e_p}$ annihilates
every Ext group of $W_p$. Finally apply $\Hom_\Lambda(W_p,-)$
to $0\to\Lambda\xrightarrow{p}\Lambda\to B\to0$. The Hom group
into $\Lambda$ vanishes, so $\Hom_\Lambda(W_p,B)$ is the kernel
of $p$ on $\Ext^1_\Lambda(W_p,\Lambda)$. This gives the last
isomorphism.
\end{proof}

Thus, in dimension three, if $\operatorname{cd}_{\Z}G=3$ then
almost all $W_p$ have projective dimension at most one over
$\Z_{(p)}G$. This assertion alone gives no finiteness statement
about kernels after reduction modulo $p$.

The local modules just obtained are independent of the choices
up to finitely many primes. Indeed, a second pair $P,L$ gives
a complex $\widetilde C$ whose rationalization resolves $\Q$.
Comparison maps in both directions and the homotopies to the
identities involve finitely many matrices between finite
projectives. After inverting one more integer they are defined
over the same ring and still satisfy the homotopy identities.
Localization and homology in degree $r$ give
$W_p\cong\widetilde W_p$ as $\Z_{(p)}G$-modules for almost all
$p$. For a subgroup $H$ of finite index, restriction of $P$
and $L$ gives the very same $W_p$ with the action restricted
to $H$. Thus even for independent choices the two families
agree over $H$ off a finite set.

\begin{proposition}\label{tor:layers}
Keep $p\nmid N$ and put $I=A/\delta_p A$ with trivial action.
For any right $\Lambda$-module $V$ there are natural isomorphisms
\[
 \operatorname{Tor}^{\Lambda}_i(V,W_p)
 \cong \operatorname{Tor}^{\Lambda}_{r+1+i}(V,I)
 \qquad(i\ge2)
\]
and an exact sequence
\[
 0\to\operatorname{Tor}^{\Lambda}_{r+2}(V,I)
 \to\operatorname{Tor}^{\Lambda}_1(V,W_p)
 \to\Hom_\Lambda(W_p,V^{\mathrm{op}})
 \to\operatorname{Tor}^{\Lambda}_{r+1}(V,I).
\]
Here $V^{\mathrm{op}}$ is the left module given by inversion.
For every subgroup $H\le G$ and every $i\ge1$ one has
\[
 H_i(H;W_p)\cong H_{r+1+i}(H;I)
    \cong H^{r-i}(G;I[G/H]).
\]
In particular $H_r(H;W_p)$ is $I$ if $H$ has finite index
and zero otherwise. The groups in degrees $i>r$ vanish.
\end{proposition}

\begin{proof}
Put $a=Jf^\vee:(P')^\vee\to C_p$. The cone of $a$ is homotopy
equivalent to $D_p^\vee[1]$, by dualizing the triangle of $f$.
By \eqref{degreef}, the cone of $fa$ is homotopy equivalent to
the cone of multiplication by $\delta_p$ on $P'$, a projective
resolution of $I$. Thus the triangle for a composite reads
\[
 D_p^\vee[1]\longrightarrow\operatorname{Cone}(fa)
   \longrightarrow D_p\longrightarrow D_p^\vee[2].
\]
Tensor this triangle of bounded projective complexes with $V$.
By finite projectivity and Lemma~\ref{onlyW},
\[
 H_j(V\otimes_\Lambda D_p^\vee[1])
 =H^{n+1-j}\Hom_\Lambda(D_p,V^{\mathrm{op}})
 \cong\Ext^{r+1-j}_\Lambda(W_p,V^{\mathrm{op}}).
\]
Indeed the dual is reversed about $n$, and the resolution of
$W_p$ in $D_p$ starts in degree $r+1$. The homology sequence
in degrees $j=r+1+i$ gives the assertions about Tor.

If $V$ is torsion-free over $A$, the Hom term vanishes, and
the isomorphism holds also for $i=1$. Take $V=A[H\backslash G]$.
Shapiro's lemma identifies the two Tor groups with the indicated
homology groups of $H$. Local duality for $G$ with coefficients
$I[G/H]$ gives the cohomology formula. In degree zero a constant
function on $G/H$ has finite support only if it is zero or
$[G:H]$ is finite.
\end{proof}

For later use, if $V$ is torsion-free over $A$, write $Z(V)$ for
the kernel of $H_r(V\otimes_\Lambda f)$. Then
\begin{equation}\label{tor:zero}
 0\to H_{r+1}(G;V)/\delta_p H_{r+1}(G;V)
 \to V\otimes_\Lambda W_p\to Z(V)\to0.
\end{equation}
Indeed $V\otimes_\Lambda\operatorname{Cone}(a)$ has zero homology
in degrees $\ge r+1$ by the Ext computation above. Thus $a$
induces an isomorphism in degree $r+1$ after tensoring. By
\eqref{degreef} the image of $f$ in that degree is exactly
$\delta_p H_{r+1}(G;V)$. Apply the homology sequence of $f$.

\subsection{Reduced products of regular modules}\label{sec:reduced}

We continue under the hypotheses of Theorem~\ref{odd}.
Use $P,K,L,W_p$ as in
Proposition~\ref{primary}. Here $\mathfrak c=2^{\aleph_0}$. For a family of modules indexed
by the primes put
\[
 \mathcal R(X_p)=\left(\prod_p X_p\right)\Big/
                         \left(\bigoplus_p X_p\right).
\]
For $p$-primary abelian groups $Y_p$, let
\[
  Y_p[G]=Y_p\otimes_\Z R,\qquad
  U(Y)=\mathcal R(Y_p[G]).
\]
We use the two regular actions on the group ring factor.
In particular $U_b=\mathcal R((\Z/p^{b_p}\Z)G)$ for positive
integers $b_p$. Write $U_k$ for the constant choice $b_p=k$,
so $U_1=U_G$. Each reduced product of $p$-primary groups is
a rational vector space, since multiplication by any nonzero
integer is invertible outside finitely many coordinates.
Reduced products are exact by coordinatewise lifting.
We denote change of sides by inversion by $\mathrm{op}$, and
write $X[d]=\ker(d:X\to X)$.

\begin{proposition}\label{prd:primary}
Under the hypotheses of Theorem~\ref{odd} there are isomorphisms
of left $R$-modules, natural in the family $(Y_p)$,
\[
 H^i(G;U(Y))^{\mathrm{op}}\cong
 \begin{cases}
  \mathcal R\big(\operatorname{Tor}^{\Z}_1(Y_p,W_p)\big)&i=r,\\
  \mathcal R(Y_p\otimes_\Z W_p)&i=r+1,\\
  \mathcal R(Y_p)&i=n,\\
  0&\text{otherwise}.
 \end{cases}
\]
The action in degree $n$ is trivial. For $U_b$ the two middle
groups are $\mathcal R(W_p[p^{b_p}])$ and
$\mathcal R(W_p/p^{b_p}W_p)$, respectively. If $p^{b_p}W_p=0$
for almost all $p$, both are isomorphic as abelian groups to
$\ker\rho_{r+2}$.
\end{proposition}

\begin{proof}
Put $A_0=\Z[1/N]$ and omit the primes dividing $N$. Fix the
equivalence $J:C^\vee\to C$ chosen before
Lemma~\ref{onlyW} for all the coefficient systems. As $U=U(Y)$
is rational, adjunction first over $S$ and then over $A_0G$
allows us to compute cohomology by $\Hom_{A_0G}(C,U)$.
For a finite projective term there is an isomorphism
\[
 U\otimes_{A_0G} C^\vee_{n-i}
 \longrightarrow \Hom_{A_0G}(C_i,U)^{\mathrm{op}},
 \qquad v\otimes\varphi\longmapsto
           \big(x\mapsto\varphi(x)v^*\big).
\]
Here $*$ inverts the group elements on each coordinate.
The formula is balanced since $(va)^*=a^*v^*$ and
$(a\varphi)(x)=\varphi(x)a^*$. It is an isomorphism on a
finite free module and hence on each direct summand.

Apply $1\otimes J$. Tensoring with each term of $C$ commutes
with products and direct sums by finite projectivity. Since
$Y_p$ is a $\Z_{(p)}$-module, we obtain
\[
 H^i(G;U)^{\mathrm{op}}
  \cong\mathcal R\big(H_{n-i}(Y_p\otimes_{\Z_{(p)}}C_p)\big).
\]
In fact $Y_p[G]\otimes_{A_0G}C$ identifies with the indicated
complex by $y g\otimes x\mapsto y\otimes gx$.
By Lemma~\ref{onlyW} and its proof the only nonzero homology
allowed in $C_p$ is $\Z_{(p)}$ in degree zero and $W_p$ in
degree $r$. The universal coefficient sequence over $\Z_{(p)}$
has at most one nonzero outer term in each degree, also for
$r=1$ since $H_0(C_p)$ is free. Localization identifies its
tensor and Tor terms with those over $\Z$. This proves the
formula. The last assertion follows from Proposition~\ref{prodf}.
\end{proof}

For $c_p\ge b_p$, multiplication by $p^{c_p-b_p}$ from $U_b$
to $U_c$ induces the inclusions on $W_p[p^{b_p}]$ in degree $r$
and multiplication by $p^{c_p-b_p}$ on the quotients in degree
$r+1$. This follows by lifting the coefficient map between the
two-term resolutions of the cyclic groups, with the identity
in degree one.

In particular the single choice $Y_p=\Q/\Z_{(p)}$ gives
$\mathcal R(W_p)$ in degree $r$ after change of sides and zero in degree $r+1$.
Indeed, tensor $0\to\Z_{(p)}\to\Q\to Y_p\to0$ with $W_p$.
The action of $\prod_p\Z_p$ on $U(Y)$ induces an action on
cohomology. With $e_p=0$ for $W_p=0$ and $p^{e_p}$ the exponent
otherwise, we have
\[
 \operatorname{Ann}_{\prod_p\Z_p} H^r(G;U(Y))
  =\{(a_p):a_p\in p^{e_p}\Z_p\text{ for almost all }p\}.
\]
On the Tor group at $p$ a scalar in $\Z_p$ acts by its residue
modulo $p^{e_p}$. Indeed this follows by naturality for integers,
and the difference from an integral representative is a multiple
of $p^{e_p}$, which annihilates the Tor group. This proves one
inclusion. For the other, choose an element
of order $p^{e_p}$ at every coordinate violating the divisibility.
If there are infinitely many, the resulting class has nonzero
multiple by $(a_p)$. Thus this annihilator determines $(e_p)$
up to finitely many entries.

\begin{proposition}\label{prd:fixed}
Under the hypotheses of Theorem~\ref{odd}, the module
$U_G=\mathcal R(\F G)$ is independent of the resolution and
satisfies
\[
 \dim_\Q H^r(G;U_G)=
 \begin{cases}
 0 &\text{if $G$ is an orientable $\PD_n(\Z)$-group},\\
 \mathfrak c &\text{otherwise}.
 \end{cases}
\]
\end{proposition}

\begin{proof}
The set $\{p:W_p\ne0\}$ is finite in the first case since
$K/L$ is then finitely generated over $R$ and torsion over $\Z$.
In the second case it is infinite by Proposition~\ref{primary}.
Apply Proposition~\ref{prd:primary} with $b_p=1$. In the first
case the reduced product vanishes. In the second, choose an
element of order $p$ in each nonzero $W_p$. The reduced
product of the cyclic subgroups they generate has cardinality
$\mathfrak c$, since a finite-support equivalence class of
sequences is countable. Each $W_p$ is countable, giving
the same upper bound. An uncountable rational vector space
has dimension equal to its cardinality.
\end{proof}

For a nonprincipal ultrafilter $\mathcal U$ on the primes the
displayed cohomology formula of Proposition~\ref{prd:primary}
also holds with each reduced product replaced by the corresponding
ultraproduct. Indeed ultraproducts are exact and finite projectivity
still applies.
In particular $H^r(G;\prod_{\mathcal U}\F G)\ne0$ if and only if
$\{p:W_p\ne0\}\in\mathcal U$.

For a nonzero commutative ring $A$ take $Y_p=\F$ for
$p\in\Pi(A)$ and $Y_p=0$ elsewhere. We obtain
\[
  G\text{ is an orientable }\PD_n(A)\text{-group}
   \ \Longleftrightarrow\ H^r(G;U(Y))=0
   \ \Longleftrightarrow\ H^{r+1}(G;U(Y))=0 .
\]
Indeed $W_p[p]$ and $W_p/pW_p$ are nonzero at exactly the
same primes, so both assertions follow from \eqref{ringtest}.

In dimension three the required
$\FP_1(\Z)$ holds automatically. Thus integral duality is
equivalent to the existence of a common fixed point for each
affine action on $U_G$ of the form
\[
                   g\cdot x=gx+b(g),
\]
where $gx$ denotes the given left action and $b$ is a
one-cocycle. Indeed such a fixed point exists precisely when
$b$ is a coboundary. The action on $U_G$ is algebraic.
No Hilbert space structure on this module is assumed.

\smallskip
\noindent\textit{Connecting maps.}
For a family $b=(b_p)$ of positive integers put
\[
  T_i(p)=(p^iW_p)[p],\qquad N_i(p)=p^iW_p/p^{i+1}W_p
                      \qquad(i\ge0).
\]
Thus both modules vanish for $i\ge e_p$. For $j\ge1$ put
$S_j(p)=T_{j-1}(p)/T_j(p)$. The reduced products in
\eqref{bockgroups} are determined by the connecting maps and
the coefficient maps of the sequences
\[
 0\longrightarrow U_1\longrightarrow U_{b+1}
       \longrightarrow U_b\longrightarrow0 ,
\]
where the maps at $p$ are multiplication by $p^{b_p}$ and
reduction. Denote the connecting map in degree $r$ by $\partial_b$.
Write $s_b:U_b\to U_1$ for reduction and $t_b:U_1\to U_b$
for multiplication by $p^{b_p-1}$ in coordinate $p$.
The composite $H^{r+1}(t_b)\partial_b$ factors through
$H^r(s_b)$, with image contained in
$\operatorname{im}H^{r+1}(t_b)$. Write the induced map as
\[
 d_b:\operatorname{im}H^r(s_b)\longrightarrow
               \operatorname{im}H^{r+1}(t_b).
\]
More precisely, after change of sides and up to sign, $d_b$ is the reduced
product of the natural maps
\[
      T_{b_p-1}(p)\longrightarrow N_{b_p-1}(p),\qquad
                         x\longmapsto x\bmod p^{b_p}W_p .
\]

To verify this and the factorization, use the same $J$ as in
Proposition~\ref{prd:primary}. Write $k=b_p$ at a fixed prime.
If a cycle modulo $p^k$ in degree $r+1$ lifts to $z$ with
$\partial z=p^k y$, it represents $[y]\in W_p[p^k]$ under
the universal coefficient isomorphism. Its reduction modulo
$p$ corresponds to $p^{k-1}[y]$. The connecting map gives
$[y]\bmod pW_p$, up to the common sign convention. Applying
$H^{r+1}(t_b)$ gives $p^{k-1}[y]\bmod p^kW_p$. Since
$p^{k-1}W_p[p^k]=T_{k-1}(p)$, the assertion follows.
Consequently
\begin{equation}\label{bockgroups}
\begin{aligned}
 (\ker d_b)^{\mathrm{op}}&\cong\mathcal R(T_{b_p}(p)),\\
 (\operatorname{im}d_b)^{\mathrm{op}}&\cong\mathcal R(S_{b_p}(p)),\\
 (\operatorname{coker}d_b)^{\mathrm{op}}&\cong\mathcal R(N_{b_p}(p)).
\end{aligned}
\end{equation}
For the last equality use multiplication by $p$ from
$N_{k-1}(p)$ onto $N_k(p)$, whose kernel is the image of
$T_{k-1}(p)$. These products are unchanged by modifications at
finitely many primes. For example, take $G=\Z^3$ with standard
generators $x,y,z$ and let $K$ be the integral cycle module.
It is finitely generated. Both $L=K$ and $L=p_0K$ are allowed
in Proposition~\ref{primary}. At the prime $p_0$ they give
$S_1(p_0)=0$ and $S_1(p_0)=K/p_0K\ne0$, respectively, as the
cycle $(y-1,1-x,0)$ shows. Their reduced products agree.

For $b_p=1$ at every prime, $d_1$ is the Bockstein
\[
 \beta:H^r(G;U_1)\longrightarrow H^{r+1}(G;U_1)
\]
for the sequence with middle term $U_2$. Its kernel and
cokernel vanish simultaneously, precisely when $pW_p=0$ for
almost all $p$. Indeed a nonzero bounded $p$-group contains
an element of order $p$ and is not equal to its multiple by $p$.
Section~\ref{sec:layers} gives hypotheses under which either
vanishing suffices for integral duality.

\subsection{Lengths on finite covers}

Fix $p\nmid N$ and revert to the notation $A=\Z_{(p)}$,
$\Lambda=AG$. For $H\triangleleft G$ of finite index we keep
$Q_H=G/H$.
Put $V_H=A[Q_H]$, with the regular left and right actions through
$Q_H$. Write $H_i(B;V_H)$ for $H_i(V_H\otimes_{\Lambda}B)$ and
$H^j(B;V_H)$ for the cohomology of $\Hom_\Lambda(B,V_H)$.
Define
\[
 \ell_{H,p}=\operatorname{length}_A\ker
 \big(H_r(C_p;V_H)\longrightarrow H_r(P';V_H)\big),\qquad
 \sigma_H=\sum_{j=0}^r(-1)^j\dim_\Q H_j(H;\Q).
\]
All kernels and cokernels on homology have finite length since
the comparison is an isomorphism after rationalization. The
homology of $D_p$ with these coefficients has finite length as
well. Set
\[
 \chi_{H,p}=\sum_i(-1)^i\operatorname{length}_A H_i(D_p;V_H).
\]

\begin{lemma}\label{length}
For every $H\triangleleft G$ of finite index and every $p\nmid N$,
\begin{equation}\label{lenform}
 \chi_{H,p}=(-1)^{r+1}\ell_{H,p}-a_p\sigma_H .
\end{equation}
For each fixed $H$, $\ell_{H,p}=0$ for almost all $p$.
If $G$ is residually finite, then for almost all primes with
$W_p\ne0$ there exists an $H$ with $\ell_{H,p}>0$.
\end{lemma}

\begin{proof}
On homology $f$ is an isomorphism below $r$ and a surjection in
degree $r$, since it is the identity through degree $r$.
On cohomology with coefficients in $V_H$, the map $f^*$ is an
isomorphism through degree $r$, including degree $r$. Indeed a
cochain in that degree which vanishes on $L$ vanishes on $K$
because $K/L$ is torsion and $V_H$ is torsion-free over $A$.

For a finitely generated projective module, tensoring its dual
with $V_H$ gives the module of homomorphisms into $V_H$, with
the sides changed by inversion. Hence \eqref{degreef} identifies
the map $f_*$ in degree $n-j$, $0\le j\le r$, with multiplication
by $\delta_p$ up to isomorphisms. The relevant free rank over $A$
is $\dim_\Q H_j(H;\Q)$ by Shapiro's lemma and rational duality.
For a finitely generated $A$-module of rank $b$, the length of
the cokernel of multiplication by $\delta_p$ minus that of its
kernel equals $a_pb$, since the two contributions of the torsion
submodule cancel. In the cone sequence each cokernel in degree
$i$ contributes with sign $(-1)^i$ and each kernel with sign
$(-1)^{i+1}$. This proves \eqref{lenform}, as $n$ is odd.

For fixed $H$, $H_r(C_p;V_H)$ is the localization of the homology
of one finite complex of finitely generated $\Z[1/N]$-modules.
Its torsion involves only finitely many primes. This proves the
second assertion.

Finally use Proposition~\ref{matrix} and choose a finite quotient
such that the image of $\overline yv$ is nonzero. The image of
$1\otimes y$ is a cycle for $C_p$ which bounds in $P'$.
If it bounded in $C_p$, reduction modulo $p$ followed by
multiplication by the image of the column $v$ would give zero.
Thus its class is nonzero in the indicated kernel.
\end{proof}

\subsection{Uniformity of the Euler characteristics}

We now impose the two rank hypotheses of Theorem~\ref{rf}.

\begin{lemma}\label{uniformchi}
Under the two rank assumptions in \eqref{kgroups}, there is a
finite set of primes outside which
\[
 \chi_{H,p}=d_H\chi_{G,p}
 \qquad\text{for every normal subgroup $H$ of finite index.}
\]
\end{lemma}

\begin{proof}
We first show that the Euler class of $D_p$ in $K_0(\Lambda)$
is torsion for almost every $p$. A rational contracting homotopy
can be multiplied by a power $p^e$ to give a null-homotopy of
$p^e1_{D_p}$ over $\Lambda$. We claim that $D_p$, regarded over
$R$, is perfect, that is, isomorphic in the derived category to
a bounded complex of finitely generated projectives. In fact the
cone of multiplication by $p^e$ is isomorphic there both to
$D_p\oplus D_p[1]$ and to $D_p/p^eD_p$. The first assertion uses
the null-homotopy and the second uses termwise injectivity.
Each term of the quotient is a finitely generated projective
over $\Lambda/p^e\Lambda=R/p^eR$. This last ring has the two-term
free resolution over $R$ given by multiplication by $p^e$.
Perfect complexes are closed under finite extensions and
direct summands. For the latter, use the full embedding of the
bounded homotopy category of finitely generated projectives in
the derived category and \cite[Theorem~3.4(3)]{Schn}. This proves
the claim.

The Euler class $x_p$ of this perfect $R$-complex belongs to the
first group in \eqref{kgroups}. Its image over $\Z_{(q)}G$ is zero
when $q\ne p$, since then $p^e$ is a unit. At $q=p$ it is the
Euler class of $D_p$ over $\Lambda$. Thus the $x_p$ for which
the latter class is nontorsion are rationally independent, by
localizing a finite relation at each of its primes. There are
only finitely many of them.

For the remaining primes a positive number $m$ of copies of $D_p$
has zero Euler class over $\Lambda$. Adding contractible two-term
complexes makes this sum a finite free complex $B$. Indeed, starting
at the lowest degree, add a projective complement to a free module
in that degree and the same complement in the next. At the last
degree the remaining projective has class equal to a multiple
of the free class, so is stably free. Stabilize once more using a
free contractible complex in the last two degrees.

Choose bases and a contraction $s$ of $S\otimes_\Lambda B$ with
$s^2=0$, using splittings of the boundary sequences. The
isomorphism
\[
 T=\partial+s:(S\otimes_\Lambda B)_{\rm odd}
       \longrightarrow(S\otimes_\Lambda B)_{\rm even}
\]
defines a class in $K_1(S)$. Its source and target have equal
free rank, as is seen by applying the augmentation to $\Q$.
For a matrix over $S$ let $\det_H$
be the ordinary determinant after applying the rational right
regular representation of $Q_H$ to its entries, in row convention.
For this $T$ we have
\begin{equation}\label{torsdet}
 v_p(\det_H T)=m\chi_{H,p}.
\end{equation}
Here is a verification. After applying the representation, the
rational contraction may be replaced by any other one of square
zero without changing the valuation. Indeed each contraction
splits the rational chain groups as boundaries and lifts of
boundaries one degree lower. Changing the lifts is triangular with
identity diagonal in each degree. With bases of boundaries fixed,
$\partial+s$ simply exchanges the corresponding summands. Now over
$A$, cycles are free and split off in each chain group, since the
images of the differentials are free. Use elementary divisors for
the inclusion of boundaries in cycles and lift a basis of each
boundary group. The complex is a sum of two-term complexes with
differential $p^k$ up to units. A factor with lower term in degree
$i$ contributes $(-1)^ik$ to both sides of \eqref{torsdet}, counting
the $m$ copies on the right. This proves the formula.

For $u\in K_1(S)$ define
\[
 \Phi_q(u)_H=v_q(\det_H u)-d_H v_q(\det_G u).
\]
These are homomorphisms, since elementary matrices have determinant
one in each representation. They vanish on scalars and on group
elements. Each $u$ has only finitely many primes $q$ for which
$\Phi_q(u)_H$ can be nonzero for any $H$. To see this, choose a
matrix representing $u$ and clear denominators in both the matrix
and its inverse. Outside the resulting finite set all represented
matrices are invertible over $\Z_{(q)}$, simultaneously for all $H$.
Choose finitely many classes spanning the second group in
\eqref{kgroups} after tensoring with $\Q$. Outside the union of
their exceptional sets the homomorphisms $\Phi_q(-)_H$ are zero
for every $H$, since $\Z$ is torsion-free. Applying this to $T$
at $q=p$ and cancelling $m$ in \eqref{torsdet} proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rf}]
For almost every $p$ we have $\ell_{G,p}=0$ by Lemma~\ref{length}.
Combining the two lemmas gives, for all remaining primes outside
a fixed finite set,
\begin{equation}\label{lengthfinal}
 (-1)^{r+1}\ell_{H,p}
    =a_p(\sigma_H-d_H\sigma_G)\qquad\text{for every }H.
\end{equation}
If infinitely many $W_p$ are nonzero, Lemma~\ref{length} gives
infinitely many primes at which $\ell_{H,p}>0$ for some $H$
depending on $p$. At every such prime in \eqref{lengthfinal},
$a_p>0$. Fix any $H$ now. Since $\ell_{H,p}=0$ for almost every
$p$ with this $H$ fixed, \eqref{lengthfinal} gives
$\sigma_H=d_H\sigma_G$. This holds for every $H$. Substitution
back into \eqref{lengthfinal} contradicts the positive lengths.
Proposition~\ref{primary} completes the proof.
\end{proof}

The proof only needs finite rational rank of the image of the map
$u\mapsto(\Phi_q(u)_H)_{q,H}$ in place of the second rank assumption.
It does not show that the ranks in \eqref{kgroups} are finite for
an arbitrary group in Problem~21.70.

\subsection{Cap products with arbitrary coefficients}

In this subsection assume the hypotheses of Theorem~\ref{odd}.
Put $D=H_n(G;\Z)$. By Theorem~\ref{odd}(i) and
Proposition~\ref{cdform}, $D$ is torsion-free of rank one
and $D_{(p)}$ is free of rank one over $\Z_{(p)}$ for every $p$.
We use all top classes at once. For a left $R$-module $U$ put
$U_p=\Z_{(p)}\otimes_\Z U$, $\Lambda_p=\Z_{(p)}G$ and
\[
 T_j(U)=
 \frac{\displaystyle\prod_p
   \operatorname{Tor}^{\Lambda_p}_j(U_p^{\mathrm{op}},W_p)}
      {\displaystyle\bigoplus_p
   \operatorname{Tor}^{\Lambda_p}_j(U_p^{\mathrm{op}},W_p)}
 \qquad (j\ge0),
\]
where $\mathrm{op}$ changes sides by inversion. This notation
for $T_j(U)$ is separate from the filtration $T_j(p)$ of $W_p$.
Set $T_j(U)=0$
for $j<0$. Each factor is killed by a power of $p$, by
Proposition~\ref{primary}. Thus $T_j(U)$ is uniquely divisible
and omitting finitely many primes has no effect.

For any abelian group $U$ put $B_U=\prod_p U_{(p)}$ and
$V_U=(B_U)_{\Q}$. There is an exact sequence
\begin{equation}\label{localsq}
 0\longrightarrow U\longrightarrow U_{\Q}\oplus B_U
    \longrightarrow V_U\longrightarrow0 ,
\end{equation}
with the diagonal and difference maps. Indeed, for $d>0$ the
maps $U[d]\to B_U[d]$ and $U/dU\to B_U/dB_U$ are isomorphisms.
This follows by primary decomposition of the two groups killed
by $d$, since localization is exact. In particular the diagonal
map is injective. Given $b/d\in V_U$, choose $u\in U$ with
$b-u\in dB_U$, proving surjectivity. If $u/d$ and $b$ agree in
$V_U$, then $db-u$ is torsion in $B_U$. It comes from a torsion
element of $U$, so we may change $u$ by that element to obtain
$db=u$. Now $u=du'$ for some $u'\in U$, and $b-u'$ comes from
$U[d]$. This proves exactness in the middle.

In this subsection let $M=(M^{-1}\to M^0)$ be a free
resolution of $D$ over $\Z$,
in cohomological degrees $-1,0$. Put
\[
 F_U^i=U^{\mathrm{op}}\otimes_R P_{n-i},\qquad
 E^i(U)=H^i\Hom_\Z(M,F_U),
\]
using the usual signs for reversing degrees and the total Hom
complex. The two columns give a natural exact sequence
\[
 0\longrightarrow \Ext^1_\Z(D,H_{n-i+1}(G;U))
   \longrightarrow E^i(U)\longrightarrow
   \Hom_\Z(D,H_{n-i}(G;U))\longrightarrow0 .
\]
Here and below the groups in negative homological degrees are zero.

\begin{proposition}\label{lcp:cap}
Under the hypotheses of Theorem~\ref{odd} there is an exact
sequence natural in $U$,
\[
 \cdots\longrightarrow H^i(G;U)\xrightarrow{\alpha^i_U}
 E^i(U)\longrightarrow \Hom_\Z(D,T_{r+1-i}(U))
 \longrightarrow H^{i+1}(G;U)\longrightarrow\cdots .
\]
The composite of $\alpha^i_U$ with projection to the Hom group
in the preceding short exact sequence sends $x$ to
$c\mapsto c\frown x$. One has $T_j(U)=0$ for $j>r+1$.
Thus $\alpha^i_U$ is onto for $i=r+2$ and an isomorphism for
$i\ge r+3$.

If $D=\Z c$, evaluation at $c$ gives the sequence
\[
 \cdots\longrightarrow H^i(G;U)\xrightarrow{c\frown -}
 H_{n-i}(G;U)\longrightarrow T_{r+1-i}(U)
 \longrightarrow H^{i+1}(G;U)\longrightarrow\cdots .
\]
In this case only $T_0$ and $T_1$ can be nonzero, and cap
product is an isomorphism for $i\notin\{r,r+1,r+2\}$.
\end{proposition}

\begin{proof}
Lift the identity of $D=H^0(F_\Z)$ to a cochain map
$M\to F_\Z$. Lift a basis of $M^0$ to cycles and fill each
relation from $M^{-1}$ by a chain. Two lifts are homotopic. First fill the differences on $M^0$, then use
$H^{-1}(F_\Z)=H_{n+1}(G;\Z)=0$ on $M^{-1}$.
Use a diagonal approximation on $P$ to take cap products
of these chains with cochains and pass to the adjoint map
\[
 A_U:\Hom_R(P,U)\longrightarrow\Hom_\Z(M,F_U).
\]
Explicitly take $d^a_F=(-1)^{a+1}\partial$ and evaluate a
cochain $u$ of degree $b$ on the first factor of the diagonal.
For $z\in F_\Z^a$ the formula
\[
 \partial(z\frown u)=(-1)^b\big((\partial z)\frown u
                                      -z\frown\delta u\big)
\]
makes $u\otimes z\mapsto(-1)^{ab}z\frown u$ a cochain map.
Composing on the second factor with $M\to F_\Z$ gives $A_U$
by adjunction. Evaluating
at a lift of $c$ in $M^0$ gives cap product with a cycle
representing $c$, which proves the assertion about $\alpha^i_U$.

The cone of $A_U$ is degreewise exact as a functor of $U$,
since the terms of $P$ and $M$ are free. If $U$ is a
$\Lambda_p$-module, the target is
$\Hom_{\Z_{(p)}}(M_{(p)},F_U)$. A lift of a generator of
$D_{(p)}$ gives a homotopy equivalence
$\Z_{(p)}[0]\to M_{(p)}$. Evaluation on this lift therefore
identifies $A_U$ up to quasi-isomorphism with local cap product.

Here is why this cap product is a quasi-isomorphism for every
local coefficient module. Put $A=\Z_{(p)}$ and $\Lambda=AG$.
By Theorem~\ref{odd}\textup{(i)} take a length $n$ resolution
$Q$ of $A$ by finitely generated projective left $\Lambda$-modules.
Use the right dual $Q_i^*=\Hom_\Lambda(Q_{n-i},\Lambda)$ with
differential $(-1)^{n-i+1}\delta$. It resolves the trivial right
module $A$. Under the identification
\[
 U^{\mathrm{op}}\otimes_\Lambda Q
       \cong Q^{\mathrm{op}}\otimes_\Lambda U,\qquad
 u^{\mathrm{op}}\otimes q\longmapsto q^{\mathrm{op}}\otimes u ,
\]
cap product with a cycle representing the chosen local generator,
taken first with $U=\Lambda$, gives a right linear chain map
$Q_*^*\to Q_*^{\mathrm{op}}$ by the boundary formula above.
On zeroth homology it is given by
\[
 H^n(G;\Lambda)\ \cong\ H^n(G;\Lambda)\otimes_\Lambda A
 \ \cong\ H^n(G;A)\longrightarrow
 \Hom_A(H_n(G;A),A)\xrightarrow{\rm ev} A .
\]
The first isomorphism uses the trivial action. The second follows
by taking the top cokernel and using finite projectivity.
The arrow to the Hom group is onto by the universal coefficient
theorem over the principal ideal domain $A$, and evaluation on
the generator is an isomorphism. The composite is therefore a
surjection between free $A$-modules of rank one. The comparison
theorem makes the chain map a homotopy equivalence. Tensoring
over $\Lambda$ with $U$ gives cap product for $U$, since each
term of $Q$ is finitely generated projective. Comparison of
resolutions gives the same map for $P$ localized at $p$.

The same argument applies to rational modules. Put $B=\prod_p U_p$.
Applying
the cone functor to \eqref{localsq} gives a quasi-isomorphism
$\operatorname{Cone}(A_U)\to\operatorname{Cone}(A_B)$.

Let $\widetilde g$ be the cochain map obtained by reversing
degrees about $n$ in the natural chain map
\[
 g:B^{\mathrm{op}}\otimes_R P\longrightarrow
              \prod_p (U_p^{\mathrm{op}}\otimes_R P).
\]
Both Hom complexes commute with products in the second
variable. Hence $\Hom_\Z(M,\widetilde g)A_B$ is the product
of the local quasi-isomorphisms. The cone sequence of a
composite gives
\[
 H^i\operatorname{Cone}(A_U)
  \cong H^{i-1}\Hom_\Z(M,\operatorname{Cone}(\widetilde g)).
\]
The homological cone in degree $j$ has the target in degree $j$
and the source in degree $j-1$. Thus cochain degree $a$ of
$\operatorname{Cone}(\widetilde g)$ corresponds to homological
degree $n-a$ of $\operatorname{Cone}(g)$. With our differentials
the identification multiplies the source component by
$(-1)^{a+1}$.

In each degree $g$ is injective. In terms of the chosen free
basis its image consists of families supported on a common
finite set of basis elements. Thus the cone of $g$ is
quasi-isomorphic to its cokernel. The latter is uniquely divisible
in each degree.
Indeed, for any positive integer $d$, one can discard the finitely
many coordinates at primes dividing $d$, since every family
supported there lifts. On the remaining coordinates both $d$
and its inverse preserve the common support condition. We may
therefore omit the primes dividing $N$ on both sides, replacing
$B$ by $\prod_{p\nmid N}U_p$, and rationalize $g$. The discarded
summand of $g$ is an isomorphism since the set of omitted
primes is finite. The new $B$ is a $\Z[1/N]G$-module.

Put $A_0=\Z[1/N]$. Before rationalizing, use the isomorphism
\[
  B^{\mathrm{op}}\otimes_{A_0G} C\ \cong\
  \prod_{p\nmid N}(U_p^{\mathrm{op}}\otimes_{\Lambda_p}C_p).
\]
It holds termwise for finite free modules and hence for their
direct summands. Lift the augmentation to a chain map
$C\to A_0\otimes_\Z P$. This gives a map from the left side to
the source of $g$. On the target of $g$ use the product of
comparisons from the localized $P$ to the resolutions $P'_p$
used to define $f_p:C_p\to P'_p$. At each prime the composite
comparison on $C_p$ is homotopic to $f_p$ since both lift the
identity. Taking products of these homotopies identifies the
composite with the product of the maps induced by $f_p$.
The target comparisons are homotopy equivalences. The source
comparison becomes one after rationalizing.

\smallskip\noindent\emph{The product and the degree shift.}
Put $D_p=\operatorname{Cone}(f_p)$. We first form the product
of the local cones and then rationalize it. Exactness of products
and of rationalization gives
\[
 H_j\operatorname{Cone}(g)\cong
 \Q\otimes_\Z\left(\prod_{p\nmid N}
 H_j(U_p^{\mathrm{op}}\otimes_{\Lambda_p}D_p)\right).
\]
Rationalizing each factor first would give zero, since
$(D_p)_\Q$ is contractible. By Lemma~\ref{onlyW}, up to
contractible summands $D_p$ is a projective resolution of $W_p$
shifted by $r+1$. Thus the factor at $p$ is
$\operatorname{Tor}^{\Lambda_p}_{j-r-1}(U_p^{\mathrm{op}},W_p)$,
taken to be zero in negative degrees. Each factor is killed by
a power of $p$. Hence the torsion subgroup of the product is the
direct sum, and the quotient is uniquely divisible. Rationalizing
the product gives precisely this quotient. In particular,
\[
 H^{i-1}\operatorname{Cone}(\widetilde g)
  \cong H_{n-i+1}\operatorname{Cone}(g)
  \cong T_{n-i+1-(r+1)}(U)=T_{r+1-i}(U).
\]
These groups are injective over $\Z$. Thus the two-column
calculation for $\Hom_\Z(M,\operatorname{Cone}(\widetilde g))$
has zero $\Ext^1_\Z$ term and gives
$H^i\operatorname{Cone}(A_U)\cong\Hom_\Z(D,T_{r+1-i}(U))$.
The cone sequence gives the asserted exact sequence. The bound
on $j$ follows from Proposition~\ref{extcone}.

When $D=\Z c$, Proposition~\ref{extcone} gives $a_p=0$ for
almost all $p$, and at those primes
$\Ext^j_{\Lambda_p}(W_p,\Lambda_p)=0$ for $j>1$.
Splitting the last dual differential successively in a finite
projective resolution gives $\operatorname{pd}_{\Lambda_p}W_p\le1$.
This proves the remaining assertions.
\end{proof}

\begin{proposition}\label{cap:defect}
Under the hypotheses of Theorem~\ref{odd}, fix $0\ne c\in D$.
Let $C_c(U)$ be the cochain cone of cap
product with $c$, and put $I_p=D_{(p)}/\Z_{(p)}c$ with trivial
action. There is an exact sequence natural in $U$,
\[
 0\to\bigoplus_p\operatorname{Tor}^{\Lambda_p}_{n-i}
                  (U_p^{\mathrm{op}},I_p)
 \to H^i C_c(U)
 \to\mathcal R\big(\Ext^{i-r}_{\Lambda_p}(W_p,U_p)\big)\to0 .
\]
Negative subscripts and superscripts on Tor and Ext give zero.
The first term is the torsion subgroup. The last is a rational
vector space and vanishes unless $r\le i\le n$.
\end{proposition}

\begin{proof}
At $p$ choose a generator of $D_{(p)}$ and write $c$ as its
multiple by $u_p\in\Z_{(p)}$. Cap product with the generator is
a quasi-isomorphism. Hence $C_c(U_p)$ is quasi-isomorphic to
the cone of $u_p$ on $F_{U_p}$. Before reversing degrees, the
cone of $u_p$ on $P_{(p)}$ resolves $I_p$, identified via
the chosen generator with $\Z_{(p)}/u_p\Z_{(p)}$. Thus
\[
 H^i C_c(U_p)\cong
 \operatorname{Tor}^{\Lambda_p}_{n-i}(U_p^{\mathrm{op}},I_p),
\]
a group killed by a power of $p$. On the kernel and cokernel
of $U\to U_p$, multiplication by $p$ is invertible. Since $C_c$
is exact in each degree, the same holds on the cohomology of
the cone of $C_c(U)\to C_c(U_p)$. Indeed, factor $U\to U_p$
through its image and use the triangle of the two cones.
The maps from $H^*C_c(U_p)$ to this last cohomology
are zero, as their sources are $p$-primary.
Thus $H^i C_c(U)\to H^i C_c(U_p)$ is onto with uniquely
$p$-divisible kernel. A lift of an element killed by $p^k$
can be corrected uniquely by a kernel element so as to be killed
by $p^k$. This identifies the $p$-primary torsion with the target.
After removing this torsion the group is $p$-divisible, so
modulo all torsion it is divisible at every prime.

It remains to compute the rationalization. As in the proof of
Proposition~\ref{lcp:cap}, \eqref{localsq} gives
$C_c(U)\simeq C_c(B)$ for $B=\prod_p U_p$.
The square of cap products for $B\to B_\Q$, with the source
row rationalized, identifies the rationalized cone with
\[
 \operatorname{Cone}\big(\Q\otimes_\Z\Hom_R(P,B)
                       \longrightarrow\Hom_R(P,B_\Q)\big).
\]
Indeed $F_B\otimes_\Z\Q=F_{B_\Q}$ and cap product over $\Q$
is a quasi-isomorphism. Omit $p\mid N$ since each omitted local
cone has torsion cohomology. Put $A_0=\Z[1/N]$. Precompose in the target with
$C\to A_0\otimes_\Z P$, a homotopy equivalence over $\Q G$.
Finite projectivity of $C$ identifies the new target with
$\Q\otimes_\Z\prod_{p\nmid N}\Hom_{\Lambda_p}(C_p,U_p)$.
Comparing $P_{(p)}$ with $P'_p$ as before, the resulting map
is the rationalization of the product of the $f_p^*$.
The cone of $f_p^*$ has cohomology in degree $i$ equal to
\[
 H^{i+1}\Hom_{\Lambda_p}(D_p,U_p)
 \cong \Ext^{i-r}_{\Lambda_p}(W_p,U_p).
\]
Each group is killed by a power of $p$. Rationalizing their
product therefore gives the stated reduced product. The degree
bound follows from Proposition~\ref{extcone}.
\end{proof}

\smallskip
\noindent\textit{Induced coefficients.}
For any abelian group $Y$ put $Y[G]=Y\otimes_\Z R$ and
\[
 B_1(Y)=\mathcal R(\operatorname{Tor}^\Z_1(Y,W_p)),
 \qquad B_0(Y)=\mathcal R(Y\otimes_\Z W_p).
\]
For $r>1$ we obtain, naturally in $Y$,
\[
 H^i(G;Y[G])^{\mathrm{op}}\cong
 \begin{cases}
  B_1(Y)&i=r+1,\\
  B_0(Y)&i=r+2,\\
  \Hom_\Z(D,Y)&i=n,\\
  \Ext^1_\Z(D,Y)&i=n+1,\\
  0&\text{otherwise}.
 \end{cases}
\]
For $r=1$ replace the two entries in degree three by
\[
 0\to B_0(Y)\to H^3(G;Y[G])^{\mathrm{op}}
     \to\Hom_\Z(D,Y)\to0 .
\]
These formulas hold as left $R$-modules, with trivial action on
the Hom and Ext terms. The last sequence splits over $\Z$ by
divisibility of $B_0(Y)$, without any claim of equivariant
splitting. Indeed $H_j(G;Y[G])$ is $Y$ in degree zero and
vanishes otherwise by Shapiro's lemma. A free resolution of
$Y$ tensored with $R$ computes $T_j(Y[G])^{\mathrm{op}}=B_j(Y)$
for $j=0,1$ and zero for $j>1$. Here inversion identifies the
right module obtained by changing sides with the ordinary
induced right module. The right translations on $Y[G]$ give
the indicated left actions after inversion. Apply
Proposition~\ref{lcp:cap}, identifying $\Hom_\Z(D,B_j(Y))$
with $B_j(Y)$ by evaluation at any fixed $0\ne c\in D$.

For instance $Y=\Q/\Z$ gives
$H^{r+1}(G;(\Q/\Z)[G])^{\mathrm{op}}\cong\mathcal R(W_p)$,
since $\operatorname{Tor}^\Z_1(\Q/\Z,W_p)=W_p$.
Thus vanishing in this one degree is equivalent to integral
duality. For $Y=\Z$ we recover the kernel in
Proposition~\ref{prodf} by naturality under $R\to S$.

More generally let $A$ be any nonzero commutative ring and
$A^+=\Hom_\Z(A,\Q/\Z)$. Then $G$ is an orientable
$\PD_n(A)$-group if and only if $H^{r+1}(G;A^+[G])=0$.
Equivalently the map given by all top classes,
\[
 H^{r+2}(G;AG)\longrightarrow\Hom_\Z(D,H_{r-1}(G;AG)),
 \qquad x\longmapsto(c\mapsto c\frown x),
\]
is injective.
Indeed $A^+[p]=\Hom_{\F}(A/pA,\F)$, and each bounded $p$-group
$W_p$ is a direct sum of cyclic groups. Thus
$\operatorname{Tor}_1^\Z(A^+,W_p)$ and $A\otimes_\Z W_p$ are
nonzero precisely when $p\in\Pi(A)$ and $W_p\ne0$. Use the
preceding computation and \eqref{ringtest}. In the vanishing
test one can replace $A^+$ by the countable abelian group
$\bigoplus_{p\in\Pi(A)}\F$.

\begin{proposition}\label{lcp:bounded}
Under the hypotheses of Theorem~\ref{odd} with $D=\Z c$, let
$A$ be a commutative ring, $\rho:G\to\mathrm{GL}_d(A)$
a representation and $V$ any $A$-module. For $U=A^d\otimes_A V$
with $G$ acting through $\rho$ on the first factor, cap product
with $c$ is an isomorphism in every degree. The same holds
for any direct sum of such modules with a common bound on $d$,
allowing $A$, $\rho$ and $V$ to vary.
\end{proposition}

\begin{proof}
Let $S_d$ be the coordinate ring over $\Z$ of the representation
scheme of $G$ in $\mathrm{GL}_d$, and $F=S_d^d$ its universal
module. Since $G$ is finitely generated, $S_d$ is a quotient
of the coordinate ring of a finite product of general linear
groups, hence Noetherian. The integral torsion submodules of
$F$ and of
\[
 H_r\big(F[1/N]^{\mathrm{op}}\otimes_{\Z[1/N]G} C\big)
\]
are killed by one positive integer, by finite generation over
$S_d$ and $S_d[1/N]$, respectively. Exclude its prime divisors,
those of $N$ and the finitely many primes with $a_p>0$.

At any remaining prime $f_p$ induces a homology isomorphism
with coefficients $F_p^{\mathrm{op}}$ below $r$ and a
surjection in degree $r$, as $f_p$ agrees with the identity
through degree $r$. Its kernel there is torsion by
rational comparison and hence zero by the choice of primes.
The map on cohomology with coefficients $F_p$ is an isomorphism
through degree $r$. In degree $r$ this uses that a cochain
vanishing on $L$ kills the localized $K$, since $K/L$ is
torsion and $F_p$ is torsion-free over $\Z_{(p)}$.
Finite projectivity identifies
\[
 \Hom_{\Lambda_p}(C_p,F_p)
 \cong F_p^{\mathrm{op}}\otimes_{\Lambda_p}(C_p^\vee)_{n-*},
\]
and likewise for $P'$. Now \eqref{degreef} and the invertibility
of $\delta_p$ give the homology isomorphisms in degrees $n-j$
for $0\le j\le r$. No self-duality of $F_p$ is required.

Thus $F_p^{\mathrm{op}}\otimes_{\Lambda_p}
\operatorname{Cone}(f_p)$ is a bounded acyclic complex of
projective modules over $\Z_{(p)}\otimes_\Z S_d$, hence
contractible. Specialize along $S_d\to A$ and tensor with $V$,
localizing throughout at $p$. The contraction persists, so all
the corresponding $\operatorname{Tor}$ groups vanish outside
the same finite set. For bounded $d$ take the finite union of
the exceptional sets and use commutation of $\operatorname{Tor}$
with direct sums. Apply Proposition~\ref{lcp:cap}.
\end{proof}

\subsection{Cohomology of direct sums}

\begin{proposition}\label{sum:defect}
Under the hypotheses of Theorem~\ref{odd}, let $(U_b)_{b\in B}$
be any family of left $R$-modules and $U=\bigoplus_b U_b$.
For a fixed degree $j$ put
\[
 E_{p,b}=\Ext^{j-r-1}_{\Lambda_p}(W_p,(U_b)_p),
\]
taking negative degrees to be zero. There is an isomorphism
\[
 \frac{H^j(G;U)}{\bigoplus_b H^j(G;U_b)}
 \ \cong\
 \frac{\mathcal R_p(\bigoplus_b E_{p,b})}
      {\bigoplus_b\mathcal R_p(E_{p,b})}.
\]
Here $\mathcal R_p$ denotes the reduced product over the primes.
This quotient vanishes if and only if there are finite sets $S$
of primes and $F\subseteq B$ such that $E_{p,b}=0$ whenever
$p\notin S$ and $b\notin F$. Otherwise it is a rational vector
space of dimension at least $2^{\aleph_0}$, with equality if $U$
is countable.
\end{proposition}

\begin{proof}
Fix $0\ne c\in D$. In the short exact sequence of complexes
\[
 0\to F_U\to C_c(U)\to\Hom_R(P,U)[1]\to0
\]
divide each term by the direct sum of the corresponding
complexes for $U_b$. The inclusions are injective both on
complexes and on cohomology, by projection to each summand.
The quotient sequence is exact and its first term is zero,
since tensor product commutes with direct sums. Consequently
the quotient in the statement equals
$H^{j-1}C_c(U)/\bigoplus_b H^{j-1}C_c(U_b)$.
In Proposition~\ref{cap:defect} the torsion terms commute
with direct sums. At each $p\nmid N$, $W_p$ has a resolution
by finitely generated projectives, so the individual Ext
groups also commute with direct sums. Taking the quotient
gives the formula.

Each row indexed by $p$ has finite support in $B$. Under the
stated condition, discarding the finitely many rows in $S$
leaves only the columns in $F$, giving zero in the quotient.
Otherwise choose successively pairs $(p_k,b_k)$ with the $p_k$
distinct, the $b_k$ distinct and $E_{p_k,b_k}\ne0$. At each
pair choose a subgroup of order $p_k$, possible since $W_{p_k}$
is killed by a power of $p_k$. The product of these subgroups
maps to the quotient with kernel exactly their direct sum. A sequence on the chosen pairs supported in finitely many
columns outside finitely many rows has finite support.
The resulting reduced product has rational dimension
$2^{\aleph_0}$ as in Proposition~\ref{prd:fixed}. For countable
$U$ a countable resolution gives the reverse bound.
\end{proof}

Put $D_b=H^j(G;U_b)$. The kernel of the projection to
$\prod_b D_b$ injects into the displayed quotient. Its image
is the kernel of the induced map to
$(\prod_b D_b)/(\bigoplus_b D_b)$. Indeed a class whose
projections have finite support can be made zero on all
summands by subtracting that finite family. We shall need
a separate argument for the common kernel.

\subsection{Direct sums of permutation modules}\label{sec:permutation}

We allow $D$ to be noncyclic.
Consider a set $\mathcal H$ of subgroups of finite index
in $G$ satisfying the following condition. For every finite
$E\subset G$ there are $H\in\mathcal H$ and $x\in G/H$ such
that $g\mapsto gx$ is injective on $E$. Examples are the
terms of any descending chain of finite-index subgroups with
trivial intersection and, for residually finite $G$, the
family of all normal subgroups of finite index. Indeed for
a chain one can take $x=H$ after excluding all nonidentity
elements of $E^{-1}E$. We do not require normality.

\begin{proposition}\label{lcp:covers}
Under the hypotheses of Theorem~\ref{odd}, let $\mathcal H$
be as above. Put $V_H=\Z[G/H]$ and $U=\bigoplus_{H\in\mathcal H}V_H$.
The following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ is an orientable $\PD_n(\Z)$-group.
\item For some $0\ne c\in H_n(G;\Z)$, the cap product
$c\frown-:H^{r+2}(G;U)\to H_{r-1}(G;U)$ is injective.
\item $H^{r+2}(G;U)$ is countable.
\item The map $\bigoplus_H H^{r+2}(H;\Z)\to H^{r+2}(G;U)$
induced by Shapiro's isomorphisms and inclusion of the summands
is onto.
\item The map induced by projection to the summands
\[
       H^{r+2}(G;U)\longrightarrow\prod_H H^{r+2}(H;\Z)
\]
is injective.
\end{enumerate}
If integral duality fails, the kernel in \textup{(v)} contains
a copy of $\Q^{(2^{\aleph_0})}$. Every top class annihilates
this kernel by cap product.
\end{proposition}

\begin{proof}
Under integral duality choose a generator $c$. Cap product is
an isomorphism, and cohomology commutes with direct sums by
a finite resolution with finitely generated terms. Countability
follows since $G$ is finitely generated and has only finitely
many subgroups of each given index. In all cases the composite
of the maps in \textup{(iv)} and \textup{(v)} is the inclusion
of a direct sum in the product. Naturality of cap product and
commutation of homology with direct sums prove the assertion
about annihilation. Thus it suffices to prove the assertion
about the kernel.

Put $B=\prod_H V_H$ and $X=B/U$. From $0\to U\to B\to X\to0$
and commutation of cohomology with products, the kernel in
\textup{(v)} is naturally isomorphic to
\[
 \operatorname{coker}\big(\Hom_R(K,B)\longrightarrow\Hom_R(K,X)\big).
\]
Indeed $H^{r+1}(G;X)$ is the quotient of $\Hom_R(K,X)$ by
restrictions from $P_r$, since $K=\operatorname{im}\partial_{r+1}$.
Every map $P_r\to X$ lifts to $B$.

Suppose that integral duality fails. By Proposition~\ref{primary}
there are infinitely many primes with $W_p\ne0$. Discard the
finite exceptional set of \eqref{depth} and denote the remaining
set by $\mathcal P$. For each such $p$ choose $(y_p,v_p)$ in \eqref{depth} with
$k=e_p$ and choose $H(p),x_p$ separating the support of $y_pv_p$
modulo $p$. We may take the $H(p)$ distinct. In fact $G$ is
infinite, so at each step we may enlarge the finite set to
have size greater than the indices already used.
Lift $v_p$ to an integral column and compose the resulting
map $P_r\to R$ with $R\to V_{H(p)}$, $a\mapsto ax_p$. We obtain
$\lambda_p:P_r\to V_{H(p)}$ with
\[
  \lambda_p(L)\subset p^{e_p}V_{H(p)},\qquad
  \lambda_p(y_p)\notin pV_{H(p)}\quad\text{for some }y_p\in K.
\]

Let $\Delta$ act on $B$ by $p^{e_p}$ on $V_{H(p)}$ and by
$1$ elsewhere. It induces an injection on $X$ since each $V_H$
is torsion-free. For $(a_p)\in\prod_{p\in\mathcal P}\Z$ let
$\lambda_a:P_r\to B$ have components $a_p\lambda_p$ and zero
elsewhere. For every $y\in K$ some $m>0$ has $my\in L$.
Thus $\lambda_p(y)$ is divisible by $p^{e_p}$ for $p\nmid m$.
Writing a bar for passage to $X$, we obtain an $R$-map
\[
              F_a:K\to X,\qquad
              F_a(y)=\Delta^{-1}\overline{\lambda_a(y)}.
\]
Changing $a_p$ by multiples of $p^{e_p}$ changes $F_a$ by
a map lifting to $B$. Finitely many changes give zero in $X$.
We have therefore defined a homomorphism from
$\mathcal R_{p\in\mathcal P}(\Z/p^{e_p}\Z)$ to the cokernel above.

If $F_a$ lifts to $b:K\to B$, then $\Delta b-\lambda_a|_K$
takes values in $U$. On a finite generating set of $L$ this
difference has support in finitely many summands. Hence, for
almost all $p\in\mathcal P$, $p^{e_p}b_{H(p)}=a_p\lambda_p$
on $L$ and therefore on $K$, since $K/L$ is torsion and
$V_{H(p)}$ torsion-free. Evaluating at $y_p$ shows that
$p^{e_p}\mid a_p$. This proves injectivity. The reduced product
has rational dimension $2^{\aleph_0}$ by the counting argument
of Proposition~\ref{prd:fixed}.
\end{proof}

The degree $r+2$ is the first possible failure for torsion-free
coefficients. In fact cohomology commutes with direct sums of
modules torsion-free over $\Z$ through degree $r+1$. Through
degree $r$ use the finite bases. In degree $r+1$ a homomorphism
from $K$ to such a direct sum is supported on the finite set of
summands supporting the image of $L$, since $K/L$ is torsion.
Pass to the quotient by restrictions from $P_r$.

When $H_n(G;\Z)=\Z c$, there is more. By
Proposition~\ref{lcp:bounded} cap product with $c$ is an
isomorphism on each $V_H$. Inverting on each summand and
using the inclusions gives a section of cap product on $U$ in
every degree, since homology commutes with direct sums.
Thus the map in \textup{(iv)} is split injective, and the kernels
of cap product with $c$ and of the map in \textup{(v)} coincide.
By Proposition~\ref{lcp:cap} this kernel is $T_0(U)$.
When nonzero it has rational dimension $2^{\aleph_0}$, the
upper bound following from a countable resolution.

\subsection{Free submodules of the kernel of rationalization}\label{v:section}

We return to the hypotheses of Theorem~\ref{odd}. We shall need
a form of Corollary~\ref{obstruction} which takes account of the
right module structure. Retain $R=\Z G$, $S=\Q G$ and put
$\mathfrak c=2^{\aleph_0}$. As in Proposition~\ref{primary},
$L$ is a finitely generated submodule of $K$ spanning it
rationally, and $W=K/L$.

\begin{lemma}\label{v:separate}
For any field $k$ and any nonzero $u,v\in kG$ there is a $g\in G$
with $ugv\ne0$.
\end{lemma}
\begin{proof}
Let $\Delta$ denote the normal subgroup of elements having finite
conjugacy class. Each finitely generated subgroup of $\Delta$ has
centre of finite index, by intersecting the centralizers of a finite
generating set. Its derived group is finite by Schur's theorem,
hence trivial by torsion-freeness. Thus $\Delta$ is torsion-free
abelian and $k\Delta$ is a domain.

Write $u=\sum_i s_i u_i$ and $v=\sum_j v_j t_j$ using distinct
cosets of $\Delta$ on the indicated sides and nonzero coefficients
in $k\Delta$. The supports of two distinct terms
$s_i u_i g v_j t_j$ can meet only if $xgy=x'gy'$ for elements
in the respective supports of $u,v$. If just one coset changes
this is impossible by normality of $\Delta$. If both change,
$y(y')^{-1}\notin\Delta$ and the solutions, if any, form a coset
of a centralizer of infinite index. Finitely many such cosets
cannot cover $G$ by B.~H.~Neumann's covering lemma~\cite{BHNeu}.
Taking $g$ outside them, the terms have disjoint supports and
each is nonzero since $u_i(gv_jg^{-1})\ne0$.
\end{proof}

\begin{proposition}\label{v:family}
Assume that $G$ does not have integral duality. Let $R\to B$ be
a unital map to a nonzero countable ring torsion-free over $\Z$.
Suppose that
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item each nonzero element of $B$ stays nonzero in $B/pB$ for
almost all primes $p$,
\item for almost all $p$ with $W_p\ne0$, given $0\ne u\in\F G$
and $0\ne v\in B/pB$, there is a $g\in G$ with $ugv\ne0$.
\end{enumerate}
There are $\mathfrak c$ elements of $\ker\rho_{r+2}$ whose images
in $H^{r+2}(G;B)$ are right $B$-linearly independent.
\end{proposition}
\begin{proof}
Dimension shifting and the sequence $0\to L\to K\to W\to0$ give
a natural sequence of right $B$-modules, exact at the product,
\[
  \Hom_R(L,B)\longrightarrow\prod_p\Ext^1_R(W_p,B)
       \longrightarrow\Ext^1_R(K,B)\cong H^{r+2}(G;B).
\]
The product occurs because $W$ is a direct sum. The first term
is countable. Use also this sequence for $B=R$ and for $B=S$.
All classes obtained from the product for $R$ belong to
$\ker\rho_{r+2}$ since $\Ext^1_R(W_p,S)=0$ for every $p$.

By Proposition~\ref{primary} there are infinitely many primes with
$W_p\ne0$. Write $p^e=\exp W_p$ at such a prime. For almost all
of them there is a map
\[
      \beta_p:W_p\to R/p^eR,\qquad
             \alpha_p=\beta_p(w_p)\bmod p\ne0
             \quad\text{for some }w_p\in W_p .
\]
Indeed take the map of order $p^e$ in the proof of \eqref{depth}.
Multiplication by $p^e$ gives natural isomorphisms
\[
             \Ext^1_R(W_p,B)\cong\Hom_R(W_p,B/p^eB)
\]
including for $B=R$. Here $p^e$ kills the first argument and
$\Hom_R(W_p,B)=0$.

Enumerate the nonzero elements $b_j$ of $B$. For every pair
$(s,j)$ with $s$ a finite binary string choose distinct primes
$p(s,j)$ as above, successively, such that $\bar b_j\ne0$ in
$B/p(s,j)B$. Choose $g_{s,j}\in G$ so that
$\alpha_{p(s,j)}g_{s,j}\bar b_j\ne0$. For each infinite binary
sequence $\eta$ take in the product for $R$ the family having
entry $\beta_{p(s,j)}g_{s,j}$ at $p(s,j)$ whenever $s$ is a
prefix of $\eta$, and zero elsewhere. Its image and the images
of the other families are right $B$-linearly independent in the
product for $B$. In a finite relation choose a nonzero coefficient
$b_j$ and a prefix $s$ distinguishing that sequence from the
others. Evaluation at $w_{p(s,j)}$ and reduction modulo $p(s,j)$
give a contradiction.

The free submodule just constructed meets the image of
$\Hom_R(L,B)$ in a countable set. Only countably many sequences
occur in the unique finite expressions for those elements.
Discard them. The remaining families give independent images in
cohomology, and naturality gives the required classes over $R$.
\end{proof}

\begin{proposition}\label{v:free}
The group $\ker\rho_{r+2}$ consists of the classes which vanish
over $\Z_{(p)}G$ for every $p$. It is uniquely divisible. It
vanishes under integral duality and otherwise contains a free
right $\Q G$-module of rank $\mathfrak c$. Thus integral duality
is equivalent to the assertion that every element of this kernel
has a nonzero right annihilator in $\Z G$.
\end{proposition}
\begin{proof}
By Theorem~\ref{odd}\textup{(i)} the map from cohomology with
coefficients in $\Z_{(p)}G$ to that with coefficients in $S$ is
injective in this degree. Indeed one can rationalize a finite
resolution by finitely generated projectives. This proves the
first assertion. Each class in the kernel reduces to zero
modulo $p$ since reduction factors through $\Z_{(p)}G$. It
therefore admits division by $p$, uniquely by Lemma~\ref{torsion}.
The quotient remains in the kernel. Integral duality gives a zero
kernel by the same rationalization argument. Otherwise take
$B=R$ in Proposition~\ref{v:family} using Lemma~\ref{v:separate}.
Clearing denominators gives independence over $S$.
\end{proof}

\section{Subgroups, ends and quotients in dimension three}\label{sec:groups}

In this section we assume that $G$ is an orientable $\PD_3$-group
over every field, except where another dimension is specified
or where a group is constructed without this assumption.
We make no assumption on $H_3(G;\Z)$ unless indicated.
Sections~8.1--8.4 and~8.9--8.10 give subgroup and geometric
criteria. The applications to quotients and extensions are
grouped in Sections~8.5--8.8 and~8.11--8.13. Readers interested
in linear groups may pass directly to Section~\ref{sec:two}.

\subsection{Infinite intersections in dimension three}

The next result uses no finite quotients. Recall that $H$ is
commensurated in $G$ if $H\cap gHg^{-1}$ has finite index in both
$H$ and $gHg^{-1}$ for every $g\in G$.

\begin{proposition}\label{comm}
Let $G$ be an orientable $\PD_3$-group over every field.
Suppose that $G$ has an infinite finitely generated subgroup $H$
of infinite index which is commensurated in $G$. Then $G$ is
an orientable $\PD_3(\Z)$-group.
\end{proposition}

\begin{proof}
Choose a finite generating set $X$ of $H$ and extend it to a
finite generating set $Y$ of $G$. Denote the free groups on these
sets by $F_X\le F_Y$ and the natural map by $\pi:F_Y\to G$.
Use the Cayley graph resolution of Corollary~\ref{three}.
For a word $w$ in $F_Y$, write $[w]\in P_1$ for the chain of
the path starting at the identity. Thus
\[
 [uv]=[u]+\pi(u)[v],\qquad \partial[w]=\pi(w)-1 .
\]
The chains $[w]$ with $\pi(w)=1$ generate $K$. Fix a finitely
generated $R$-submodule $L$ of $K$ with $\Q\otimes_{\Z}L=\Q\otimes_{\Z}K$.

For $t\in Y^{\pm1}$, abbreviate $\pi(t)$ to $t$ in group
actions. Let $B_t\le F_X$ be the preimage of $H\cap tHt^{-1}$.
It has finite index and is free of finite rank. Choose a
homomorphism $\beta_t:B_t\to F_X$ lifting the map
$u\mapsto t^{-1}\pi(u)t$, by choosing words on a free basis.
Enlarge $L$ to include
\[
 [ut]-[t\beta_t(u)]
\]
for each member $u$ of that basis, for all $t\in Y^{\pm1}$.
These are finitely many elements of $K$.

Fix a prime $p$ and a map $f:P_1\to\F G$ killing $L$. Put
$b(w)=f([w])$, so $b(uv)=b(u)+\pi(u)b(v)$. The relations just
imposed give
\begin{equation}\label{der}
 b(u)+\pi(u)b(t)=b(t)+t b(\beta_t(u))\qquad (u\in B_t).
\end{equation}
Indeed after subtracting $b(t)$ on both sides we have two
derivations on $B_t$ agreeing on a free basis.

If $w\in F_X\cap\ker\pi$, then $w\in B_t$ for all $t$, and
$b(w)=t b(\beta_t(w))$ with $\beta_t(w)\in F_X\cap\ker\pi$.
All the $b(w)$ for words on $X$ have support in
$\Lambda_0=\bigcup_{x\in X}H\operatorname{supp} b(x)$.
This union of finitely many right cosets is a proper subset of
$G$. Iterating the identity for a relation $w$ therefore gives
\[
 \operatorname{supp} b(w)\subseteq\bigcap_{g\in G}g\Lambda_0
 =\varnothing.
\]
Thus $b$ on $F_X$ descends to a derivation $b_H:H\to\F G$.

For $w=t_1\cdots t_l\in\ker\pi$ let $g_i=\pi(t_1\cdots t_i)$,
$g_0=1$, and take $h$ in the infinite subgroup
$\bigcap_{i=0}^l g_i H g_i^{-1}$. Putting $h_i=g_i^{-1}hg_i$,
we have $h_{i-1}\in H\cap t_iHt_i^{-1}$. By \eqref{der},
\[
 b_H(h_{i-1})+h_{i-1}b(t_i)=b(t_i)+t_i b_H(h_i).
\]
Multiply by $g_{i-1}$ on the left and sum over $i$. Since
$g_l=1$, the terms involving $b_H$ cancel and $h b(w)=b(w)$.
A finitely supported element invariant under an infinite subgroup
is zero. Hence $f(K)=0$ for every $p$. Propositions~\ref{matrix}
and~\ref{primary} prove the result.
\end{proof}

The same conclusion holds if $H$ is of type $\FP_2(\Z)$, every
finite intersection of conjugates of $H$ is infinite, and
$H\cap tHt^{-1}$ is finitely generated for each $t\in Y^{\pm1}$.
Indeed the cycles of the Cayley graph of $H$ on $X$ are finitely
generated over $\Z H$ by Schanuel's lemma. Include a set of
generators in $L$, so that $b$ on $F_X$ descends to $H$ at once.
For each $t$, choose words on $X$ representing generators $h$ of
$H\cap tHt^{-1}$ and their conjugates $t^{-1}ht$. Include the
corresponding finitely many path differences in $L$. Then
$b_H(h)+h b(t)=b(t)+t b_H(t^{-1}ht)$ on the chosen generators,
hence on the whole intersection by the derivation identity. The
last paragraph of the proof applies unchanged.

\subsection{One-ended subgroups}

A one-ended subgroup allows us to use just one element of an
intersection. In the following proposition no finite generation
condition on the intersections is required.

\begin{proposition}\label{adjoin}
Let $G$ be an orientable $\PD_3$-group over every field. Let
$\mathcal H$ be the set of finitely generated one-ended subgroups
of $G$ which either are of type $\FP_2(\Z)$ or are virtually
locally indicable and of type $\FP_2(\Q)$. Suppose there is a chain
\[
             H_0\le H_1\le\cdots\le H_m=G,\qquad H_0\in\mathcal H .
\]
At each step, with $U=H_{i-1}$, suppose that one of the following
holds.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $H_i=\langle U,t\rangle$ with $U\cap tUt^{-1}$ infinite.
\item $H_i=\langle U,J\rangle$ with $J\in\mathcal H$ and $U\cap J$
infinite.
\end{enumerate}
Then $G$ is an orientable $\PD_3(\Z)$-group.
\end{proposition}

\begin{proof}
Choose finite generating sets for $H_0$ and for all the groups
$J$ in \textup{(ii)}. Together with the elements $t$ in
\textup{(i)} these give a finite generating set $Y$ of $G$.
Use the notation $[w]$, $\pi$, $K$, $L$ and $b$ of the proof of
Proposition~\ref{comm}. We describe finitely many additions to
$L$, independent of $p$.

For each subgroup $B\in\mathcal H$ used in the construction,
let $X$ be its chosen generating set. The module of finite integral
cycles of its Cayley graph admits a finite set of generators over
$\Z B$ in the first case, by Schanuel's lemma. In the second
case take finitely many integral cycles spanning the rational
cycle module over $\Q B$. Include these chosen cycles in $L$,
viewing the Cayley graph of $B$ as a subgraph of that of $G$.

In \textup{(i)} choose $1\ne h\in U\cap tUt^{-1}$ and words
$u,u'$ on the earlier generators representing $h,t^{-1}ht$.
Include $[ut]-[tu']$ in $L$. In \textup{(ii)} choose
$1\ne h\in U\cap J$ and words $u,v$ for $h$ on the earlier
generators and the generators of $J$, respectively. Include
$[u]-[v]$ in $L$.

Let $f:P_1\to\F G$ kill $L$. For all but finitely many primes,
$b(w)=f([w])$ descends on each $X$ to a derivation
$B\to\F G$. This is immediate for integral generators of the
cycle module. In the rational case project the values of $f$
on the edges at $1$ indexed by $X$ to each summand $\F B g$
of $\F G$. Identify this summand with $\F B$ by right translation.
The resulting column is killed modulo $p$ by the matrix of the
chosen cycles. Apply Proposition~\ref{LI} over $B$ with $d=p$ to
an integral lift of the column. Every integral cycle kills the
column modulo $p$, with the same finite exceptional set for
all cosets and all cycles. There are only finitely many subgroups
to consider.

Every such derivation is inner. Indeed, only finitely many
summands $\F B g$ occur on the generators, hence on $B$.
For a component $c:B\to\F B$ put $a(z)=c(z^{-1})(1)$, using
coefficient notation. The derivation identity gives
\[
                 c(h)(z)=a(h^{-1}z)-a(z).
\]
Only finitely many edges of the left Cayley graph have endpoints
with distinct values of $a$. Removing these edges leaves one
infinite component and finitely many finite ones. Subtracting a
constant makes $a$ finitely supported. Thus $c(h)=(h-1)a$.

Subtract from $b$ the inner derivation on $G$ so obtained for
$H_0$, pulled back along $\pi$. This does not change its values
on relations. We prove by induction that it vanishes on all the
chosen generators. In \textup{(i)} the imposed relation gives
$(h-1)b(t)=0$. Since $G$ is torsion-free, no nonzero element of
$\F G$ is fixed by $h$. Thus $b(t)=0$. In \textup{(ii)} write
$b(v)=(h-1)a_J$ using innerness on $J$. Since $b(v)=b(u)=0$,
we have $a_J=0$ for the same reason. This proves the induction
without assuming that $b$ descends to the intermediate groups.
It follows that $f(K)=0$. Apply Propositions~\ref{matrix}
and~\ref{primary}.
\end{proof}

In particular, suppose a finite generating set of nonidentity
elements of $G$ has connected commuting graph, with edges joining
distinct commuting elements. If an edge generates $\Z^2$, start
with that subgroup and adjoin the remaining vertices in order of
increasing distance from the edge. At each step a neighbouring
vertex already present generates an infinite cyclic subgroup of
the required intersection. If no edge generates $\Z^2$, the two
endpoints of every edge generate a cyclic group by torsion-freeness.
Their cyclic subgroups are commensurable. By connectedness and
finiteness all these cyclic subgroups have infinite intersection.
It is central, and has infinite index since a finite-index
subgroup has rational duality in dimension three. Apply
Proposition~\ref{comm}.

\subsection{Schreier graphs of a finitely presented group}\label{sec:ends}

Let $G$ be an orientable $\PD_3$-group over every field. Consider
an epimorphism
\[
 \pi:\Gamma=\langle Y\mid\mathcal R\rangle\longrightarrow G,
 \qquad N_0=\ker\pi ,
\]
where the presentation is finite. The images of $Y$ are regarded
as a labelled generating family of $G$. We allow repetitions and
the identity. For $D\le N_0$ use the left Schreier graph on
$\Gamma/D$ with edges from $xD$ to $sxD$ for $s\in Y$.
In particular $\Gamma/N_0$ has the left Cayley graph of $G$.
A graph has one end if the complement of every finite vertex set
has exactly one infinite component. In general the number of ends
here is the supremum of the numbers of such components.

The Cayley graph of $G$ has one end. Indeed $G$ is infinite, and
$H^1(G;\Q G)=0$. If a finite cut left two infinite components,
let $a$ be the characteristic function of one of them. Then
$g\mapsto ga-a$ takes values in $\Q G$. Innerness would make $a$
constant off a finite set, a contradiction.

For a prime $p$ consider the following two conditions.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\alph{enumi})}}
\item\label{notdescend} There is a derivation
$b:\Gamma\to\F G$ for the action through $\pi$ which does not
vanish on $N_0$.
\item\label{manyends} Some $D\triangleleft N_0$ of index $p$
in $N_0$ has a Schreier graph $\Gamma/D$ with more than one end.
\end{enumerate}

\begin{lemma}\label{schreier}
Conditions \textup{(a)} and \textup{(b)} are equivalent. For every
$D$ as in \textup{(b)} the graph has exactly $p$ ends.
\end{lemma}

\begin{proof}
Given $b$ as in \textup{(a)}, define a left action on
$G\times\F$ by
\begin{equation}\label{lamps}
 \gamma(z,t)=\big(\pi(\gamma)z,\,
 t+b(\gamma)(\pi(\gamma)z)\big).
\end{equation}
Here the value at a group element means its coefficient.
The derivation identity is exactly the action law.
On $N_0$ the map $b$ is additive, and
$b(\gamma u\gamma^{-1})=\pi(\gamma)b(u)$ for $u\in N_0$.
Thus $u\mapsto b(u)(1)$ maps $N_0$ onto $\F$. The action is
transitive, with stabilizer $D$ of $(1,0)$ equal to the kernel
of this homomorphism in $N_0$. For each $s\in Y$ only finitely
many edges change the second coordinate. Outside a finite set
the graph is therefore the disjoint union of $p$ copies of the
complement of a finite set in the Cayley graph. It has $p$ ends.

Conversely the map $\Gamma/D\to G$ is a graph covering, with
$N_0/D$ acting regularly on the right on each fibre and commuting
with the left action. Identify this deck group with $(\F,+)$.
If the covering graph has more than one end, delete the full
preimage of a finite set of base vertices so that at least two infinite
components remain. This is possible by projecting a finite cut
and enlarging it upstairs, since the graphs are locally finite.
The remaining base has a unique infinite component $B$, with
finite complement in $G$. The preimage of $B$ is disconnected.
The group of translations on one fibre obtained by lifting
loops in $B$ is a proper subgroup of $\F$, hence trivial.
Thus the preimage consists of $p$ copies of $B$. Label the
copies equivariantly by $\F$ and extend the labels equivariantly
to the finitely many remaining fibres. Left multiplication acts
by translation between the labelled fibres. For a generator this
translation is zero on all edges over $B$, hence is supported at
only finitely many vertices. The same holds for every word.
Writing the action in the form \eqref{lamps} gives a derivation
with values in $\F G$. Transitivity on the fibre at $1$ by $N_0$
gives \textup{(a)}, and the decomposition over $B$ proves the
assertion on ends.
\end{proof}

In the right Cayley graph put
\[
 K=\ker\partial_1,\qquad L=\sum_{w\in\mathcal R} R[w],
 \qquad W=K/L .
\]
In fact $W\cong (N_0)_{\rm ab}$ as a left $R$-module. The cover
$X$ of the presentation complex corresponding to $N_0$ has this
Cayley graph as its one-skeleton, with the translates of $[w]$
as boundaries of the two-cells. Now use $H_1(X;\Z)=(N_0)_{\rm ab}$.

\begin{proposition}\label{covercriterion}
The following conditions are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ is an orientable $\PD_3(\Z)$-group.
\item Some finitely presented group maps onto $G$ with perfect
kernel.
\item For some epimorphism $\pi$ as above, for almost all primes
$p$ every $D\triangleleft N_0$ of index $p$ in $N_0$ has one-ended
Schreier graph $\Gamma/D$.
\item For some such $\pi$ the numbers of ends of these graphs are
bounded independently of $p$ and $D$.
\end{enumerate}
If $W$ is torsion as an abelian group, then for almost all primes
$p$ conditions \textup{(a)} and \textup{(b)} above are each
equivalent to $W_p\ne0$.
\end{proposition}

\begin{proof}
Suppose first that $W$ is torsion. A column $v$ as in
Proposition~\ref{matrix} defines a derivation on $F_Y$ by
$w\mapsto [w]v$ modulo $p$. It kills the relators, hence their
normal closure, and so descends to $\Gamma$. Conversely every
derivation on $\Gamma$ is obtained in this way from its values on
$Y$. The chains of words representing $1$ in $G$ generate $K$.
Thus nonvanishing on $N_0$ is equivalent to the existence of
$y\in K$ with $\overline yv\ne0$. This proves the last assertion
by Proposition~\ref{matrix} and Lemma~\ref{schreier}.

If \textup{(i)} holds, $K$ is finitely generated. Choose finitely
many words representing $1$ in $G$ whose chains generate $K$
and use them as defining relators for $\Gamma$. This gives
\textup{(ii)}, which implies \textup{(iii)}. Lemma~\ref{schreier}
gives the equivalence of \textup{(iii)} and \textup{(iv)}.

Given \textup{(iii)}, add finitely many relators true in $G$ so
that their chains together with $L$ generate $\Q\otimes K$ over $\Q G$.
This is possible by rational finite generation. Write
$\Gamma'\to G$ for the new epimorphism. Its kernel is the image
of $N_0$. A derivation as in \textup{(a)} for $\Gamma'$ would
pull back to one for $\Gamma$. Hence \textup{(a)} fails at almost
all primes also for $\Gamma'$. The last assertion applied to
$\Gamma'$ and Proposition~\ref{primary} give \textup{(i)}.
\end{proof}

\subsection{Fixed point properties}

Recall that a subset $E$ of a $\Gamma$-set is commensurated if
$|\gamma E\triangle E|$ is finite for each $\gamma\in\Gamma$.
The pair $(\Gamma,N_0)$ has relative property $\mathrm{FW}$ if
these numbers are bounded on $N_0$ for every such subset.
Property $\mathrm{FW}$ means the same with $N_0$ replaced by
$\Gamma$ \cite[Definition~5.A.1]{CorFW}.

\begin{proposition}\label{fw}
Let $G$ be an orientable $\PD_3$-group over every field. If some
epimorphism $\pi$ as above has $(\Gamma,N_0)$ with relative
property $\mathrm{FW}$, then $G$ is an orientable $\PD_3(\Z)$-group.
In particular the conclusion holds if $G$ has Kazhdan's
property \textup{(T)}.
\end{proposition}

\begin{proof}
In \eqref{lamps} take $E=G\times\{0\}$. Then
$|\gamma E\triangle E|=2|\operatorname{supp}b(\gamma)|$.
If $b(u)\ne0$ for some $u\in N_0$, choose arbitrarily many
pairwise disjoint translates of its support in the infinite group
$G$. Conjugates of $u$ realize these translates, and on their
product the derivation is their sum. This contradicts the required
bound. Apply Lemma~\ref{schreier} and Proposition~\ref{covercriterion}.

By Shalom's theorem \cite[Theorem~6.7]{Shalom}, also stated in
\cite[Theorem~1]{CorT}, a group with property \textup{(T)} is a
quotient of a finitely presented group $\Gamma$ with that property.
For a commensurated subset $E$ of a $\Gamma$-set $\Omega$,
$\gamma\mapsto {\bf1}_{\gamma E}-{\bf1}_E$ is a cocycle in the
unitary permutation representation on $\ell^2(\Omega)$. Property
\textup{(T)} makes its norm bounded, and its squared norm is
$|\gamma E\triangle E|$. Thus $\Gamma$ has property $\mathrm{FW}$.
\end{proof}

In particular a residually finite orientable $\PD_3$-group over
every field cannot have property \textup{(T)}. Otherwise
Proposition~\ref{fw} gives integral duality, contrary to Rudd's
theorem for residually finite $\PD_3(\Z)$-groups
\cite[Theorem~1]{Rudd}.

One can also enlarge the family of subgroups allowed in
Proposition~\ref{adjoin} by including all infinite quotients $B$
of finitely presented groups $\Delta$ with property $\mathrm{FW}$.
In particular one may use infinite subgroups with property
\textup{(T)}. Indeed, for each such $B$, use the images of the
generators of $\Delta$ as a labelled generating family for $B$.
Add to $L$ the chains of the finitely many defining relators of
$\Delta$. This makes the restriction of $b$ on these letters a
derivation $\Delta\to\F G$. In the action \eqref{lamps} with
$\Delta\to B\le G$, the zero section differs by a finite set
from an invariant subset by \cite[Theorem~4.E.1]{CorFW}. Every
$B$-orbit in $G$ is infinite, so this subset meets each fibre in
exactly one point. Its section is a finitely supported function
on $G$ and gives an inner derivation on these letters. This is
all that the induction in Proposition~\ref{adjoin} requires.

The argument just given uses a fixed point property of a group
mapping onto $G$. For $G$ itself we have the following criterion
in any dimension $n\ge2$. Integral homological dimension is the
flat dimension of the trivial integral module.

\begin{proposition}\label{fwhd}
Let $n\ge2$ and let $G$ be an orientable $\PD_n$-group over
every field. Fix any field $k$. The following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ has property $\mathrm{FW}$.
\item Every infinite-index subgroup of $G$ has integral
homological dimension at most $n-2$.
\item $H_{n-1}(H;k)=0$ for every finitely generated
infinite-index subgroup $H$ of $G$.
\end{enumerate}
In this case $H_{n-2}(H;\Z)$ is torsion-free for every
infinite-index subgroup $H$.
\end{proposition}

\begin{proof}
Assume \textup{(i)}. For $H\le G$ of infinite index, a field
$F$ and a left $FH$-module $V$, put $M=FG\otimes_{FH}V$.
Write $M=\bigoplus_{x\in G/H}M_x$ using the cosets.
Each derivation $b:G\to M$ gives an action on the disjoint
union of the fibres by
\[
                  g(x,v)=(gx,gv+b(g)_{gx}).
\]
The zero section is commensurated. By
\cite[Theorem~4.E.1]{CorFW} it differs from an invariant
subset by a finite set. This subset meets each fibre in one
point, since that holds off finitely many fibres and the base
is infinite and transitive. The resulting section belongs to
$M$ and is fixed under the affine action. Thus $b$ is inner.
By Shapiro's lemma and duality,
\[
        H_{n-1}(H;V)\cong H_{n-1}(G;M)\cong H^1(G;M)=0 .
\]
Dimension shifting gives the same vanishing in all higher
degrees.

For a $\Z H$-module $U$ torsion-free over $\Z$, the group
$H_{n-1}(H;U)$ has zero rationalization. Multiplication by
every prime $p$ on this group is injective since
$H_n(H;U/pU)=0$. Thus $H_{n-1}(H;U)=0$. For a torsion
module the same conclusion follows first for bounded exponent,
by filtering with factors killed by primes, and then by taking
the filtered union of the bounded-exponent submodules.
Homology commutes with these unions. Applying the homology
sequence to the torsion submodule and the torsion-free
quotient gives vanishing for all $U$. This proves
\textup{(ii)}, which implies \textup{(iii)}. Universal
coefficients and $H_{n-1}(H;\F)=0$ give
$H_{n-2}(H;\Z)[p]=0$ for every prime $p$.

Suppose \textup{(i)} fails. There is a commensurated subset
of a $G$-set with unbounded symmetric differences. Since
$G$ is finitely generated, only finitely many orbits meet
the symmetric differences for a fixed finite generating set.
On all other orbits the subset is invariant. Thus on some
orbit $G/J$ the subset is infinite and coinfinite. For its
characteristic function $a$ the derivation $g\mapsto ga-a$
into $k[G/J]$ cannot be inner, since $a$ is not constant
off a finite set. By duality and Shapiro's lemma,
$H_{n-1}(J;k)\ne0$. A bar cycle representing a nonzero
class involves only finitely many elements of $J$. They
generate an infinite-index subgroup of $G$ in which the
cycle still does not bound. This contradicts \textup{(iii)}.
\end{proof}

Returning to the three-dimensional field hypotheses, suppose
that $G$ fails property $\mathrm{FW}$ and
$\operatorname{cd}_{\Z}G=4$. Taking $k=\Q$ above gives a finitely generated
infinite-index subgroup $H$ with $H_2(H;\Z)$ a nonzero direct
sum of copies of the noncyclic group $H_3(G;\Z)$, by
Propositions~\ref{cdform} and~\ref{cup3}. In particular this $H$
cannot be of type $\FP_2(\Z)$, since that would make $H_2(H;\Z)$
finitely generated.

The duality hypothesis in Proposition~\ref{fw} is important. The
following example also concerns the linear case of
Corollary~\ref{linear}.

\begin{proposition}\label{texample}
There exists a torsion-free linear group in characteristic zero
with property \textup{(T)} which is of type $\FP_2(k)$ over every
field $k$ but not of type $\FP_2(\Z)$.
\end{proposition}

\begin{proof}
Fix a prime $\ell$. Take the finitely presented Kazhdan group
$\Gamma$ of de Cornulier \cite[Definition~2.4, Proposition~2.7
and \S3]{CorEx}, with block sizes $1,3,3,1$ over $\Z[1/\ell]$.
Its diagonal blocks are $1,B_2,B_3,1$ with $B_i$ of determinant
one, its upper blocks are arbitrary and its lower blocks zero.
Let $C$ be the full central subgroup given by the $(1,4)$ block,
so $C\cong\Z[1/\ell]$ additively. We quotient by this whole
subgroup, which is larger than the cyclic subgroup used for the
non-Hopfian quotient in \cite{CorEx}. The group $\Gamma/C$ embeds
in a product of two linear groups by retaining the first three
and the last three diagonal blocks with their upper blocks.
Indeed the common kernel of these two projections is $C$.

Choose an odd prime $q\ne\ell$. Let $B$ be the kernel in
$\Gamma/C$ of reduction modulo $q$ in this representation.
It has finite index and is torsion-free. In fact if a nonidentity
matrix congruent to the identity had prime order $t$, write it
as $I+q^a U$ with $a\ge1$ and $U$ nonzero modulo $q$. In its
$t$-th power the first term after $I$ has valuation $a$ if
$t\ne q$ and $a+1$ if $t=q$, with all later terms of higher
valuation. This is impossible. Property \textup{(T)} passes to
quotients and finite-index subgroups, so $B$ has this property.

The preimage $\Gamma_0$ of $B$ in $\Gamma$ is finitely presented.
Take a finite-rank free group $F$ mapping onto $\Gamma_0$ and
write $J$ and $U_0$ for the kernels of the maps to $\Gamma_0$
and to $B$. We have an exact sequence
\[
                J_{\rm ab}\longrightarrow (U_0)_{\rm ab}
                       \longrightarrow C\longrightarrow0 .
\]
The first image is finitely generated over $\Z B$, since $J$ is
normally generated in $F$ by finitely many relators and $U_0$
acts trivially on its own abelianization. The action on $C$ is
trivial. Over any field $k$ the space $k\otimes C$ has dimension
at most one. Right exactness gives finite generation of
$k\otimes (U_0)_{\rm ab}$ over $kB$, whereas $(U_0)_{\rm ab}$
cannot be finitely generated over $\Z B$ since $C$ is not
finitely generated over $\Z$. The relation module $(U_0)_{\rm ab}$
is the integral cycle module of the Cayley graph of $B$ for this
free presentation. Its reduction to $k$ is the cycle module over
$k$. Schanuel's lemma gives the two assertions on $\FP_2$.
\end{proof}

\subsection{Free products as quotients of the kernel}

The following result concerns the kernel itself. Write $C_m$ for
a cyclic group of order $m$ and $F_\infty$ for a free group of
countably infinite rank.

\begin{proposition}\label{freeprod}
Suppose $G$ is an orientable $\PD_3$-group over every field but
is not an orientable $\PD_3(\Z)$-group. For every epimorphism
$\Gamma\to G$ from a finitely presented group, its kernel $N_0$
admits an epimorphism
\begin{equation}\label{bigfree}
 N_0\longrightarrow
       \mathop{*}_{p\in\mathcal P}\ \mathop{*}_{i\ge1} C_{p^{e_p}}
\end{equation}
for an infinite set of primes $\mathcal P$ and integers $e_p\ge1$.
If $(N_0)_{\rm ab}$ is torsion, one can take all but finitely
many $p$ for which $W_p\ne0$, with $p^{e_p}$ the exponent of
$W_p$. For every $p\in\mathcal P$ some normal subgroup of
index $p$ in $N_0$ maps onto $F_\infty$.
\end{proposition}

\begin{proof}
As in Proposition~\ref{covercriterion}, adding finitely many
relators gives a quotient whose kernel over $G$ has torsion
abelianization. Since $N_0$ maps onto the new kernel it suffices
to treat the case where $W$ is torsion. Use the complex $X$ above.
Proposition~\ref{primary} gives infinitely many $p$ with $W_p\ne0$.
Exclude the prime divisors of the integer in Lemma~\ref{linking}.
For each remaining $p$, take a column
$v$ as in \eqref{depth} with $k=e_p$. Label the oriented edge
$(g,s)$, from $g$ to $g\pi(s)$, by
\[
                   v_s(g^{-1})\in\Z/p^{e_p},
\]
and its reverse by the negative. Only finitely many edges have
nonzero label. Along the path from $g$ reading a word $w$ the sum
is the coefficient of $g^{-1}$ in $[w]v$. In particular the sum
around every two-cell is zero. Some closed path has sum a unit
modulo $p^{e_p}$, since the chains of closed paths generate $K$
and $yv$ is nonzero modulo $p$ for some $y\in K$.

Enumerate the factors in \eqref{bigfree} in a sequence. For each
one take a finite connected subgraph containing its labelled edges
and a closed path with generating sum. Translate these subgraphs
one at a time by deck transformations in $G$, translating the
labels and paths with them. Require the distance between any two
chosen subgraphs to exceed the maximum length of a defining
relator (or zero for the empty presentation). Also avoid the
base vertex and all previously chosen paths from it to the
subgraphs. At each step only finitely many translates are
excluded, since $G$ acts freely on vertices and the graph is
locally finite. After placing a subgraph, choose a path from the
base vertex to its first point of entry and then continue inside
the subgraph to the chosen closed path.

Regard each label as an element of its own factor, and give all
remaining edges label $1$. Each two-cell meets labels from at
most one factor, so its boundary word is trivial in the free
product. Multiplication along paths defines a homomorphism
$\pi_1(X)\to\mathop{*}_{p,i} C_{p^{e_p}}$. For the $j$-th
subgraph the path from the base vertex has label a word in the
earlier factors followed by an element of the $j$-th factor.
The based loop thus gives a generator of the $j$-th cyclic factor
conjugated by a word in earlier factors. Induction on $j$ proves
surjectivity.

For a fixed $p$, kill the other factors and reduce each remaining
factor onto $C_p$. In $*_{i\ge1}C_p$ map the standard generators
$x_i$ to one generator of $C_p$. The kernel is free on
\[
        x_1^j x_i x_1^{-j-1}\qquad(i\ge2,\ 0\le j<p-1).
\]
Indeed, with transversal $1,x_1,\ldots,x_1^{p-1}$ the Schreier
generators for each $i\ge2$ have $0\le j<p$. The rewrites of
$x_i^p$ say that their product, and its cyclic permutations, are
trivial. Eliminating the last generator for each $i$ leaves no
relations. Taking the preimage of this kernel proves the assertion.
\end{proof}

In particular, integral duality holds if one such kernel $N_0$
contains no nonabelian free subgroup. Indeed a surjection onto a
free group splits. The same conclusion holds if every finite-index
subgroup of one such $N_0$ has finite first Betti number.

\subsection{Intermediate wreath products}

Write $S\wr G=S^{(G)}\rtimes G$ for the restricted wreath
product. We index the coordinates so that
$(h\cdot u)(z)=u(zh)$ for $h,z\in G$. In the next result both
the projection onto $G$ and the image of its kernel are prescribed.

\begin{proposition}\label{wreath}
Suppose that $G$ is an orientable $\PD_3$-group over every field
but is not an orientable $\PD_3(\Z)$-group. Let $m>0$ and let
$\pi:\Gamma\to G$ be an epimorphism with $\Gamma$ of type
$\FP_2(\Z[1/m])$. There is an infinite set $\mathcal P$ of
primes not dividing $m$ with the following property. For each
$p\in\mathcal P$ and each finitely generated nonabelian simple
group $S$ containing an element of order $p$, there is a
factorization by epimorphisms
\begin{equation}\label{intermediate}
              \Gamma\xrightarrow{\ \Phi\ } S\wr G
                  \xrightarrow{\ \mathrm{pr}\ }G,\qquad
              \Phi(\ker\pi)=S^{(G)} .
\end{equation}
In particular one may take $S$ to be the alternating group of
degree $p$ for $p\ge5$.
\end{proposition}

\begin{proof}
First let $\Gamma$ be finitely presented, and take $\mathcal P$
and the finite edge labellings of Proposition~\ref{freeprod}.
If relators were added in that proof, it suffices to work with
the resulting quotient and then compose. Fix $p\in\mathcal P$.
A nonidentity element of order $p$ normally generates $S$.
As $S$ is finitely generated, finitely many conjugates
of that element generate $S$. We may in fact choose any
generating tuple $s_1,\ldots,s_d$ of elements of order $p$.

Keep $d$ of the factors belonging to $p$ in \eqref{bigfree},
reduce them modulo $p$ and kill all other factors. This gives
a labelling with finite support by elements of
$P=*_{i=1}^d C_p$. Every defining two-cell has boundary label
$1$, and the labels on loops at $1$ generate $P$. Write
$u_\gamma(z)$ for the product of the labels read along a word for
$\gamma$ starting at $z$. It is independent of the word by the
two-cell relations. It is $1$ for all but finitely many $z$, since
a path with a fixed word can meet a given edge for only finitely
many starting points. The identity
\[
 u_{\gamma\eta}(z)=u_\gamma(z)u_\eta(z\pi(\gamma))
\]
gives a homomorphism $\Psi:\Gamma\to P\wr G$ over $G$. Compose
with the map on wreath products induced by the epimorphism
$P\to S$ sending the $i$-th generator to $s_i$. This gives
$\Phi$. Put $J=\Phi(\ker\pi)\le S^{(G)}$. By construction $J$
projects onto $S$ at $1$, and hence at each coordinate by
conjugation.

For $z\in G$ let $L_z$ be the kernel on $J$ of projection to
coordinate $z$. Each $L_z$ is maximal among proper normal
subgroups of $J$. If $L_z=L_1$ for $z\ne1$, conjugating by
lifts of powers of $z$ gives $L_{z^i}=L_1$ for every $i$.
Conjugation permutes the coordinates and acts within them by
inner automorphisms. Since $G$ is torsion-free, an element
nontrivial at $1$ would have infinite support. Thus
$L_z\ne L_1$, so the image of $L_z$ at $1$ is $S$.

Choose $a\in J$ nontrivial at $1$. For any other $z$ in its
support take $b\in L_z$ whose value at $1$ does not commute
with that of $a$. This is possible since $S$ has trivial centre.
Replacing $a$ by $[a,b]$ removes $z$, keeps the value at $1$
nontrivial and adds no new support. After finitely many steps
$J$ meets the single factor at $1$ nontrivially. This intersection
is normal in that factor since $J$ projects onto it. Simplicity
and conjugation give $J=S^{(G)}$. The projection of $\Phi$ onto
$G$ is $\pi$, proving surjectivity.

Now put $A=\Z[1/m]$ and assume only $\FP_2(A)$ for $\Gamma$.
There is a finitely presented group $\Delta$ mapping onto
$\Gamma$ with kernel $U$ such that $A\otimes U_{\rm ab}=0$.
Indeed $\Gamma$ is finitely generated, and its Cayley cycle module
over $A$ is finitely generated by Schanuel's lemma. Choose finitely
many closed words whose chains generate it, and use them as the
defining relators of $\Delta$. The corresponding cover of the
presentation complex has first homology zero over $A$, as required.

Apply the first part to $\Delta\to G$, excluding the primes
dividing $m$. For $p$ left over, $\Psi(U)$ is contained in
$P^{(G)}$. Each coordinate on $U$ is a homomorphism to $P$.
Every nontrivial subgroup of $P$ maps onto $C_p$, by the Kurosh
subgroup theorem, whereas $U$ admits no such map. Thus $\Psi$
and hence $\Phi$ factor through $\Gamma$. It is essential here
to descend the map with values in the free product before
passing to the simple group.
\end{proof}

A group is SQ-universal if every countable group embeds in a
quotient of it. For finitely presented groups the implication
from the existence of a nontrivial wreath product quotient with
infinite acting group to SQ-universality is due to Genevois and
Tessera \cite[Corollary~1.3]{GT}. Here one can prescribe where
the embedding lies.

\begin{proposition}\label{allmark}
Under the hypotheses on $G$ in Proposition~\ref{wreath}, let $B$
be any countable group. There is a single two-generator nonabelian
simple group $S$ containing $B$ such that \eqref{intermediate}
holds for every $\pi$ as in that proposition, independently of
$m$. In particular, each $\Gamma$ is SQ-universal, with $B$
embedded in the image of $\ker\pi$.

Moreover, fix any finite generating family $Y$ of $G$. For each
integer $l\ge1$ there is a generating family of this same $S\wr G$
lifting $Y$, with exactly the same relations of length at most
$l$ as $Y$ in $G$.
\end{proposition}

\begin{proof}
By Schupp's embedding theorem \cite{Schupp}, embed the countable
group $B*\big(*_{p\ {\rm prime}} C_p\big)$ in a two-generator
simple group $S$. This group works by Proposition~\ref{wreath},
and the copy of $S$ at $1$ lies in the image of the kernel.
For the last assertion let $\Gamma_l$ be presented on $Y$ by all
words of length at most $l$ trivial in $G$. Apply
\eqref{intermediate} to $\Gamma_l\to G$. The images of the
generators satisfy the required relations, and projection to
$G$ precludes additional ones.
\end{proof}

For alternating groups it suffices to use two cyclic factors.
Let $P_{p,2}=C_p*C_p$. For $p\ge5$ prime define
$\psi_p:P_{p,2}\to\operatorname{Alt}(p)$ by sending the two
generators to
\[
  a=(1\,2\,\ldots\,p),\qquad b=a(1\,2\,3)=(1\,3\,2\,4\,\ldots\,p)
\]
with the rightmost permutation acting first. Both have order $p$.
The conjugates of $a^{-1}b$ by powers of $a$ include all adjacent
three-cycles, so $\psi_p$ is onto. Indeed the first two adjacent
three-cycles generate $\operatorname{Alt}(4)$, since their group
is transitive and a point stabilizer contains a three-cycle.
Inductively, conjugation of the next adjacent three-cycle by
$\operatorname{Alt}(l)$ gives all three-cycles through $l+1$
by double transitivity for $l\ge4$.

\begin{proposition}\label{wreathiff}
Let $G$ be an orientable $\PD_3$-group over every field.
Integral duality fails if and only if the following holds for
every $m\ge1$ and every epimorphism $\pi:\Gamma\to G$ with
$\Gamma$ of type $\FP_2(\Z[1/m])$. For infinitely many primes
$p\ge5$ not dividing $m$, there is a factorization of $\pi$
\[
 \Gamma\xrightarrow{\ \Psi\ }P_{p,2}\wr G
 \xrightarrow{\ \psi_p\wr\mathrm{id}_G\ }\operatorname{Alt}(p)\wr G
 \xrightarrow{\ \mathrm{pr}\ }G
\]
in which $\mathrm{pr}$ is the natural projection and the
composite of the first two maps is onto.
\end{proposition}

\begin{proof}
Use the generating pair above in Proposition~\ref{wreath}.
Its proof gives the required lift, including descent to
$\Gamma$. Surjectivity of $\Psi$ is not asserted.

Conversely, if integral duality holds, take $m=1$ and choose a
finitely presented $\Gamma$ with perfect kernel over $G$ by
Proposition~\ref{covercriterion}. Since both wreath products
project to $G$ compatibly, $\Psi(\ker\pi)\subseteq P_{p,2}^{(G)}$.
Each coordinate image is perfect and therefore trivial by the
Kurosh subgroup theorem. But surjectivity of the composite
onto $\operatorname{Alt}(p)\wr G$ would map $\ker\pi$ onto
$\operatorname{Alt}(p)^{(G)}$, a contradiction.
\end{proof}

Thus integral duality follows if even one group of type
$\FP_2(\Z[1/m])$ mapping onto $G$ is not SQ-universal. It also
follows if the kernel of one such map has no quotient isomorphic
to a direct sum of infinitely many copies of a nonabelian finite
simple group. The latter condition follows already if the kernel
has only finitely many homomorphisms to each finite simple group.

\subsection{A family of quotients with the same finite quotients}

Two groups are abstractly commensurable if they have isomorphic
subgroups of finite index. For a fixed finite generating family
of $\Gamma$, the topology on its marked quotients is given by
agreement on relations of bounded length. We use the usual product
topology on the subsets of $\mathbb N=\{1,2,\ldots\}$, identified
with $\{0,1\}^{\mathbb N}$.

\begin{proposition}\label{cantor}
Assume the hypotheses of Proposition~\ref{wreath} and fix $\pi$.
There are strictly increasing primes $p_i\ge5$ and factorizations
$\Gamma\twoheadrightarrow E_I\twoheadrightarrow G$, for all
$I\subseteq\mathbb N$, with the following properties. Put
$S_i=\operatorname{Alt}(p_i)$.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $E_\varnothing=G$ and the kernel of $E_I\to G$ is
$R_I=\bigoplus_{i\in I} S_i^{(G)}$.
For finite $I$ the extension is the restricted wreath product
$(\prod_{i\in I} S_i)\wr G$. For infinite $I$ it does not split
over any finite-index subgroup of $G$.
\item Every homomorphism from $E_I$ to a finite group or to
$\mathrm{GL}_d(k)$, for any field $k$ and $d\ge1$, factors
through $G$. In particular the maps induce isomorphisms of
profinite completions.
\item Distinct $I$ give groups which are not abstractly
commensurable. The assignment $I\mapsto E_I$ embeds the Cantor
space in the space of marked quotients of $\Gamma$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose a finite generating family for $\Gamma$. Let $\Gamma_i$
be the quotient of $\Gamma$ obtained by killing all words of length
at most $i$ in $N_0=\ker\pi$. Each $\Gamma_i$ is still of type
$\FP_2(\Z[1/m])$. Indeed on a free presentation the relation
module of the new group is generated by the old relations and
the finitely many added ones, after extension of coefficients.
More explicitly, if $V\le V'$ are the two kernels in the free
group, the image of $V_{\rm ab}$ in $V'_{\rm ab}$ is acted on by
$\Gamma_i$, and the quotient is generated as a module by the
new relators. Tensor with $\Z[1/m]$ and use the cycle module
criterion.

Applying Proposition~\ref{wreath} to $\Gamma_i\to G$ gives
strictly increasing choices of $p_i$ and epimorphisms
$\Phi_i:\Gamma\to S_i\wr G$ over $G$ killing every word of
length at most $i$ in $N_0$. Define $E_I$ to be the image of
\[
       \gamma\longmapsto
         \big(\pi(\gamma),(\Phi_i(\gamma))_{i\in I}\big)
              \quad\text{in }G\times\prod_{i\in I}(S_i\wr G).
\]
The image of $N_0$ lies in $R_I$, since each of its elements is
killed by all sufficiently late maps. It projects onto each
$S_i^{(G)}$. The kernels of two different single-coordinate
projections on this image are distinct. For the same $i$ this
follows from surjectivity onto that block, and for different
$i$ the simple quotients have different orders. The commutator
argument of Proposition~\ref{wreath}, now on pairs $(i,z)$,
isolates each coordinate since every support is finite.
This proves equality with $R_I$.

For finite $I$ we have obtained the entire product of the wreath
products over their common quotient $G$, which gives \textup{(i)}
in this case. Suppose $I$ is infinite and there is a section over
a finite-index subgroup $H\le G$. On $\pi^{-1}(H)$ compare the
given map to $E_I$ with the composite of $\pi$ and this section.
On a finite generating set the two values differ by elements
of $R_I$, so the projections to some $i\in I$ agree on the whole
generating set. Thus $\Phi_i$ vanishes on $N_0$, a contradiction.

Within a fixed block the coordinate groups are conjugate in
$E_I$ and commute pairwise. In a linear representation, if any
one has nontrivial image, all have nonabelian images by simplicity.
Adjoining successive images strictly decreases their common
centralizer in the vector space of $d$ by $d$ matrices. Indeed the
next image centralizes the preceding ones but does not centralize
itself. This cannot continue indefinitely. Thus $R_I$ is killed.
Finite groups have faithful finite-dimensional permutation
representations, proving \textup{(ii)}.

Every subgroup of finite index contains $R_I$ by the action on
its cosets. Its torsion elements are precisely $R_I$, by local
finiteness of $R_I$ and torsion-freeness of $G$. The minimal
nontrivial normal subgroups of $R_I$ are exactly its individual
simple factors. Indeed commuting a nontrivial element with a
suitable element of one coordinate isolates a nontrivial element
there. Thus the isomorphism types of these factors recover $I$
even from a finite-index subgroup of $E_I$. Finally, a word
nontrivial in $G$ remains nontrivial in every $E_I$. For a word
of length $l$ trivial in $G$, only the membership in $I$ of
indices $i<l$ can affect its value being trivial. This proves
continuity, and compactness and the Hausdorff property give the
embedding.
\end{proof}

In particular, take $\Gamma$ free on a given generating family
of $G$. If some neighbourhood of this marking contains at most
countably many marked groups with the same finite quotients as
$G$, integral duality holds. Indeed every neighbourhood under the
contrary hypothesis contains the images of all subsets of a tail
of $\mathbb N$. When $G$ is residually finite the groups $E_I$
with $I\ne\varnothing$ are still not residually finite, since
$R_I$ is nontrivial and killed by every finite quotient.

\subsection{Finite actions and free quotients}

Recall that a group is \emph{large} if a subgroup of finite index
maps onto a nonabelian free group. For finitely presented groups
mapping onto a wreath product with infinite residually finite
acting group and a base factor admitting a nontrivial finite
quotient, largeness follows from Cornulier and Kar~\cite{CK}.
We give a quantitative assertion using finite labelled graphs.
Compare Lackenby's use of disjoint regular cocycles and linear
growth of mod $p$ homology \cite[Theorems~3.6 and~6.1]{Lack}.

\begin{proposition}\label{modelbound}
Assume the hypotheses of Proposition~\ref{wreath}. Fix a finite
generating family $Y$ of $\Gamma$. There is an infinite set
$\mathcal P$ of primes not dividing $m$ and integers $e_p\ge1$
as follows. For every finite nonempty $T\subseteq\mathcal P$
there are $R_T\ge1$ and $c_T>0$ with the following property.

Let $\Omega$ be a finite transitive right $\Gamma$-set with
stabilizer $U_\Omega$ of a point. Suppose $b$ vertices have
rooted labelled balls of radius $R_T$ isomorphic to the ball
in the right Cayley graph of $G$ on $\pi(Y)$. Then $U_\Omega$
maps onto
\[
             \mathop{*}_{j=1}^{a}\ \mathop{*}_{p\in T} C_{p^{e_p}}
             \qquad\text{for some }a\ge c_T b .
\]
We allow $a=0$ and the trivial target if $b=0$.
For $a\ge1$ and each $p\in T$ a normal subgroup of index $p$
in $U_\Omega$ maps onto a free group of rank $(a-1)(p-1)$.
\end{proposition}

\begin{proof}
Use the finitely presented group $\Delta\to\Gamma$ on $Y$
constructed in Proposition~\ref{wreath}, with kernel $U$. Use
Proposition~\ref{freeprod} for $\Delta\to G$, omitting primes
dividing $m$. Additional relators used there do not affect the
validity of the labellings on the original defining relators.
For each $p\in T$ take one labelling by $C_{p^{e_p}}$ together
with a closed path on which the label generates this group.
Put these finitely many labelled subgraphs in $G$ at mutual
distance greater than the maximum defining relator length $l$
of $\Delta$ (zero if there are no relators). Each is taken connected and includes its chosen
path. Enclose the union in a ball of radius $r$ about $1$.
Take $R_T=r+l+2$.

In the graph of $\Omega$ choose a maximal set of the specified
vertices mutually more than $2R_T$ apart. Their number $a$
is at least $b/(1+2|Y|)^{2R_T+1}$, since balls of radius $2R_T$
about them cover the specified vertices. Copy the whole pattern
at each centre, using distinct factors for the different copies
and primes. All other edges have label $1$. Each defining loop
meeting a nonidentity label lies in the corresponding larger
ball. Its label is $1$ since it sees only one factor and the
same labelled loop exists in $G$.

The labelled graph with these defining two-cells attached is
a cover of the presentation complex of $\Delta$. Multiplication
of labels along based loops defines a homomorphism from the
preimage of $U_\Omega$ in $\Delta$ to the displayed free product.
Order the connected subgraphs carrying the individual factors by
nondecreasing distance from the base vertex. Follow a shortest
path to each subgraph, then a path in it to the chosen loop.
Before first entry only earlier subgraphs can occur. As in the
proof of Proposition~\ref{freeprod}, the resulting based loops
generate the free product by induction. Since every nontrivial
subgroup of the target maps onto some $C_p$ with $p\in T$ by
the Kurosh subgroup theorem, $U$ has trivial image. The map
descends to $U_\Omega$. Finally project onto the $a$ factors
at a single prime and reduce them to $C_p$. The finite version
of the Schreier calculation in Proposition~\ref{freeprod} gives
the last assertion.
\end{proof}

A group is LEF if each finite subset admits an injective map into
a finite group respecting all products within the subset. For
a finitely generated group this is equivalent to the existence
of finite marked groups whose Cayley balls agree with any given
ball for all sufficiently late terms. Indeed, map a sufficiently
large ball and take the subgroup generated by the images of the
generators. Products of length at most twice the required radius
plus one suffice to check equality and adjacency.

\begin{proposition}\label{modelcor}
Let $G$ be an orientable $\PD_3$-group over every field which
fails integral duality.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item If $G$ is LEF, every finitely presented group mapping onto
$G$ is large.
\item If $G$ is residually finite, every group $\Gamma$ of type
$\FP_2(\Z[1/m])$ mapping onto $G$ is large. For any nested
sequence of finite-index normal subgroups $H_i$ of $G$ with
trivial intersection, put $U_i=\pi^{-1}(H_i)$. For infinitely
many primes $p$ one has
\[
         \liminf_{i\to\infty}
         \frac{\dim_{\F}H_1(U_i;\F)}{[\Gamma:U_i]}>0 .
\]
At each such $p$ one can choose subgroups $V_i\triangleleft U_i$
of index $p$ for all sufficiently large $i$ with
$\liminf_i b_1(V_i)/[\Gamma:V_i]>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
For \textup{(i)} use the marking induced by the finite presentation.
The finitely many relators hold in every sufficiently late finite
marked group. Thus each such group, with its regular right action,
is a transitive $\Gamma$-set. For \textup{(ii)} take $\Omega=G/H_i$
with the action through $\pi$. In both cases all balls of a fixed
radius agree eventually with the ball of $G$, and the orders
tend to infinity. Proposition~\ref{modelbound} with $T=\{p\}$
gives $a\ge c_T|\Omega|$. The mod $p$ abelianization of the free
product has dimension $a$, and the free quotient after passing
to index $p$ has rank $(a-1)(p-1)$. This proves both claims.
\end{proof}

The two assertions use different hypotheses on the source.
For general LEF approximations the maps defined by the marking
need not respect infinitely many defining relations of $\Gamma$.
Likewise, the finite actions in Proposition~\ref{modelbound}
are actual actions. Approximate actions alone do not supply
the subgroups used in its proof.

\subsection{Positive words and heights}\label{v:height}

The following use of Proposition~\ref{matrix} requires only a
partial order on the group. For a finite generating set $X$, let
$P$ be the semigroup of nonempty positive words on $X$, viewed
as a subset of $G$. Inverses are allowed only when they belong
to $X$.

\begin{proposition}\label{v:positive}
If $1\notin P$ and the graph on $X$ joining $s,t$ when
$sP\cap tP\ne\varnothing$ is connected, then $G$ has integral
duality.
\end{proposition}
\begin{proof}
For each edge of a spanning tree choose equal positive words
in $G$ starting with the two letters at its ends. Include the
differences of their chains among the rows generating $L$.
Use the strict partial order $u\prec v$ given by $v\in Pu$,
and take $x\in X$ maximal in $X$. Then
\[
                   sx^{-d}s^{-1}\notin P\qquad(s\in X,\ d>0).
\]
Indeed membership would give $s=(sx^{-d}s^{-1})sx^d\in Px$.

Given a column $v$ over $\F G$ with $\overline Mv=0$, form in the left
translation module of all functions $G\to\F$ the elements
\[
       w=-\sum_{j\ge0}x^j v_x,\qquad z_s=v_s-(s-1)w .
\]
The sum is pointwise finite by finite support and the infinite
order of $x$. Thus $z_x=0$ and $Mz=0$. The union of the
supports of the $z_s$ is contained in a finite set and finitely
many rays $x^jt$ and $sx^jt$, $j\ge0$. It contains no infinite
strictly descending chain. Otherwise some ray would contain two
members of the chain in order of occurrence with increasing
indices. This would give $x^{-d}\in P$ or $sx^{-d}s^{-1}\in P$
for some $d>0$, both impossible.

If the union is nonempty take a minimal point $h$. In the chain
of a positive word all terms after the first have nonempty
prefixes $b\in P$. Their values on $z$ at $h$ vanish since
$b^{-1}h\prec h$. Each tree equation gives $z_s(h)=z_t(h)$.
Connectedness and $z_x=0$ give a contradiction. Thus
$v_s=(s-1)w$ for all $s$ and every cycle kills $v$, even though
$w$ may have infinite support. Apply Propositions~\ref{matrix}
and~\ref{primary} and Theorem~\ref{odd}.
\end{proof}

In particular in a counterexample generated by $x,y$ the positive
semigroup is either free on the pair or all of $G$. Indeed a
positive relation to $1$ uses both letters by torsion-freeness,
and cyclic rotation expresses both inverses by positive words.
Otherwise in any equality of distinct positive words cancel their
longest common prefix. Neither remainder is empty. Appending a
common letter if necessary gives intersecting right ideals.

For groups without a nonabelian free subgroup we give a way to
obtain such a generating set from a real homogeneous
quasimorphism. In the next lemma we use right Cayley graphs
and the left action by translation.

\begin{lemma}\label{ap:height}
Let $G$ be of type $\FP_2(\Q)$ and contain no
nonabelian free subgroup. Let $x,y$ belong to a finite generating
set $S$ of $G$. Suppose $q:G\to\mathbb R$ satisfies $q(1)=0$
and has bounded variation across edges of the Cayley graph on $S$.
Suppose there are $\alpha_x,\alpha_y>0$
and $C\ge0$ such that
\[
 |q(s^n g)-q(g)-n\alpha_s|\le C
 \qquad(s=x,y,\ n\in\mathbb Z,\ g\in G).
\]
For some $D\ge0$ suppose all the positive powers of $x,y$ have height
greater than $D$, and all their negative powers have height
less than $-D$. Then either a positive power of $x$ is joined
to a positive power of $y$ in $\{q>D\}$, or a negative power
of $x$ is joined to a negative power of $y$ in $\{q<-D\}$.
\end{lemma}

\begin{proof}
Suppose both connections fail. The rational cycle space of the
Cayley graph is generated by closed paths of length at most some
$L$. Indeed, it is the kernel of the cellular boundary in degree
one, hence is finitely generated over $\mathbb QG$ by
$\FP_2(\Q)$. Each generator is a finite rational
sum of closed paths, and left translation preserves their lengths.

Let $M$ bound the change of height across one edge, and choose
$A>(L+2)M$. Let $B$ be the component of $1$ in the subgraph
induced by $|q|\le A$. Write $f$ for the indicator of $\{q>0\}$.
On oriented edges put
\[
 c(u,v)=
 \begin{cases}
 f(v)-f(u)& u,v\in B,\\
 0&\text{otherwise}.
 \end{cases}
\]
Any closed path of length at most $L$ containing an edge on
which $c$ is nonzero lies entirely in $B$. Indeed that edge
has both endpoints at heights of absolute value at most $M$.
Thus $c$ sums to zero on every such path, and hence on all closed
paths. It has a primitive $F$ with $F(1)=0$. This primitive is
$f$ on $B$ and takes only the values $0,1$ everywhere, as one
sees by following a path to its first vertex in $B$. In particular
$F$ is constant along every edge having an endpoint outside $B$.
Along the two positive power paths from $1$ its value after the
first step is $1$, and along both negative paths its value is $0$.

Choose $n$ so large that $n\min(\alpha_x,\alpha_y)>A+C+D$.
For $r$ in $\mathcal D=\{x^n,y^n,x^{-n},y^{-n}\}$ let $\epsilon_r$
be $1$ for positive powers and $0$ for negative powers.
The four connected translates $rB$ are pairwise disjoint.
Indeed, each positive translate lies in $\{q>D\}$ and meets
the corresponding positive power path, and likewise on the
negative side. The same argument shows that the path of powers
from $1$ to $r$ misses $tB$ whenever $t\ne r$ in $\mathcal D$.

Put $U_r=\{g:F(r^{-1}g)=\epsilon_r\}$. Then $1\notin U_r$,
since $F(r^{-1})=1-\epsilon_r$. For $r\ne t$ the path from $1$
to $t$ just described, followed by any path in $tB$, avoids
$rB$. Thus $tB$ misses $U_r$. The sets $U_r$ are pairwise
disjoint. Otherwise a path from $U_r\cap U_t$ to $1$ would have
to meet $rB\cup tB$, and its first point there would still
belong to both sets. Finally,
\[
                r^2(G\setminus U_{r^{-1}})=U_r .
\]
Applying a nonempty reduced word in $x^{2n},y^{2n}$ to $1$
therefore puts it in one of these four sets. This gives a free
subgroup of rank two, a contradiction.
\end{proof}

\begin{proposition}\label{ap:quasi}
Suppose that $G$ is of type $\FP_2(\Q)$,
contains no nonabelian free subgroup and admits a nonzero
homogeneous quasimorphism to $\mathbb R$. There is a finite
generating set $X$ of $G$ whose positive semigroup $P$ omits $1$
and for which the graph on $X$ joining $u,v$ when
$uP\cap vP\ne\varnothing$ is connected. In particular, if $G$
is an orientable $\PD_3$-group over every field, it
satisfies integral duality.
\end{proposition}

\begin{proof}
Let $q$ be such a quasimorphism, with defect $D$, so that
\[
 q(g^n)=nq(g),\qquad |q(gh)-q(g)-q(h)|\le D.
\]
Choose $a$ with $q(a)>0$ and a finite generating set $S_0$.
For sufficiently large $m$, all members of the generating set
\[
              S=\{a^m,a^{m+1}\}\cup a^m S_0
\]
have height greater than $D$. On $S$ take the two equivalence
relations given by connectivity of $x,y$ in $\{q>D\}$ and of
$x^{-1},y^{-1}$ in $\{q<-D\}$, respectively, using the same
Cayley graph on $S$. Lemma~\ref{ap:height} applies to every pair
with $\alpha_s=q(s)$ and $C=D$. Each power path, starting at
exponent $1$ or $-1$, stays in the indicated set. Thus every
pair is equivalent under at least one of the relations. One
relation must be universal. Indeed, if the first has two or more
classes, points from distinct classes are equivalent under the
second, and points in the same class can be compared through a
point outside it.

Replacing $q,S$ by $-q,S^{-1}$ if necessary, join the members
of $S$ by finitely many paths in $\{q>D\}$. Let $X$ consist
of $S$ and all vertices of these paths. Since
$\{q>D\}$ is closed under multiplication, the positive semigroup
$P$ on $X$ omits $1$. Two consecutive vertices are $g,gs$ in
some order, with $s\in S$, so their right ideals in $P$ meet
at $gs^2$. Hence the graph of intersections of the right
ideals $uP$, $u\in X$, is connected. Proposition~\ref{v:positive} gives the result.
\end{proof}

Thus if $G$ is infinite simple with locally cyclic proper
subgroups and integral duality fails, every real homogeneous
quasimorphism is zero. Indeed a nonabelian free subgroup could
neither be proper nor equal to $G$. It follows also that
$H_b^2(G;\mathbb R)=0$. In fact $H^2(G;\mathbb R)=0$ by
duality and perfectness. A bounded real two-cocycle is therefore
the coboundary of a quasimorphism. Its homogenization vanishes,
and the original quasimorphism differs from its homogenization
by a bounded function. To see the latter assertion for a
quasimorphism $f$ of defect $D$, apply subadditivity to
$f(g^n)+D$ and use $|f(g^n)-nf(g)|\le(n-1)D$. The limits
$\lim_n f(g^n)/n$ give a homogeneous quasimorphism by this
bound and the defect inequality, including inversion by applying
the latter to $g^n,g^{-n}$.

\subsection{Rational fillings of isometric circuits}\label{geo:section}

Assume again that $G$ is an orientable $\PD_3$-group over every
field. We give a geometric condition for the uniformity in
Corollary~\ref{three}. Fix a finite generating set of $G$ and
let $K$ be the integral cycle module of the right Cayley graph.
Choose finitely many closed words whose translates generate
$\Q\otimes_{\Z}K$ over $\Q G$. This is possible by type
$\FP_2(\Q)$, since each finite cycle is a sum of circuits with
coefficients in the given field. Attach a two-cell along every
translate of each chosen word. Write $Y$ for the resulting
complex and $L$ for the $\Z G$-span of the attaching cycles.
Then $W=H_1(Y;\Z)=K/L$ is torsion. All distances below are
measured in the Cayley graph.

For $W_p\ne0$ put
\[
 \lambda_p=\min\{|C|: C\text{ is a closed path whose class
 has nonzero projection to }W_p\}.
\]
The minimum tends to infinity along distinct such primes.
Indeed there are only finitely many closed words of bounded
length, and translation preserves the order of a class in $W$.
A path attaining the minimum is an isometric circuit on its
vertices. A shortcut strictly shorter than both arcs between
two vertices would express its cycle as a sum of two shorter
cycles. The same argument excludes repeated vertices apart
from the endpoints.

\begin{proposition}\label{geo:filling}
Let $G$ be an orientable $\PD_3$-group over every field.
Suppose that there is a constant $C$ such that each sufficiently
long isometric circuit of length $l$ admits a rational filling
in $Y$ supported on at most $C l^2$ two-cells. Then $G$ is an
orientable $\PD_3(\Z)$-group.

More precisely, suppose an integral cycle $z$ has image of order
$p^d>1$ in $W_p$. For any finite rational two-chain $F$ with
$\partial F=z$,
\begin{equation}\label{geo:bound}
 \#\{\sigma:F_\sigma\notin\Z_{(p)}\}
 \ \ge\ c\lambda_p^2
       \frac{d\log p}{\lceil\log(2+d\log p)\rceil^2},
\end{equation}
where $c>0$ depends only on the marking and the list of words.
More generally, integral duality holds if, for each sufficiently
large $p$ with $W_p\ne0$, one can choose a circuit of length
$\lambda_p$ detecting $W_p$ and a rational filling $F_p$ with
\[
 N_p(F_p):=\#\{\sigma:(F_p)_\sigma\notin\Z_{(p)}\}
       =o\!\left(\lambda_p^2\frac{\log p}{(\log\log p)^2}\right)
          \qquad(p\to\infty,\ W_p\ne0).
\]
In particular $N_p(F_p)\le C\lambda_p^2$ with $C$ independent
of $p$ suffices.
\end{proposition}

The upper bound on $N_p(F_p)$ is an additional hypothesis.
We do not know whether duality over all fields gives even
the little-$o$ estimate. No bound
on the size of a coefficient is required. In
Proposition~\ref{pd18:support} we shall compare the left side
of \eqref{geo:bound} with the support of a column modulo a
prime power. We first estimate the
torsion carried by finitely many cells.

\begin{lemma}\label{geo:carrier}
Let $Y_0$ be the union of $n$ closed two-cells of $Y$ and their
faces. Let $l\ge1$ and let $B$ be an abelian group. Suppose a
homomorphism $\psi:W\to B$ kills the classes of all closed paths
of length less than $l$ and the composite
\[
             H_1(Y_0;\Z)\longrightarrow W\xrightarrow{\psi} B
\]
maps the torsion subgroup onto a group of order at least $t\ge2$.
Then for a constant $c>0$ independent of $Y_0,\psi,l,t$,
\[
                 n\ge c l^2\frac{\log t}
                           {\lceil\log(2+\log t)\rceil^2}.
\]
\end{lemma}

\begin{proof}
Let $a\ge1$ bound the attaching lengths. We have
$\log t\le n\log(2a)$. Indeed the torsion in the cokernel
of the cellular two-boundary is the torsion in first homology,
since the image of the one-boundary is free abelian.
The product of the nonzero Smith factors divides each nonzero
minor of maximal rank, and each column has norm at most $a$.
Apply Hadamard's inequality.

Put $r=\lceil\log(2+\log t)\rceil$, $R=l/(500r)$ and $h=4a$.
The preceding bound suffices if $R<32h$. Otherwise, anchor each
cell of $Y_0$ at the initial vertex of its attaching word.
Make a graph on the $n$ cells, joining those whose anchors are
at distance at most $h$. Diameters of sets of cells refer to
their anchors. Choose a set $D$ of minimum cardinality whose
removal leaves only components of diameter less than $R$. Let
$D'$ be the union of the components of $D$ of diameter at
least $R$.

\smallskip\noindent
\emph{Packing.}
Choose a maximal collection of $k$ cells in $D'$ with anchors
at pairwise distances greater than $R/8$. We claim that
\begin{equation}\label{geo:packing}
                         k\le C_a n/R^2 .
\end{equation}
Write $B_s(o)$ for the closed ball of radius $s$ about $o$.
For each selected anchor $o$, the diameter condition gives a
simple path in $D$ from its cell to a cell with anchor at
distance at least $R/2$ from $o$. Each step has length at most
$h$. Thus, for $1\le j\le\lfloor R/(16h)\rfloor$, the first $j$
cells of this path have anchors in $B_{jh}(o)$. Replace the part
of $D$ in this ball by \emph{all} cells of $Y_0$ anchored in
$B_{jh}(o)\setminus B_{(j-1)h}(o)$. The inner ball has diameter
less than $R$ and cannot be adjacent to a cell outside
$B_{jh}(o)$. Outside that ball the old separation remains in
force. Since $D$ has minimum cardinality, the shell contains at
least $j$ cells. Summing over the disjoint shells gives at
least $c_a R^2$ cells in $B_{R/16}(o)$.
These balls are disjoint, proving \eqref{geo:packing}.

\smallskip\noindent
\emph{Grouping cells.}
If $k>\log t$, \eqref{geo:packing} proves the lemma. Assume
$k\le\log t$. Partition $D'$ into $k$ blocks, assigning each
cell to a selected anchor within $R/8$ and keeping the selected
cells fixed. Call these the central blocks. Each remaining component of
$D$ forms one block, as does each component of the complement
of $D$. Assign each complementary component adjacent to a
central block to one such block. Merge the components assigned
to the same central block, keeping the resulting block separate
from the central one. Every block has diameter at most $3R$,
since each merged block lies within $R+h+R/8$ of a selected
anchor.

Form the simple graph of blocks using adjacency of cells.
Distinct noncentral blocks in $D$ are nonadjacent, as are
distinct blocks in its complement. Thus every triangle
contains a central block. No remaining component of $D$ is
adjacent to a central block. Hence all vertices of triangles
belong to the at most $2k$ central and merged blocks. In the
graph induced by these blocks we make one further identification.

On any graph of $m\ge1$ vertices one can group the vertices
around centres at graph distance at most $\log_2 m$ so that
the resulting simple graph has at most $m$ edges. Indeed take
a vertex in the remaining graph and the first integer $s\ge0$
for which its successive balls satisfy
$|B_{s+1}|\le2|B_s|$. Then $s\le\log_2 m$ by growth up to
this point. Remove $B_s$ as one group and repeat. The group
has at most $|B_s|$ neighbours among all later groups, since
each meets $B_{s+1}\setminus B_s$. Summing proves the claim.

Apply this observation to the indicated induced graph, doing
nothing if $k=0$. Each block moves by at most
$\log_2(2k)\le4r$ steps when $k\ge1$. Keep all other blocks
fixed. In the simple image of the whole block graph attach a
face for each image of an original triangle whose three
vertices remain distinct, and no other faces. A triangle created
by the identification need not bound a face. Denote this complex
by $Q$. At most $2k$ edges occur in its face boundaries, since
they all come from the induced graph just considered.

\smallskip\noindent
\emph{The homology map.}
We show that the given map $H_1(Y_0;\Z)\to B$ factors through
$H_1(Q;\Z)$. For each vertex of $Y_0$ choose an incident cell
and use the block of that cell. Vertices of a common cell give
equal or adjacent blocks, since their chosen anchors are at
distance at most $4a$. Pass to the image blocks, sending each
edge to the corresponding edge or to a point. Before the last
identification, every attaching path maps into a complete
subgraph. Joining one vertex to the others expresses its chain
as a sum of triangle boundaries. Under identification each
summand maps to a face boundary or to zero. This defines the map
$H_1(Y_0;\Z)\to H_1(Q;\Z)$.

For the second map choose a representative anchor in each
original block. Adjacent representatives are within
$6R+h\le7R$. Use the representative of the chosen centre
after identification, moving each representative by at most
$28rR$. Realize each edge of $Q$ by a geodesic between the
final representatives, consistently with reversal. Its length
is at most $63rR$, so each face yields a closed path of length
at most $189rR<l$. Applying $\psi$ on cycles therefore gives
a map on $H_1(Q;\Z)$. Join each original vertex to its final
representative by a path of length at most $a+3R+28rR$.
An original edge, the two joining paths and the reversed
realization of the image edge give a closed path of length at most
\[
                   1+2(a+3R+28rR)+63rR<l .
\]
The joining paths cancel on cycles, proving the factorization.

The torsion in $H_1(Q;\Z)$ has order at least $t$. In
particular $k=0$ is impossible. In that case there are no
triangles to supply faces, so $Q$ is a graph and $H_1(Q;\Z)$
is torsion-free, contrary to $t\ge2$. For $k>0$ the cellular
two-boundary has at most $2k$ nonzero rows and column norms
at most $\sqrt3$. The same minor estimate as at the start gives
$\log t\le2k\log\sqrt3$. Now apply \eqref{geo:packing}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{geo:filling}]
Retain from $F$ only the cells whose coefficients are outside
$\Z_{(p)}$, obtaining $F'$. Choose an integer $b>0$ prime to $p$
clearing the denominators of $F-F'$. Then
\[
               \partial(bF')=bz-\partial\bigl(b(F-F')\bigr)
\]
is an integral cycle whose image in $W_p$ still has order
$p^d$. On the union of the cells of $F'$ and their faces this
cycle represents a torsion class, by clearing the remaining
denominators. Apply Lemma~\ref{geo:carrier} to the projection
$W\to W_p$, with $t=p^d$ and $l=\lambda_p$. This proves
\eqref{geo:bound}.

Suppose that infinitely many $W_p$ are nonzero. For the chosen
circuit at $p$ let the order of its projection be $p^{d_p}$.
Put $x=d_p\log p\ge\log p$. For large $x$ the function
$x/\log^2(2+x)$ is increasing, and
$\lceil\log(2+x)\rceil\le2\log(2+x)$. Hence \eqref{geo:bound}
gives, for all sufficiently large such primes,
\[
 \frac{N_p(F_p)}{\lambda_p^2}\ge
 \frac{c}{4}\frac{x}{\log^2(2+x)}
 \ge\frac{c}{4}\frac{\log p}{\log^2(2+\log p)} .
\]
Since $\log(2+\log p)\sim\log\log p$, this contradicts the
little-$o$ estimate. The quadratic bound implies that estimate
since $\log p/(\log\log p)^2\to\infty$. The original hypothesis
on isometric circuits supplies the quadratic bound, since
$\lambda_p\to\infty$ and a minimizing circuit is isometric.
Now apply Proposition~\ref{primary} and Theorem~\ref{odd}.
\end{proof}

\smallskip\noindent
\emph{Denominators.}
For a filling as in Proposition~\ref{geo:filling}, put
$m_\sigma=\max\{0,-v_p(F_\sigma)\}$ when $F_\sigma\ne0$ and
$m_\sigma=0$ otherwise. Then
\[
 \sum_\sigma m_\sigma\ \ge\
 \frac{c\lambda_p^2 d(d+1)\log p}
      {2\lceil\log(2+d\log p)\rceil^2}.
\]
Indeed, apply \eqref{geo:bound} to $p^{j-1}F$ for $1\le j\le d$.
The cells counted are precisely those with $m_\sigma\ge j$,
and the boundary has image of order $p^{d-j+1}$. Sum over $j$,
using the largest denominator on the right throughout and
\[
 \sum_{j=1}^d \#\{\sigma:m_\sigma\ge j\}
 =\sum_\sigma \min\{m_\sigma,d\}\le\sum_\sigma m_\sigma.
\]

\smallskip\noindent
\emph{Simultaneous fillings.}
Suppose the projections of finitely many integral cycles $z_i$
generate a subgroup $P\le W_p$ of order $p^d>1$. For rational
fillings $F_i$ of $z_i$, the bound \eqref{geo:bound} holds with
left side $\#\bigcup_i\{\sigma:(F_i)_\sigma\notin\Z_{(p)}\}$.
Indeed, choose a common $b$ prime to $p$ as in the proof above.
On the union of the retained cells and their faces, the cycles
$\partial(bF_i')$ represent torsion classes with images generating
$bP=P$. Apply Lemma~\ref{geo:carrier}.

Write $m_{i,\sigma}$ for the multiplicity defined above for $F_i$.
If $P$ has elementary divisors $p^{e_1},\ldots,p^{e_s}$, the
denominator bound above holds with $m_\sigma$ replaced by
$\max_i m_{i,\sigma}$ and $d(d+1)$ by $\sum_\nu e_\nu(e_\nu+1)$.
Indeed, for the simultaneous fillings $p^{j-1}F_i$ one has
$\log_p |p^{j-1}P|=\sum_\nu\max\{e_\nu-j+1,0\}$. Sum as before
for $1\le j\le\max_\nu e_\nu$.

\subsection{Extensions over locally free subgroups}\label{v:loc}
Assume again that $G$ has orientable three-dimensional duality over every field. Take $\pi:\Gamma\to G$ as in Section~\ref{sec:ends}, with
$W=(\ker\pi)_{\rm ab}=K/L$ torsion. We may always arrange this
by adjoining finitely many relators whose chains generate the
rational cycle module. Put $\Gamma_H=\pi^{-1}(H)$ for $H\le G$.

\begin{proposition}\label{v:locsub}
Outside a finite set of primes independent of $H$, if $W_p\ne0$
then for every locally free subgroup $H$ of infinite index
\[
 \dim_{\F}((W_p)_H/p(W_p)_H)=
 \dim_{\F} H_1(\Gamma_H;\Z)[p]=\aleph_0 .
\]
Consequently for any one such $H$, integral duality is equivalent
to the torsion of $H_1(\Gamma_H;\Z)$ involving only finitely many
primes.
\end{proposition}
\begin{proof}
Write $k=\F$ and $V=W_p/pW_p$. By Lemma~\ref{onlyW} and
Proposition~\ref{extcone}, after a finite exclusion independent
of $H$, $V$ is finitely presented over $kG$ and
$T=\Hom_{kG}(V,kG)\ne0$ if $W_p\ne0$. Evaluation on a fixed list
of generators identifies $T$ with the kernel of a map between
finite free right $kG$-modules. We claim that summing the
coefficients over each coset $gH$ gives an infinite-dimensional
image of $T$ in a finite sum of copies of $k[G/H]$.

Choose bases of the free modules over $kH$ indexed by cosets
$gH$ in each coordinate. Given $n$, take $x_1,\ldots,x_n\in T$,
each having a nonzero coordinate outside the previous supports.
This is possible by multiplying a nonzero element on the right
by group elements since $[G:H]$ is infinite. Let $C_i$ be the
union of the supports through $x_i$, with $C_0$ empty. Restrict
the matrix to $C_n$ and to the finite target support of these
basis vectors. Its entries and the coordinates of all $x_i$ lie
in $kJ$ for some finitely generated free subgroup $J\le H$.

Let $U$ be the kernel over $kJ$ of the resulting finite matrix.
The ring $kJ$ is hereditary, by tensoring the augmented tree
resolution over $k$ with an arbitrary module with diagonal
action. Thus the image is projective, so $U$ is a summand of
$(kJ)^{C_n}$. Also $U_i=U\cap(kJ)^{C_i}$ gives a split filtration
of $U$, since $U_i/U_{i-1}$ is a nonzero submodule of
$(kJ)^{C_i\setminus C_{i-1}}$. Each such factor $P$ has nonzero
coinvariants. Otherwise $P=PI^m$ for every $m$ with $I$ the
augmentation ideal of $kJ$. But $\bigcap_m I^m=0$, since a
nonzero group ring element retains its support in a finite
$p$-group quotient of the free group $J$, and the augmentation
ideal there is nilpotent. Here we have used residual $p$-finiteness of free groups for
each prime $p$. Since $U$ is a summand, its coinvariants
embed in $k^{C_n}$, with dimension at least $n$. It lies in the claimed image of $T$.

For $f\in T$, the functional on $V$ taking the sum of the
coefficients of $f(v)$ over $H$ factors through $V_H$. Its
values on $g^{-1}v$ record the sums over $gH$. Thus a zero
functional gives zero in the entire coset projection above,
so $V_H$ is infinite-dimensional. It is countable as a set.
Finally $H_2(H;\Z)=0$ and $H_1(H;\Z)$ is torsion-free by
passage to the directed union of free subgroups. The five-term
sequence identifies the torsion of $H_1(\Gamma_H;\Z)$ with
$W_H$. The dimensions modulo $p$ and in the subgroup killed
by $p$ agree for a bounded abelian $p$-group by its cyclic
decomposition. Apply Proposition~\ref{primary} and
Theorem~\ref{odd}.
\end{proof}

\subsection{Extensions by left ideals}\label{v:ext}
Here no simplicity assumption is needed.

\begin{proposition}\label{v:ideals}
Integral duality fails if and only if there exists a finitely
generated group $E$ fitting into an extension
\[
       1\longrightarrow\bigoplus_{p\in\mathcal P}D_p
         \longrightarrow E\longrightarrow G\longrightarrow1
\]
with $\mathcal P$ infinite and each $D_p$ a nonzero left ideal
of $\F G$ with the indicated conjugation action. In every such
extension, any subgroup mapping onto $G$ contains $D_p$ for
almost all $p\in\mathcal P$.
\end{proposition}
\begin{proof}
For the forward implication use the presentation above. By
Propositions~\ref{primary} and~\ref{matrix} there are nonzero
maps $W\to\F G$ for infinitely many primes. Each factors through
$W_p$, so we have a surjection onto the direct sum of their
images. Divide $\Gamma$ by the kernel of the resulting map
from $\ker\pi$. Conversely, choose an epimorphism $F\to E$
from a free group of finite rank. Put $N=\ker(F\to E\to G)$.
Then $N$ maps onto $\ker(E\to G)$, and this map factors through
the relation module $N_{\rm ab}$ since the kernel is abelian.
Under integral duality the relation module is finitely generated
over $R$ by $\FP_2(\Z)$, whereas generators of the kernel must
meet infinitely many prime coordinates.

Let $B\le E$ map onto $G$. Compare each generator of $E$ with
an element of $B$ having the same image. The differences lie in
$D_F=\bigoplus_{q\in F}D_q$ for some finite $F$, so $BD_F=E$.
For $p\notin F$ every element of $D_p$ agrees modulo $D_F$
with an element of $B$ in the kernel. Multiplication by
$\prod_{q\in F}q$ kills the difference and is invertible on $D_p$.
Thus $D_p\le B$.
\end{proof}

If $G$ is perfect the constructed $E$ can be taken perfect.
Indeed add relators whose exponent vectors are the standard
basis, possible by perfectness. If also $G$ is simple with
locally cyclic proper subgroups, one can start with any
noncommuting pair. The resulting $E$ is two-generated and every
torsion-free subgroup embeds in a proper subgroup of $G$, hence
is locally cyclic.

\subsection{Abelian extensions and their splittings}\label{ip:section}

Let $G$ be an orientable $\PD_3$-group over every field. We use
the epimorphism $\pi:\Gamma=\langle Y\mid\mathcal R\rangle\to G$
of Section~\ref{sec:ends}, with $N_0=\ker\pi$, $R=\Z G$ and
\[
        W=(N_0)_{\rm ab}=K/L,\qquad
        L=\sum_{w\in\mathcal R}R[w].
\]
We assume that $W$ is torsion, as we may by adjoining finitely many
relators whose chains generate the rational cycle module.
Put $b=b_1(G)$ and fix $0\ne c\in H_3(G;\Z)$. For each prime $p$
write $A=\Z_{(p)}$ and $Ac=p^{h_p}H_3(G;A)$ as in
Proposition~\ref{cdform}. Put
\[
        E_p=\Gamma/\ker(N_0\to W_p),\qquad
        \xi_p=[1\to W_p\to E_p\to G\to1].
\]

\begin{lemma}\label{ip:local}
Outside a finite set of primes one has
\[
 (W_p)_G\cong (A/p^{h_p}A)^b,\qquad
 H^1(G;W_p)=0,\qquad H^2(G;W_p)\cong A/p^{h_p}A .
\]
The projection $K\to W_p$ represents $\xi_p$ under dimension
shifting along the Cayley sequence, and $\xi_p$ generates the
last group. Thus $E_p\to G$ splits if and only if $h_p=0$,
in which case the complements are conjugate by elements of $W_p$.
\end{lemma}

\begin{proof}
Take $r=1$ in Section~\ref{sec:compare} and omit the exceptional
primes of Propositions~\ref{extcone} and~\ref{tor:layers}, so
$\delta_p A=p^{h_p}A$. In \eqref{tor:zero} take $V=A$ with
trivial action. By Lemma~\ref{length} for the fixed subgroup
$H=G$, the length of $Z(A)$ is $\ell_{G,p}=0$ after a further
finite exclusion. Hence by local duality
\[
 (W_p)_G\cong H_2(G;A)/\delta_p H_2(G;A)
       \cong H^1(G;A)/\delta_p H^1(G;A)
       \cong (A/p^{h_p}A)^b ,
\]
since $G$ is finitely generated. Local duality identifies
$H^1(G;W_p)$ and $H^2(G;W_p)$ with $H_2(G;W_p)$ and
$H_1(G;W_p)$, respectively. Proposition~\ref{tor:layers}
with $H=G$ gives the stated groups.

Write $K_A=A\otimes_\Z K$ and similarly for $L_A$. The map
$L_G\to K_G$ becomes an isomorphism over $\Q$ since $K/L$ is
torsion. Its kernel is finite since $L_G$ is finitely generated
as an abelian group. Omitting the primes dividing the order of
this kernel makes $(L_A)_G\to(K_A)_G$ injective. Thus the
homology sequence of $0\to L_A\to K_A\to W_p\to0$ gives a
surjection $H_1(G;K_A)\to H_1(G;W_p)$. Cap product with a
generator of $H_3(G;A)$ gives natural duality isomorphisms,
so $H^2(G;K_A)\to H^2(G;W_p)$ is also onto.

For the augmentation ideal $I$ of $AG$, the connecting maps of
\[
  0\to I\to AG\to A\to0,\qquad
  0\to K_A\to(AG)^Y\to I\to0
\]
identify $A=H^0(G;A)$ with $H^2(G;K_A)$, since the free terms
have vanishing cohomology below degree three. Choose a word
$s(g)$ representing each $g\in G$. Lifting $g-1$ by $[s(g)]$
shows that $1$ corresponds to the cocycle
\[
 (g,h)\longmapsto [s(g)]+g[s(h)]-[s(gh)]
                 =[s(g)s(h)s(gh)^{-1}].
\]
Its projection to $W_p$ is the factor set of the section
of $E_p\to G$ given by these words. The same lifts over $\Z$
give the asserted description on $K$. Thus $\xi_p$ generates
$H^2(G;W_p)$, and the vanishing in degree one gives conjugacy
when the extension splits.
\end{proof}

Let $\mathcal P$ consist of the primes with $W_p\ne0$ outside
the finite exceptional set in the proof. Then $H_3(G;\Z)$ is
cyclic exactly when $E_p\to G$ splits for almost all
$p\in\mathcal P$. Indeed $h_p=0$ for almost all primes outside
$\mathcal P$ by Lemma~\ref{ip:local}. The torsion group
$H_3(G;\Z)/\Z c$ has $p$-primary component $A/p^{h_p}A$ at
each prime. It is finite precisely when $H_3(G;\Z)$ is cyclic,
by Proposition~\ref{cdform}.

Put $D=\bigoplus_{p\in\mathcal P}W_p$,
$V=(\prod_{p\in\mathcal P}W_p)/D$, and let $\xi\in H^2(G;D)$
be the extension class of $\Gamma/\ker(N_0\to D)\to G$.
Write
\[
  R_p=\operatorname{End}_R(W_p),\qquad
  B_p=\{f\in R_p:f_*\xi_p=0\}.
\]
Since $\xi_p$ generates $H^2(G;W_p)$, $B_p$ is the two-sided
ideal annihilating this cyclic group. Scalar endomorphisms give
$R_p/B_p\cong\Z/p^{h_p}\Z$.

\begin{proposition}\label{ip:classes}
There are isomorphisms of abelian groups
\[
 H^2(G;D)\cong\frac{\prod_p R_p}{\bigoplus_p B_p},
 \qquad
 H^1(G;V)\cong\frac{\prod_p B_p}{\bigoplus_p B_p},
\]
with indices in $\mathcal P$. A family $f=(f_p)_p$ represents
the extension of class $f_*\xi$. Its total group is finitely
generated if and only if $f_p$ is onto for almost all $p$.
It splits if and only if all $f_p$ belong to $B_p$ and only
finitely many are nonzero.
\end{proposition}

\begin{proof}
By dimension shifting $H^2(G;D)$ is the cokernel of
$\Hom_R(R^Y,D)\to\Hom_R(K,D)$. The map $K\to W\to D$ represents
$\xi$ by the cocycle calculation above. Given a map $K\to D$,
the image of $L$ involves only finitely many prime coordinates
since $L$ is finitely generated. Off these coordinates the map
factors through $W$, hence is given by endomorphisms of the
corresponding $W_p$. At the finitely many remaining primes
every class comes from an endomorphism by Lemma~\ref{ip:local}.
The resulting corrections to the map on $K$ extend to $R^Y$
coordinatewise and together, since there are only finitely many.

If $f_*\xi=0$, the composite $K\to D\xrightarrow{f}D$ extends
to $R^Y$, so its image has finite prime support. Since $K\to D$
is onto, $f$ has finite support and each $f_p$ belongs to $B_p$.
The converse follows by finite additivity. This proves the first
formula. Cohomology commutes with products of coefficient
modules, by applying $\Hom$ to a free resolution. Thus
$H^1(G;\prod_p W_p)=0$ and the connecting map identifies
$H^1(G;V)$ with the kernel of projection to all the local
classes, giving the second formula.

In the pushout along $f$, the image of $\Gamma$ maps onto $G$
and meets $D$ in $fD$. Thus the total group is finitely generated
exactly when $D/fD$ is finitely generated over $R$. Indeed, to
the images of the generators of $\Gamma$ one can adjoin lifts
in $D$ of module generators. Conversely a finite generating set
differs from suitable elements of the image of $\Gamma$ by a
finite subset of $D$, which must generate $D$ modulo $fD$ as a
module. Each $W_p$ is finitely generated by
Proposition~\ref{primary}. A finite set meets only finitely many
prime coordinates, giving the assertion.
\end{proof}

\smallskip\noindent\emph{Local splitting and global splitting.}
Suppose that $\mathcal P$ is infinite and $H_3(G;\Z)$ is cyclic.
In this paragraph only, restrict the direct sum in
Proposition~\ref{ip:classes} to the cofinite subset
$\mathcal P'=\{p\in\mathcal P:h_p=0\}$. Each local extension
then splits. The family $(1_{W_p})_{p\in\mathcal P'}$ lies
in $\prod_{p\in\mathcal P'} B_p$ but not in
$\bigoplus_{p\in\mathcal P'} B_p$, so the extension by the
direct sum does not split. This implication assumes
infinitely many nonzero $W_p$ and does not assert that such
a group exists.

We now impose simplicity on $G$. No condition on its proper
subgroups is needed. Write $\Phi(H)$ for the intersection of
the maximal proper subgroups of $H$.

\begin{proposition}\label{ip:frattini}
Suppose that integral duality fails and that $G$ is infinite
simple. Exactly one of the following alternatives holds.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item There are continuum many pairwise nonisomorphic perfect
quotients of $\Gamma$ over $G$ with trivial Frattini subgroup and
kernel $\bigoplus_{p\in S}M_p$, where $S$ ranges over all infinite
subsets of some fixed infinite $\mathcal S\subseteq\mathcal P$.
Each $M_p$ is a simple quotient of $W_p$, faithful as a
representation of $G$ over $\F$ and infinite-dimensional. For
each $T\subseteq S$ the extension obtained by keeping the
coordinates in $T$ splits exactly when $T$ is finite.
\item For almost every $p\in\mathcal P$ one has $h_p>0$ and
$W_p\le\Phi(E_p)$. For each such prime every lift to $E_p$ of
a generating family of $G$ generates $E_p$, and the Jacobson
radical of $\F G$ contains an element transcendental over $\F$.
\end{enumerate}
In particular \textup{(i)} holds if $H_3(G;\Z)$ is cyclic.
\end{proposition}

\begin{proof}
The set $\mathcal P$ is infinite by Proposition~\ref{primary}.
Let $\mathcal S$ consist of the $p\in\mathcal P$ for which
$W_p\not\le\Phi(E_p)$. Equivalently, some proper subgroup of
$E_p$ maps onto $G$. Indeed if a maximal subgroup $H$ does
not contain $W_p$, then $HW_p=E_p$ by normality, and every proper
subgroup lies in a maximal one since $E_p$ is finitely generated.
This condition is also equivalent to splitting after dividing
by some proper submodule $U<W_p$. Intersect the subgroup with
$W_p$ to obtain $U$, which is $G$-stable since $W_p$ is abelian
and the subgroup maps onto $G$. Conversely take the inverse
image of a complement.

Suppose first that $\mathcal S$ is infinite. For each
$p\in\mathcal S$ enlarge $U$ to a maximal proper submodule
using Proposition~\ref{primary}. The quotient extension still
splits. The simple module $M_p=W_p/U$ is killed by $p$ since
$W_p$ has bounded $p$-power exponent. As $G$ is perfect, $b=0$,
so $(M_p)_G=0$ by Lemma~\ref{ip:local}. Thus the action is
nontrivial, hence faithful by simplicity and infinite-dimensional
since $G$ is infinite and $\F$ is finite.

For any infinite $S\subseteq\mathcal S$ take the quotient
\[
             \Gamma/\ker(N_0\to\bigoplus_{p\in S}M_p).
\]
It is perfect by the vanishing of the coinvariants and
perfectness of $G$. Its extension on any finite set of
coordinates splits by additivity. If an extension on infinitely
many coordinates split, the kernel components of a finite
generating set in the resulting semidirect product would have
to generate the kernel as an $R$-module. Their supports meet
only finitely many coordinates, a contradiction.
In each $M_p\rtimes G$ the complement $G$ is maximal by
simplicity of the module. Its core centralizes $M_p$ and
hence is trivial by faithfulness. The inverse images of these
complements are maximal, and their cores intersect trivially
since the coordinate maps separate elements. The Frattini
subgroup is normal and contained in every such core, so it is
trivial. The primes occurring as element orders recover $S$
since $G$ is torsion-free. This proves \textup{(i)}.

Conversely, take any quotient in \textup{(i)} and $p\in S$.
Keeping just that coordinate gives an epimorphism
$\Gamma\to M_p\rtimes G$ over $G$. Its restriction to $N_0$
factors through $W_p$ since $M_p$ is abelian of exponent $p$.
Thus $E_p$ maps onto $M_p\rtimes G$ over $G$, and the inverse
image of the complement is a proper subgroup mapping onto $G$.
Hence $S\subseteq\mathcal S$, which excludes \textup{(ii)}.

Finally suppose $\mathcal S$ is finite. For
$p\in\mathcal P\setminus\mathcal S$ every lift of a generating
family generates $E_p$. In particular $E_p\to G$ does not split
since $W_p\ne0$, so $h_p>0$ by Lemma~\ref{ip:local}.

Put $B=\F G$. We claim that every $R$-map $\phi:W_p\to B$ has
image in the Jacobson radical $J(B)$. Otherwise there is a
maximal left ideal $M$ of $B$ not containing the image. The
composite $W_p\to B\to B/M$ is onto. The induced map on
$H^2$ factors through $H^2(G;B)=0$ by field duality, so the
quotient extension splits. The inverse image in $E_p$ of a complement in this
split quotient is again a proper subgroup mapping onto $G$,
a contradiction.

By Proposition~\ref{extcone},
$\Hom_B(W_p/pW_p,B)\ne0$ since $W_p[p]\ne0$. Thus $J(B)$
contains a nonzero element. Left translate it to obtain
$z\in J(B)$ with nonzero identity coefficient. In $z^{p^j}$
this coefficient is its $p^j$-th power. Indeed cyclic rotation
preserves the words with group product $1$ and their weights.
The orbit of every nonconstant word has size divisible by $p$, and a
constant word with product $1$ consists of identity letters by
torsion-freeness. Thus $z$ is not nilpotent. A polynomial
relation would give $z^m q(z)=0$ with $q(0)\ne0$, making $q(z)$
a unit since $z\in J(B)$, a contradiction. This proves
\textup{(ii)}. If $H_3(G;\Z)$ is cyclic, almost all $E_p\to G$
split, so only \textup{(i)} is possible.
\end{proof}

\section{Simultaneous comparison at two primes}\label{sec:two}

We keep the hypotheses of Theorem~\ref{odd}. In particular,
$n=2r+1$ and $G$ is of type $\FP_r(\Z)$. We retain $M$, $W_p$,
$C$, $N$ and $C_0$ from Section~\ref{sec:compare}.

We say that $G$ is locally embeddable into a class of groups if for
every finite $E\subseteq G$ containing $1$ there is an injection
$\eta:E\to\Gamma$ into a member of the class with
$\eta(xy)=\eta(x)\eta(y)$ whenever $x,y,xy\in E$. We may take $E$
symmetric. We use the class of residually finite groups $\Gamma$
for which
\begin{equation}\label{modelK}
 \ker\big(K_0(\Z\Gamma)\to K_0(\Q\Gamma)\big)
 \quad\text{and}\quad K_1(\Q\Gamma)/\langle\Q^\times,\Gamma\rangle
 \quad\text{are torsion}.
\end{equation}
Every torsion-free residually finite Farrell--Jones group belongs
to this class by the discussion following Theorem~\ref{rf}.

The targets here may be taken countable. More precisely, every
finite subset of such a $\Gamma$ lies in a countable subgroup
satisfying \eqref{modelK}. Start with the subgroup $\Gamma_0$
it generates. Given a countable $\Gamma_j$, both groups in \eqref{modelK} for $\Gamma_j$ are countable, by their
descriptions using finite matrices. Each element maps to a
torsion element for $\Gamma$. A relation killing a positive
multiple holds already in a subgroup obtained by adjoining
finitely many elements to $\Gamma_j$. Indeed $K_0$ and $K_1$
commute with filtered unions of rings, as the matrices and the
relations witnessing equality involve finitely many entries.
This also applies to the kernel and quotient in \eqref{modelK}
by exactness of filtered colimits and the description of the
subgroup generated by scalars and group elements. Adjoin the
elements needed for all these relations to obtain a countable
$\Gamma_{j+1}$. Each class for $\bigcup_j\Gamma_j$ comes from
one stage and becomes torsion at the next. The union is still
residually finite. This justifies the countability convention
in the comparison with Theorem~\ref{sof}\textup{(ii)}.

\smallskip
\noindent\textit{The finite matrix identities.}
Fix a finite set $F$ of primes $u\nmid N$ for which
\eqref{depth} holds with $k=1$. Write $A_u=\Z_{(u)}$ and
choose $(y_u,w_u)$ in \eqref{depth} with minimal support $s_u$.
Write $f_u:C_u\to P'_u$ for the local comparison and $D_u$
for its cone. We list the identities needed at all $u\in F$.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item Represent all projectives by idempotents. Retain the
idempotent, differential and chain map identities for the
common $C$, its localizations, $P'_u$ and $f_u$, including the
identities through degree $r$. Retain $J,J'_u$, their homotopy
inverses and homotopies, \eqref{degreef} and a rational
contracting homotopy of $D_u$.
\item Write $B_u$ for the matrix of boundaries of the ambient
free generators in degree $r+1$ of $P'_u$, after projection.
Its rows lie in $\Q\otimes_\Z K$ and hence in the rational
row span of $M$. Clearing powers of $u$ gives
\begin{equation}\label{rowrel}
                 u^{k_u} B_u=Z_u M,\qquad Z_u\text{ over }A_u G,
                    \quad k_u\ge0 .
\end{equation}
\item Choose $t_u$ in $P'_{u,r+1}$ bounding $y_u$. Keep
\begin{equation}\label{localtest}
 \partial_{C_u} y_u=0,\quad\partial_{P'_u} t_u=y_u,\quad
 M w_u=0\bmod u,\quad y_u w_u\ne0\bmod u,
\end{equation}
including the support and all coefficients of the last product.
\end{enumerate}
These requirements involve finitely many sums, products and
involutions. Take a finite symmetric subset of $G$ containing
$1$ and the supports of all entries and intermediate products.
A partial embedding of this set preserves the listed identities,
the augmentations and the indicated support sizes. In particular
one matrix $M$ over $\Z G$ works for all $u\in F$. Exactness of the
transported $P'_u$ is unnecessary.

\begin{theorem}\label{localmodels}
Let $n=2r+1$, where $r\ge1$. Suppose that $G$ is an orientable
$\PD_n$-group over every field and is of type $\FP_r(\Z)$.
If a subgroup of finite index in $G$ is locally embeddable into
the class of residually finite groups satisfying \eqref{modelK},
then $G$ is an orientable $\PD_n(\Z)$-group.
\end{theorem}

\begin{corollary}\label{linear}
Under the hypotheses of Theorem~\ref{odd}, integral duality holds
if $G$ is linear over a field of characteristic zero. It also holds
if $G$ is linear over a field of positive characteristic of
transcendence degree at most one over its prime field.
In particular these conclusions apply in dimension three without
any additional finiteness assumption.
\end{corollary}

Two arithmetic comparisons motivated the argument. The matrix calculation
in \cite[pp.~1, 14]{Adelic} counts the loss at a prime with the
multiplicity of each Smith factor. In \cite[Theorem~7.13]{SAC}
the sum over all places of the logarithmic changes of volume
equals the alternating sum of the lengths of the cohomology
groups of a mapping cone. That theorem concerns the category of
\cite[Definition~7.3]{SAC}. We prove the comparisons needed here
directly over ordinary group rings. The point is to evaluate one
matrix on the same finite group at both primes. There need be
no homomorphism from $G$ to this finite group.

\subsection{Loss at prime powers}

Call $p$ exceptional if it divides $N$ or the integer in
Lemma~\ref{linking}, or if $\ell_{G,p}\ne0$. This excludes only
finitely many primes by Lemma~\ref{length}. Let $\mathcal P$ consist
of the remaining primes with $W_p\ne0$. For $p\in\mathcal P$ let
$p^{e_p}$ be the exponent of $W_p$, which exists by
Proposition~\ref{primary}.

For each $p\in\mathcal P$ and $1\le k\le e_p$, let $s_{p,k}$
be the smallest size of the support of $yv$ modulo $p$ among
the pairs in \eqref{depth}. The argument after
Proposition~\ref{matrix} gives such pairs with one exceptional
set for all $k$. In particular $s_{p,1}=s_p$.

\begin{proposition}\label{smith}
Suppose $G$ is locally embeddable into finite groups. Then
\begin{equation}\label{budget}
 \sum_{p\in\mathcal P}\log p\sum_{k=1}^{e_p}\frac{1}{s_{p,k}}
 \ \le\ a\log C_0 .
\end{equation}
\end{proposition}

\begin{proof}
Fix a finite subset of $\mathcal P$ and minimizing pairs for all
its levels. For each row $y$ choose a row $z$ over $\Q G$ with
$y=zM$. Take a partial embedding into a finite group $Q$ preserving
these equations, \eqref{depth} and the indicated supports. It
suffices to include the supports of all entries and the products
used when expanding each matrix equation. Write $d=|Q|$, and let
$B$ be the ordinary integral matrix obtained from $M$ by applying
the partial embedding and then the regular representation of $Q$.

For each pair, write $Y,V$ for the resulting matrices of $y,v$.
The rows of $Y$ lie in the rational row space of $B$, and
$BV=0$ modulo $p^k$. Put $B$ into Smith form by unimodular
operations and change $Y,V$ compatibly. More explicitly, for
$B'=UBD$ take $Y'=YD$ and $V'=D^{-1}V$. The columns of $Y'$
corresponding to the rational nullspace of $B'$ vanish.
For a nonzero Smith factor of valuation less than $k$, the
corresponding row of $V'$ vanishes modulo $p$. Thus the rank of
$YV$ modulo $p$ is at most the number of nonzero Smith factors
divisible by $p^k$. It is at least $d/s_{p,k}$ by the translate
argument of Proposition~\ref{sum}.

Let $u_1,\ldots,u_q$ be all the nonzero Smith factors of $B$.
Their product in absolute value divides every nonzero minor of
order $q$. Each row of $B$ has norm at most $C_0$, so
\[
 \sum_p\log p\sum_{k\ge1}\#\{j:p^k\mid u_j\}
 =\log|u_1\cdots u_q|\le ad\log C_0 .
\]
Using the lower bounds for the chosen pairs and dividing by $d$
proves the assertion for every finite subsum.
\end{proof}

Inequality~\eqref{budget} by itself allows infinitely many primes
with increasing support sizes. We next obtain a positive lower
bound independent of the second prime by keeping the first prime
fixed.

\subsection{Comparison on a common finite model}

We record the determinant calculation used below. Suppose
$\Gamma$ satisfies \eqref{modelK}. Let $A=\Z_{(p)}$ and let $D$
be a bounded complex of finitely generated projective $A\Gamma$-
modules, contractible over $\Q\Gamma$. For a finite quotient
$\Gamma\to Q$, denote by $\chi_Q(D)$ the alternating sum of
the $A$-lengths of its homology after tensoring with $A[Q]$.
Write $\chi_1(D)$ for the trivial quotient.

\begin{lemma}\label{scale}
For every such $p,D,Q$ we have $\chi_Q(D)=|Q|\chi_1(D)$.
\end{lemma}
\begin{proof}
Restriction to $\Z\Gamma$ gives a perfect complex by the argument
of Lemma~\ref{uniformchi} using the cone of a power of $p$.
Its Euler class is in the kernel in \eqref{modelK} and hence is
torsion. Localizing back at $p$ and stabilizing a positive number
$m$ of copies gives a finite free complex as in that lemma.
For the isomorphism $T$ of the odd and even terms over $\Q\Gamma$,
the computation of \eqref{torsdet} gives
\[
 m\big(\chi_Q(D)-|Q|\chi_1(D)\big)
 =v_p(\det_Q T)-|Q|v_p(\det_1 T).
\]
The right hand side is the value of an integer-valued homomorphism
on the second group in \eqref{modelK}. It vanishes because that
group is torsion. There is no exceptional set depending on $\Gamma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{localmodels}]
By the finite index argument at the end of Section~6 it suffices
to treat the case where $G$ itself has the local embeddings.
If $\mathcal P$ is empty, Proposition~\ref{primary} gives the
assertion. Otherwise fix $p_0\in\mathcal P$ and fix all its
comparison data, including a minimizing pair. Let $F$ be any
finite subset of $\mathcal P$ containing $p_0$. Take the finite
set specified before the theorem for these primes and transport
the identities to a single group $\Gamma$ as in the hypothesis.
We shall use $F=\{p_0,p\}$ with $p$ variable.

By residual finiteness of $\Gamma$, choose one finite quotient $Q$
which is injective on the support of each product $y_u w_u$. Put
$d=|Q|$. A subscript $Q$ will denote evaluation on the regular
module of $Q$ after the preceding transport. At each prime let
$\ell_{Q,u}$ be the length of the kernel of $H_r(f_{u,Q})$ and
write $\chi_{Q,u}$ for the alternating length of the cone homology.
These lengths are finite by rational contractibility of the cone.
Set
\[
 \sigma_Q=\sum_{j=0}^r(-1)^j
       \dim_{\Q} H_j(\Q\otimes C_Q),
\]
where rationalization is over the coefficient ring of $C_Q$.
In particular, $\sigma_Q$ is the same for all $u\in F$.

We claim that
\begin{equation}\label{modelchi}
 \chi_{Q,u}=(-1)^{r+1}\ell_{Q,u}-a_u\sigma_Q,\qquad
 a_u=\operatorname{ord}_u(\delta_u).
\end{equation}
Indeed, $f_{u,Q}$ is the identity through degree $r$.
Consequently it induces isomorphisms on homology below $r$ and a
surjection in degree $r$. On cohomology it is an isomorphism
through degree $r$. In that last degree a cochain vanishing on
the rows of $M$ vanishes on the transported boundaries by \eqref{rowrel}
and torsion-freeness of $A_u[Q]$ over $A_u$. The preserved homotopy
\eqref{degreef} identifies the homology maps in degrees $n-j$,
$0\le j\le r$, with multiplication by $\delta_u$ up to
isomorphisms. The free rank in degree $n-j$ equals the rational
Betti number in degree $j$ of $C_Q$. Indeed, evaluation preserves
$J$, with sides changed by inversion, and taking the coefficient
of $1$ identifies the $A_u[Q]$-dual with the $A_u$-dual since $Q$
is finite. The cone sequence now gives \eqref{modelchi} with the
same signs as in Lemma~\ref{length}.

Augmentation leaves the original matrices at the trivial quotient
unchanged. Hence $\chi_{1,u}=-a_u\sigma_G$ by our exclusion of the
primes with $\ell_{G,u}\ne0$. Lemma~\ref{scale} applied to the
transported cone gives
\begin{equation}\label{commonb}
 \frac{\ell_{Q,u}}{d}=a_u b_Q,\qquad
 b_Q=(-1)^{r+1}(\sigma_Q/d-\sigma_G)
 \quad (u\in F).
\end{equation}

We now bound these lengths. Multiplication by the transported
column $w_u$ after reduction modulo $u$ vanishes on the boundaries
of $C_{u,Q}$ in degree $r$. On the kernel defining $\ell_{Q,u}$
its image contains all translates of $y_u w_u$, by \eqref{localtest}. The
dimension of their span is at least $d/s_u$. Thus
\[
 \frac{\ell_{Q,u}}{d}\ge\frac{1}{s_u}.
\]
On the other hand the kernel is a torsion submodule of the
cokernel of the common matrix $M_Q$ over $A_u$. If $d_j$ are
the nonzero integral Smith factors of that matrix, then
\begin{equation}\label{twobound}
 \sum_{u\in F}\ell_{Q,u}\log u
 \le\log\big|\textstyle\prod_j d_j\big|\le ad\log C_0.
\end{equation}
The last inequality is the minor bound of
Proposition~\ref{smith}.

By \eqref{commonb} each $a_u$ is a positive integer. Taking
$F=\{p_0,p\}$ we get
\[
 \frac{1}{s_{p_0}a_{p_0}}\le b_Q
 \le\frac{\ell_{Q,p}}{d}\le\frac{a\log C_0}{\log p}.
\]
The left side was fixed before choosing $p$. Thus $\mathcal P$
is finite, and Proposition~\ref{primary} proves the theorem.
\end{proof}

More precisely, under the local embedding hypothesis on $G$ itself,
\eqref{commonb} and \eqref{twobound} give
$b_Q\sum_{u\in F}a_u\log u\le a\log C_0$.
Taking $F=\mathcal P$ and using the lower bound from $p_0$ gives
\begin{equation}\label{weighted}
 \sum_{p\in\mathcal P}a_p\log p
 \ \le\ s_{p_0}a_{p_0}\,a\log C_0
 \qquad(p_0\in\mathcal P).
\end{equation}

\subsection{Specialization of linear groups}\label{v14:linear}

\begin{proof}[Proof of Corollary~\ref{linear}]
Recall that $G$ is finitely generated and torsion-free. Suppose
first that it embeds in $\mathrm{GL}_d(F)$ in characteristic zero.
We may replace $F$ by the field generated over $\Q$ by the entries
of a finite generating set and its inverses. This field is finite
over $\Q(t_1,\ldots,t_s)$ for a transcendence basis
$\mathbf t=(t_1,\ldots,t_s)$. By restriction of scalars and
clearing the finitely many denominators of the new generating
matrices and their inverses we obtain an embedding
\[
 G\ \longrightarrow\ \mathrm{GL}_m(B),\qquad
 B=\Z[\mathbf t,1/h],\quad 0\ne h\in\Z[\mathbf t].
\]
Take $\mathbf c\in\Z^s$ with $h(\mathbf c)\ne0$ and an odd prime
$\ell\nmid h(\mathbf c)$. Let $G_0$ be the kernel of evaluation at
$\mathbf c$ followed by reduction modulo $\ell$. It has finite
index. At every $\mathbf b\in\mathbf c+\ell\Z^s$, $h(\mathbf b)$
is an $\ell$-adic unit. Evaluation at $\mathbf b$ sends $G_0$
into the kernel of
\[
 \mathrm{GL}_m(\Z_{(\ell)})\longrightarrow
 \mathrm{GL}_m(\mathbb F_\ell).
\]
This kernel is torsion-free. In fact, for
$X=1+\ell^jY$ with $j\ge1$ and $Y$ nonzero modulo $\ell$, the
minimum valuation of the entries of $X^q-1$ is $j$ for any prime
$q\ne\ell$ and $j+1$ for $q=\ell$, by the binomial formula and
$\ell>2$. Thus the kernel contains no element of prime order.

Given a finite subset of $G_0$, select for each pair of distinct
matrices a nonzero entry of their difference. The product of
the numerators is a nonzero polynomial. It cannot vanish on the
entire grid $\mathbf c+\ell\Z^s$, by induction on $s$ using the
one-variable root bound. For $s=0$ simply use the given matrices.
We have obtained a specialization into $\mathrm{GL}_m(\Q)$
injective on the prescribed subset, whose image group is torsion-free.
It is residually finite by reducing the $\ell$-integral matrices
modulo successive powers of $\ell$. By
\cite[Theorem~8.12(i)(f), (ii)(a)]{Luc}, $\mathrm{GL}_m(\Q)$
satisfies the Farrell--Jones conjecture and the property
passes to subgroups. Thus the specialized image satisfies
\eqref{modelK}, and Theorem~\ref{localmodels} applies to $G$.

In characteristic $\ell>0$ the finitely generated coefficient field
of transcendence degree at most one is finite over $\mathbb F_\ell(t)$
or is finite itself. Restriction of scalars, followed in the finite
case by inclusion of constants, embeds $G$ in
$\mathrm{GL}_m(\mathbb F_\ell(t))$. Thus $G$ is again a Farrell--Jones group
by \cite[Theorem~8.12(i)(f), (ii)(a)]{Luc}. To see residual finiteness,
write the generator entries and their inverses over
$\mathbb F_\ell[t,1/h]$ and reduce modulo irreducible polynomials
avoiding $h$ and the numerator of a chosen nonzero difference.
As $G$ itself is torsion-free, Theorem~\ref{localmodels} gives
the assertion.
\end{proof}

The proof in characteristic zero uses one congruence subgroup
before all specializations. In positive characteristic a principal
congruence subgroup may contain nonidentity unipotents of finite
order. We have not shown that the local embeddings required by
Theorem~\ref{localmodels} exist for every group in the question.
In Section~\ref{pd20:section} we instead prescribe a congruence
quotient before specialization. The bound needed there concerns
the images of finite subgroups in that quotient.

\section{Sofic approximations}\label{sec:sof}

We can dispense with the finite quotients in the two comparison
theorems. We use the following convention. A countable group
$\Gamma$ is sofic if there are maps $\tau_i$ from $\Gamma$ to
the permutation matrices of degrees $d_i$ with $\tau_i(1)=1$
such that, for fixed $g,h\in\Gamma$,
\begin{enumerate}
\item $\tau_i(gh)$ and $\tau_i(g)\tau_i(h)$ agree on all but
$o(d_i)$ rows,
\item if $g\ne h$, then $\tau_i(g)$ and $\tau_i(h)$ differ on
all but $o(d_i)$ rows.
\end{enumerate}
A countable residually finite group is sofic by taking regular
representations of finite quotients separating successively
larger finite subsets.

\begin{theorem}\label{sof}
Let $n=2r+1$, $r\ge1$. Suppose that $G$ is an orientable
$\PD_n$-group over every field and is of type $\FP_r(\Z)$.
Then $G$ is an orientable $\PD_n(\Z)$-group in each of the
following cases.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ is sofic and both groups in \eqref{kgroups} have
finite rational rank.
\item A subgroup of finite index in $G$ is locally embeddable
into countable sofic groups satisfying \eqref{modelK}.
\end{enumerate}
\end{theorem}

In particular, by the discussion following Theorem~\ref{rf},
a sofic counterexample in dimension three would violate the
$K$-theoretic Farrell--Jones conjecture for at least one of the
coefficient rings $\Z$ and $\Q$. The proof will use
one sequence of permutations for all primes under consideration.
The difficulty is that these permutations need not define actions
on finite sets. We give the details of the length calculation.

\subsection{Normalized rank and length}

Fix a prime $p$, put $A=\Z_{(p)}$ and fix a nonprincipal
ultrafilter $\omega$ on the positive integers. Write $\lim_\omega$
for the ultralimit of a bounded real sequence. Let $\mu(X)$ be
the least number of generators of a finitely generated $A$-module.
Take the category of sequences $(X_i)$ of such modules with
$\mu(X_i)=O(d_i)$ and componentwise homomorphisms. Those with
$\mu(X_i)/d_i\to0$ along $\omega$ form a Serre subcategory. Indeed
over a principal ideal domain $\mu$ does not increase on passing
to a subquotient and is subadditive on extensions. Denote the
abelian quotient by $\mathcal B_p$ and call the objects of the
subcategory negligible. The quotient functor is exact
\cite[Tag 02MS]{Stacks}. We call an object represented by a
sequence of free modules a lattice.

\begin{lemma}\label{lat}
Every map from a lattice in $\mathcal B_p$ is represented by
componentwise maps, unique up to maps with negligible image.
Kernels and images of maps between lattices are lattices, and
the surjections onto these images split. Transposition gives
duality on lattices.
\end{lemma}

\begin{proof}
A morphism from $X$ to $Y$ in the quotient can be represented
by $X'\to Y/Y'$ with $X/X'$ and $Y'$ negligible. In fact in a
fraction $X\leftarrow Z\to Y$ the left arrow has negligible
kernel and cokernel. Take its image for $X'$ and the image of
its kernel in $Y$ for $Y'$. If $X$ is a lattice, Smith form
exhibits in each $X'_i$ a direct summand of $X_i$ of corank
$\mu(X_i/X'_i)$. Restrict to these summands, lift to $Y_i$
by freeness and extend by zero on the complements. This leaves
the map in the quotient unchanged. Exactness gives the assertion
on uniqueness, and the assertions on kernels, images and
splittings follow componentwise over $A$. For maps between free
modules the number of generators of the image is its rational
rank, which is unchanged by transposition.
\end{proof}

In particular, lattices are projective in $\mathcal B_p$.
Represent an epimorphism by $Y\leftarrow V\to Z$ with the
left arrow invertible in the quotient and the right arrow
having negligible cokernel. Given a componentwise representative
of a map from a lattice $L$ to $Z$, the inverse image in $L$
of the image of $V$ has negligible quotient. Smith form again
gives direct summands of $L_i$ of negligible corank on which
the map lifts to $V_i$. Extend by zero and compose with the
map to $Y$. We use transposition only on lattices.

Define
\[
 R_\omega(X)=\lim_\omega\frac{\operatorname{rank}_A X_i}{d_i}.
\]
For $p^e X=0$ in $\mathcal B_p$ define
\[
 L_p(X)=\lim_\omega
    \frac{\operatorname{length}_A(X_i/p^eX_i)}{d_i}.
\]
Rank zero alone does not suffice for this definition. For example
$X_i=(A/p^iA)^{d_i}$ gives an object of rank zero killed by no
fixed power of $p$.

\begin{lemma}\label{normlen}
Rank is well defined and additive. Length is well defined and
additive on the subcategory of objects killed by a power of $p$.
For any $X$ and any $a\ge0$,
\begin{equation}\label{torsdiff}
 L_p(X/p^aX)-L_p(X[p^a])=aR_\omega(X).
\end{equation}
\end{lemma}

\begin{proof}
An isomorphism in the quotient is represented by a fraction
with negligible kernels and cokernels on both arrows. A subobject
of $X$ is represented by an actual subobject, by taking the
image of the right arrow of a fraction ending in $X$. This proves
the assertions for rank by componentwise additivity.

If $p^eX=0$, the sequence $(p^eX_i)$ is negligible. Thus
$(X_i/p^eX_i)$ represents $X$. Increasing $e$ to $f$ changes
the numerator by at most $f\mu(p^eX_i)$. Between two sequences
annihilated termwise by $p^e$ an isomorphism may be represented
by a fraction through a sequence also killed termwise by $p^e$,
by dividing the middle term by its $p^e$-multiple. The kernels
and cokernels have lengths at most $e$ times their numbers of
generators. Hence the normalized lengths agree. For additivity
represent the middle term of a short exact sequence by a sequence
killed termwise by a fixed power of $p$ and take an actual
subobject as above. The ordinary length formula applies in each
component. Finally \eqref{torsdiff} follows from the elementary
divisors of $X_i$. Each torsion summand makes equal contributions
to the two lengths, and each free summand of rank one contributes
$a$ to their difference.
\end{proof}

On this subcategory $L_p(X)=0$ implies $X=0$. Indeed on
representatives killed termwise by $p^e$, the length of $X_i$
lies between $\mu(X_i)$ and $e\mu(X_i)$.

\subsection{The index of a rational isomorphism}

On lattices tensor the groups of morphisms with $\Q$ to obtain
the category of rational maps. Integral maps inject into these
groups since multiplication by $p$ on a lattice is monic.
For a rational isomorphism $T:X\to Y$ choose $k\ge0$ with
$p^kT$ integral. This integral map is injective with cokernel
killed by a power of $p$, as is seen by clearing denominators in
the inverse. In particular $R_\omega(X)=R_\omega(Y)$. Set
\[
 \operatorname{ind}_p T=L_p(\operatorname{coker}(p^kT))-kR_\omega(Y).
\]
For a composite of two integral injections the cokernel is an
extension of the second cokernel by the first. Applying this
first to multiplication by $p$ and using \eqref{torsdiff}, then
to two arbitrary maps after clearing denominators, shows that
the index is independent of $k$ and additive under composition.
It is additive under direct sums. Integral isomorphisms have
index zero. So do rational block unitriangular matrices, since a
shear is conjugate to an integral shear by scaling one summand
by a power of $p$.

\begin{lemma}\label{coneindex}
Let $D$ be a bounded complex of lattices with a rational
contraction $s$ satisfying $s^2=0$. Then
\[
 \operatorname{ind}_p\big(\partial+s:D_{\rm odd}\to D_{\rm even}\big)
 =\sum_j(-1)^j L_p(H_j(D)).
\]
\end{lemma}

\begin{proof}
Clearing denominators in $s$ shows that one power of $p$ kills
the homology. Write $Z_j$ and $B_j$ for cycles and boundaries.
By Lemma~\ref{lat} we can split $D_j=Z_j\oplus B_{j-1}$ integrally.
The inclusion $I_j:B_j\to Z_j$ has cokernel $H_j(D)$ and is a
rational isomorphism. Indeed the contraction on cycles gives its
rational inverse by lifting them one degree and projecting onto
$B_j$ in the splitting of $D_{j+1}$. In these coordinates the
differential is $I_{j-1}$ on the second summand and zero on the
first. Use $I_j^{-1}$ on the first summand as contraction, zero
on the second. The odd to even map is then, up to permutations,
the direct sum of $I_j$ for even $j$ and $I_j^{-1}$ for odd $j$.
Its index is the asserted sum. Any square-zero contraction gives
a rational splitting by lifting a boundary with $s$. Two such
splittings differ by a shear in each degree. This does not change
the index.
\end{proof}

Given a sofic approximation $\tau=(\tau_i)$, send $g$ to the
endomorphism of the lattice $(A^{d_i})$ given by $(\tau_i(g))$.
The product identities hold in $\mathcal B_p$, since each error
has rank $o(d_i)$. With the row convention this evaluates matrices
over $A\Gamma$ as maps of lattices. For a group ring
matrix $B$ let $B^*$ be its transpose with group elements inverted.
Then $\tau(B^*)=(\tau B)^t$ in the quotient, since
$\tau_i(g^{-1})-\tau_i(g)^t$ has rank $o(d_i)$ by approximate
multiplicativity. Projectives are evaluated by taking the images of their
idempotents. Rational matrices are evaluated by clearing
denominators. A fixed rational matrix thus has the same normalized
rank at every prime, computed by the rational ranks of the same
ordinary matrices after evaluation at $\tau_i$. Write $\tau D$
for an evaluated complex and $\chi_{\tau,p}(D)$ for the alternating
sum of its normalized homology lengths when $D$ is rationally
contractible.

\begin{lemma}\label{sofscale}
Suppose $\Gamma$ is sofic and satisfies \eqref{modelK}. For any
bounded complex $D$ of finitely generated projective $A\Gamma$-
modules contractible over $\Q\Gamma$,
\[
 \chi_{\tau,p}(D)=\chi_1(D),
\]
where the right hand side is the ordinary alternating length
after augmentation. If the two groups in \eqref{modelK} merely
have finite rational rank, the equality holds outside a finite
set of primes for any given family with one such $D_p$ at each
prime under consideration.
\end{lemma}

\begin{proof}
The difference
\[
 T\longmapsto
 \operatorname{ind}_p(\tau T)-v_p(\det_1 T)
\]
defines a homomorphism on $K_1(\Q\Gamma)/\langle\Q^\times,\Gamma\rangle$.
Indeed it is additive under multiplication and stable under
adjoining identity blocks. It vanishes on elementary matrices
by the shear calculation, on group elements by invertibility over
$A$, and on scalars since $R_\omega((A^{d_i}))=1$.
Under \eqref{modelK} it is zero. Stabilize a positive number
$m$ of copies of $D$ to a finite free complex as in
Lemma~\ref{scale}. Apply the homomorphism to $T=\partial+s$ of
Lemma~\ref{uniformchi}. By Lemma~\ref{coneindex} and
\eqref{torsdet} its value is
$m(\chi_{\tau,p}(D)-\chi_1(D))$.

In the finite rank case the independence argument for the
integral Euler classes in Lemma~\ref{uniformchi} gives the same
stabilization for all but finitely many $p$. For each of finitely
many representatives spanning the second group rationally, clear
denominators in the matrix and its inverse. Outside the resulting
finite set the evaluated matrix and its augmentation are integral
isomorphisms. Both terms of the homomorphism are zero on these
representatives, which proves the assertion.
\end{proof}

\subsection{Comparison in the quotient category}

\begin{proof}[Proof of Theorem~\ref{sof}]
In case \textup{(i)} use $\Gamma=G$ and discard the finitely many
additional primes in Lemma~\ref{sofscale} for the family $D_p$ of
Section~\ref{sec:compare}. In case \textup{(ii)} pass to the indicated subgroup
as in Section~6. Take a finite set $F$ of remaining primes in
$\mathcal P$ and the finite data listed before Theorem~\ref{localmodels}.
In case \textup{(i)} keep the data over $G$. In case \textup{(ii)}
transport the finite list of identities to a single countable
sofic group $\Gamma$ satisfying \eqref{modelK}. Fix one sofic
approximation $\tau$ of $\Gamma$ and one ultrafilter for all $u\in F$.

Put $\ell_{\tau,u}=L_u(\ker H_r(\tau f_u))$. This is defined
since the kernel is a quotient of a homology object of
$\tau D_u$, killed by a power of $u$. Put
\[
 \sigma_\tau=\sum_{j=0}^r(-1)^j R_\omega(H_j(\tau C_u)).
\]
This number is independent of $u$, since the ranks of the
differentials and of the idempotents defining the chain objects
are computed from the same rational matrices at every prime.

The map $\tau f_u$ is the identity through degree $r$.
To compare the dual complexes in degree $r$, put $B=B_u$ as in
\eqref{rowrel}. The projection from the ambient free module onto
the projective in degree $r+1$ of $P'_u$ splits. Its evaluated
transpose is therefore monic, so we may compute the cocycle
kernel using $B$. In the common dual lattice in degree $r$
the following inclusions hold in $\mathcal B_u$.
\[
 \begin{aligned}
  \ker((\tau M)^t)&\subseteq\ker((\tau B)^t)
                         &&\text{by \eqref{rowrel}},\\
  \ker((\tau B)^t)&\subseteq\ker((\tau M)^t)
                         &&\text{by the chain map }\tau f_u .
 \end{aligned}
\]
Indeed, the evaluated transpose of $u^{k_u}B=Z_uM$ vanishes
on $\ker((\tau M)^t)$, and multiplication by $u^{k_u}$ is monic
on a lattice. Conversely, precomposition with $\tau f_u$ carries
cocycles on $\tau P'_u$ to cocycles on $\tau C_u$ and is the
identity in degree $r$. Both arguments take place in the quotient
category, where the matrix identities hold. Since the coboundaries
also agree, the dual map induces isomorphisms on cohomology through
degree $r$.

The rank of a homology object is computed by subtracting the
ranks of the adjacent differentials from that of the chain object.
Transposition preserves all three ranks. Hence the equivalence
$\tau J$ identifies the ranks in complementary degrees. By
\eqref{degreef}, in degrees $n-j$ with $0\le j\le r$ the homology
maps are multiplication by $\delta_u$ up to isomorphisms.
Formula~\eqref{torsdiff} and the cone sequence now give
\[
 \chi_{\tau,u}(D_u)=(-1)^{r+1}\ell_{\tau,u}-a_u\sigma_\tau .
\]
The augmentation is unchanged by transport. Lemma~\ref{sofscale}
therefore gives
\begin{equation}\label{sofb}
 \ell_{\tau,u}=a_u b_\tau,\qquad
 b_\tau=(-1)^{r+1}(\sigma_\tau-\sigma_G)\quad (u\in F).
\end{equation}

The row $y_u$ induces a map from the lattice $(A_u^{d_i})$ into
the kernel defining $\ell_{\tau,u}$, since it is a cycle in
$C_u$ and bounds in $P'_u$. Multiplication by $w_u$ modulo $u$
is defined on this kernel since $Mw_u=0$ modulo $u$. Their
composite is the evaluation of $y_u w_u$ modulo $u$. This product
has support $s_u$. On all but $o(d_i)$ rows its $s_u$ permutations
have distinct positions, so those rows are nonzero. Each column
has at most $s_u$ nonzero entries. A basis of columns must cover
all nonzero rows, giving rank at least $(d_i-o(d_i))/s_u$.
Taking normalized lengths gives $\ell_{\tau,u}\ge 1/s_u$.

On the other hand the kernel is a subobject of
$(\operatorname{coker}\tau M)[u^{m_u}]$ for some fixed $m_u$,
by clearing denominators in a rational contraction of the cone.
Let $c_{ij}$ be the nonzero integral Smith factors of the
ordinary matrix obtained by replacing $g$ in $M$ by $\tau_i(g)$.
Exactness of passage to $\mathcal B_u$ gives
\[
 \ell_{\tau,u}\le
 \lim_\omega\frac{1}{d_i}\sum_j\min\{m_u,v_u(c_{ij})\}.
\]
The row norm bound is still $C_0$. Multiplying by $\log u$ and
summing over $F$, the same minor estimate as in
\eqref{twobound} gives $\sum_{u\in F}\ell_{\tau,u}\log u\le a\log C_0$.

If the set of remaining primes is nonempty, fix one $p_0$ and
its data before taking $F=\{p_0,p\}$. By \eqref{sofb} all $a_u$
in this set are positive integers and
\[
 \frac{1}{s_{p_0}a_{p_0}}\le b_\tau\le\frac{a\log C_0}{\log p}.
\]
Only finitely many $p$ are possible. Proposition~\ref{primary}
finishes the proof.
\end{proof}

The $K$-theoretic assumptions are used in Lemma~\ref{sofscale}.
Soficity alone suffices for the prime power estimate.

\begin{proposition}\label{sofsmith}
Under the standing hypotheses of Section~\ref{sec:two},
inequality~\eqref{budget} holds if $G$ is sofic.
\end{proposition}

\begin{proof}
Fix $(y,v)$ in \eqref{depth} and put $U=(A^{d_i})$. Since
$y$ is in the rational row span of $M$, its image in
$\operatorname{coker}\tau M$ lies in
$X=(\operatorname{coker}\tau M)[p^h]$ for some $h$.
The column $v$ induces $g:X\to U/p^kU$. Identify $U/pU$
with $p^{k-1}(U/p^kU)$ by multiplication by $p^{k-1}$.
Since $p^{k-1}g(x)=g(p^{k-1}x)$, the composite modulo $p$
factors through $p^{k-1}X/p^kX$. Thus
\[
 \lim_\omega\frac{\operatorname{rank}_{\F}\tau_i(yv\bmod p)}{d_i}
 \le L_p(p^{k-1}X/p^kX)
 \le\lim_\omega\frac{\#\{j:p^k\mid c_{ij}\}}{d_i}.
\]
In the Smith form a nonzero factor contributes only if its
valuation and $h$ are both at least $k$. For a minimizing pair
the left side is at least $1/s_{p,k}$ by the column count in
the proof of Theorem~\ref{sof}. Sum over the levels at finitely
many primes and apply the minor bound of Proposition~\ref{smith}.
\end{proof}

\subsection{A spectral bound and amenable groups}
Retain the notation of \eqref{depth} and \eqref{budget}. For
spectral convergence and the determinant bound for sofic groups,
see \cite[Lemma~2.3 and Corollary~2.5]{Hay}. We retain the
multiplicities of the nonzero Smith factors.
Let $\nu$ be the spectral measure of $(MM^*)^{1/2}$ in the
regular representation, with the unnormalized matrix trace.
Thus $\nu$ has mass $a$ and its $2j$th moment is the coefficient
of $1$ in the matrix trace of $(MM^*)^j$.

\begin{proposition}\label{spc:bound}
Suppose that $G$ is sofic and satisfies the hypotheses of
Theorem~\ref{odd}. Fix an approximation $\tau$ and a nonprincipal
ultrafilter $\omega$. Put
\[
 \beta_{p,k}=\sup_{(y,v)}
    \lim_\omega \frac{\operatorname{rank}_{\F}
      \tau_i(yv\bmod p)}{d_i},
\]
where the supremum ranges over all pairs in \eqref{depth} at
$p,k$. Then
\[
 \begin{aligned}
 \sum_{p\in\mathcal P}\log p\sum_{k=1}^{e_p}\beta_{p,k}
    &\le \sum_{p\in\mathcal P}\ell_{\tau,p}\log p\\
    &\le\min\left\{\nu((0,\infty))\log C_0,\,
                \int_{(0,\infty)}\log x\,d\nu(x)\right\}.
 \end{aligned}
\]
Here $\beta_{p,k}\ge 1/s_{p,k}$. If $\mathcal P$ is infinite,
$\beta_{p,1}\log p\to0$ along $\mathcal P$.
\end{proposition}

\begin{proof}
Write $M_i=\tau_i M$ and let $\nu_i$ count the eigenvalues
of $(M_iM_i^{\mathsf t})^{1/2}$ with multiplicity, divided by
$d_i$. All measures are supported on a common interval $[0,C]$,
since the sum of the absolute values of the coefficients of
$M$ bounds all the operator norms. For fixed $j$ expand
the trace of $(M_iM_i^{\mathsf t})^j$ in words. Each word has
trace divided by $d_i$ tending to $1$ or $0$ according as its
product in $G$ is trivial or not. Indeed transposition agrees
with evaluation of the inverse outside $o(d_i)$ rows.
Thus the even moments converge. Polynomials in $x^2$ are
dense in the continuous functions on $[0,C]$, so
$\nu_i$ converges weakly to $\nu$.

Let $t_i$ be the rational rank of $M_i$ and $P_i$ the product
of its nonzero Smith factors, taken positive. This is the gcd
of the minors of order $t_i$. By Cauchy--Binet the sum of
their squares is the square of the product of the positive
singular values. Taking empty products to be $1$ gives
\[
       0\le d_i^{-1}\log P_i
          \le \int_{(0,C]}\log x\,d\nu_i(x).
\]
For $0<\epsilon\le1$ take $f_\epsilon(x)=\log x$ for
$x\ge\epsilon$ and $f_\epsilon(x)=(x/\epsilon)\log\epsilon$
for $0\le x\le\epsilon$. These continuous functions majorize
the logarithm on $(0,C]$ and vanish at zero. They decrease
as $\epsilon\downarrow0$ since $(\log\epsilon)/\epsilon$
is increasing on $(0,1]$. Weak convergence followed by
monotone convergence applied to $f_1-f_\epsilon$ gives
\[
  \limsup_i d_i^{-1}\log P_i
  \le \lim_{\epsilon\downarrow0}\int f_\epsilon\,d\nu
  = \int_{(0,C]}\log x\,d\nu(x).
\]
We also need convergence of the mass at zero. Enlarge $C$
to be at least one. The same product estimate gives
\[
  \nu_i((0,\epsilon])\,|\log\epsilon|
       \le a\log C \qquad(0<\epsilon<1).
\]
Approximate the indicator of zero by $\max(1-x/\epsilon,0)$.
The error in its integral against $\nu_i$ is uniformly at
most $a\log C/|\log\epsilon|$. Weak convergence followed by
$\epsilon\downarrow0$ gives $\nu_i(\{0\})\to\nu(\{0\})$.
Thus $t_i/d_i\to\nu((0,\infty))$. Clearing denominators
shows that the normalized rational ranks for every fixed
matrix over $\Q G$ have limits independent of the sofic
approximation and ultrafilter.

For each $p\in\mathcal P$ put $X=\ker H_r(\tau f_p)$ and
$U=(A^{d_i})$ in $\mathcal B_p$. Each pair $(y,v)$ in
\eqref{depth} gives maps
\[
        U\xrightarrow{y}X\xrightarrow{v}U/p^kU .
\]
Indeed $y$ is a cycle in $C_p$ and bounds in $P'_p$, and
$v$ annihilates the boundaries of $C_p$ modulo $p^k$.
Multiplication by $p^{k-1}$ identifies $U/pU$ with
$p^{k-1}(U/p^kU)$. Under this identification the composite
modulo $p$ factors through $p^{k-1}X/p^kX$, as in
Proposition~\ref{sofsmith}. Its normalized rank is at most
$L_p(p^{k-1}X/p^kX)$. Taking the supremum at each level and
summing gives at most $L_p(X)=\ell_{\tau,p}$ by additivity.
A minimizing pair gives $\beta_{p,k}\ge 1/s_{p,k}$ by the
column count in the proof of Theorem~\ref{sof}.

The Smith bound for $\ell_{\tau,p}$ following \eqref{sofb}
uses no $K$-theoretic assumption. Multiplying it by $\log p$
and summing over any finite set of primes bounds the sum by
$\lim_\omega d_i^{-1}\log P_i$. Also $P_i\le C_0^{t_i}$ by
Hadamard's inequality. Taking the supremum of the finite
subsums and using both bounds proves the assertion.
\end{proof}

For general integral matrices neither numerical bound dominates
the other.
For the column $(1,1)^{\mathsf t}$ the row bound is zero and
the integral is $\tfrac12\log 2$. For the matrix
$\left(\begin{smallmatrix}1&m\\0&1\end{smallmatrix}\right)$
the integral is zero and the row bound grows with $m$.

For comparison, Degrijse \cite[Theorem~A]{Deg} proves that
an amenable group of integral cohomological dimension $d$ is
of type $\FP(\Z)$ if it is of type $\FP_{d-1}(\Z)$ and
$\Z G$ is a domain.

\begin{proposition}\label{spc:amenable}
Under the hypotheses of Theorem~\ref{odd}, suppose $G$ is
amenable and $\F G$ has no zero divisors for almost all $p$.
Then $G$ is an orientable $\PD_n(\Z)$-group.
For amenable $G$ it suffices that for each sufficiently large
$p\in\mathcal P$ some pair in \eqref{depth} at $k=1$ gives
$w=yv\bmod p$ with right multiplication by $w$ injective on $\F G$.
\end{proposition}

\begin{proof}
Take a right F\o lner sequence $F_i$ in $G$. On each $F_i$
complete every partial right translation $x\mapsto xg$ to a
permutation, acting on rows. These permutations give a sofic
approximation, since for fixed $g,h$ all but $o(|F_i|)$
points $x\in F_i$ have both $xg$ and $xgh$ in $F_i$, and
distinct translations disagree wherever both are defined.

Fix such a $w$. For $x\in F_i$ with $x\operatorname{supp}(w)
\subseteq F_i$, row $x$ of $\tau_i w$ equals $xw$.
These $|F_i|-o(|F_i|)$ rows are independent by injectivity.
Hence $\beta_{p,1}=1$ for all sufficiently large $p\in\mathcal P$.
Propositions~\ref{spc:bound} and~\ref{primary} give finiteness
of $\mathcal P$ and integral duality. On the subset $\mathcal P'$
where $\F G$ is a domain the same argument at all levels gives
\[
 \sum_{p\in\mathcal P'} e_p\log p
 \le\min\left\{\nu((0,\infty))\log C_0,\,
                  \int_{(0,\infty)}\log x\,d\nu(x)\right\}.
\]
\end{proof}

\begin{proposition}\label{primesep}
Suppose that $G$ is sofic and satisfies the hypotheses of
Theorem~\ref{odd}. For all but finitely many $p\in\mathcal P$
and every sofic approximation and ultrafilter,
\[
 \big|\chi_{\tau,p}(D_p)-\chi_1(D_p)\big|
 \ \ge\ \ell_{\tau,p}\ \ge\
 \sum_{k=1}^{e_p}\beta_{p,k}\ \ge\
 \sum_{k=1}^{e_p}\frac1{s_{p,k}} .
\]
In particular the exceptional set is independent of the
approximation, which may be chosen separately at each prime.
\end{proposition}

\begin{proof}
By the rank calculation in the proof of
Proposition~\ref{spc:bound}, $\sigma_\tau$ for $G$ is independent
of both the approximation and the ultrafilter. Apply it to the
differentials and the idempotents of the rational complex.
Put $b=(-1)^{r+1}(\sigma_\tau-\sigma_G)$. Before using any
$K$-theoretic assumption, the cone calculation preceding
\eqref{sofb} and the Smith bound following it give
\[
 \chi_{\tau,p}(D_p)-\chi_1(D_p)
    =(-1)^{r+1}(\ell_{\tau,p}-a_pb),\qquad
 0\le\ell_{\tau,p}\le\frac{a\log C_0}{\log p}.
\]
Here $\chi_1(D_p)=-a_p\sigma_G$ by the choice of $\mathcal P$.
If $b\le0$ or $a_p=0$ the first inequality follows at once.
Otherwise $a_p\ge1$, and the upper bound is less than $b/2$
for all sufficiently large $p$. Then
$a_pb-\ell_{\tau,p}\ge b-\ell_{\tau,p}>\ell_{\tau,p}$.
The remaining inequalities were proved in
Proposition~\ref{spc:bound}.
\end{proof}

\section{Reduction modulo a prime and the layers of the obstruction}\label{sec:layers}

We compare lengths by taking traces on the layers of $W_p$.
This argument uses neither rank assumption in
\eqref{kgroups}. Recall that a ring is left coherent if the
kernel of every map between finite free left modules is finitely
generated. A module is called perfect if it admits a finite
resolution by finitely generated projective modules.

\begin{theorem}\label{coherent}
Let $G$ be a residually finite orientable $\PD_3$-group over
every field. If $\F G$ is left coherent for almost all primes
$p$, then $G$ is an orientable $\PD_3(\Z)$-group.
\end{theorem}

Recall the modules $T_i(p),N_i(p)$ and $S_j(p)$ of
Section~\ref{sec:reduced}. For a prime $p$ consider the condition
\begin{equation}\label{nocong}
 g\in G,\quad g\text{ conjugate to }g^{p^a}\text{ for some }a\ge1
                         \quad\Longrightarrow\quad g=1 .
\end{equation}
In dimension three this condition follows from the field
hypotheses by Lemma~\ref{properpower} below.

\begin{theorem}\label{layers}
Suppose that $G$ is residually finite and satisfies the hypotheses
of Theorem~\ref{odd}. Fix $L$ as in Proposition~\ref{primary}.
For all but finitely many primes $p$ satisfying \eqref{nocong}
with $W_p\ne0$, the following statements hold over $B=\F G$.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item At least one $N_i(p)$ is not perfect. In particular the
condition
\begin{equation}\label{finiteT}
 T_i(p)\text{ is of type }\FP_{n-2}(B)
                 \quad\text{for all }0\le i<e_p-1
\end{equation}
fails.
\item There are $1\le j<k\le e_p$ and $-1\le t\le n-3$
such that $S_j(p)$ has type $\FP_t$ but not $\FP_{t+1}$,
and $S_k(p)$ has type $\FP_{t+1}$ but not $\FP_{t+2}$.
Here $\FP_{-1}$ imposes no condition. Both modules have
countably infinite dimension over $\F$. If $W_p[p]$ has
type $\FP_{n-2}$, a third index $i<j$ can be chosen with
$S_i(p)$ of type $\FP_{t+1}$ but not $\FP_{t+2}$.
\end{enumerate}
\end{theorem}

For $n=3$, \eqref{finiteT} asks only for finite presentations.
Part \textup{(ii)} implies that two different orders of cyclic
summands must each occur infinitely often in the bounded abelian
$p$-group $W_p$. Indeed on a cyclic group of order $p^l$ the
quotient $S_j$ has dimension one for $j=l$ and zero otherwise.
Use the decomposition of a bounded abelian group into cyclic
groups. The two orders may depend on $p$.

In dimension three there are just two possibilities for the
pair in \textup{(ii)}. Either $S_j$ is not finitely generated
and $S_k$ is finitely generated but not finitely presented,
or $S_j$ is finitely generated but not finitely presented
and $S_k$ is finitely presented but not of type $\FP_2$.

\subsection{Perfect modules modulo a prime}

We work first in every odd dimension under the hypotheses
of Theorem~\ref{odd}. Recall from Section~\ref{sec:compare}
that $A=\Z_{(p)}$, $\Lambda=AG$ and $p\nmid N$.
Lemma~\ref{onlyW} gives a finite projective resolution of
$W_p$ over $\Lambda$. We now examine reduction modulo $p$.

\begin{lemma}\label{passlayer}
Put $B=\F G$. Suppose that $X$ is a perfect $\Lambda$-module
annihilated by a power of $p$.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item If $pX=0$, then $X$ is perfect over $B$.
\item If $X[p]$ is of type $\FP_{n-2}(B)$, then
$X/pX$ is perfect over $B$ and $pX$ is perfect over $\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
The global dimension of $B$ is at most $n$. Indeed, tensor a
length $n$ projective resolution of $\F$ over $B$ with any
$B$-module $V$ over $\F$, using the diagonal action. The terms
remain projective, since $g\otimes v\mapsto g\otimes g^{-1}v$
identifies the diagonal action on $B\otimes_{\F} V$ with the
action on the first factor.

Reduce a finite projective resolution of $X$ modulo $p$ to get
a perfect complex $E$ over $B$. Its only possible homology groups
are $H_0(E)=X/pX$ and $H_1(E)=X[p]$, by the two-term resolution
of $B$ over $\Lambda$. Truncation gives a triangle
\begin{equation}\label{layertri}
 X[p][1]\longrightarrow E\longrightarrow X/pX
           \xrightarrow{\alpha} X[p][2].
\end{equation}
If $pX=0$, the cone of $\alpha:X\to X[2]$ is perfect. The same
holds for the composite $\alpha^j:X\to X[2j]$ of its successive
shifts, by the triangle for the cones of a composite. This
composite is zero for $2j>n$, since $\Ext_B^{2j}(X,X)=0$.
Its cone is then isomorphic to $X[2j]\oplus X[1]$. Perfect
complexes are closed under direct summands as in
Lemma~\ref{uniformchi}, proving \textup{(i)}.

For \textup{(ii)}, choose a projective resolution $Q_*$ of $X[p]$
finite through degree $n-2$. Represent the first map in
\eqref{layertri} by $Q_*[1]\to E$. This is possible since the
shifted resolution is bounded below and projective. Its cone
resolves $X/pX$ and has term $E_j\oplus Q_{j-2}$ in degree $j$,
where negative subscripts give zero. Its terms through degree
$n$ are finitely generated. The $n$th syzygy is projective by
the dimension bound and finitely generated as the image of the
term in degree $n$. Thus $X/pX$ is perfect over $B$.
Every finite projective $B$-module is perfect over $\Lambda$,
being a direct summand of a finite sum of copies of $B$. Thus
$X/pX$ is perfect over $\Lambda$ and so is the kernel of
$X\to X/pX$.
\end{proof}

In dimension three part \textup{(ii)} uses finite presentation.
If $X[p]$ is only finitely generated we can take $Q_0$ finite,
but the argument gives no bound on $Q_1$, which occurs in
degree three. Whether finite generation suffices for the
specific modules in Theorem~\ref{layers} is unclear.

It follows by applying the lemma successively to $X=p^iW_p$
that \eqref{finiteT} makes every $N_i(p)$
perfect over $B$. At $i=e_p-1$ use part \textup{(i)}.
If $B$ is left coherent, the same conclusion holds in every
odd dimension. At each step $X/pX$ is finitely presented over
$B$, by right exactness of tensoring a finite presentation of
$X$ with $B$ over $\Lambda$. Coherence gives a
resolution with finitely generated free terms, and the dimension
bound gives a finite projective resolution. Once more $pX$ is
perfect over $\Lambda$.

We next relate these finiteness conditions to the images in
\eqref{bockgroups}. We use the usual rules for type $\FP_t$
in a short exact sequence $0\to A'\to A\to A''\to0$.
An extension of two modules of type $\FP_t$ is of type $\FP_t$.
If $A$ is of type $\FP_t$, then $A''$ is of type $\FP_t$
when $A'$ is of type $\FP_{t-1}$, and $A'$ is of type $\FP_t$
when $A''$ is of type $\FP_{t+1}$. These follow from the
horseshoe lemma and the mapping cones of lifts between
projective resolutions. In the last case split off the
surjection in degree zero of the cone before shifting.

For a $B$-module $V$ put
\[
  f(V)=\sup\{t\ge-1:V\text{ is of type }\FP_t(B)\},
\]
where $\FP_{-1}$ imposes no condition. Thus $f(V)=-1$ means
that $V$ is not finitely generated. Since $B$ has global
dimension at most $n$, $f(V)=\infty$ precisely when $V$ is
perfect. In the following lemma suppress $p$ in the subscripts.

\begin{lemma}\label{twolayers}
Let $p\nmid N$ and suppose some $N_i$ is not perfect.
Put $t=\min_{1\le j\le e_p} f(S_j)$. Then
\[
 -1\le t\le n-3,\qquad f(N_0)\ge t+2,\qquad
                   f(N_i)\ge t+1\quad(i\ge0).
\]
Whenever $f(S_j)=t$ one has $f(N_j)=t+1$ and
$f(T_{j-1})=t$. For the last such $j$ there is $k>j$ with
$f(S_k)=t+1$. If $f(T_0)\ge t+1$, there is also an $i<j$
with $f(S_i)=t+1$.
\end{lemma}

\begin{proof}
The descending filtration of $T_0$ has factors $S_j$.
If all were of type $\FP_{n-2}$, condition~\eqref{finiteT}
would hold and all $N_i$ would be perfect. Thus $t\le n-3$.
For $t\ge0$ the module $T_0$ is of type $\FP_t$, so the cone
in the proof of Lemma~\ref{passlayer} for $X=W_p$ has finite
terms through degree $t+2$. For $t=-1$ use finite presentation
of $N_0$ by reduction. This proves the bound for $f(N_0)$.
Multiplication by $p$ gives exact sequences
\[
             0\longrightarrow S_i\longrightarrow N_{i-1}
                           \longrightarrow N_i\longrightarrow0
                    \qquad(1\le i\le e_p).
\]
Indeed an element $x\in p^{i-1}W_p$ with $px\in p^{i+1}W_p$
differs from an element of $p^iW_p$ by one killed by $p$.
The quotient rule gives $f(N_i)\ge t+1$ by induction.

If $f(S_j)=t$, the kernel rule precludes $N_j$ of type
$\FP_{t+2}$. Also $T_{j-1}/T_j=S_j$ and $f(T_j)\ge t$, so
$f(T_{j-1})=t$. Choose the last minimizing $j$. Since
$N_{e_p}=0$, the filtration of $N_j$ has factors $S_k$ with
$k>j$. All have type $\FP_{t+1}$, and at least one fails
$\FP_{t+2}$. Finally, if $f(T_0)\ge t+1$, take the first
$i$ with $f(T_i)=t$. Then $i<j$. The quotient
$S_i=T_{i-1}/T_i$ is of type $\FP_{t+1}$, but cannot be of
type $\FP_{t+2}$ by the kernel rule.
\end{proof}

\subsection{Conjugacy to a power in dimension three}

We prove the group-theoretic fact needed for the trace calculation.
Compare the obstruction for actions of Baumslag--Solitar groups
on coarse duality spaces in \cite[\S9]{KK}. We give the argument
with rational coefficients.

\begin{lemma}\label{properpower}
If a finite-index subgroup of $G$ is an orientable
$\PD_3(\Q)$-group, then no infinite-order element $a\in G$ is
conjugate to $a^q$ for an integer $q>1$.
\end{lemma}

\begin{proof}
First suppose that $G$ itself is an orientable $\PD_3(\Q)$-group.
Suppose that $tat^{-1}=a^q$ and put $H=\langle a,t\rangle$.
The union $U=\bigcup_{j\ge0}t^{-j}\langle a\rangle t^j$ is
isomorphic to $\Z[1/q]$. Conjugation by $t$ acts on $U$ as
multiplication by $q$. Since no nonzero power of $t$ centralizes
$U$, we have
\[
 H=U\rtimes\langle t\rangle
   =\langle a,t\mid tat^{-1}=a^q\rangle .
\]
Indeed the same union in the presented group is abelian and
normal, and maps injectively to $U$ on each cyclic subgroup.
Write $k=\Q$. The presentation complex is the mapping torus of
the degree $q$ map of a circle. Its infinite cyclic cover is a
telescope in which each finite interval of mapping cylinders
retracts to a circle. Every sphere of dimension at least two
in the cover lies in such a finite interval and is null-homotopic.
Thus its universal cover is contractible and the cellular
resolution $B_*$ over $kH$ has length two with one generator
in degree two.

Put $D=H^2(H;kH)$, a right $kH$-module. The boundary of the
two-cell, read along $tat^{-1}a^{-q}$, gives
\[
 D=kH\big/\big((t-1-a-\cdots-a^{q-1})kH+(1-a^q)kH\big).
\]
If $d$ is the image of $1$, then $da^q=d$. Each $dh$ is fixed
by a nonzero power of $a$, since $h^{-1}a^qh$ is a nontrivial
element of $U$ and some positive power belongs to $\langle a\rangle$.
Thus every element of $D$ is periodic under $a$. On taking
$U$-coinvariants we obtain
\begin{equation}\label{BScoin}
 D_U=k[t,t^{-1}]/(t-q).
\end{equation}

We next realize $D$ as the augmentation submodule of a permutation
module. We include the details because taking the full algebraic
dual twice would not justify this assertion. Give $E=k^G$ the
commuting left actions
\[
 (g f)(z)=f(zg),\qquad (h\star f)(z)=f(h^{-1}z)
 \quad(g\in G,\ h\in H).
\]
Let $E_H$ consist of functions supported in a finite union of
cosets $Hx$. Give $Y=k^H$ the analogous actions. A superscript
$\mathrm{op}$ changes the first action into a right action by
inversion. Extension by zero gives an isomorphism
\[
 Y^{\mathrm{op}}\otimes_{kH} kG\longrightarrow E_H^{\mathrm{op}},
 \qquad f\otimes g\longmapsto \widetilde f\cdot g .
\]
The pairing of $f\in Y$ with $b=\sum b_xx\in kH$ given by
$\sum b_x f(x^{-1})$ identifies $Y^{\mathrm{op}}\otimes_{kH}B_*$
with the $k$-dual of $\Hom_{kH}(B_*,kH)$. The second action
corresponds to $(h\varphi)(v)=\varphi(vh)$ on the dual.
Consequently Shapiro's lemma and duality give $H$-isomorphisms
\begin{equation}\label{enddual}
 D^*=\Hom_k(D,k)\cong H_2(H;Y^{\mathrm{op}})
 \cong H_2(G;E_H^{\mathrm{op}})\cong H^1(G;E_H).
\end{equation}

Choose a finite generating set $X$ of $G$. We claim that there
is a single radius $R$ such that all classes in \eqref{enddual}
have representative cocycles $c_\varphi$, linear in $\varphi$,
with $c_\varphi(x)$ supported in the $R$-neighbourhood of $H$
for each $x\in X$. In addition $c_\varphi(x)(z)$, for fixed $x,z$,
is evaluation of $\varphi$ at an element of $D$.
Indeed take a finite projective $kG$-resolution $P_*$ with
$P_0=kG$ and $P_1$ free on $X$, with boundaries $x-1$.
Choose a comparison $B_*\to P_*|_H$ and a chain equivalence
$P_*\to P_*^\vee$. To compute \eqref{enddual} start with
the cycle in $Y^{\mathrm{op}}\otimes_{kH}B_2$ corresponding to
$\varphi$. Its one coordinate is the function
$h\mapsto\varphi(dh^{-1})$. Apply the comparison, extend the
coefficients by zero as above and apply the duality map.
After embedding the finite projectives as summands of finite free
modules, both maps are given by fixed finite matrices.
Hence the resulting functions are finite
linear combinations of fixed right translates of the extended
function. This proves both assertions.

In the Cayley graph with edges $z$ to $zx$, let $S$ be the set
of components of the complement of the $R$-neighbourhood of $H$
on which the distance from $H$ is unbounded. All remaining
components lie in a single larger neighbourhood. Indeed every
component meets the $(R+1)$-neighbourhood, which has finitely
many $H$-orbits. Since $E$ is coinduced, $H^1(G;E)=0$.
Thus $c_\varphi(x)(z)=f_\varphi(zx)-f_\varphi(z)$ for a function
$f_\varphi$ unique up to a constant. This function is constant
on each complementary component.

Conversely a function on $S$ extends to a function on $G$ constant
on the indicated components and zero elsewhere. Its differences
along the generators are supported in the $(R+1)$-neighbourhood.
This construction induces an $H$-isomorphism
$k^S/k\to H^1(G;E_H)$. It is onto by the preceding paragraph and
the uniform bound for the other components. Its kernel before
dividing by $k$ consists of the constants, since a function in
$E_H$ vanishes sufficiently far from $H$.

Regard $k[S]$ as a right $kH$-module by $s\cdot h=h^{-1}s$.
For $s,s'\in S$ the difference of the two values of $f_\varphi$
is computed along a fixed finite path joining points of $s,s'$.
By the second assertion of the claim it equals $\varphi(v)$
for some $v\in D$. Thus the isomorphism $D^*\to k^S/k$ is
the dual of a map $\ker(k[S]\to k)\to D$ sending $s-s'$ to
$v$. These assignments are well defined and equivariant since
the functionals on $D$ separate points. The map is an isomorphism
since its dual is.

By \eqref{BScoin} the set $S$ has at least two points. Periodicity
of $s-s'$ for $s\ne s'$ implies that each point is periodic
under $a$, and therefore under every element of $U$ by conjugacy.
If a class in $k^S/k$ is fixed by $U$, each $u\in U$ changes a
representative by a constant. Summing on a finite $u$-orbit shows
that this constant is zero. Hence
\[
 (D_U)^*\cong (k^S/k)^U=k^{S/U}/k.
\]
By \eqref{BScoin} this space has dimension one and $t$ acts by
$q$. But $S/U$ must then have two points, on which $t$ acts by
a permutation. On the quotient by constants it acts by $1$ or
$-1$, a contradiction.

The same conclusion holds if $G$ has a finite-index subgroup which
is an orientable $\PD_3(\Q)$-group. Indeed, let $C$ be the core of
such a subgroup. It is again an orientable $\PD_3(\Q)$-group.
Choose positive integers $m,r$ such that $a^m,t^r\in C$. Then
\[
 t^r a^m t^{-r}=a^{m q^r}=(a^m)^{q^r},
\]
which contradicts the first part because $a^m$ has infinite order.
\end{proof}

\subsection{A trace calculation}

For a finite quotient $Q$ of $G$ and a finitely generated
projective $\F G$-module $V$ put
\[
 d_Q(V)=\dim_{\F}\big(\F[Q]\otimes_{\F G}V\big).
\]
Write $d_1$ for the dimension at the trivial quotient. We use a
fixed-prime version of the cyclic word argument for the
Hattori--Stallings trace. For the power conjugacy restriction
over $\Z G$ compare \cite[Theorem~A]{BH}.

\begin{lemma}\label{modtrace}
Suppose that no $g\ne1$ in $G$ is conjugate to $g^{p^j}$ for any
$j\ge1$. Then $d_Q(V)=|Q|d_1(V)$ for every $V$ as above and every
finite quotient $Q$ of $G$.
\end{lemma}

\begin{proof}
Take an idempotent representing $V$. Fix $b\ge1$ and a lift
to an idempotent $E$ over $(\Z/p^b)G$. We keep both $b$ and $E$
fixed while varying $l$ in $E^{p^l}$. For example, starting
with any lift $X$, replace $X$ by $3X^2-2X^3$ repeatedly. Each
step squares the ideal containing the error $X^2-X$.

Take the matrix trace of $E$ and collect coefficients on each
conjugacy class of $G$. Denote this finite sum of classes by
$\xi$. Since $E=E^{p^l}$, we can also compute $\xi$ by expanding
the trace of the power. A term is a closed sequence of matrix
indices with one group element from the support of each selected
entry. Rotation leaves the product of the coefficients and the
conjugacy class of the group product unchanged. An orbit of size
at least $p^b$ contributes zero modulo $p^b$. Every other orbit
has size $p^c$ with $0\le c<b$ and consists of words of period
$p^c$. Hence for every $l\ge b$ the support of $\xi$ is contained in
\[
 \bigcup_{0\le c<b}\{[w^{p^{l-c}}]:w\in S_c\},
\]
where $S_c$ is the finite set of products of $p^c$ elements of
the supports of $E$. These sets are independent of $l$. If a
nonidentity class persisted, some fixed $w,c$ would give this
class for two different values of $l$. An element of that class
would be conjugate to a proper $p$-power of itself. Thus $\xi$ is
supported at $1$.

The trace in the regular representation of $Q$ is therefore
$|Q|$ times the trace after augmentation, modulo $p^b$.
Indeed a group element acts with trace zero unless it maps to
$1$, and its entire conjugacy class has the same image up to
conjugacy. The image and kernel of an idempotent over the local
ring $\Z/p^b$ are free. Its trace equals its image rank modulo
$p^b$, and this rank is the dimension after reduction modulo $p$.
Thus $d_Q(V)\equiv |Q|d_1(V)\pmod {p^b}$ for all $b$, proving
the equality of integers.
\end{proof}

The equality in Lemma~\ref{modtrace} uses the regular action of
an actual finite quotient. It gives no such equality for an
arbitrary sofic approximation. We now state the comparison
needed for those approximations separately.

\subsection{A comparison using only the layers}

For a sofic approximation $\tau$ of $G$ let $d_\tau(V)$ be the
normalized rank of the idempotent of $V$ after evaluation modulo
$p$ in Section~\ref{sec:sof}. Explicitly it is the ultralimit of the ordinary
ranks over $\F$ divided by $d_i$. The image in the quotient
category is a direct summand of a sum of copies of
$(A^{d_i}/pA^{d_i})$, so its normalized length is $d_\tau(V)$.
This also shows independence of the idempotent representing $V$.

\begin{proposition}\label{ranklayers}
Under the hypotheses of Theorem~\ref{odd}, suppose $p\nmid N$
and every $N_i(p)$ is perfect over $\F G$. Let $V_{ij}$ be the
terms in degree $j$ of finite projective resolutions of $N_i(p)$
by finitely generated modules. Then
\begin{equation}\label{layerformula}
 \chi_{\nu,p}(D_p)=(-1)^{r+1}
  \sum_{i=0}^{e_p-1}\sum_j(-1)^j d_\nu(V_{ij})
 \qquad(\nu=Q,1,\tau).
\end{equation}
Here $Q$ denotes any finite quotient and $\tau$ any sofic
approximation when one exists. For $W_p=0$ the sum is empty.
\end{proposition}

\begin{proof}
A perfect complex over $\Lambda$ which is contractible over
$\Q G$ has a representative by bounded finite projectives.
Evaluation preserves chain homotopies and mapping cones. Its
alternating length is therefore well defined and additive on
triangles of such complexes by the homology sequence and, for
$\tau$, Lemma~\ref{normlen}. A rational contraction gives the
required bound on the exponents.

For the module $\F G$ in degree zero, evaluate the resolution
$\Lambda\xrightarrow{p}\Lambda$ in degrees one and zero.
Multiplication by $p$ is injective on each evaluated lattice.
The only homology is the reduction modulo $p$ in degree zero.
For a finite projective $\F G$-module $V$, apply the idempotent
defining it to a finite sum of these resolutions in the derived
category. A matrix lift of the idempotent acts in both degrees
and induces the given idempotent on homology. Its square differs
from itself by a null-homotopic map, since the difference is
divisible by $p$. The evaluated homology for the summand is
therefore concentrated in degree zero with length $d_\nu(V)$.

Apply additivity first to the resolutions of the $N_i(p)$ and
then to the exact sequences
\[
 0\longrightarrow p^{i+1}W_p\longrightarrow p^i W_p
       \longrightarrow N_i(p)\longrightarrow0.
\]
All terms are perfect over $\Lambda$ by descending induction on
$i$. The shift in Lemma~\ref{onlyW} gives the sign in
\eqref{layerformula}.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{layers} and~\ref{coherent}]
Suppose that infinitely many primes satisfy \eqref{nocong},
have $W_p\ne0$ and have all $N_i(p)$ perfect. Omit the
finitely many exceptions specified in Section~\ref{sec:two},
in particular those with $\ell_{G,p}\ne0$.
Lemmas~\ref{modtrace} and~\ref{length} and
Proposition~\ref{ranklayers} give, for every normal subgroup
$H$ of finite index,
\[
 \chi_{H,p}=[G:H]\chi_{G,p},\qquad
 (-1)^{r+1}\ell_{H,p}
       =a_p\big(\sigma_H-[G:H]\sigma_G\big).
\]
At each remaining prime some $H$ has $\ell_{H,p}>0$, so $a_p>0$.
For any fixed $H$ the length is zero for almost all primes.
Thus $\sigma_H=[G:H]\sigma_G$ for every $H$, contradicting
the positive lengths. Lemma~\ref{passlayer} and its application
above now give part \textup{(i)}.

Apply Lemma~\ref{twolayers} with its last minimizing $j$.
It supplies $k$ and, if $W_p[p]$ has type $\FP_{n-2}$,
also $i$, since $t+1\le n-2$. A finite-dimensional $B$-module
is perfect by the diagonal tensor argument of
Lemma~\ref{passlayer}, since tensoring over $\F$ with a
finite-dimensional space preserves finite generation there.
The indicated modules are therefore infinite dimensional.
They are countable since $W_p$ is countable. This proves
part \textup{(ii)}.

If \eqref{nocong} holds at almost all primes and $\F G$ is left
coherent at almost all primes, the argument after
Lemma~\ref{passlayer} gives perfect $N_i(p)$ there. Thus only
finitely many $W_p$ are nonzero and Proposition~\ref{primary}
together with Theorem~\ref{odd}\textup{(ii)} gives integral
duality. In dimension three $G$ is torsion-free by the field
hypotheses, and Lemma~\ref{properpower} gives \eqref{nocong}
at every prime. This proves Theorem~\ref{coherent}.
\end{proof}

\subsection{Bockstein maps on a set of primes}

For a set $\Pi$ of primes let $U_{k,\Pi}$ denote the reduced
product of $(\Z/p^k\Z)G$ over $\Pi$, with the convention that
a finite set gives zero. Let $\beta_\Pi$ be the connecting
map in degree $r$ for the sequence
$0\to U_{1,\Pi}\to U_{2,\Pi}\to U_{1,\Pi}\to0$.
Its maps are multiplication by $p$ and reduction at $p$.
Write $d_{b,\Pi}$ for the corresponding restriction of $d_b$
in \eqref{bockgroups}.

\begin{proposition}\label{bockcriterion}
Assume the hypotheses of Theorem~\ref{odd}. Let $A$ be a
nonzero commutative ring, $\Pi=\Pi(A)$ and
$E=\{p\in\Pi:W_p\ne0\}$. Suppose $G$ is residually finite
and \eqref{nocong} holds at almost every $p\in E$. The latter
condition is automatic for $n=3$. The following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ is an orientable $\PD_n(A)$-group.
\item $\beta_\Pi:H^r(G;U_{1,\Pi})\to H^{r+1}(G;U_{1,\Pi})$
is injective.
\item $\beta_\Pi$ is surjective.
\end{enumerate}
If \textup{(i)} fails, the kernel and cokernel have rational
dimension $2^{\aleph_0}$. There is then a family $b$ for which
the kernel, image and cokernel of $d_{b,\Pi}$ all have this
dimension. If in addition $W_p[p]$ has type $\FP_{n-2}(\F G)$
at almost every $p\in E$, one may also replace $\beta_\Pi$
in both tests by $d_{b,\Pi}$ with $b_p=2$ for all $p$.
\end{proposition}

\begin{proof}
By \eqref{ringtest}, \textup{(i)} is equivalent to finiteness
of $E$, in which case both groups vanish by
Proposition~\ref{prd:primary}. Otherwise, at almost every
$p\in E$ Theorem~\ref{layers} gives indices $j<k$ as in
part \textup{(ii)}. Thus $e_p\ge2$ and both $T_1(p)$ and
$N_1(p)$ are nonzero. Apply \eqref{bockgroups} on $\Pi$
with $b_p=1$ and the cardinality argument of
Proposition~\ref{prd:fixed}. Next take $b_p=j$ at the indicated
primes and $1$ elsewhere. Then $S_j(p)\ne0$, and $k>j$
implies that $p^jW_p\ne0$, so $T_j(p)$ and $N_j(p)$ are
nonzero as well. This gives the three dimension assertions.
Under the additional assumption, Lemma~\ref{twolayers} gives
three distinct indices and thus $e_p\ge3$ almost everywhere
on $E$. Use \eqref{bockgroups} with $b_p=2$.
\end{proof}

One can also work over fields of characteristic zero obtained
from the prime fields. Suppose $E$ is infinite and fix a
nonprincipal ultrafilter $\mathcal U$ containing $E$.
Replace the reduced products by ultraproducts. The kernel
and cokernel of the resulting Bockstein each have dimension
$2^{\aleph_0}$ over $K=\prod_{\mathcal U}\F$. The same holds
for all three groups of the variable $d_b$ constructed above.
Indeed, exactness and the finite complexes in
Proposition~\ref{prd:primary} give the ultraproduct formulas.
At almost every $p\in E$ both $S_j(p)$ and $S_k(p)$ are
countably infinite dimensional. Thus the relevant factors
$T_1,N_1,T_j,N_j,S_j$ are also countably infinite dimensional,
by the filtrations in Lemma~\ref{twolayers}. Enumerate $E$ as
$p_1,p_2,\ldots$ after omitting the exceptions. At $p_i$ assign
distinct basis elements to the binary words of length $i$.
The vectors attached to the successive prefixes of each
infinite binary sequence define an element of the ultraproduct.
Finitely many distinct sequences give independent vectors at
every sufficiently late coordinate, hence independent vectors
over $K$. Countability of the factors gives the matching upper
bound.

\subsection{Local embeddings and ranks of projectives}

The finite quotient argument admits the following local version.
For a prime $p$, consider the condition
\begin{equation}\label{localpow}
 \begin{gathered}
 \text{Some finite-index subgroup of }G\text{ is locally embeddable}\\
 \text{into residually finite groups satisfying \eqref{nocong} at }p .
 \end{gathered}
\end{equation}
The subgroup and its index may depend on $p$. The targets may
also depend on the finite subset. Finite
$p$-groups are allowed, since taking a $p$th power decreases the
order of each nonidentity element of such a group.

\begin{proposition}\label{localpowresult}
Assume the hypotheses of Theorem~\ref{odd}. For all but
finitely many $p$ satisfying \eqref{localpow} with $W_p\ne0$,
both conclusions of Theorem~\ref{layers} hold. In particular,
for $A$ and $E$ as in Proposition~\ref{bockcriterion}, one
may replace residual finiteness and the conjugacy assumption
there by \eqref{localpow} at almost every $p\in E$. In this
case left coherence of $\F G$ at almost every $p\in E$ implies
orientable duality over $A$.
\end{proposition}

\begin{proof}
Fix a prime satisfying \eqref{localpow} and take the normal
core $H$ of the indicated subgroup. The local embedding property
passes to $H$. In particular \eqref{nocong} holds in $H$, as
a violation is witnessed on a finite set. It holds in $G$ as
well. Indeed $G$ is torsion-free, and a relation
$tat^{-1}=a^{p^j}$ with $a\ne1$ would yield
$t^m a^m t^{-m}=(a^m)^{p^{jm}}$ in $H$ for $m=[G:H]$.

Exhaust $H$ by finite
symmetric sets containing $1$. For each set choose a partial
embedding in a group $\Gamma_i$ as in \eqref{localpow}, followed
by a finite quotient $Q_i$ separating its image. The regular
permutations of $Q_i$, extended by identity permutations outside
the chosen set, form a sofic approximation $\eta$ of $H$.
For any idempotent over $\F H$, all entries and products in
its defining equation are supported on the chosen set for large
$i$. Transport to $\Gamma_i$ therefore gives an idempotent with
unchanged augmentation. Applying Lemma~\ref{modtrace} to
$\Gamma_i\to Q_i$ gives
\[
                 d_{\eta}(U)=d_1^H(U)
\]
for every finitely generated projective $\F H$-module $U$.

Choose representatives $t$ of $H\backslash G$ and write
$tg=h(t,g)t'$ with $h(t,g)\in H$. Use the permutations
\[
 (x,t)\longmapsto (x\eta_i(h(t,g)),t')
\]
on $Q_i\times(H\backslash G)$. They give a sofic approximation
$\tau^{(p)}$ of $G$. Indeed, multiplicativity follows on each
of the finitely many blocks from the product rule for $h(t,g)$,
and a nonidentity element either moves the block or acts there
by the approximation of a nonidentity element of $H$.
The block matrix of an idempotent defining $V$ over $\F G$ is
the evaluation of its matrix on restricting scalars to $\F H$,
in the basis $t$. Consequently
\[
 d_{\tau^{(p)}}(V)
 =\frac{d_1^H(\operatorname{Res}^G_H V)}{[G:H]}
 =\frac{d_{G/H}(V)}{[G:H]}=d_1(V).
\]
The middle equality follows by taking $H$-coinvariants and the
last by Lemma~\ref{modtrace} for $G$.

In particular, if all $N_i(p)$ are perfect,
\eqref{layerformula} gives
$\chi_{\tau^{(p)},p}(D_p)=\chi_1(D_p)$. Existence of even
one such approximation shows that $G$ is sofic. By
Proposition~\ref{primesep} this is possible at only finitely
many $p\in\mathcal P$. Lemmas~\ref{passlayer} and~\ref{twolayers} now give
both conclusions as before. The proof of
Proposition~\ref{bockcriterion} applies unchanged. Under
coherence the argument following Lemma~\ref{passlayer}
gives perfect layers, so $E$ is finite and \eqref{ringtest}
applies.
\end{proof}

For arbitrary sofic approximations the congruence in
Lemma~\ref{modtrace} has not been established here. We applied it
only to genuine finite quotients of the target groups.
More generally, if all $N_i(p)$ are perfect, the absolute
difference of the two alternating sums in \eqref{layerformula}
for $\nu=\tau$ and $\nu=1$ is at least
$\sum_{k=1}^{e_p}1/s_{p,k}$ for every sufficiently large
$p\in\mathcal P$. This conclusion needs only soficity.

\smallskip
\noindent\textit{Lifting projective classes.}
Here is another sufficient condition for the rank comparison.
Let $\Lambda=\Z_{(p)}G$, $B=\F G$ and
$\lambda_p:K_0(\Lambda)\to K_0(B)$ be reduction. Suppose $G$
is sofic and \eqref{nocong} holds at $p$. Then $d_\tau$ and
$d_1$ agree on $\operatorname{im}\lambda_p$ for every $\tau$.
Here both dimensions are extended by additivity to $K_0(B)$.

Indeed, take an idempotent $E$ over $\Lambda$ and put
$E_i=\tau_i(E)$. Over $\Z_{(p)}$ the kernel of $E_i^2-E_i$
is invariant under $E_i$ and is a direct summand over
$\Z_{(p)}$, since the quotient is free. Its corank is $o(d_i)$ by approximate multiplicativity.
On it $E_i$ is idempotent and has the same rank before and
after reduction. Thus the rank of the full reduction differs
from this rank by $o(d_i)$. Over $\mathbb R$ the operator
induced on the quotient has uniformly bounded norm for the
quotient norm. Its trace is $o(d_i)$. It follows that
\[
 d_\tau(\overline E)=\lim_i d_i^{-1}\operatorname{Tr}(E_i)
              = [1]\operatorname{Tr}(E),
\]
where $[1]$ denotes the identity coefficient. The last equality
uses freeness of the approximation on the fixed finite support.
Apply the cyclic word argument of Lemma~\ref{modtrace} to the
reductions of $E$ modulo $p^b$ for every $b$. Each nonidentity
class sum lies in $\bigcap_b p^b\Z_{(p)}=0$. Hence the last
display equals the trace after augmentation, or
$d_1(\overline E)$.

In particular, suppose all layers $N_i(p)$ are perfect and put
$z_p=\sum_{i,j}(-1)^j[V_{ij}]\in K_0(B)$ as in
Proposition~\ref{ranklayers}. Both dimensions are unchanged
under the involution $*$ given by duality and inversion,
by the transpose calculation in Section~\ref{sec:sof}.
If a positive multiple of $z_p+z_p^*$ belongs to
$\operatorname{im}\lambda_p$, then $d_\tau(z_p)=d_1(z_p)$.
By \eqref{layerformula} and Proposition~\ref{primesep} this
can occur at only finitely many $p\in\mathcal P$ satisfying
\eqref{nocong}. Thus, for sofic $G$, torsion of the cokernel
of $\lambda_p$ at almost every $p\in E$ in
Proposition~\ref{bockcriterion} can replace residual finiteness
there, retaining the hypothesis on conjugacy.

\smallskip
\noindent\textit{Other filtrations.}

\begin{proposition}\label{arbitraryfiltration}
Let $G$ and $L$ be as in Theorem~\ref{layers}. For only finitely
many primes satisfying \eqref{nocong} with $W_p\ne0$ is there
a finite filtration
\[
              0=U_0\subseteq U_1\subseteq\cdots\subseteq U_t=W_p
\]
by $\Lambda$-submodules such that each $U_i/U_{i-1}$ is killed
by $p$ and perfect over $\F G$.
\end{proposition}

\begin{proof}
Take $p\nmid N$. The proof of Proposition~\ref{ranklayers}
uses only additivity on the successive short exact sequences
and perfectness of the factors. It therefore gives
\eqref{layerformula} with resolutions of $U_i/U_{i-1}$ in place
of those of $N_i(p)$. Lemma~\ref{modtrace} and \eqref{nocong}
give the same equality $\chi_{H,p}=[G:H]\chi_{G,p}$ for all
finite quotients. The contradiction in the proof of
Theorem~\ref{layers} applies to any infinite set of these primes.
\end{proof}

The same finiteness assertion holds if, for some $m\ge1$ and
some module $V$, both $V$ and $W_p^{\oplus m}\oplus V$ have
such filtrations. Indeed the length equalities for these modules
subtract to give the required equality for $m$ copies of $W_p$,
and one cancels $m$. Both $m$ and $V$ may depend on $p$.

The distinction between filtrations already occurs for modules of
projective dimension one. Let $B=\F G$ and let a matrix $T$ give
a map $B^a\to B^b$ on rows. For a lift $\widetilde T$ to
$\Lambda$, take the cokernel $U$ of right multiplication by
\[
              \begin{pmatrix}pI_a&\widetilde T\\0&pI_b\end{pmatrix}.
\]
The matrix is injective, and projection to the first block gives
$0\to B^b\to U\to B^a\to0$. Thus the two factors are free over
$B$. But multiplication by $p$ on a lift of $x\in B^a$ gives
$-xT$ in $B^b$, so there is an exact sequence
$0\to B^b\to U[p]\to\ker T\to0$. When $\ker T$ is not finitely
generated, neither is $U[p]$. This example is a statement about
modules only. We do not assert that such a $U$ occurs as $W_p$.

\subsection{Higher Ext groups of the lower layers}\label{im:section}

Suppose now that $G$ is an orientable $\PD_3$-group over every
field and has no nontrivial finite quotient. Fix $L$ as in
Proposition~\ref{primary}. Put $A=\Z_{(p)}$, $\Lambda=AG$ and
$B=\F G$, and suppress $p$ in $T_i,N_i,S_j$. For a perfect
$B$-module $Y$ put
\[
           \chi(Y)=\sum_i(-1)^i\dim_{\F} H_i(G;Y).
\]
This is the alternating sum of the coinvariant dimensions of the
terms of a finite projective resolution. Every finite-dimensional
$B$-module has trivial action, since its automorphism group over
$\F$ is finite. Thus it is perfect and has Euler characteristic
zero by duality.

Consider a faithful Sylvester matrix rank function $\rho$ on $B$.
Thus $\rho(1)=1$, only zero matrices have rank zero, the rank of
a product is at most the smaller rank, ranks add on block diagonal
matrices and the rank of a block triangular matrix is at least the
sum of the diagonal ranks. Extend it to maps of finitely generated
projectives by adding zero on complements in finite free modules,
and put $\rho(P)=\rho(1_P)$. This is independent of the splittings
by the product inequality. We impose the additional conditions
\begin{equation}\label{im:rank}
 \rho(g-1)=1\quad\text{for some }g\ne1,\qquad
 \rho(P)=\dim_{\F} P_G\quad\text{for all such }P .
\end{equation}
The second follows if the kernel of $K_0(B)\to K_0(\F)$ is
torsion, by additivity.

\begin{proposition}\label{im:obstruction}
Outside a fixed finite set of primes, the following assertions
hold for every $p$ with $W_p\ne0$ for which $B$ admits a faithful
Sylvester matrix rank function satisfying \eqref{im:rank}.
There is an index $1\le j<e_p$ such that $S_j$ is not perfect
or $\Ext^2_B(S_j,B)$ is infinite-dimensional over $\F$.
If $B$ is left coherent, the latter alternative must occur.
For this $j$ the abelian group $W_p$ has infinitely many cyclic
summands of each of the orders $p^j$ and $p^{e_p}$.

At every such prime, if all $S_j$ with $1\le j<e_p$ are perfect,
then
\begin{equation}\label{im:quant}
                 \sum_{j=1}^{e_p-1}(e_p-j)\chi(S_j)\ge e_p+a_p .
\end{equation}
\end{proposition}

Write $Y^*=\Hom_B(Y,B)$ with the usual change of sides by inversion.

\begin{lemma}\label{im:euler}
Under \eqref{im:rank}, let $Y$ be perfect over $B$ with projective
dimension at most two and $Y^*\ne0$. If $F_i=\Ext^i_B(Y,B)$ is
finite-dimensional for $i=1,2$, then $\chi(Y)>0$.
\end{lemma}
\begin{proof}
Dualize a finite projective resolution of length two, writing
the dual complex as $Q_0\to Q_1\to Q_2$. Its images and kernels
are perfect, working from the right since $F_2,F_1$ are perfect.
Put $V=\ker(Q_1\to Q_2)$ and $U=\operatorname{im}(Q_0\to Q_1)$.
Since $B$ has global dimension at most three by the proof of
Lemma~\ref{passlayer}, $V$ has projective dimension at most one
by shifting twice from $F_2$. As $V/U=F_1$, $U$ has projective
dimension at most two. Hence $Y^*$ has projective dimension at
most one, with
\[
            \Ext^1_B(Y^*,B)\cong\Ext^2_B(U,B)
                            \cong\Ext^3_B(F_1,B)
\]
finite-dimensional by duality, since $F_1$ is a finite sum of
trivial modules. Also $\chi(Y^*)=\chi(Y)$ by additivity,
since the $F_i$ have Euler characteristic zero and dualizing a
finite projective preserves its coinvariant dimension.

Take a finite projective resolution $0\to P_1\to P_0\to Y^*\to0$.
The dual map $f:P_0^*\to P_1^*$ has trivial-action cokernel.
For a split epimorphism $\pi:B^s\to P_1^*$ let $D$ multiply
each coordinate on the right by $g-1$. Then $\pi D$ lifts through
$f$, since its image lies in $\operatorname{im}f$ and its source
is free. Thus $\rho(f)=\rho(P_1^*)$, as $\rho(D)=s$ implies
$\rho(\pi D)=\rho(\pi)$. Indeed for composable maps $u,v$ through
$P$ one has $\rho(u)+\rho(v)\le\rho(P)+\rho(vu)$, by eliminating
the off-diagonal blocks in $\left(\begin{smallmatrix}u&0\\1_P&v
\end{smallmatrix}\right)$ after exchanging the rows (row convention).
Since $Y^*\ne0$, evaluation gives $Y^{**}\ne0$. Take a nonzero
map $u:B\to P_0^*$ with image in $\ker f=Y^{**}$. We obtain
$\rho(P_0^*)\ge\rho(u)+\rho(f)>\rho(P_1^*)$, as required.
\end{proof}

The next lemma uses no rank hypothesis.

\begin{lemma}\label{im:top}
Let $k=\F$ and $B=kG$. Suppose that $G$ is an orientable
$\PD_3(k)$-group with no nontrivial finite quotient. For every
perfect left $B$-module $S$ there are isomorphisms of $k$-spaces
\[
             \Ext^3_B(S,B)^\vee\cong S^G\cong H_3(G;S),
             \qquad (-)^\vee=\Hom_k(-,k).
\]
In particular $\Ext^3_B(S,B)$ is finite-dimensional.
\end{lemma}

\begin{proof}
Give $D=B^\vee$ the right action $(f\cdot g)(x)=f(gx)$.
For a finitely generated projective left $B$-module $P$ the map
\[
 D\otimes_B P\longrightarrow\Hom_B(P,B)^\vee,\qquad
 f\otimes u\longmapsto\big(\varphi\mapsto f(\varphi(u))\big)
\]
is an isomorphism, first for finite free modules and then for
their summands. Apply this to a finite projective resolution of
$S$. Exactness of the $k$-linear dual gives the first isomorphism
in
\[
 \Ext^3_B(S,B)^\vee
 \cong\operatorname{Tor}^B_3(D,S)
 \cong H_3(G;D^{\mathrm{op}}\otimes_k S)
 \cong (D^{\mathrm{op}}\otimes_k S)^G .
\]
For the second, take a projective left $B$-resolution $R_*$
of $k$. With the diagonal action, $R_*\otimes_k S$ resolves
$S$ by projectives as in Lemma~\ref{passlayer}, and
\[
 D\otimes_B(R_*\otimes_k S)
 \cong R_*^{\mathrm{op}}\otimes_B(D^{\mathrm{op}}\otimes_k S)
\]
by $f\otimes(u\otimes s)\mapsto u^{\mathrm{op}}\otimes
(f^{\mathrm{op}}\otimes s)$. Indeed $(f\cdot g)\otimes(u\otimes s)$
and $f\otimes(gu\otimes gs)$ have the same image by the diagonal
action. The last isomorphism in the chain above is orientable
duality.

Identify $D^{\mathrm{op}}\otimes_k S$ with the subspace of
$\operatorname{Map}(G,S)$ consisting of functions whose values
span a finite-dimensional subspace, via
$f\otimes s\mapsto[x\mapsto f(x)s]$. Indeed, expanding in a
basis of such a span gives the inverse. The action is
$(gF)(x)=gF(g^{-1}x)$, so an invariant function satisfies
$F(x)=xF(1)$. The span of this orbit is a finite-dimensional
representation over the finite field $k$. Its image is finite
and hence trivial. Thus evaluation at $1$ identifies the
invariants with $S^G$, with inverse given by constant functions.
By duality $S^G\cong H_3(G;S)$. The latter is finite-dimensional
since it can be computed by tensoring the trivial right module
$k$ with the finite projective resolution of $S$. This proves
finite dimensionality of the dual and hence of $\Ext^3_B(S,B)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{im:obstruction}]
Omit the primes dividing $N$ in Section~\ref{v:compare} and
those with $\ell_{G,p}\ne0$, a finite set by Lemma~\ref{length}.
Fix any remaining $p$ satisfying the two hypotheses of the
proposition and write $e=e_p$. If some $S_j$ with $1\le j<e$
is not perfect, we already have the required index. Suppose for
now that all these layers are perfect. Then every $N_i$ is
perfect, since a failure would give two distinct
nonperfect layers by Lemma~\ref{twolayers}. Thus $S_e=N_{e-1}$
and all $T_i$ are perfect as well. In this case the filtrations
in that lemma give
\[
       \chi(T_i)=\chi(N_i)=\sum_{j=i+1}^e\chi(S_j)
       \qquad(0\le i<e).
\]
The finitely generated abelianization of $G$ is trivial since
$G$ has no nontrivial finite quotient. Thus $\sigma_G=1$, and
\eqref{lenform} and \eqref{layerformula} at the trivial quotient
with $r=1$ give
\[
                    \sum_{i=0}^{e-1}\chi(T_i)=-a_p .
\]

By Lemma~\ref{onlyW} and Proposition~\ref{extcone} take a
resolution of $W_p$ of length at most two by finitely generated
projective $\Lambda$-modules. Denote its reduction modulo $p$ by
$E_0$. For any $B$-module $V$, \eqref{layertri} gives the exact
sequence
\begin{equation}\label{im:triangle}
 H^{q+1}\Hom_B(E_0,V)\longrightarrow\Ext^q_B(T_0,V)
                     \longrightarrow\Ext^{q+2}_B(N_0,V).
\end{equation}
At $q=2$ the outer terms vanish since $E_0$ has length at most
two and $B$ has global dimension at most three. Hence
$\operatorname{pd}_B T_0\le1$. For $i<e$
we have $0\ne T_i\subseteq T_0\cong N_0^*$ by
Proposition~\ref{extcone}. Since $N_0$ is finitely generated,
each $T_i$ embeds in a finite free module. In particular
$T_i^*\ne0$ and $\operatorname{pd}_B T_i\le2$.

At $q=1$ and $V=B$ the right term of \eqref{im:triangle} is
finite-dimensional by Lemma~\ref{im:top} applied to $N_0$.
Reduction of the last dual differential and
Proposition~\ref{extcone} give
\[
 H^2\Hom_B(E_0,B)\cong\Ext^2_\Lambda(W_p,\Lambda)/p
                     \cong (A/\delta_p A)/p .
\]
Thus $\Ext^1_B(T_0,B)$ is finite-dimensional, and
Lemma~\ref{im:euler} gives $\chi(T_0)\ge1$. Consequently
\[
 \sum_{j=1}^{e-1}(e-j)\chi(S_j)
       =e\chi(T_0)-\sum_{i=0}^{e-1}\chi(T_i)
       =e\chi(T_0)+a_p ,
\]
proving \eqref{im:quant}.

Since the sum of the $\chi(T_i)$ is nonpositive and
$\chi(T_0)>0$, we have $e>1$. Take the least $1\le i<e$
with $\chi(T_i)\le0$.
The quotient $C_i=T_0/T_i$ is perfect with filtration factors
$S_1,\ldots,S_i$. As $\operatorname{pd}_B T_0\le1$, we have
\[
              \Ext^2_B(T_i,B)\cong\Ext^3_B(C_i,B),
\]
which is finite-dimensional by Lemma~\ref{im:top}.
Lemma~\ref{im:euler} now forces $\Ext^1_B(T_i,B)$ to be
infinite-dimensional. In the exact sequence
\[
 \Ext^1_B(T_0,B)\longrightarrow\Ext^1_B(T_i,B)
                         \longrightarrow\Ext^2_B(C_i,B)
\]
the first term is finite-dimensional, so the last is
infinite-dimensional. The long exact sequences of the filtration
therefore give a $j$ with $1\le j\le i$ for which
$\Ext^2_B(S_j,B)$ is infinite-dimensional.

If $B$ is left coherent, the argument after
Lemma~\ref{passlayer} makes all $N_i$ and hence all $S_j$
perfect. Finally, in either case the selected $S_j$ is
infinite-dimensional, since a finite-dimensional module is
perfect with vanishing second Ext into $B$ by duality.
Independently of perfectness of the lower layers,
$S_e=T_{e-1}\ne0$ embeds in $T_0\cong N_0^*$ and hence in a
finite free module, since $W_p$ is finitely generated.
As $G$ is infinite, such a free module has no nonzero invariant
vector, so $S_e$ too is infinite-dimensional. The description
of the cyclic summands following Theorem~\ref{layers} gives
the assertion about both orders.
\end{proof}

\section{A product formula for the indices}\label{sec:volume}

For the relation between determinants, torsion and entropy see
Li and Thom~\cite{LT} and Hayes~\cite{Hay}. For rank approximation
in different characteristics see Jaikin-Zapirain~\cite{JZ}.
Here we compute the determinant of a rational group ring
automorphism from the indices of Section~\ref{sec:sof}.
Let $G$ be countable and sofic. For a square matrix $B$ over $\Q G$
let $\operatorname{tr}_G B$ be the coefficient of $1$ in its
ordinary matrix trace. For $T\in\mathrm{GL}_m(\Q G)$ put
\[
 \mathcal L_G(T)=\tfrac12\operatorname{tr}_G\log(TT^*).
\]
This is the logarithm of the Fuglede--Kadison determinant in
the regular representation, with the matrix trace unnormalized.
Equivalently, apply $\operatorname{tr}_G$ to polynomials in $TT^*$
approximating $\log$ uniformly on
$[\|T^{-1}\|_1^{-2},\|T\|_1^2]$ and divide the limit by two.
Here $\|\cdot\|_1$ is the sum of the absolute values of all
coefficients in all entries. This bounds the regular operator norm.
We use the same sofic approximation and ultrafilter at every prime.

\begin{theorem}\label{product}
For every $T\in\mathrm{GL}_m(\Q G)$,
\begin{equation}\label{prodindex}
 \mathcal L_G(T)=\sum_p\operatorname{ind}_p(\tau T)\log p.
\end{equation}
Only finitely many terms are nonzero. If
$T\in\mathrm{GL}_m(\Z[1/p]G)$, then
$\operatorname{ind}_p(\tau T)=\mathcal L_G(T)/\log p$ for every
sofic approximation and ultrafilter.
\end{theorem}

\begin{proof}
Multiplying by a positive integer $b$ adds $m\log b$ on the left
and $m\sum_p v_p(b)\log p$ on the right. We may thus suppose
$T$ integral. Choose $c>0$ integral with $S=cT^{-1}$ integral.
Only primes dividing $c$ can contribute. Write $A_i,B_i$ for the
ordinary integral matrices evaluating $T,S$ at $\tau_i$, and
put $l_i=md_i$. The matrices $A_iB_i$ and $cI_{l_i}$ agree
outside $k_i=o(d_i)$ rows. Let $R_i$ select the agreeing rows.
Put
\[
 J_i=R_iA_i,\qquad U_i=B_iR_i^t,\qquad J_iU_i=cI_{l_i-k_i}.
\]
All nonzero Smith factors $s_{ij}$ of $J_i$ divide $c$.
In the row convention the map of free modules given by $J_i$ is
injective and omits only $k_i$ rows of $A_i$. The inclusion of
the retained coordinates becomes an isomorphism in $\mathcal B_p$.
The free summand of the cokernel has rank $k_i$ and disappears
in the quotient. Thus
\begin{equation}\label{indexsmith}
 \operatorname{ind}_p(\tau T)=
 \lim_\omega d_i^{-1}\sum_j v_p(s_{ij}).
\end{equation}

We compare the product of these factors with the Euclidean
volume of the rows. For a full row rank integral matrix $J$
with nonzero Smith factors $s_j$,
\[
 \det(JJ^t)^{1/2}=
 \big|\textstyle\prod_j s_j\big|\,
 \operatorname{covol}(\ker_{\Z} J),
\]
where the kernel is taken on columns and its covolume in its
real span. Indeed the exterior product of the rows has coordinates
the maximal minors, with greatest common divisor
$|\prod_j s_j|$. Dividing by this integer gives a primitive
exterior vector. Its Hodge dual is, up to sign, the exterior
product of a basis of the integer kernel. Both are primitive
vectors on the same rational line, since this kernel is a
saturated sublattice. The Hodge dual preserves norm.

The columns of $cI-U_iJ_i$ belong to the integer kernel of $J_i$
and span its rational kernel, since on that kernel the matrix
acts as $cI$. Their norms are bounded by a fixed $C\ge1$,
using $\|T\|_1$ and $\|S\|_1$. Choose $k_i$ independent columns.
Their lattice has finite index in the integer kernel, so
\[
 1\le\operatorname{covol}(\ker_{\Z}J_i)\le C^{k_i}.
\]
The logarithm of this covolume divided by $d_i$ tends to zero.

The spectra of $J_iJ_i^t$ lie in the interval in the definition
of $\mathcal L_G$, because $U_i/c$ is a right inverse of $J_i$
of norm at most $\|T^{-1}\|_1$. For every polynomial $P$,
\[
 \lim_i d_i^{-1}\operatorname{Tr}P(J_iJ_i^t)
      =\operatorname{tr}_G P(TT^*).
\]
For $A_iA_i^t$ this follows by expanding each monomial. A fixed
word acts as its group product outside $o(d_i)$ rows, and a
nonidentity element fixes only $o(d_i)$ points. Compression to
the retained coordinates changes each trace by $O_P(k_i)$.
Indeed, after padding by zeros the difference of the two matrices
has rank at most $2k_i$ and bounded norm. Expand a difference
of powers and account separately for the constant term.
Uniform polynomial approximation now gives
\[
 \mathcal L_G(T)=\lim_i\frac{\log\det(J_iJ_i^t)}{2d_i}
             =\lim_i\frac{1}{d_i}\sum_j\log|s_{ij}|.
\]
Use \eqref{indexsmith} and sum over the prime divisors of $c$.
\end{proof}

\subsection{The remaining determinant comparison}

Write $x^*$ for the involution on $K_0(\Z G)$ given by projective
duality and inversion. Let $E$ be a bounded complex of finitely
generated projective $\Z G$-modules contractible over $\Z[1/p]G$,
and let $x$ be its Euler class. At $p$ we evaluate its localization
over $\Z_{(p)}G$. Write $\chi_1(E)$ for the alternating length
after augmentation at $p$.

\begin{proposition}\label{oneprime}
If $m(x-x^*)=0$ for a positive integer $m$, there is an invertible
matrix $T$ over $\Z[1/p]G$ such that
\begin{equation}\label{defect}
 2m\big(\chi_{\tau,p}(E)-\chi_1(E)\big)\log p
 =\mathcal L_G(T)-\log|\det_1 T|.
\end{equation}
In particular $\chi_{\tau,p}(E)$ is independent of the
approximation and ultrafilter.
\end{proposition}

\begin{proof}
Use the dual complex $E^\sharp$ with
$E^\sharp_j=\Hom_{\Z G}(E_{1-j},\Z G)$ and sides changed by
inversion. We use the transposed differential without a sign.
Its Euler class is $-x^*$. Its alternating length
equals that of $E$ at both evaluations. Indeed the odd to even
isomorphism of Lemma~\ref{coneindex} for the dual is the transpose
of the original one, using the dual contraction. For a projective
summand the image of the transposed idempotent is naturally the
dual lattice.

In fact transposition preserves the index of any rational
isomorphism of lattices. Clear denominators and represent the
integral map by componentwise maps of free modules.
Choose $p^e$ killing the cokernels of the map and its transpose
in the quotient. The kernel and free cokernel ranks are negligible.
The nonzero Smith factors $s_{ij}$ are the same for both maps,
so both cokernel lengths are
$\lim_\omega d_i^{-1}\sum_j\min\{e,v_p(s_{ij})\}$.
The ranks used to correct for the denominator also agree.
The argument at the augmentation is ordinary Smith reduction.

Stabilize $m$ copies of $E\oplus E^\sharp$ to a finite free
complex over $\Z G$ as in Lemma~\ref{uniformchi}. Choose a
square-zero contraction over $\Z[1/p]G$ and take
$T=\partial+s$ from odd to even terms. The index at $p$ is
$2m\chi_{\tau,p}(E)$ by Lemma~\ref{coneindex}. By
\eqref{torsdet} the valuation at $p$ of $\det_1 T$ is
$2m\chi_1(E)$. At other primes both contributions vanish.
Theorem~\ref{product} proves \eqref{defect}.
\end{proof}

\begin{corollary}\label{arch}
Under the hypotheses of Theorem~\ref{odd}, suppose $G$ is sofic.
Assume that $x-x^*$ is torsion for every $x$ in the kernel in
\eqref{kgroups}. Suppose also that for almost every prime $p$
\begin{equation}\label{realtest}
 \mathcal L_G(T)=\log|\det_1 T|
 \qquad\big(T\in\mathrm{GL}_m(\Z[1/p]G),\ m\ge1\big).
\end{equation}
Then $G$ is an orientable $\PD_n(\Z)$-group.
\end{corollary}

\begin{proof}
Take for $E$ the perfect integral representative of $D_p$ from
Lemma~\ref{uniformchi}. It becomes acyclic over $\Z[1/p]G$ by
the null-homotopy of a power of $p$, hence contractible there
since it is bounded projective. Its localization at $p$ is
homotopy equivalent to $D_p$, and its Euler class lies in the
indicated kernel. Apply Proposition~\ref{oneprime} to get
$\chi_{\tau,p}(D_p)=\chi_1(D_p)$ for almost all $p$. The proof
of Theorem~\ref{sof}\textup{(i)} now applies.
\end{proof}

On $K_1(\Q G)$ write $*$ for the involution induced by matrix
transposition and inversion of group elements. It preserves the
subgroup generated by the scalars and $G$. We use additive
notation for both $K$-groups.

\begin{corollary}\label{archK1}
Under the hypotheses of Theorem~\ref{odd}, suppose that $G$ is sofic.
Put
\[
 B_0=\ker\big(K_0(\Z G)\to K_0(\Q G)\big),\qquad
 B_1=K_1(\Q G)/\langle\Q^\times,G\rangle .
\]
If $(1-*)B_0$ and $(1+*)B_1$ have finite rational rank, then
$G$ is an orientable $\PD_n(\Z)$-group.
\end{corollary}

\begin{proof}
Let $x_p$ be the integral Euler class of the comparison cone
$D_p$ in Lemma~\ref{uniformchi}. Localizing $x_p-x_p^*$ at
$q\ne p$ gives zero, since localization commutes with projective
duality. Thus the classes $x_p-x_p^*$ with nontorsion image
at $p$ are rationally independent, by localizing any finite
relation. There are only finitely many such primes. For every
remaining $p$ a positive number of copies of
$D_p\oplus D_p^\sharp$ can be stabilized to a finite free
complex over $\Z_{(p)}G$. Here the dual is taken as in
Proposition~\ref{oneprime}, now over $\Z_{(p)}G$.
Both alternating lengths double under this direct sum.

Fix a sofic approximation $\tau$ and an ultrafilter. The map
\[
 \phi_p(T)=\operatorname{ind}_p(\tau T)-v_p(\det_1 T)
\]
of Lemma~\ref{sofscale} factors through $B_1$. We have
$\phi_p(T^*)=\phi_p(T)$ by the transpose calculation of
Proposition~\ref{oneprime}. Take finitely many representatives
spanning $(1+*)B_1$ rationally. Outside a finite set of primes
they and their inverses are integral at $p$, so $\phi_p$ is zero
on this subgroup. Hence $2\phi_p(u)=\phi_p(u+u^*)=0$ for all
$u\in B_1$. Apply Lemma~\ref{coneindex} to the stabilized
complex exactly as in Lemma~\ref{sofscale}. Cancelling the
multiplicity and the factor two gives
$\chi_{\tau,p}(D_p)=\chi_1(D_p)$ for almost all $p$.
The proof of Theorem~\ref{sof}\textup{(i)} now applies.
\end{proof}

The same sofic group can fail \eqref{realtest} at every odd
prime. Let $G=\langle g\mid g^2=1\rangle$. For each odd prime
$p$ put $a=(p+1)/2$, $b=(p-1)/2$ and $T_p=a+bg$.
Since $a^2-b^2=p$, one has $T_p^{-1}=(a-bg)/p$. The eigenvalues
of $T_p$ in the regular representation are $p$ and $1$. Thus $\mathcal L_G(T_p)=\tfrac12\log p$, whereas
$\log|\det_1 T_p|=\log p$. This group has torsion and lies
outside the hypotheses of Problem~21.70. We have no general
comparison under those hypotheses.

There is also a quantitative consequence. Assume $G$ is sofic
and satisfies the hypotheses of Theorem~\ref{odd}. For
$p\in\mathcal P$ let $x_p$ be the integral class used above.
Consider those $p$ for which $m_p(x_p-x_p^*)=0$ in $K_0(\Z G)$
for some positive integer $m_p$. Proposition~\ref{oneprime}
gives $T_p$ invertible over $\Z[1/p]G$. By
Proposition~\ref{primesep}, for all sufficiently large such $p$,
\[
 \left|\mathcal L_G(T_p)-\log|\det_1 T_p|\right|
    \ \ge\ 2m_p\log p\sum_{k=1}^{e_p}\frac1{s_{p,k}}>0 .
\]
The corresponding classes $[T_p]+[T_p^*]$ are rationally
independent in $B_1$. Indeed the homomorphism $\phi_p$ just
defined is nonzero on this class by \eqref{defect} and
Theorem~\ref{product}, and vanishes on all the other classes
by invertibility at $p$. This argument requires torsion of the
integral difference, since the free stabilization must be
made over $\Z G$.

\section{A class on the direct product and fixed classes}\label{v:direct}

Give $R=\Z G$ the left $G\times G$-action $(g,h)x=gxh^{-1}$ and
denote this module by $R_\Delta$. It is the permutation module on
the cosets of the diagonal subgroup. Consider the composite
\[
 \theta:H^n(G\times G;R_\Delta)
 \xrightarrow{\ \res\ } D^n
 \xrightarrow{\ \rho_n\ } H^n(G;S),
\]
where restriction is to the first factor.

\begin{theorem}\label{oneclass}
Let $G$ satisfy the hypotheses of Theorem~\ref{main}. Then $G$ is
an orientable $\PD_n(\Z)$-group if and only if $\theta\ne0$.
If $D^j$ is countable for $h<j<n$, these conditions are also
equivalent to
\begin{equation}\label{invariant}
 \rho_n\big((D^n)^G\big)\ne0.
\end{equation}
In particular, for $n=3$ it suffices that a single $G$-invariant
class in $D^3$ have nonzero rational image.
\end{theorem}

\begin{proof}
The total complex of $P\otimes_{\Z}P$ is a free resolution of $\Z$
over $\Z[G\times G]$, the two factors acting separately. Exactness
follows from the splitting of the augmented complex over $\Z$. Let
$\lambda$ be an $n$-cocycle with values in $R_\Delta$. Put
$\epsilon_0=1$ and $\epsilon_i=(-1)^{n-i}\epsilon_{i-1}$ for
$1\le i\le n$. Define
\begin{equation}\label{tensor}
 A_i:P_i\longrightarrow C^{n-i}(R),\qquad
 A_i(v)(x)=\epsilon_i\lambda(x\otimes v)
 \quad(x\in P_{n-i}).
\end{equation}
The action on $R_\Delta$ gives $R$-linearity in $v$ with the
involution convention of Section~3. For $x\in P_{n-i+1}$ and
$v\in P_i$, with $1\le i\le n$, the cocycle equation gives
\[
 \lambda(\partial x\otimes v)=(-1)^{n-i}\lambda(x\otimes\partial v).
\]
Thus the cocycle equations are precisely
\begin{equation}\label{lifts}
 \delta A_0=0,\qquad
 \delta A_i=A_{i-1}\partial\quad(1\le i\le n),\qquad
 A_n\partial_{n+1}=0 .
\end{equation}
Conversely, any such family defines a cocycle by \eqref{tensor}.
The map $x\mapsto x\otimes1$, with $1\in P_0=R$, computes
restriction to the first factor. Hence $\res[\lambda]=[A_0(1)]$.

Suppose $\theta[\lambda]\ne0$. If $G$ is of type $\FP_r(\Z)$
with $1\le r<h$, choose $P$ finitely generated through degree
$r$. At each step represent the same class on the resolution
$P\otimes_{\Z}P$ just chosen. Compose $A_i$
with the inclusion $C^{n-i}(R)\to C^{n-i}(S)$ and extend scalars
on the source. We obtain a chain map $F:B\to B^\vee$ which sends
$1$ on $H_0$ to $\theta[\lambda]$, hence induces an isomorphism.
Apply Lemma~\ref{compare}. For $z=\partial t$ with $t\in P_{r+1}$
we obtain
\begin{equation}\label{single}
 z=\partial J_{r+1}A_{r+1}(t)+\partial u_r(z).
\end{equation}
Here $A_{r+1}(t)$ is integral. Restricting it to the finite set
determining $J_{r+1}$ and extending by zero gives \eqref{bound}
with $d=1$. The argument following \eqref{bound} proves
$\FP_{r+1}(\Z)$. Starting with $r=1$ gives $\FP_h(\Z)$, and
Theorem~\ref{main} applies. Notice that this step uses only the
maps $A_0,\ldots,A_{r+1}$.

Conversely, suppose that $G$ is an orientable $\PD_n(\Z)$-group.
A generator $\alpha$ of $D^n$ is invariant and $\rho_n(\alpha)\ne0$
by rationalizing a finite resolution by finitely generated projectives.
Take a cocycle $a$ representing $\alpha$ and put $A_0(1)=a$.
By invariance $A_0$ sends the augmentation ideal into the
coboundaries. Thus $A_0\partial$ lifts through $\delta$ to $A_1$
by freeness of $P_1$. For $2\le i\le n$, the image of
$A_{i-1}\partial$ consists of cocycles of degree $n-i+1$. Since
$D^{n-i+1}=0$, freeness of $P_i$ gives the next lift $A_i$.
Finally $A_n\partial_{n+1}$ takes its values in $Z^0(R)=D^0=0$.
By \eqref{lifts} we have constructed a class mapping to
$\rho_n(\alpha)\ne0$.

It remains to prove sufficiency of \eqref{invariant} under the
stated countability assumption. Proposition~\ref{rank} gives
$D^j=0$ for $h<j<n$. Suppose that $G$ is of type $\FP_r(\Z)$
with $1\le r<h$. Then $n-r\ge h$. If equality holds, we have
$r=h-1$ and $D^h=\ker\rho_h=0$ by Lemma~\ref{torsion}, since
$h<n$. In either case
\[
 D^j=0\qquad(n-r\le j<n).
\]
Choose an invariant class as in \eqref{invariant}. The preceding
lifting argument constructs $A_0,\ldots,A_{r+1}$ on a resolution
finitely generated through degree $r$. Lemma~\ref{compare} for the
resulting partial map gives \eqref{single}, and hence
$\FP_{r+1}(\Z)$. Induction and Theorem~\ref{main} finish the proof.
\end{proof}

For $n=3$ we can express the distinction between ordinary
and invariant classes by a splitting. By
Proposition~\ref{cdform}, $\rho_3\ne0$ is equivalent to
$H_3(G;\Z)=\Z c$ for some $c$. In that case the computation for induced coefficients following
Proposition~\ref{cap:defect} gives
\[
 0\longrightarrow\ker\rho_3\longrightarrow D^3
       \xrightarrow{c\frown-}\Z\longrightarrow0.
\]
It splits over $\Z$. It splits as a sequence of right $R$-modules
precisely when integral duality holds. Indeed a section yields
an invariant class with nonzero rational image, so
Theorem~\ref{oneclass} applies. Under integral duality the
kernel is zero.

The criterion of Theorem~\ref{oneclass} can be expressed by an
integer pairing. Let $\varepsilon:R\to\Z$ denote augmentation.

\begin{corollary}\label{pair}
Under the hypotheses of Theorem~\ref{main}, the pairing
\[
 H^n(G\times G;R_\Delta)\times H_n(G;\Z)\longrightarrow\Z,\qquad
 (\xi,z)\longmapsto
 \langle\varepsilon_*\res\xi,z\rangle
\]
has image $\{0\}$ or $\Z$. The latter case occurs
precisely when $G$ is an orientable $\PD_n(\Z)$-group.
\end{corollary}

\begin{proof}
Let $\varepsilon_S$ be the rational augmentation and $z_{\Q}$ the
image of $z$ in $H_n(G;\Q)$. By naturality
\[
 \langle(\varepsilon_S)_*\theta(\xi),z_{\Q}\rangle
    =\langle\varepsilon_*\res\xi,z\rangle\quad\text{in }\Q .
\]
Thus a nonzero value implies integral duality by Theorem~\ref{oneclass}.

Conversely, assume integral duality and take a length $n$ resolution
$L$ by finitely generated projective left $R$-modules. In each
degree we have a natural isomorphism
\[
 \Z\otimes_R L_i\ \cong\
 \Hom_{R^{\mathrm{op}}}\big(\Hom_R(L_i,R),\Z\big),\qquad
 1\otimes x\longmapsto\big(f\mapsto\varepsilon(f(x))\big).
\]
Taking kernels in degree $n$ gives
$H_n(G;\Z)\cong\Hom_{R^{\mathrm{op}}}(D^n,\Z)$ by evaluation.
By the proof of Theorem~\ref{oneclass} some $\res\xi$ generates
$D^n\cong\Z$ with trivial action. Take $z$ corresponding to the
homomorphism sending this generator to $1$.
\end{proof}

\subsection{How far an invariant class must lift}

Filtering the double complex used in \eqref{tensor} by the
degree in the second factor gives a first quadrant spectral
sequence
\[
 E_2^{a,b}=H^a(G;(D^b)^{\mathrm{op}})
             \ \Longrightarrow\ H^{a+b}(G\times G;R_\Delta).
\]
Here the second factor acts on $D^b$ by $g\cdot x=xg^{-1}$. Indeed the double complex has terms
$\Hom_R(P_a,C^b(R))$ with this convention, and $P_a$ is free.
The first column has no incoming differentials. Thus
$E_t^{0,n}$ for $t\ge2$ is a subgroup of $(D^n)^G$, and
$E_\infty^{0,n}$ is the image of restriction.

\begin{proposition}\label{survival}
Under the hypotheses of Theorem~\ref{main}, suppose $n\ge3$
and put $q=\lfloor n/2\rfloor$. Then
\[
 G\text{ is an orientable }\PD_n(\Z)\text{-group}
       \quad\Longleftrightarrow\quad \rho_n(E_{q+1}^{0,n})\ne0.
\]
In particular, for $n=4,5$ it suffices that an invariant
class with nonzero rational image lie in the kernel of
$d_2^{0,n}: (D^n)^G\to H^2(G;(D^{n-1})^{\mathrm{op}})$.
\end{proposition}

\begin{proof}
Necessity follows from Theorem~\ref{oneclass} and the edge map.
For sufficiency let $\alpha\in E_{q+1}^{0,n}$ have nonzero
rational image. By the definition of cycles for the column
filtration there is a total cochain of degree $n$ whose
differential vanishes in columns $0,\ldots,q$ and whose
component in column zero represents $\alpha$. Equivalently
we have the first $q+1$ maps $A_0,\ldots,A_q$ of
\eqref{lifts} satisfying the equations through $i=q$.
These partial lifts are available on every free resolution
as in Section~2. Indeed comparison maps from the new resolution
to the old one in the two factors preserve the column filtration
and induce the identity on the edge class.

Starting with $\FP_1(\Z)$, the argument of \eqref{single}
therefore gives $\FP_{r+1}(\Z)$ for $1\le r<q$, successively.
For $n=2q$ this suffices by Theorem~\ref{main}. If $n=2q+1$,
use a resolution finite through degree $q$. By
Lemma~\ref{torsion}, $D^{q+1}=\ker\rho_{q+1}=0$. Hence
$A_q\partial_{q+1}$ takes values in coboundaries and lifts
through $\delta$ to $A_{q+1}$. Now \eqref{single} gives
$\FP_{q+1}(\Z)$ and Theorem~\ref{main} applies again.
\end{proof}

We give examples where the differential $d_2$ already
prevents every nonzero invariant class from lifting. Let
$G=J_p\times\Z^{n-4}$ for $n\ge4$, with $J_p$ as in
\cite[Theorem~A, p.~1]{LW}. By \cite[Corollary~5.4, p.~17]{LW} these groups
satisfy the field hypotheses and fail $\FP_2(\Z)$.
The finite free resolution for the free abelian factor gives
cohomology with coefficients in $\Z G$ concentrated in degree
$n-4$, where it is $\Z J_p$. The spectral sequence for this
factor therefore has just one row, giving
\[
    D^i\cong H^{i-n+4}(J_p;\Z J_p).
\]
By \cite[Theorem~F, p.~27]{LW} the only nonzero rows for the direct
product spectral sequence with coefficients in $R_\Delta$
are $n$ and $n-1$. Here $D^n\cong\Z$ with trivial action and
$D^{n-1}$ contains a copy of $\Q_p$ as an abelian group.
Proposition~\ref{rank} gives injectivity of $\rho_n$, whereas
Theorems~\ref{main} and~\ref{oneclass} give $\theta=0$.
Consequently $E_\infty^{0,n}=0$. The only possible outgoing
differential from this position is
\[
        d_2^{0,n}:\Z\longrightarrow H^2(G;(D^{n-1})^{\mathrm{op}}).
\]
It is injective. Thus the countability assumption in the second
part of Theorem~\ref{oneclass} cannot in general be omitted,
even when the only uncountable group in the indicated range
occurs in degree $n-1$.

\subsection{Classes fixed by a subgroup in dimension three}\label{fx:section}

Let $G$ be an orientable $\PD_3$-group over every field. Use $R=\Z G$, $S=\Q G$ and $\Lambda=\Z_{(p)}G$. Write $K_{(p)}=\Z_{(p)}\otimes_\Z K$. Fix a
finite generating tuple $s_1,\ldots,s_b$ and use the Cayley sequence
\[
  0\longrightarrow K\longrightarrow R^b
  \xrightarrow{\partial_1} R\longrightarrow\Z\longrightarrow0,
  \qquad \partial_1(c)=\sum_i c_i(s_i-1).
\]
Take $L,W,W_p$ as in Proposition~\ref{primary} and let the rows of
$M$ generate $L$. Put $B_{p,k}=R/p^kR$ and write $p^{e_p}$ for
the exponent of $W_p$, with $e_p=0$ if $W_p=0$. For a nonempty
set $I$ of indices with $s_i\ne1$ put $H=\langle s_i:i\in I\rangle$.
Consider the condition
\begin{equation}\label{fx:test}
  h\in B_{p,k}^b,\quad Mh=0
  \quad\Longrightarrow\quad
  h_i=(s_i-1)v\quad(i\in I)
  \quad\text{for some }v\in B_{p,k}.
\end{equation}
Here $h$ is a column. The element $v$ may depend on $p,k,h$
but must be the same for every $i\in I$. Once $I$ is fixed, the
finite exceptional sets in the next two propositions are
independent of $k$ and $h$.

\begin{proposition}\label{fx:columns}
Outside a finite set of primes, for every $k\ge1$ there is an
isomorphism of right modules
\begin{equation}\label{fx:quotient}
 \frac{\{h\in B_{p,k}^b:Mh=0\}}
      {\{((s_i-1)v)_i:v\in B_{p,k}\}}
       \ \cong\ W_p[p^k]^{\mathrm{op}} .
\end{equation}
At each such prime with $W_p\ne0$, condition~\eqref{fx:test} for
$k=e_p$ implies it for all $k\ge1$. If $W_p=0$ it holds for all $k$.
\end{proposition}

\begin{proof}
Write $B=B_{p,k}$. Since $H^1(G;B)=H^2(G;B)=0$ by the filtration
with factors $\F G$, every map $K\to B$ extends to $R^b$ and
two extensions differ by a map through $\partial_1$ with values
given by right multiplication on $R$. Thus restriction to $K$
identifies the quotient with $\Hom_R(W_p,B)$, since $B$ is
$p$-primary. Put $\Lambda=\Z_{(p)}G$. Applying
$\Hom_\Lambda(W_p,-)$ to multiplication by $p^k$ on $\Lambda$
identifies this Hom group with
$\Ext^1_\Lambda(W_p,\Lambda)[p^k]$, since $\Hom_\Lambda(W_p,\Lambda)=0$.
Proposition~\ref{extcone} gives \eqref{fx:quotient}.

For $k<e_p$ multiply the column by $p^{e_p-k}$ to embed it at
level $e_p$. The resulting $v$ vanishes modulo $p^{e_p-k}$,
since $s_i-1$ is injective there for any $i\in I$. Indeed
$G$ is torsion-free by finite cohomological dimension over
each $\F$, and the vectors have finite support. Division gives
the required solution. For $k>e_p$, every map $W_p\to B_{p,k}$
takes values in $p^{k-e_p}B_{p,k}\cong B_{p,e_p}$. Hence modulo
the denominator in \eqref{fx:quotient} every column comes from
level $e_p$ by multiplication by $p^{k-e_p}$. This proves the
assertions, including the case of a zero quotient.
\end{proof}

\begin{proposition}\label{fx:fixed}
One has $(D^3)^H\ne0$ if and only if $H_3(G;\Z)$ is cyclic and
\eqref{fx:test} holds for $k=e_p$ at almost all primes with
$W_p\ne0$. In this case, outside a finite set of primes,
\begin{equation}\label{fx:kernel}
 \{h\in B_{p,k}^b:Mh=0,\ h_i=0\ (i\in I)\}
       \ \cong\ W_p[p^k]^{\mathrm{op}}
                   \qquad(k\ge1).
\end{equation}
For any $a\ne1$ one has
$(D^3)^{\langle a\rangle}\cong H^2(G;\Z[G/\langle a\rangle])$.
\end{proposition}

\begin{proof}
By the calculation for induced coefficients following
Proposition~\ref{cap:defect}, $(\ker\rho_3)^{\mathrm{op}}\cong
\mathcal R(W_p)$. No nonidentity element fixes a nonzero vector
in this module. Indeed, for almost all $p$,
Proposition~\ref{extcone} embeds $W_p[p]$ in a finite free
$\F G$-module by evaluation on generators of $W_p/pW_p$ and
change of sides. A nonzero fixed vector in $W_p$ would give one
of order $p$, contrary to finite support. This proves the assertion
on passing to the reduced product. Also $D^2=0$ by
Lemma~\ref{torsion} since $X_1$ is finite and $H^2(G;S)=0$. Thus the last isomorphism follows from
\[
 0\longrightarrow R\xrightarrow{\,\cdot(a-1)\,}R
       \longrightarrow\Z[G/\langle a\rangle]\longrightarrow0 .
\]

Let $0\ne x\in(D^3)^H$. Then $\rho_3(x)\ne0$, so $H_3(G;\Z)$
is cyclic by Proposition~\ref{cdform}. By dimension shifting
represent $x\in\Ext^1_R(K,R)$ by
\[
                 0\longrightarrow R\longrightarrow Y
                      \longrightarrow K\longrightarrow0 .
\]
Put $d_i=s_i^{-1}-1$. Right multiplication by $d_i$ on $R$
extends to $\sigma_i:Y\to S$, since $\rho_3(x)d_i=0$ by
rational duality. For $i\in I$ we can take $\sigma_i:Y\to R$
since $xd_i=0$. Both assertions follow by applying $\Hom_R$
to the extension. Put
\[
  j:S\longrightarrow S^b,\qquad j(u)=(ud_i)_i,\qquad
  Q=S^b/j(S).
\]
The row $(\sigma_i(y))_i$ modulo $j(S)$ depends only on the
image of $y$ in $K$, and defines $f:K_\Q\to Q$ by rational
extension. Its class in $H^2(G;Q)$ maps to $\rho_3(x)$ under
the connecting map for $j$, by the morphism of extensions
given by the $\sigma_i$.

We claim that
\begin{equation}\label{fx:inverse}
  1_Q=fu+v l,\qquad
  u:Q\to K_\Q,\quad l:Q\to S^m,\quad v:S^m\to Q
\end{equation}
for some finite $m$. Take a length three resolution of $\Q$
by finitely generated projectives starting with the rational
Cayley sequence, as in Section~\ref{sec:compare}. Its reversed
dual resolves $\Q$ and has second syzygy $Q$. Comparison maps
in both directions induce mutually inverse maps on the second
syzygies modulo maps through finite projectives. Indeed on cycles
the homotopies factor the differences through the next terms.
Now $H^2(G;Q)$ is the quotient of $\Hom_S(K_\Q,Q)$ by just
these maps, since maps into finite projectives extend to $S^b$
by $H^2(G;S)=0$. The comparison class is nonzero, since otherwise
$K_\Q$ would be projective, contradicting $\operatorname{cd}_\Q G=3$.
The connecting map identifies $H^2(G;Q)$ with $H^3(G;S)=\Q$
since $j_*$ vanishes in degree three. Thus $f$ represents a
nonzero multiple of the comparison class. This gives
\eqref{fx:inverse} on enlarging a finite projective to a finite
free module.

For $Mh=0$ lift $h$ to an integral column $\widetilde h$ and put
$z=p^{-k}\widetilde h$, $q=[(z_i^*)_i]\in Q$. Each fixed
$S$-linear functional on $Q$ takes at $q$ the value $(cz)^*$
for a fixed $c\in K_\Q$, since vanishing on $j(S)$ is precisely
the cycle equation after inversion. Some integer multiple of $c$
lies in $L$, and $Lz\subseteq R$. Apply this to the coordinates
of $u$ and $l$ in \eqref{fx:inverse}. Outside a finite set of
primes, independently of $k$ and $h$, we have
$u(q)\in K_{(p)}$ and $l(q)\in\Lambda^m$. Exclude also the
denominators of representatives for the images under $v$ of the
basis vectors. Since $\sigma_i$ is integral for $i\in I$,
\eqref{fx:inverse} gives one $w\in S$ with
\[
               z_i-(s_i-1)w\in\Lambda\qquad(i\in I).
\]
The image of $p^kw$ in $S/\Lambda$ is fixed by $s_i$ for
$i\in I$, hence zero by finite support. Reducing $p^kw$ modulo
$p^k$ proves \eqref{fx:test}. Each class in \eqref{fx:quotient}
now has a unique representative vanishing on $I$, since $s_i-1$
is injective on $B_{p,k}$. This proves \eqref{fx:kernel}.

Conversely, cyclicity supplies $x$ with $\rho_3(x)\ne0$ by
Proposition~\ref{cdform}. Take $Y$ and the $\sigma_i$ as above,
now all with values in $S$. Choose $m>0$ clearing their denominators
on lifts of the rows of $M$. If $y$ lifts $c\in K$, we obtain maps
\[
  \beta_i:W\longrightarrow T=S/R,\qquad c+L\longmapsto m\sigma_i(y)+R.
\]
For each row $r$ of $M$, the map
$y\mapsto\sum_i\sigma_i(y)r_i^*$ vanishes on $R$ by the cycle
equation. It factors through $K$ and extends rationally to
$S^b$ by $H^2(G;S)=0$. Clearing the denominators of these finitely
many extensions gives, for almost all $p$ and all $w\in W_p$,
\[
                       \sum_i\beta_i(w)r_i^*=0 .
\]
Indeed a fixed nonzero integer kills each sum, which is $p$-primary.
Identify $T[p^{e_p}]$ with $B_{p,e_p}$ by multiplication by $p^{e_p}$
on representatives. Apply \eqref{fx:test} to the column
$(\beta_i(w)^*)_i$. After inversion we obtain
$\beta_i(w)=\delta_p(w)d_i$ for all $i\in I$ with a common
$\delta_p(w)\in T[p^{e_p}]$. Right multiplication by any one
of these $d_i$ is injective, so $\delta_p$ is unique and $R$-linear.
Choose $n>0$ killing the finitely many omitted $W_p$. Taking the
direct sum of $n\delta_p$, extended by zero on the omitted terms,
gives $\delta:W\to T$ with $n\beta_i=\delta d_i$ for $i\in I$.

Pull these maps back to $K$. For the connecting map
$\partial:\Hom_R(K,T)\to\Ext^1_R(K,R)$ we have
$\partial\beta_i=mx d_i$. Indeed $m\sigma_i:Y\to S$ induces
$\beta_i$ on quotients and right multiplication by $md_i$ on
kernels. Hence $mnx-\partial\delta$ is fixed by $H$ and has
nonzero rational image, as $\partial\delta$ dies over $S$.
\end{proof}

\smallskip\noindent\emph{Invariants of the whole group.}
In dimension three we have
\[
 G\text{ is an orientable }\PD_3(\Z)\text{-group}
                  \quad\Longleftrightarrow\quad (D^3)^G\ne0 .
\]
Indeed, the proof of Proposition~\ref{fx:fixed} gives
$(\ker\rho_3)^G=0$, so a nonzero invariant has nonzero
rational image. Apply Theorem~\ref{oneclass}. Conversely,
integral duality gives $D^3\cong\Z$ with trivial action.
The examples following Proposition~\ref{survival} explain
the need for the survival condition in higher dimensions.

\begin{proposition}\label{fx:simple}
Suppose in addition that $G$ is infinite simple and every proper
subgroup is locally cyclic. Fix $a\ne1$ and $t$ not commuting
with $a$. Put $d=tat^{-1}$ and write $t=w(a,d)$. Let $U$ be the
second coordinate of the path of $w$ in the generating pair
$(a,d)$ and put $\alpha=1-U(1-d)$. If $(D^3)^{\langle a\rangle}\ne0$,
then for almost all $p$ there are embeddings of right modules
\[
  W_p[p^k]^{\mathrm{op}}\ \hookrightarrow\
                  \{v\in B_{p,k}:\alpha v=0\}\qquad(k\ge1).
\]
Thus if $\F G$ is a domain at infinitely many primes with
$W_p\ne0$, then for every $a\ne1$ one has
\[
   (D^3)^{\langle a\rangle}=0,\qquad H^2(G;\Z[G/\langle a\rangle])=0 .
\]
Under integral duality both groups are infinite cyclic.
\end{proposition}

\begin{proof}
The centralizer of $a$ is proper and abelian, and contains every
proper subgroup containing $a$. It is therefore maximal and
self-normalizing by simplicity. Distinct such centralizers intersect
trivially, since any common nonidentity element has an abelian
centralizer containing both. Thus $a$ and $d$ do not commute,
so both $(a,d)$ and $(a,t)$ generate $G$.

Pass to the tuple $(a,t)$. By the comparison following
Proposition~\ref{extcone} this preserves $W_p$ up to isomorphism
for almost all $p$. The second coordinate of the path of
$tat^{-1}$ is $1-d$, so the cycle of the word $tw(a,tat^{-1})^{-1}$
has second coordinate $\alpha$. A nonzero
integer multiple of this cycle belongs to $L$. Hence outside
finitely many primes every column $(0,v)^t$ killed by $M$
satisfies $\alpha v=0$. Apply \eqref{fx:kernel} with $I=\{1\}$.
For $k=1$ the target vanishes whenever $\F G$ is a domain,
since $\alpha$ has augmentation one. Under integral duality
$D^3=\Z$ with trivial action.
\end{proof}

Under the hypotheses on $G$ in Proposition~\ref{fx:simple}, if integral duality fails, the stabilizer of any nonzero class
$x\in D^3$ is trivial or a maximal proper subgroup. Indeed if
$a\ne1$ fixes $x$ then for $g\in C_G(a)$ the class $x(g-1)$
lies in $\ker\rho_3$ and is fixed by $a$, hence vanishes by
the proof of Proposition~\ref{fx:fixed}. The stabilizer contains
$C_G(a)$ and cannot be $G$ by Theorem~\ref{oneclass}.

\section{Inverting coefficients from proper subgroups}
\label{inv:section}

Throughout this section $G$ is an orientable
$\PD_3$-group over every field. Assume also that
\begin{equation*}\tag{S}\label{inv:simple}
 G\text{ is infinite simple and every proper subgroup is locally cyclic.}
\end{equation*}
The group is torsion-free by considering prime fields. Each
noncommuting pair generates $G$. For $g\ne1$ the centralizer
$C_G(g)$ is proper and contains every proper subgroup containing
$g$. Hence the maximal proper subgroups are precisely these
centralizers. Two distinct ones intersect trivially, and each
is self-normalizing by simplicity and maximality. Thus each is
malnormal. Let $\mathcal C$ be their set, with the conjugation
action, and put $\Delta=\ker(\Z[\mathcal C]\to\Z)$.

Write $R=\Z G$, $S=\Q G$. For $H\in\mathcal C$ let $R_H=\Z H$
and let $\Sigma_H$ consist of the elements of $R_H$ whose
coefficients have greatest common divisor one. This set is
multiplicative since $kH$ is a domain for every field $k$,
as one sees by restricting finite supports to cyclic subgroups.
Denote by $U$ the ring obtained from $R$ by adjoining a symbol
$t_s$ with $st_s=t_ss=1$ for each $s\in\bigcup_H\Sigma_H$.
In particular $g-1$ is a unit for $g\ne1$. The involution of $R$
extends to $U$. Write $X^{\rm op}$ for change of sides by this
involution. For a commutative ring $k$ write $U_k=k\otimes_\Z U$.
This notation for $U_k$ is local to this section. Below we prove that $R$ embeds in $U$. We shall see that even
inverting the coefficients from all proper subgroups at once
preserves the orders of the individual relations at almost all
primes.

\subsection{The construction of the ring}

Call a left $R$-module $M$ regular in this section if each
$s\in\bigcup_H\Sigma_H$ acts injectively on $M$. Use the same
convention for right modules. Denote restriction to $H$ by
$M|_H$ and put
\[
  M(H)=\Sigma_H^{-1}(M|_H),\qquad T_H(M)=M(H)/(M|_H)
\]
for regular $M$. These localizations are over the commutative
rings $R_H$.

\begin{lemma}\label{inv:filtration}
For regular $M$ the map $M\to U\otimes_R M$ is injective.
If $M$ is torsion-free over $\Z$ and each $M/pM$ is regular,
the target and the cokernel are torsion-free over $\Z$.
For any regular $M$ the map induces an isomorphism on $H_j(G;-)$
for $j\ge2$ and an injection for $j=1$.
\end{lemma}
\begin{proof}
Choose representatives $\mathcal T$ of the conjugacy classes
in $\mathcal C$. To $M$ adjoin the modules
$R\otimes_{R_H}M(H)$, $H\in\mathcal T$, by the pushout
\[
\begin{array}{ccc}
 \displaystyle\bigoplus_{H\in\mathcal T} R\otimes_{R_H} M|_H
    &\longrightarrow&M\\
 \big\downarrow&&\big\downarrow\\
 \displaystyle\bigoplus_{H\in\mathcal T} R\otimes_{R_H}M(H)
    &\longrightarrow&M^+ .
\end{array}
\]
The top map is multiplication and the left map is injective.
Thus $M\subset M^+$ and
\begin{equation}\label{inv:quot}
 M^+/M=\bigoplus_{H\in\mathcal T} R\otimes_{R_H}T_H(M).
\end{equation}
On restriction to $K'\in\mathcal T$ the double coset
decomposition has only one summand with nontrivial intersection
$K'\cap gHg^{-1}$, namely $H=K'$, $g\in K'$. On this summand
the top map is the identity. Taking its pushout first gives
\begin{equation}\label{inv:res}
 0\to M(K')\to M^+|_{K'}\to
     \bigoplus_{H,g}R_{K'}\otimes_\Z T_H(M)\to0 ,
\end{equation}
where the sum uses the remaining double cosets.
For every abelian group $V$, elements of $\Sigma_{K'}$ act
injectively on $R_{K'}\otimes_\Z V$. It suffices to take the
finitely generated subgroup of $V$ spanned by the coefficients
of a proposed kernel element. For an infinite cyclic summand
use the domain property, and for a summand of order $p^m$ reduce
modulo $p$ and induct on $m$. Thus $M^+$ is regular by
\eqref{inv:res} and conjugation.

Under the additional hypotheses each $T_H(M)$ is torsion-free
over $\Z$. Indeed $p(x/s)=y\in M$ implies $px=sy$, whence
$y=py'$ by regularity modulo $p$ and $x=sy'$ by cancellation.
Now \eqref{inv:quot} gives torsion-freeness of $M^+$, and
\eqref{inv:res} remains exact modulo $p$ with both end terms
regular for $K'$. Thus the hypotheses persist.

Iterate, starting with $M_0=M$ and putting $M_{j+1}=M_j^+$.
Every specified element acts bijectively on the union, since
division is possible at the next stage. Every $R$-map from
$M$ to a $U$-module extends uniquely through the pushouts
by localization and induction. Hence the union is $U\otimes_R M$.
Finally the quotients in \eqref{inv:quot} have zero homology
in degrees at least two by Shapiro's lemma. Each $H$ is a
directed union of cyclic subgroups, so the assertion for $H$
with arbitrary coefficients follows from the bar complex.
The homology assertions now follow by passage to the union.
\end{proof}

The lemma applies to $R$ and to $\Delta$, since $\Delta|_H$
is free over $R_H$. Indeed $[K']-[H]$ for $K'\ne H$ form a
basis permuted freely by $H$. In particular
\[
                    Y=U\otimes_R\Delta
\]
is torsion-free over $\Z$ and contains $\Delta$.
Write $Y_k=k\otimes_\Z Y$. For a field $k$, the construction
over $kG$ using the images of the same denominators gives
$U_k$ by its presentation. The proof of the lemma applies
over $k$ and gives $kG\subset U_k$ and $k\otimes_\Z\Delta
\subset Y_k$.

\begin{lemma}\label{inv:tor}
The right $R$-module $U$ has flat dimension at most one.
For regular $M$ one has $\operatorname{Tor}_1^R(U,M)=0$.
Moreover
\begin{equation}\label{inv:shift}
 \operatorname{Tor}_1^R(U,\Z)\cong Y,\qquad
 \Ext^i_U(Y,N)\cong H^{i+1}(G;N)\quad(i\ge0)
\end{equation}
for every left $U$-module $N$. The same conclusions hold over
any field $k$, with $R,U,Y,\Z$ replaced by $kG,U_k,Y_k,k$.
\end{lemma}
\begin{proof}
Apply the right module construction to $M_0=R$. Each $M_j$
is flat on restriction to every $R_H$, by induction using
\eqref{inv:res}. The first term is flat by localization and
the last by integer torsion-freeness of $T_H(M_j)$.
Consequently $M_j|_H\to M_j(H)$ gives a flat resolution of
$T_H(M_j)$ of length one. It remains injective on tensoring
with $M|_H$ for regular $M$, since one may localize the second
factor instead and $M_j|_H$ is flat. Induce to $R$, use
\eqref{inv:quot} and pass to the union. This proves both
assertions on flatness and Tor.

For $H\in\mathcal C$ all homology and cohomology of $H$ with
coefficients in a $U$-module vanish. A nonidentity central
element $h$ acts as the identity on these groups whereas $h-1$
is invertible on the coefficients as an $R_H$-map. The module
$\Z[\mathcal C]$ is a direct sum of the permutation modules
$\Z[G/H]$ for $H\in\mathcal T$. By induction from the stabilizers,
its Tor with $U$ and its Ext into $N$ vanish in all degrees.
The augmentation sequence gives the Tor formula and
$\Ext_R^i(\Delta,N)\cong H^{i+1}(G;N)$. A projective
resolution of $\Delta$ remains a resolution on tensoring with
$U$ by the first part, so adjunction proves \eqref{inv:shift}.
The field case has the same proof. The Ext isomorphism holds also after localization at any set of integer primes, by localizing a projective resolution and applying adjunction.
\end{proof}

\subsection{A left ideal and its quotient}

Fix a noncommuting pair $a,b$ and use the Cayley sequence
with this marking. Put
\[
 K=\{(u,v)\in R^2:u(a-1)+v(b-1)=0\},\qquad \pi(u,v)=v .
\]
Take $L\subset K$ as in Proposition~\ref{primary}. Write
$W=K/L$, $J=\pi(K)$ and $J_0=\pi(L)$.

\begin{proposition}\label{inv:main}
One has $U\otimes_R K\cong UJ$, $U/UJ\cong Y$ and an exact
sequence
\begin{equation}\label{inv:exact}
 0\to U\otimes_R W\to U/UJ_0\xrightarrow{q} Y\to0 ,
 \qquad 1\otimes[c]\longmapsto\pi(c)+UJ_0 .
\end{equation}
For almost every $p$ the map $W_p\to U\otimes_R W_p$ is
injective. Thus for every $c\in K$ the $p$-part of the
order of $\pi(c)+UJ_0$ equals the order of the projection of
$[c]$ to $W_p$ at all such primes. Integral duality holds if
and only if $UJ$ is finitely generated.
\end{proposition}
\begin{proof}
For the augmentation ideal $I$ in $R$ one has
$\operatorname{Tor}_1^R(U,I)=0$ by Lemma~\ref{inv:tor}.
Tensoring $0\to K\to R^2\to I\to0$ embeds $U\otimes_R K$
in the kernel of $(u,v)\mapsto u(a-1)+v(b-1)$ over $U$.
Its cokernel in this kernel is
$\operatorname{Tor}_1^R(U,\Z)\cong Y$. Projection to $v$
identifies the kernel with $U$, since $a-1$ is a unit, and
identifies the image with $UJ$. Right exactness on $L\to K\to W$
gives \eqref{inv:exact}.

For almost all $p$ with $p^e=\exp W_p>1$,
Proposition~\ref{extcone} identifies $W_p$ after inversion
of sides with $\Hom_R(W_p,R/p^eR)$. Indeed apply the connecting
map for multiplication by $p^e$ on $\Z_{(p)}G$, using that $p^e$
kills $W_p$. Evaluation on a finite generating set embeds this
dual in a finite free $(R/p^eR)$-module. Thus $W_p$ is regular,
and Lemma~\ref{inv:filtration} proves injectivity. Tensor products
commute with the primary direct sum, which gives the order
assertion. Under integral duality $K$ is finitely generated.
Conversely, if $UJ$ is finitely generated, enlarge $L$ by
finitely many elements of $K$ to make $UJ_0=UJ$. Apply the
injectivity assertion to the enlarged $L$ and use
Proposition~\ref{primary}.
\end{proof}

\begin{proposition}\label{inv:field}
For every field $k$, $Y_k=U_k/U_kJ$ has projective dimension
one and $U_kJ$ is finitely generated projective. Moreover
\begin{equation}\label{inv:endo}
 \operatorname{End}_{U_k}(Y_k)=k,\qquad
 \Hom_{U_k}(Y_k,U_k)=0,\qquad
 \Ext^1_{U_k}(Y_k,U_k)\cong Y_k^{\rm op}.
\end{equation}
\end{proposition}
\begin{proof}
The argument with $I$ applies over $k$, since
$k\otimes_\Z K$ is the cycle module over $k$. It is finitely
generated by $\FP_2(k)$. By \eqref{inv:shift} and duality
$\Ext^2_{U_k}(Y_k,N)\cong H_0(G;N)=0$ for every $U_k$-module $N$.
Taking $N=U_k$ gives the Hom and Ext formulas by the vanishing
of $\operatorname{Tor}_2^{kG}(U_k,k)$ and the calculation of
$\operatorname{Tor}_1$ in Lemma~\ref{inv:tor}. Since $Y_k\ne0$
its projective dimension is exactly one, so $U_kJ$ is projective.
Finally
\[
 \operatorname{End}_{U_k}(Y_k)\cong H^1(G;Y_k)\cong H_2(G;Y_k)
    \cong H_2(G;k\otimes_\Z\Delta)\cong H_3(G;k)\cong k .
\]
The third isomorphism follows from Lemma~\ref{inv:filtration},
and the fourth from the permutation sequence, whose middle
term has zero homology in degrees two and three. The identity
spans this one-dimensional algebra.
\end{proof}

\subsection{Lifting an endomorphism}

Fix $0\ne c\in H_3(G;\Z)$ and the heights $h_p$ of
Proposition~\ref{cdform}. For a positive integer $m$ put
$O=\Z[1/m]$, $B=U_O$ and $E=B/BJ_0$. Write $q$ also for
the map obtained from \eqref{inv:exact} over $O$, so
\begin{equation}\label{inv:lift}
 0\to T=\bigoplus_{p\nmid m}T_p\to E\xrightarrow{q} Y_O\to0,
 \qquad T_p=U\otimes_R W_p .
\end{equation}
Use the subscript $(p)$ for localization over
$\Z$ at $p$.

\begin{proposition}\label{inv:integral}
For $m$ divisible by a suitable fixed integer one has
$\operatorname{End}_B(Y_O)=O$ and composition with $q$ embeds
$\Hom_B(Y_O,E)$ in $O$. Its image is nonzero if and only if
$G$ has integral duality. For $p\nmid m$ the map formed after
localizing the modules and ring at $p$ has image
$p^{h_p}\Z_{(p)}$. This image agrees with the localization of
the global image for some $p\nmid m$ if and only if $G$ has
integral duality, in which case it agrees for every $p\nmid m$.
\end{proposition}
\begin{proof}
Rationalization embeds the endomorphism ring in $\Q$ by
\eqref{inv:endo} and integer torsion-freeness of $Y$. If it
contained a rational number with reduced denominator divisible
by $p\nmid m$, it would contain $1/p$, whereas $Y_{\F}\ne0$.
This also gives the endomorphism ring over $B_{(p)}$.

Take $m$ divisible by all the exceptional primes of
Propositions~\ref{extcone} and~\ref{inv:main} and
Lemma~\ref{ip:local}. Here $L$ may be generated by cycles
of closed words as in that lemma. Indeed each finite integral
cycle is a sum of circuits with signs, and one may join them
to the base vertex and concatenate, reversing when necessary.
To compute the order of the class in
$\Ext_B^1(Y_O,T_p)$ obtained by projecting \eqref{inv:lift}
to $T_p$, use $0\to B\otimes_R K\to B\to Y_O\to0$.
The map on $K$ describing the extension is
$z\mapsto1\otimes[z]_p$, where $[z]_p$ is the projection to
$W_p$. In the Cayley sequence this represents the image of
$\xi_p\in H^2(G;W_p)$ from Lemma~\ref{ip:local}.
Restriction of a map $R^2\to T_p$ to $K$ is
multiplication on the second coordinate by
$v-(b-1)(a-1)^{-1}u$, where $u,v$ are its two values.
Thus the two cokernels computing these groups agree. The
same argument applies after localization at $p$.

The map $W_p\to T_p$ of Lemma~\ref{inv:filtration} induces an isomorphism
on $H_2(G;-)$ and an injection on $H_1(G;-)$. Local duality and
Lemma~\ref{ip:local} give $H^1(G;T_p)=0$ and show that the
projected extension has order $p^{h_p}$. If $W_p=0$ then
$h_p=0$ by Proposition~\ref{extcone}. Thus
$\Hom_B(Y_O,T_p)=0$ by \eqref{inv:shift} and adjunction, and the same holds
with $T$ in place of $T_p$ since $Y_O$ is cyclic. This proves
injectivity. Over $B_{(p)}$ the obstruction to lifting a scalar
is its product with the projected class, of the same order by
the calculation on $K$. This gives the local image.

Suppose a nonzero scalar lifts. Clearing its denominator gives
$s:Y_O\to E$ with $qs=d\,1_{Y_O}$ for some nonzero integer $d$.
The image of $d\,1_E-sq$ lies in $T$ and is cyclic over $B$
since $E$ is cyclic. Thus some positive integer $N$ kills this
image. Restricting to $T$ gives $NdT=0$. Consequently $T_p=0$
for $p\nmid mNd$, so $W_p=0$ at these primes by
Proposition~\ref{inv:main}. This gives integral duality by
Proposition~\ref{primary} and Theorem~\ref{odd}\textup{(ii)}.
Conversely, under integral duality only finitely many $W_p$
are nonzero by finite generation of $K$. An integer killing
their direct sum kills $T$, and multiplication by that integer
on $E$ factors through $q$.

If the two images agree at even one $p\nmid m$, the global
image is nonzero since $p^{h_p}\Z_{(p)}\ne0$. Conversely,
integral duality makes $UJ$ finitely generated by
Proposition~\ref{inv:main}. Hence $Y_O=B/BJ$ is finitely
presented over $B$. Applying $\Hom_B(-,E)$ to a finite
presentation and localizing the resulting kernel shows that
formation of $\Hom_B(Y_O,E)$ commutes with localization at
each $p\nmid m$. Exactness of localization gives the assertion
on images.
\end{proof}

\begin{proposition}\label{v:poly}
Let $m$ satisfy Proposition~\ref{inv:integral} and put
$\mathcal A_0=\operatorname{End}_B(E)$. The following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ has integral duality.
\item Some positive integer kills every additive commutator
$uv-vu$ in $\mathcal A_0$.
\item For some $d\ge1$ and integers $c_\sigma$ not all zero,
\[
      \sum_{\sigma\in\mathfrak S_d} c_\sigma
        z_{\sigma(1)}\cdots z_{\sigma(d)}=0
           \quad(z_1,\ldots,z_d\in\mathcal A_0).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Every endomorphism of $E$ preserves its integer torsion $T$
and induces a scalar on $Y_O$. Under integral duality $T$ has
bounded exponent by Proposition~\ref{primary}. This proves
\textup{(ii)}, which gives \textup{(iii)}.

Suppose instead that there are infinitely many primes with
$W_p\ne0$. Take one such $p\nmid m$ with some $c_\sigma$
nonzero modulo $p$. Write $p^e=\exp W_p$ and choose
$\beta:W_p\to R/p^eR$ and $w\in W_p$ with
$\alpha=\beta(w)\bmod p\ne0$ as in the proof of Proposition~\ref{v:family}.
For $g\in G$ the endomorphism $u_g(x)=\beta(x)g w$ of $W_p$
factors through $R/p^eR$. It therefore kills $\xi_p$ on
cohomology since $H^2(G;R/p^eR)=0$. By the description of the
projected class in Proposition~\ref{inv:integral} and naturality,
$1\otimes u_g$ kills the class in $\Ext^1_B(Y_O,T_p)$.
In the exact sequence
\[
 \Hom_B(E,T_p)\to\Hom_B(T,T_p)\to\Ext^1_B(Y_O,T_p)
\]
the map $(1\otimes u_g)\operatorname{pr}_p$ therefore has zero
connecting image. It extends to a map $E\to T_p$.
Composing with inclusion gives $z_g\in\mathcal A_0$.

Evaluate the proposed identity on $1\otimes w$ using the
$z_{g_i}$, apply injectivity on $W_p$, then apply $\beta$ and
reduce modulo $p$. This gives
\[
       \sum_\sigma\bar c_\sigma\,
       \alpha g_{\sigma(d)}\alpha\cdots
                      \alpha g_{\sigma(1)}\alpha=0 .
\]
Here the order reverses because multiplication is composition.
Expansion gives distinct formal words with nonzero coefficients
after omitting zero terms. In each word every variable occurs once,
with one constant in each gap and at both ends.

We can assign group elements to the variables successively,
preserving distinctness after adjacent constants are multiplied.
If the remaining variable orders differ there is no collision.
If these orders agree and the variable being assigned lies in
different gaps, a collision prescribes its value. In the same
gap equality requires $xgy=x'gy'$. For distinct pairs this
excludes at most a coset of a centralizer of infinite index.
Indeed $G$ is infinite simple, and a nontrivial finite conjugacy
class is impossible. For identical pairs the words already
differ elsewhere. The covering lemma~\cite{BHNeu} permits each
choice. The final distinct group elements are linearly independent,
a contradiction. Proposition~\ref{primary} proves \textup{(i)}.
\end{proof}

\subsection{Independence after inversion}

We verify the coefficient conditions of
Proposition~\ref{v:family} for $U$. The first one requires
more than integer torsion-freeness.

\begin{lemma}\label{inv:almost}
Every nonzero element of $U$ or $Y$ remains nonzero modulo $p$
for almost all primes $p$.
\end{lemma}
\begin{proof}
Put $V_H=\Sigma_H^{-1}R_H/R_H$. A finite family in $V_H$
independent after rationalization remains independent in
$V_H/pV_H$ for almost all $p$. Indeed write its members as
$x_i/s$ with common denominator, using a single infinite cyclic
subgroup $C\le H$ containing the supports. Over $k=\Q$ or
$\F$, a linear combination vanishes in $k\otimes_\Z V_H$
precisely when $s$ divides the corresponding combination of
the $x_i$ in $kH$. This is equivalent to divisibility in $kC$
by projection onto the identity coset, and all denominators
remain nonzero. Identify $kC$ with $k[t,t^{-1}]$. Multiply $s$
by a monomial so that it has degree $d$ and nonzero constant
term. Away from the primes dividing the leading or constant
coefficient, the remainders in the basis $1,t,\ldots,t^{d-1}$
modulo $s$ reduce from their rational values. This follows by
polynomial division and the expression for $t^{-1}$ modulo $s$.
A nonzero minor proves independence. For $d=0$ the quotient
is zero.

In the construction of Lemma~\ref{inv:filtration} start with
$M_0=R$ or $\Delta$. Each $T_H(M_0)$ is a direct sum of copies
of $V_H$. Localize \eqref{inv:res} over $R_{K'}$ and compare
the two rows. The left term is already localized. Taking
cokernels gives, as abelian groups,
\[
           T_{K'}(M_{j+1})\cong
            \bigoplus_{H,g} V_{K'}\otimes_\Z T_H(M_j).
\]
Thus each successive quotient in \eqref{inv:quot} is a direct
sum of finite tensor products of the $V_H$. Every nonzero
element in one such product remains nonzero modulo almost all
primes. Indeed choose a rational basis in each factor from
the finitely many vectors occurring in an expression for the
tensor. Clear denominators in the change of coordinates and
use independence modulo $p$ in each factor and integer
torsion-freeness of the product. Now take the first stage
containing the given element. Its nonzero class in the
successive quotient, or in the free abelian group $M_0$,
survives modulo almost all primes. All later quotients are
torsion-free, so reduction of this stage embeds in reduction
of the union.
\end{proof}

\begin{lemma}\label{inv:mix}
For $k=\F$, $0\ne u\in kG$ and $0\ne v\in U_k$, there is
$g\in G$ with $ugv\ne0$.
\end{lemma}
\begin{proof}
Take the first stage containing $v$ in the reduction modulo $p$
of the filtration starting at $R$. In degree zero use Lemma~\ref{v:separate}. Otherwise the leading class has a nonzero
component in $kG\otimes_{kH}V$ for some $H\in\mathcal T$
by \eqref{inv:quot}. Write its support as distinct cosets
$t_iH$ with nonzero coefficient vectors and choose one, $t_0H$.
Fix $x_0$ in the support of $u$.

Every nonidentity element fixes at most one point of $G/H$ by
malnormality. Choose $dH$ fixed by none of $x_0^{-1}x$ for
$x\ne x_0$ in the support of $u$. Put $g=dh t_0^{-1}$ with
$h\in H$. Among the images of $t_0H$ under the letters $xg$
only $x_0g$ lands at $x_0dH$. For $i\ne0$ the map
$h\mapsto ht_0^{-1}t_iH$ is injective by malnormality.
For each such $i$ and $x$ at most one $h$ can give
$xgt_iH=x_0dH$. Avoid these finitely many choices in $H$.
The surviving coefficient at $x_0dH$ is a nonzero scalar times
a translate of the chosen vector. Thus $ugv\ne0$.
\end{proof}

\begin{proposition}\label{inv:ring}
The group $H^3(G;U)$ is divisible. Under integral duality it
is zero. Otherwise there is a family
$(x_i)_{i\in I}$ in $\ker(H^3(G;R)\to H^3(G;S))$,
$|I|=2^{\aleph_0}$, such that the map
\[
  (U_\Q)^{(I)}\longrightarrow H^3(G;U),\qquad
  (t\otimes u)_i\longmapsto\iota(t x_i)u
\]
on elementary tensors in the $i$-th summand is an injection
of right $U$-modules, where $\iota$ is change of coefficients.
Its image intersects the integer torsion trivially.
\end{proposition}
\begin{proof}
Since $H^3(G;U/pU)\cong H_0(G;U/pU)=0$, multiplication by
each $p$ on $H^3(G;U)$ is onto. Under integral duality
use $H_0(G;U)=0$. Otherwise $U$ is
countable by its presentation and torsion-free over $\Z$.
Lemmas~\ref{inv:almost} and~\ref{inv:mix} give the two
conditions of Proposition~\ref{v:family}, so we may choose
the $\iota(x_i)$ independent over $U$. By Proposition~\ref{v:free} the kernel in the statement is uniquely divisible. The formula is therefore balanced over $\Z$.
Clearing denominators proves injectivity and the last assertion.
\end{proof}

The projective dimension of $Y$ over $U$ is one under integral
duality and two otherwise. Over $U_{\Z_{(p)}}$ it is always
one. Indeed \eqref{inv:shift} and Proposition~\ref{cdform}
give $\Ext^i_U(Y,N)=0$ for $i\ge3$, since $N_G=0$.
Under integral duality, or after localization at $p$ using
local duality, the same holds for $i=2$. In either case
rationalization gives a lower bound of one by
Proposition~\ref{inv:field}. In the remaining case use
$\Ext^2_U(Y,U)\cong H^3(G;U)\ne0$.

\subsection{Heights and a criterion in degree two}

\begin{proposition}\label{inv:height}
The kernel of $H^3(G;R)\to H^3(G;U)$ is at most countable. For every
prime $p$ and $r\ge1$ there is an exact sequence of right
$U$-modules
\[
 0\to H^2(G;U)/p^rH^2(G;U)\to Y^{\rm op}/p^rY^{\rm op}
                  \to H^3(G;U)[p^r]\to0 .
\]
If $H_3(G;\Z)$ is not cyclic, this kernel is zero and
\[
 H^2(G;U)=0,\qquad
 \operatorname{tor}_\Z H^3(G;U)
                \cong Y^{\rm op}\otimes_\Z(\Q/\Z).
\]
\end{proposition}
\begin{proof}
Use a local fundamental class at $p$ for all powers of $p$.
By Theorem~\ref{odd}\textup{(i)} and \eqref{inv:shift},
\[
 H^2(G;U/p^rU)\cong H_1(G;U/p^rU)
       \cong H_1(G;U)/p^r H_1(G;U)
       \cong Y^{\rm op}/p^rY^{\rm op}.
\]
The middle step uses $H_0(G;U)=0$. For the last step, inversion
on both rings identifies $\operatorname{Tor}_1^R(\Z,U)$
with $\operatorname{Tor}_1^R(U,\Z)^{\rm op}$ as a right
$U$-module. This gives the sequence
by the coefficient exact sequence. The transition from $r$ to
$r+1$ is multiplication by $p$ on the first two terms and
inclusion on the third, by comparison of the multiplication
sequences.

Take $M=U$ or $U/R$, torsion-free over $\Z$ by
Lemma~\ref{inv:filtration}. We have $H^1(G;M/pM)=0$. For $U$
use \eqref{inv:shift} and \eqref{inv:endo} over $\F$, and
for $U/R$ use also $H^2(G;\F G)=0$. Induction gives vanishing
modulo every positive integer. Put $M_\Q=\Q\otimes_\Z M$.
Every $1$-cocycle with values in $M_\Q/M$ takes values in
$d^{-1}M/M$ for some $d$, as one sees on a finite generating
set of $G$. Consequently
\begin{equation}\label{inv:cap}
 H^2(G;M)\hookrightarrow H^2(G;M_\Q)
                       \cong H_1(G;M_\Q).
\end{equation}
The last group is countable. Taking $M=U/R$ gives the assertion
on the kernel by the coefficient sequence.

Use cap product with the fixed class $c$ in \eqref{inv:cap}.
For $M=U$ the first integral homology is $Y^{\rm op}$. For
$M=U/R$ the homology sequence gives
\[
           0\to Y^{\rm op}\to H_1(G;U/R)\to\Z\to0 .
\]
It splits over $\Z$, so every nonzero element of either first
homology group survives modulo almost all primes by
Lemma~\ref{inv:almost}. If $H_3(G;\Z)$ is not cyclic, then
$h_p>0$ for infinitely many $p$ by Proposition~\ref{cdform}
and local duality. At each such prime $c$ is divisible by $p$
after localization. For $x\in H^2(G;M)$, naturality of cap
product gives $c\frown x=0$ modulo $p$ in $H_1(G;M)$, since
localization at $p$ leaves $H_1(G;M)/pH_1(G;M)$ unchanged.
Thus $c\frown x=0$ and \eqref{inv:cap} gives $x=0$.
This proves injectivity in degree three for $R\to U$ and
vanishing in degree two for $U$. Taking the direct limit in
$r$ and summing over $p$ gives the torsion formula.
\end{proof}

\begin{proposition}\label{inv:scalar}
Fix any generator $\eta$ of the cyclic right $U_\Q$-module
$H^2(G;U_\Q)\cong Y_\Q^{\rm op}$. Then $G$ has integral
duality if and only if the image of
\[
                   H^2(G;U)\longrightarrow H^2(G;U_\Q)
\]
contains $n\eta$ for some nonzero integer $n$.
\end{proposition}
\begin{proof}
Under integral duality a finite resolution by finitely generated
projectives shows that rationalization commutes with cohomology.
In particular some nonzero integer multiple of $\eta$ lifts.

Conversely, put $A=U_\Q$, $P=UJ$ and $P_0=UJ_0$. By
\eqref{inv:exact}, $P/P_0\cong\bigoplus_p T_p$ is torsion
over $\Z$, so $P_\Q=(P_0)_\Q=AJ$. For $N=U$ or $A$ the
Cayley sequence gives a natural identification
\[
 H^2(G;N)\cong
 \Hom_U(P,N)\big/\{x\mapsto xz:z\in N\}.
\]
Indeed, by Proposition~\ref{inv:main} the second coordinate
identifies $U\otimes_R K$ with $P$. A row with second coordinate
$x$ then has first coordinate $-x(b-1)(a-1)^{-1}$. Thus the
restriction of a map $R^2\to N$ with values $r,s$ on the basis
sends $x$ to $x(s-(b-1)(a-1)^{-1}r)$, and the factor in
parentheses ranges over $N$. For $N=A$ use also
$\Hom_U(P,A)\cong\Hom_A(P_\Q,A)$ by adjunction. Hence the
coefficient map sends the class of $\sigma:P\to U$ to that of
$\sigma_\Q:P_\Q\to A$.

Choose $\sigma$ representing a lift of $n\eta$ with $n\ne0$.
Then $[\sigma_\Q]$ still generates $H^2(G;A)$ over $A$ on the
right. By Proposition~\ref{inv:field} the left $A$-module
$P_\Q$ is finitely generated projective. Take a finite dual
basis $u_i\in P_\Q$, $\varphi_i\in\Hom_A(P_\Q,A)$. For each $i$
there are $b_i,c_i\in A$ with
$\varphi_i(x)=\sigma_\Q(x)b_i+xc_i$. Consequently
\[
 x=\sum_i\varphi_i(x)u_i=\sigma_\Q(x)v+xw,\qquad
 v=\sum_i b_i u_i,\quad w=\sum_i c_i u_i .
\]
Both $v$ and $w$ lie in $(P_0)_\Q$. Choose $d>0$ with
$dv,dw\in P_0$. Since $U$ embeds in $A$, for every $x\in P$
we have
\[
              dx=\sigma(x)(dv)+x(dw)\in P_0 .
\]
Thus one integer kills $P/P_0$. For $p\nmid d$ we get $T_p=0$,
and $W_p$ embeds in $T_p$ for almost all $p$ by
Proposition~\ref{inv:main}. Hence $W_p=0$ for almost all $p$,
which gives integral duality by Proposition~\ref{primary}
and Theorem~\ref{odd}\textup{(ii)}.
\end{proof}

\subsection{An integral quotient of the first homology}

In the cyclic case choose $c$ to generate $H_3(G;\Z)$. In the
noncyclic case keep any nonzero $c$. As right $U$-modules put
\[
           Z_c=c\frown H^2(G;U)\subseteq H_1(G;U)=Y^{\rm op},
           \qquad D_c=Y^{\rm op}/Z_c .
\]
Recall that $T_p=U\otimes_R W_p$ and write
$\mathcal R(T_p)=(\prod_p T_p)/(\bigoplus_p T_p)$.

\begin{proposition}\label{v:unified}
The right $U$-module $D_c$ is cyclic and torsion-free over $\Z$.
If $H_3(G;\Z)=\Z c$, there is an exact sequence of right
$U$-modules
\begin{equation}\label{inv:reduced}
 0\longrightarrow D_c\longrightarrow\mathcal R(T_p)^{\rm op}
   \longrightarrow H^3(G;U)\longrightarrow0 .
\end{equation}
In both cases, for each prime $p$ and $r\ge1$ one has
\[
 H^3(G;U)[p^r]\cong D_c/p^rD_c,\qquad
 \operatorname{tor}_{\Z}H^3(G;U)\cong D_c\otimes_{\Z}(\Q/\Z).
\]
Integral duality is equivalent to $D_c=0$. In the cyclic case
let $\eta_c\in H^2(G;U_\Q)$ correspond under cap product with
$c$ to the image of $(1+UJ)^{\rm op}$ in $Y_\Q^{\rm op}$.
Then $G$ has integral duality if and only if $\eta_c$ itself
lifts to $H^2(G;U)$.
\end{proposition}
\begin{proof}
The module $D_c$ is cyclic since $Y=U/UJ$. If $H_3(G;\Z)$
is not cyclic, Proposition~\ref{inv:height} gives $Z_c=0$
and both torsion formulas. Thus $D_c=Y^{\rm op}$ is nonzero
and torsion-free over $\Z$ by Lemma~\ref{inv:filtration}.
Integral duality would give $H_3(G;\Z)\cong\Z$.

Suppose now that $H_3(G;\Z)=\Z c$. Apply
Proposition~\ref{lcp:cap} with $r=1$ and coefficients $U$,
using the chosen Cayley sequence. Since $a-1$ is a unit in $U$,
$H_0(G;U)=0$, so we obtain
\[
 H^2(G;U)\xrightarrow{c\frown-} H_1(G;U)
       \longrightarrow T_0(U)\longrightarrow H^3(G;U)
       \longrightarrow0 .
\]
The maps are right $U$-linear by naturality for right
multiplication on the coefficients. To identify $T_0(U)$,
write $\Lambda_p=\Z_{(p)}G$ and denote the involution by a bar.
Since $W_p$ is already a $\Lambda_p$-module, we have
\[
 U_{(p)}^{\rm op}\otimes_{\Lambda_p} W_p
 \ \cong\ (U_{(p)}\otimes_{\Lambda_p} W_p)^{\rm op}
 \ \cong\ T_p^{\rm op}.
\]
The first map sends $u^{\rm op}\otimes w$ to
$(\bar u\otimes w)^{\rm op}$. Right multiplication by $t\in U$
on the coefficients replaces $\bar u$ by $\bar t\bar u$,
as required for the right action on $T_p^{\rm op}$.
For $s$ prime to $p$, the second map sends
$(u/s\otimes w)^{\rm op}$ to $(u\otimes s^{-1}w)^{\rm op}$.
Taking reduced products and then the cokernel of cap product
gives \eqref{inv:reduced}.

Put $V=\mathcal R(T_p)^{\rm op}$. Multiplication by any nonzero
integer is invertible on all but finitely many factors since
$T_p$ is $p$-primary. Thus $V$ is uniquely divisible and $D_c$
is torsion-free over $\Z$. In $V/D_c$ we have
\[
 (V/D_c)[p^r]=p^{-r}D_c/D_c\cong D_c/p^rD_c ,
\]
where the isomorphism is multiplication by $p^r$. Inclusion
of these torsion subgroups corresponds to multiplication by
$p$ from $D_c/p^rD_c$ to $D_c/p^{r+1}D_c$. The direct limit
is $D_c\otimes_\Z(\Z[1/p]/\Z)$, and summing over $p$ gives
the second formula.

By naturality of cap product and injectivity of $Y\to Y_\Q$,
$\eta_c$ lifts exactly when $(1+UJ)^{\rm op}$ belongs to $Z_c$,
equivalently when $D_c=0$. Such a lift gives integral duality
by Proposition~\ref{inv:scalar}. Conversely, under integral
duality cap product with $c$ is an isomorphism, so $D_c=0$.
\end{proof}

\subsection{Finite presentation of the obstruction}\label{v14:factor}

Keep the choice of $c$ in Proposition~\ref{v:unified}. Thus $c$
generates $H_3(G;\Z)$ if that group is cyclic, and otherwise
$c$ is any nonzero element. For $m\ge1$ write
$M[1/m]=\Z[1/m]\otimes_\Z M$.
Let $x$ be the image of $(1+UJ)^{\rm op}$ in $D_c$ and put
$I_c=\{u\in U:xu=0\}$.

\begin{proposition}\label{inv:factor}
For every $m\ge1$ put $B=U[1/m]$ and $X=D_c[1/m]$.
Every composite of right $B$-module maps
\[
                X\xrightarrow{f}F\xrightarrow{g}X
\]
with $F$ finitely presented is zero. In particular $X$ has
no nonzero finitely presented direct summand.
The following conditions are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ has integral duality.
\item For some $m\ge1$, $D_c[1/m]$ is finitely presented
as a right $U[1/m]$-module.
\item For some $m\ge1$, $I_c[1/m]$ is finitely generated
as a right ideal of $U[1/m]$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Proposition~\ref{v:unified}, $D_c$ is torsion-free over $\Z$.
Thus a nonzero composite remains nonzero on replacing $m$ by
any multiple, and finite presentations are preserved by localization. We may
therefore take $m$ as in Proposition~\ref{inv:integral} and
put $O=\Z[1/m]$.

Suppose first that $H_3(G;\Z)=\Z c$. By \eqref{inv:reduced}
there is an injection of right $B$-modules
\[
 \iota:X\longrightarrow
 \left(\prod_{p\nmid m} T_p^{\rm op}\right)\Big/
 \left(\bigoplus_{p\nmid m} T_p^{\rm op}\right).
\]
Indeed, multiplication by $m$ is invertible on the reduced
product and deleting finitely many factors leaves it unchanged.
For $p\nmid m$ the proof of Proposition~\ref{inv:integral} gives
$\Hom_B(Y_O,T_p)=0$. Since $Y_O^{\rm op}$ maps onto $X$,
every right $B$-module map $X\to T_p^{\rm op}$ is zero.

Fix a finite presentation of $F$ and lift the values of
$\iota g$ on its generators to the product. Each defining
relation has image supported at finitely many primes. Set all
the lifts equal to zero on the union of these finitely many
supports. The images in the reduced product are unchanged. This gives a lift of $\iota g$
to the product. Its composite with $f$ vanishes in every
coordinate. Thus $\iota gf=0$, whence $gf=0$.

If $H_3(G;\Z)$ is not cyclic, Proposition~\ref{inv:height}
gives $X=Y_O^{\rm op}$. Changing sides by the involution,
write the maps as $Y_O\xrightarrow{f'}F'\xrightarrow{g'}Y_O$
with $F'$ finitely presented on the left. Fix a finite
presentation of $F'$ and lift the values of $g'$ on the
generators to $E$ along $q$ in \eqref{inv:lift}.
The finitely many defining relations give elements of $T$,
all killed by one integer $d>0$. Multiplying the lifts by $d$
gives a map $\widetilde g:F'\to E$ with $q\widetilde g=dg'$.
If $g'f'\ne0$, then $q\widetilde g f'=dg'f'\ne0$ by
torsion-freeness. Proposition~\ref{inv:integral} would give
integral duality, contrary to the noncyclicity of $H_3(G;\Z)$.

Taking a projection followed by the inclusion proves the
assertion on summands. In particular, if $X$ is finitely
presented then $1_X=0$, so $X=0$ and hence $D_c=0$.
This proves the equivalence of \textup{(i)} and \textup{(ii)}
by Proposition~\ref{v:unified}. Finally the kernel of
$B\to X$, $u\mapsto xu$, is $I_c[1/m]$ by exactness of
localization. Schanuel's lemma gives the equivalence of
\textup{(ii)} and \textup{(iii)} for the same $m$.
\end{proof}

\smallskip\noindent\textit{The remaining question.}
Take $m$ as in Proposition~\ref{inv:integral}. The local images computed there are all nonzero. When $H_3(G;\Z)$ is cyclic, they are the whole local
rings at almost all primes. These images are computed by forming
the Hom groups after localization. It would suffice to prove
agreement with the localization of the image of
$\Hom_B(Y_O,E)\to O$ at a single $p\nmid m$. Without assuming
integral duality we do not know how to obtain that agreement. The torsion formula alone cannot force
$D_c=0$ even if $D_c/pD_c=0$ for every $p$, since every rational
vector space has these vanishing quotients.
Proposition~\ref{inv:factor} reduces the problem to finite
generation of the right ideal $I_c[1/m]$ for some $m$.
The local image calculation supplies no finite generating set.
If $G$ satisfies
\eqref{inv:simple} and is an orientable $\PD_3$-group over
every field, must some nonzero integer multiple of the generator
in Proposition~\ref{inv:scalar} lift?
Section~\ref{pd16:section} gives another formulation of this
question over $U/pU$. We first examine what the same column
equations imply in the presence of a left order.

\section{Left orders and stabilizers in dimension three}\label{pd15:section}

Let $G$ be an orientable $\PD_3$-group over every field.
We drop condition~\eqref{inv:simple}. We shall use a separate
left order on each of certain two-generator subgroups. The orders
need not be Conradian or agree on intersections.

\subsection{Relations at varying primes}
The group $G$ is finitely generated by type $\FP_1(\Q)$ and
torsion-free by finite cohomological dimension over each $\F$.
It is neither free nor virtually cyclic, since
$\operatorname{cd}_{\Q}G=3$ and rational duality passes to
subgroups of finite index. For a finite generating tuple
$X=(x_1,\ldots,x_d)$ of nonidentity elements put
\[
 R=\Z G,\qquad B_p=\F G,\qquad
 \delta=(x_i-1)_{i=1}^d\ \text{(a column)},\qquad
 K=\{y\in R^d:y\delta=0\}.
\]
As in Section~\ref{fx:section}, choose a finitely generated
submodule $L\le K$ spanning $K$ rationally and a matrix $M$
whose rows generate $L$. Let $W_p$ be the $p$-primary component
of $W=K/L$. By the comparison following
Proposition~\ref{extcone}, changing $X$ or $L$ preserves these
modules up to isomorphism outside a finite set of primes.

If integral duality fails, infinitely many $W_p$ are nonzero.
For almost all primes with $W_p\ne0$, Propositions~\ref{primary}
and~\ref{matrix} give a column $v_p\in B_p^d$ and a row $y_p\in K$
such that
\begin{equation}\label{pd15:columns}
                   Mv_p=0,\qquad y_pv_p\ne0
                   \quad\text{over }B_p .
\end{equation}
On the other hand, each fixed $y\in K$ satisfies $yv_p=0$ for
almost all these primes. Indeed $m_y y\in L$ for some integer
$m_y>0$, so one need only exclude the divisors of $m_y$.
We may therefore impose any fixed finite list of rows at once.

Write $\pi:F(X)\to G$ for the marking. For the edge chain $[w]$
of the path starting at $1$ put $b_p(w)=[w]v_p$. Then
\[
 [uv]=[u]+\pi(u)[v],\qquad [w]\delta=\pi(w)-1,\qquad
 b_p(uv)=b_p(u)+\pi(u)b_p(v).
\]
Each fixed relation $w$ has $b_p(w)=0$ for almost all these $p$.
Yet for each $p$ in \eqref{pd15:columns} some relation $w_p$
has $b_p(w_p)\ne0$. Indeed a finite integral cycle is a sum of
closed paths. Joining their base points to $1$ by paths traversed
in both directions expresses the cycle as a sum of chains of
relations.

\subsection{Orders on two-generator subgroups}
For a left-ordered group $H$ and a field $k$, let
$\mathcal S_<(H,k)$ consist of the functions $H\to k$ with
well-ordered support. This is a left $kH$-module by
$(gf)(t)=f(g^{-1}t)$, since finite unions of well-ordered subsets
are well ordered. We record the part of Dubrovin's construction
needed here, with an explicit inverse for a difference of two
translations. See also \cite[Proposition~7.11 and Lemma~7.14]{Gra}.

\begin{lemma}\label{pd15:series}
Each nonzero element of $kH$ acts injectively on
$\mathcal S_<(H,k)$. For $a\ne1$, the operator $a-1$ is bijective.
Its inverse takes a function supported on a union of
$\langle a\rangle$-orbits to a function supported on the same union.
\end{lemma}

\begin{proof}
Let $t$ be the least point of the support of $f\ne0$.
For $0\ne r\in kH$ the points $gt$, $g\in\operatorname{supp}r$,
are distinct and each is least in the support of $gf$.
The least of these points therefore has nonzero coefficient in $rf$.

Split $f=f_++f_-$ according as $at>t$ or $at<t$ at each point $t$.
The direction is constant along each orbit, but may depend on the
orbit. Put
\[
                 u=-\sum_{j\ge0}a^j f_+
                     +\sum_{j\ge1}a^{-j} f_- .
\]
On each orbit meeting the support of $f$ there is a least support
point. From that point to any prescribed point in the increasing
direction there are only finitely many steps. Thus each coefficient
is a finite sum. If the union of supports in the first sum contained
a strictly decreasing sequence $a^{j_i}t_i$, we could pass to a
subsequence with $j_i$ nondecreasing and then one with $t_i$
nondecreasing, since both sequences take values in well-ordered
sets. For $i<l$ we would have
$a^{j_i}t_i\le a^{j_i}t_l\le a^{j_l}t_l$.
Apply the same argument to $a^{-1}$ in the second sum.
Thus $u$ belongs to the module and cancellation gives $(a-1)u=f$.
The support assertion follows from the formula.
\end{proof}

For two distinct generators $a,b$ which do not freely generate
a free group of rank two, let $H=\langle a,b\rangle$.
There is a nonzero row $(u,f)$ over $\Z H$ with
\[
                         u(a-1)+f(b-1)=0 .
\]
Indeed a shortest nonempty freely reduced relation gives a closed
path with no repeated vertices except its endpoints. Its chain
is nonzero in the labelled Cayley graph, since the path does not
retrace an edge. Both coefficients are nonzero, since right
multiplication by $a-1$ or $b-1$ is injective on finite sums.
We regard this row as a member of $K$ by inserting zeros.

\begin{lemma}\label{pd15:edge}
Suppose that $H$ is left-orderable and noncyclic. If $f$ remains
nonzero modulo $p$ and $v_a,v_b\in B_p$ satisfy $uv_a+fv_b=0$,
then there is a unique $w\in B_p$ with
\[
                    v_a=(a-1)w,\qquad v_b=(b-1)w .
\]
\end{lemma}

\begin{proof}
Separate the finitely many right cosets $Ht$ meeting the two
supports. By right translation we may work on $H$. For one left
order solve $(a-1)w_+=v_a$ in $\mathcal S_<(H,\F)$.
Subtracting the row identity applied to $w_+$ gives
\[
                         f\big(v_b-(b-1)w_+\big)=0 .
\]
Lemma~\ref{pd15:series} gives the second equation. With the reverse
order we obtain another solution $w_-$. In the space of all
functions the difference $w_+-w_-$ is invariant under $a,b$, hence
constant. Both supports lie in the finitely many
$\langle a\rangle$-orbits meeting the support of $v_a$.
Since a torsion-free virtually cyclic group is cyclic,
$[H:\langle a\rangle]=\infty$ and this constant is zero.
The common support is well ordered in both directions, hence finite.
Combine the solutions on the cosets and extend by zero elsewhere.
Uniqueness follows from injectivity of $a-1$ on $B_p$.
\end{proof}

\begin{result}\label{pd15:graph}
Suppose that $G$ has a finite generating set $X$ of nonidentity
elements with the following connected graph. Join distinct $a,b$
if they do not freely generate a free group of rank two and
$\langle a,b\rangle$ is left-orderable. Then $G$ has integral
duality. In particular this holds if $G$ is left-orderable and
either is generated by two elements or contains no nonabelian
free subgroup. It suffices that a subgroup of finite index in $G$
satisfy the graph condition.
\end{result}

\begin{proof}
If all edges generate cyclic groups, the infinite cyclic groups
generated by their endpoints are commensurable. By connectivity
and finiteness their intersection over all vertices contains
some $z\ne1$. Then $z$ is central and $\langle z\rangle$ has
infinite index, so Proposition~\ref{comm} applies.

Otherwise suppose that \eqref{pd15:columns} holds at infinitely
many primes. Choose one row as above for each edge. At almost all
these primes every chosen row kills $v_p$ and both its nonzero
entries remain nonzero. Fix such a prime. Start with a noncyclic
edge and obtain $w\in B_p$ from Lemma~\ref{pd15:edge}. If
$v_{p,a}=(a-1)w$ and $b$ is a neighbour of $a$, the corresponding
row gives
\[
                        f\big(v_{p,b}-(b-1)w\big)=0 .
\]
On each right coset of $\langle a,b\rangle$ apply the injectivity
in Lemma~\ref{pd15:series}. This step works also for a cyclic edge,
as $w$ already has finite support. Connectivity gives $v_p=\delta w$,
contrary to $y_pv_p\ne0$. In the two-generator case $G$ itself
is not free. In the absence of nonabelian free subgroups every
pair in a left-orderable $G$ gives an edge.

If $G_0\le G$ has finite index, restriction gives orientable
duality over each field for $G_0$. Integral duality for $G_0$
gives type $\FP_2(\Z)$. Restrict the Cayley sequence of $G$ to
$\Z G_0$. By Schanuel's lemma $K$ is finitely generated over
$\Z G_0$, hence over $\Z G$. Theorem~\ref{odd} gives the assertion.
\end{proof}

\subsection{An affine action and its stabilizers}

\begin{result}\label{pd15:affine}
Suppose integral duality fails and at least one of the following
holds.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $G$ is left-orderable.
\item $B_p$ embeds in a division ring for infinitely many primes
with $W_p\ne0$.
\end{enumerate}
There is an affine action of $G$ on a $\Q G$-module $V$ with no
global fixed point for which every nonidentity element has exactly
one fixed point. For any distinct $P,Q\in V$ the natural map
\[
              \operatorname{Stab}(P)*\operatorname{Stab}(Q)
                  \longrightarrow G
\]
is injective.
\end{result}

\begin{proof}
Choose an infinite set $E$ of primes as in \eqref{pd15:columns}.
In case \textup{(i)} put $V_p=\mathcal S_<(G,\F)$ for a fixed
left order. In case \textup{(ii)} use only primes admitting the
embedding and let $V_p$ be the corresponding division ring, with
$B_p$ acting by left multiplication. In either case $B_p$ is a
submodule of $V_p$. Put
\[
                 V=\left(\prod_{p\in E} V_p\right)
                      \Big/\left(\bigoplus_{p\in E} V_p\right).
\]
Each nonzero integer acts invertibly on $V$, so $V$ is a $\Q G$-module.
Every $0\ne r\in\Q G$ acts injectively. Indeed, after clearing
denominators it remains nonzero at almost all primes and acts
injectively there by Lemma~\ref{pd15:series} or the embedding.
Also $g-1$ is bijective on $V$ whenever $g\ne1$.

For $\pi(w)=g$ let $b(g)$ be the class of $(b_p(w))_{p\in E}$.
This is well defined since each fixed relation gives zero at
almost all primes. We have $b(gh)=b(g)+gb(h)$. Set
$g\cdot u=gu+b(g)$. For $g\ne1$ the unique fixed point is
$(1-g)^{-1}b(g)$. A global fixed point represented by $(P_p)$
would give $v_{p,i}=(1-x_i)P_p$ simultaneously for all $i$ at
almost all primes, since $X$ is finite. Thus $y_pv_p=0$ in $V_p$,
contradicting \eqref{pd15:columns}.

Move the origin to $P$ and put $q=Q-P$. The translation part
vanishes on $A=\operatorname{Stab}(P)$ and equals $(1-b)q$
for $b\in B=\operatorname{Stab}(Q)$. If $A*B\to G$ has a
nontrivial kernel, choose a shortest nonempty reduced word in it.
It has length at least two and is cyclically reduced by minimality.
After cyclic permutation write it as $a_1b_1\cdots a_mb_m$.
Put $s_j=a_1b_1\cdots a_{j-1}b_{j-1}a_j$. The translation part gives
\[
                   \left(\sum_{j=1}^m(s_j-s_jb_j)\right)q=0 .
\]
The $2m$ nonempty prefixes in parentheses represent distinct
elements of $G$, since equality of two gives a shorter nonempty
reduced word in the kernel. The coefficient is nonzero, contrary
to injectivity on $V$ and $q\ne0$.
\end{proof}

Let $\mathcal A$ consist of the nontrivial point stabilizers.
Each is proper and
\[
       G\setminus\{1\}=\bigsqcup_{A\in\mathcal A}(A\setminus\{1\}),
       \qquad A\cap tAt^{-1}=\{1\}\quad(t\notin A).
\]
Indeed $tAt^{-1}$ fixes $t\cdot P\ne P$ when $A$ stabilizes $P$
and $t\notin A$. Thus every $A$ is malnormal. Moreover
$A*\langle t\rangle\to G$ is injective for every $t\notin A$,
by applying the theorem to $P$ and the fixed point of $t$.
If $G$ admits no such partition with pairwise free products,
in particular if it contains no nonabelian free subgroup, failure
of integral duality precludes an embedding of $B_p$ in any division
ring for almost all primes with $W_p\ne0$.

\begin{proposition}\label{pd15:chain}
Let $G$ be left-orderable. Suppose there is a chain
\[
 \{1\}\ne H_0=\langle a\rangle\le H_1\le\cdots\le H_m=G,
 \qquad H_i=\langle H_{i-1},t_i\rangle,\quad t_i\ne1 ,
\]
such that the map $H_{i-1}*\langle t_i\rangle\to H_i$ has
nontrivial kernel at every step. Then $G$ has integral duality.
\end{proposition}

\begin{proof}
Otherwise take $A\in\mathcal A$ containing $a$. If $H_{i-1}\le A$
and $t_i\notin A$, then $H_{i-1}*\langle t_i\rangle$ embeds in
$A*\langle t_i\rangle$, hence in $G$. This contradicts the kernel
condition. Induction gives $G\le A$, which is impossible.
\end{proof}

\begin{proposition}\label{pd15:faithful}
Let $X=(a,b)$ generate $G$ and fix $0\ne(u,f)\in K$.
If integral duality fails, then for almost all primes with
$W_p\ne0$ there is no faithful left $B_p$-module on which
$a-1$ is surjective and $f$ is injective.
\end{proposition}

\begin{proof}
For almost all such primes we have \eqref{pd15:columns} and
$uv_{p,a}+fv_{p,b}=0$. In a faithful module choose $z$ with
$(y_pv_p)z\ne0$ and solve $(a-1)w=v_{p,a}z$. The row identity
gives $f(v_{p,b}z-(b-1)w)=0$. Thus $v_p z=\delta w$,
contradicting the choice of $z$.
\end{proof}

\subsection{Ordered quotients and circle actions}

\begin{proposition}\label{pd15:quotient}
Suppose $G$ is generated by two elements or contains no nonabelian
free subgroup. Let $q:G\twoheadrightarrow Q$ be a nontrivial
left-orderable quotient with kernel $N$. If integral duality fails,
there is a finite set $\mathcal F\subset\Z N\setminus\{0\}$ such
that for almost all primes with $W_p\ne0$ some $F\in\mathcal F$
satisfies
\[
           0\ne\overline F\in\F N,\qquad
           \overline F Z=0\quad\text{for some }0\ne Z\in\F N .
\]
In particular, integral duality holds if $\F N$ is a domain for
almost all primes. If $G$ is two-generated and $Q$ is bi-orderable,
$\mathcal F$ may be taken to be a singleton.
\end{proposition}

\begin{proof}
Choose a finite generating set $X$ and $a\in X$ with $q(a)\ne1$,
taking a generating pair in the two-generator case. For each
$b\in X\setminus\{a\}$ the pair $a,b$ does not freely generate.
Use the corresponding row $(u_b,f_b)$ above. For almost all
primes with $W_p\ne0$ take \eqref{pd15:columns} with all these
rows killing $v_p$.

Fix a left order on $Q$. The functions $G\to\F$ whose supports
have well-ordered image in $Q$ and meet each fibre in a finite
set form a left $B_p$-module. In this module solve
$(a-1)w=v_{p,a}$ by the formula in Lemma~\ref{pd15:series},
choosing the direction at $t\in G$ by comparing $q(a)q(t)$
with $q(t)$. Indeed each point of the finite support of $v_{p,a}$
gives a sequence with strictly increasing image in $Q$, meeting
each fibre at most once. We obtain
\[
             f_b z_b=0,\qquad z_b=v_{p,b}-(b-1)w .
\]
Some $z_b$ is nonzero, since otherwise $v_p=\delta w$ and
$y_pv_p=0$ in this module containing $B_p$.

Choose representatives $g_s$ with $q(g_s)=s$ and write
$f_b=\sum_s g_s F_{b,s}$, with $0\ne F_{b,s}\in\Z N$, omitting
zero terms. Take $\mathcal F$ to consist of all these coefficients
for all $b$, and exclude the finitely many primes at which one
reduces to zero. For $z_b\ne0$ let $t$ be the least point of
$q(\operatorname{supp}z_b)$. The part over $t$ is $Zg_t$ for
some $0\ne Z\in\F N$. Among the indices of $f_b$ there is a
unique $s$ minimizing $st$. By left invariance the only
contribution to $f_bz_b$ over $st$ is
$g_s\overline F_{b,s}Zg_t$. Thus $\overline F_{b,s}Z=0$.
With a bi-order the least $s$ always minimizes $st$, independently
of $t$. For a generating pair there is only one $b$, proving the
last assertion.
\end{proof}

\begin{proposition}\label{pd15:circle}
Suppose that $G$ contains no nonabelian free subgroup and acts
on the circle by orientation-preserving homeomorphisms with
infinite image and kernel $N$. If $\F N$ is a domain for almost
all primes, then $G$ has integral duality. In particular this holds
for a faithful action. Under \eqref{inv:simple}, if integral duality
fails, every orientation-preserving action on the circle is trivial.
\end{proposition}

\begin{proof}
If $b_1(G)>0$, apply Proposition~\ref{ap:quasi} to a nonzero
real character. Otherwise $H^2(G;\Q)=0$ by rational duality.
Pull back the central extension of the orientation-preserving
homeomorphism group of $\mathbb R/\Z$ by its group of lifts to
$\mathbb R$. Its kernel consists of the integral translations.
The resulting class in $H^2(G;\Z)$ comes from a homomorphism
$G\to\Q/\Z$ by the coefficient sequence
$0\to\Z\to\Q\to\Q/\Z\to0$. Its image is finite since $G$ is
finitely generated. On the finite-index kernel $G_0$ of this
homomorphism the extension splits and the action lifts to the
line. The lifted image is infinite and left-orderable. Indeed,
compare two homeomorphisms at the first rational point in a fixed
enumeration where their values differ. The lifted kernel
$N_0$ lies in $N$, so $\F N_0$ is a domain whenever $\F N$ is.
Apply Proposition~\ref{pd15:quotient} to $G_0$ and use the
finite-index argument in Theorem~\ref{pd15:graph}.
Finally, under \eqref{inv:simple} the group contains no nonabelian
free subgroup, and any nontrivial action is faithful.
\end{proof}

\section[Common right annihilators]{Common right annihilators and reduction modulo prime powers}
\label{pd16:section}

Let $G$ be an orientable $\PD_3$-group over every field.
Keep $X=(x_1,\ldots,x_d)$, $R=\Z G$, $\delta$, $M$ and $W_p$
as in Section~\ref{pd15:section}. Thus $\delta$ is the column
with entries $x_i-1$ and $M\delta=0$. Write $p^{e_p}$ for the
exponent of $W_p$, with $e_p=0$ if $W_p=0$.
In Proposition~\ref{matrix} the row detecting a nonzero class
can depend on $p$. We shall dispense with this row by extending
the coefficient ring and choosing a representative in each
cohomology class. The point is to compute the whole kernel after
extension, simultaneously for all powers of almost every prime.

\subsection{Splitting the first differential}

Let $R\subset V$ be a unital extension with an involution
extending $g\mapsto g^{-1}$. Denote change of sides by
$(-)^{\rm op}$, and put
\[
 V_{\Q}=\Q\otimes_\Z V,\qquad V_r(p)=V/p^rV,\qquad
 T_p(V)=V\otimes_R W_p .
\]
Matrices act on columns on the left, so their kernels are
right modules. For a row $u\in V^d$ with $u\delta=1$ consider
the system
\[
                         Mz=0,\qquad uz=0 .
\]

\begin{proposition}\label{pd16:compression}
Suppose that $V/R$ is torsion-free over $\Z$ and that $V$ has
flat dimension at most one as a right $R$-module. Let $u\delta=1$.
The system above has zero kernel over $V_{\Q}$. For almost all
$p$ the map $W_p\to T_p(V)$ is injective and, for every $r\ge1$,
\[
 \{z\in V_r(p)^d:Mz=0,\ uz=0\}
             \cong \big(T_p(V)[p^r]\big)^{\rm op}.
\]
Over $V_{\Q}$ and all these $V_r(p)$ the system can be replaced
by $2d$ fixed rows in the left $V$-span of the rows of $M$ and $u$.

If $x_1-1$ is a unit in $V$, take
$u=((x_1-1)^{-1},0,\ldots,0)$. On deleting the first coordinate
the system becomes $M'z'=0$, where $M'$ is obtained from $M$
by deleting its first column. In this case $2(d-1)$ fixed rows
in the left $V$-span of the rows of $M'$ suffice.
\end{proposition}

\begin{proof}
Choose $N$ as in Section~\ref{v:compare} and put $O=\Z[1/N]$,
$\Lambda=OG$, $B=V[1/N]$. For $p\nmid N$ with $W_p\ne0$ we have
an embedding of left modules
\[
                  W_p\ \longrightarrow\ (R/p^{e_p}R)^t
\]
for some $t$. Indeed, as in the proof of
Proposition~\ref{inv:main}, the coefficient sequence for
multiplication by $p^{e_p}$ on $\Z_{(p)}G$ identifies
$\Hom_R(W_p,R/p^{e_p}R)$ with the first Ext group of
Proposition~\ref{extcone}. Change sides by inversion and
evaluate on a finite generating set of $W_p$.

Since $V/R$ is torsion-free, $R/p^{e_p}R\to V/p^{e_p}V$
is injective. By naturality of $A\to V\otimes_R A$ the embedding
above gives injectivity for $A=W_p$. Also $V$ is torsion-free
over $\Z$, so $\operatorname{Tor}_1^R(V,R/p^{e_p}R)=0$.
The flat dimension bound applied to the cokernel of the
embedding gives $\operatorname{Tor}_1^R(V,W_p)=0$.

Take the complex $C$ over $\Lambda$ of Section~\ref{v:compare}
and put $F=B\otimes_\Lambda C$. The homology of $C$ is $O$ in
degree zero and $\bigoplus_{p\nmid N}W_p$ in degree one, and
vanishes in higher degrees. This follows by localizing at each
maximal ideal of $O$ and using the proof of Lemma~\ref{onlyW}.
For every left $\Lambda$-module $D$ we have
$\operatorname{Tor}_i^\Lambda(B,D)=\operatorname{Tor}_i^R(V,D)$,
since a projective $\Lambda$-resolution is flat over $R$.
Only columns $0$ and $1$ can contribute to
\[
 \operatorname{Tor}_i^\Lambda(B,H_j(C))\ \Longrightarrow\ H_{i+j}(F).
\]
Thus $H_j(F)=0$ for $j\ge2$ and
\[
 0\longrightarrow\bigoplus_{p\nmid N}T_p(V)
 \longrightarrow H_1(F)
 \longrightarrow \operatorname{Tor}_1^\Lambda(B,O)
 \longrightarrow0 .
\]
The last term is torsion-free over $\Z$. For $p\nmid N$ the
kernel of multiplication by $p$ on it is an image of
$\operatorname{Tor}_2^\Lambda(B,O/pO)=0$. Moreover $H_0(F)=0$
since $u\delta=1$.

By finite projectivity, taking the reversed dual commutes with
extension to $B$, and hence $F^\vee\simeq F$. This homotopy
equivalence persists modulo $p^r$. For $p\nmid N$ write
$\bar F=F/p^rF$, $\bar B=B/p^rB=V_r(p)$. Multiplication by
$p^r$ is injective on each term of $F$. Consequently
\[
 \begin{split}
 H^1\Hom_{\bar B}(\bar F,\bar B)
   &\cong H_2(\bar F)^{\rm op}
    \cong \big(H_1(F)[p^r]\big)^{\rm op}\\
   &\cong \big(T_p(V)[p^r]\big)^{\rm op}.
 \end{split}
\]
The cocycles are the columns killed by $M$, and the coboundaries
are the columns $\delta w$. Each class has a unique representative
killed by $u$, obtained by replacing $z$ by $z-\delta(uz)$.
Over $B$ the same argument gives zero kernel since $H_2(F)=0$,
and rationalization is exact.

It remains to bound the number of rows. Write
$J'=\ker(B^d\xrightarrow{\delta}B)$ for the kernel on rows,
$P\subset J'$ for the left row span of $M$ over $B$ and
$E=J'/P=H_1(F)$. We have $B^d=J'\oplus Bu$. Splitting off the
summand $Bu\to B$ leaves an exact sequence
\[
             0\to F_3\to F_2\to J'\to E\to0 .
\]
The first injection splits. Indeed $H^3\Hom_B(F,B)=0$ by
$H_0(F)=0$, so the dual map onto $\Hom_B(F_3,B)$ splits.
Dualize again and use finite projectivity. Thus $P$ is finitely
generated projective and $F$ is homotopy equivalent to
$P\hookrightarrow J'$ in degrees two and one.
Put $D^\dagger=\Hom_B(D,B)^{\rm op}$. The same duality in
degrees one and two gives projective presentations
\[
 0\to P\to J'\to E\to0,\qquad
 0\to (J')^\dagger\to P^\dagger\to E\to0 .
\]
By Schanuel's lemma
$P\oplus P^\dagger\cong J'\oplus(J')^\dagger$.
Adding $Bu$ and its dual shows that $P\oplus Bu$ is isomorphic
to a summand of $B^{2d}$. Projecting a basis gives $2d$ generators.
Express each as a left combination of the rows of $M$ and $u$
and clear powers of $N$ in these expressions. This gives rows
over $V$ with the same span over $B$, hence also over $V_{\Q}$
and $V_r(p)$ for every $p\nmid N$ and $r\ge1$.

If $x_1-1$ is a unit, projection onto the last $d-1$ coordinates
identifies $J'$ with $B^{d-1}$ and $P$ with the span of the rows
of $M'$. Now $P\oplus P^\dagger\cong B^{2(d-1)}$, so the same
argument gives the asserted number of rows for $M'$.
\end{proof}

For $p$ outside the exceptional set the kernel over $V_r(p)$ has
exponent $p^{\min(r,e_p)}$. Indeed $p^{e_p}$ kills $T_p(V)$
and $W_p$ embeds in it. As $V$ is torsion-free over $\Z$, a
column modulo $p^r$ has order $p^r$ precisely when it is nonzero
modulo $p$. Thus $e_p$ is the largest $r$ admitting such a solution,
with value zero for the empty set. In particular, by
Proposition~\ref{primary} and Theorem~\ref{odd}, integral duality
is equivalent to zero kernel modulo almost every prime.

The isomorphisms can be chosen compatibly with reduction. Fix
one duality equivalence over $B$ for all powers. If $1\le k\le r$,
reduction from level $r$ to level $k$ on solution columns
corresponds to
\[
 T_p(V)[p^r]\longrightarrow T_p(V)[p^k],\qquad
                    x\longmapsto p^{r-k}x
\]
after the same change of sides. Indeed, a lifted two-chain
with boundary $p^r y$ gives the class of $y$ under the connecting
map at level $r$ and the class of $p^{r-k}y$ at level $k$.
In particular the reduction on these kernels is zero for
$r\ge k+e_p$.

\subsection{Two elements in the simple group case}

Assume \eqref{inv:simple}. Take $X=(a,b)$ with $ab\ne ba$ and
use $U$, $J_0$ and $T_p=U\otimes_R W_p$ of Section~\ref{inv:section}.
Thus $J_0$ is the left ideal of $R$ generated by the entries of
the second column of $M$. Put
\[
 Z_{p,r}=\{z\in U_r(p):fz=0\text{ for all }f\in J_0\}.
\]

\begin{result}\label{pd16:ann}
For almost every $p$ and all $r\ge1$ there are isomorphisms of
right $U_r(p)$-modules
\[
                   Z_{p,r}\cong \big(T_p[p^r]\big)^{\rm op}.
\]
In particular $Z_{p,r}\cong T_p^{\rm op}$ for $r\ge e_p$.
The group $G$ has integral duality if and only if $Z_{p,1}=0$
for almost all $p$.
\end{result}
\begin{proof}
By Lemmas~\ref{inv:filtration} and~\ref{inv:tor}, $U/R$ is
torsion-free over $\Z$ and $U$ has right flat dimension at most
one over $R$. Since $a-1$ is a unit in $U$, apply
Proposition~\ref{pd16:compression} with $d=2$.
\end{proof}

In fact for a column $v_p$ in \eqref{pd15:columns} a nonzero
solution in $U_1(p)$ is
\[
             z_p=v_{p,b}-(b-1)(a-1)^{-1}v_{p,a}.
\]
For $(t,f)\in K$ one has $t(a-1)+f(b-1)=0$, whence
$fz_p=t v_{p,a}+f v_{p,b}$. This vanishes for rows of $M$
and is nonzero for the row $y_p$, since $\F G\subset U_1(p)$.
Thus if integral duality fails, every fixed $0\ne f\in J_0$
has nonzero image with a nonzero right annihilator in $U_1(p)$
for infinitely many $p$. The calculation gives no such
annihilator in $\F G$.

\begin{result}\label{pd16:pair}
There are $f_1,f_2\in UJ_0$ with zero common right annihilator
in $U_\Q$ such that for almost every $p$ and all $r\ge1$,
\[
           \{z\in U_r(p):f_1z=f_2z=0\}= Z_{p,r}.
\]
\end{result}
\begin{proof}
Take the two rows supplied by the last assertion of
Proposition~\ref{pd16:compression}. They belong to $UJ_0$ and
generate the extension of $J_0$ after inverting one integer.
\end{proof}

The projections used in this construction have coefficients in
$U[1/N]$, so the argument gives no choice of $f_1,f_2$ in $J_0$
itself.

This also gives an interpretation of \eqref{inv:reduced} by
the same two elements. Put $r_p=\max(1,e_p)$ and
$Z_p=\ker(z\mapsto(f_1z,f_2z))$ over $U_{r_p}(p)$. If
$H_3(G;\Z)=\Z c$, there is an exact sequence of right $U$-modules
\[
 0\longrightarrow D_c\longrightarrow
 \left(\prod_p Z_p\right)\Big/\left(\bigoplus_p Z_p\right)
 \longrightarrow H^3(G;U)\longrightarrow0 .
\]
Indeed $Z_p\cong T_p^{\rm op}$ for almost all $p$ by
Theorems~\ref{pd16:ann} and~\ref{pd16:pair}. Removing finitely
many coordinates does not change the reduced product.
In particular this description uses the full exponent at each
prime, whereas reduction modulo $p$ alone detects vanishing.

\subsection{Inverting a single difference}

We drop \eqref{inv:simple}. Suppose $H\le G$ is malnormal,
that is, $H\cap gHg^{-1}=1$ for $g\notin H$, and take
$1\ne a\in Z(H)$. Choose $X$ with $x_1=a$, put $m=d-1$ and
$s=a-1$, and let $U'$ be the ring obtained by adjoining a
two-sided inverse of $s$ to $R$. The involution extends to $U'$
since $s^*=-a^{-1}s$. Write $T'_p=U'\otimes_R W_p$.

\begin{result}\label{pd16:mal}
The canonical map $R\to U'$ is injective and $W_p\to T'_p$
is injective for almost all $p$. There is a fixed
$D\in M_{2m,m}(U')$ which is injective on columns over
$U'_\Q$ and satisfies
\[
 \ker\big(D:U'_r(p)^m\longrightarrow U'_r(p)^{2m}\big)
          \cong \big(T'_p[p^r]\big)^{\rm op}
\]
for almost every $p$ and every $r\ge1$. Thus $G$ has integral
duality if and only if $D$ is injective on columns modulo
almost every prime.
\end{result}

\begin{proof}
Write $S=\Z H$. Since $s$ is central in $S$, we can use central
localization over $S$. For a left $R$-module $A$ on which $s$
acts injectively write $A_s=(A|_H)[s^{-1}]$ and $Q(A)=A_s/A$.
Form the pushout of left $R$-modules
\[
             A^+=A\amalg_{R\otimes_S A}(R\otimes_S A_s)
\]
using multiplication and the localization map. The second map
is injective. Thus $A\subset A^+$ and
$A^+/A\cong R\otimes_S Q(A)$. On restriction to $H$, take the
pushout first on the double coset $H$ and use malnormality on
the other double cosets. As in \eqref{inv:res} we obtain
\[
 0\to A_s\to A^+|_H\to
 \bigoplus_{HgH\ne H} S\otimes_\Z Q(A)\to0 ,
\]
where the sum is over the nonidentity double cosets in
$H\backslash G/H$. On $S\otimes_\Z D$ multiplication by $s$
is injective for every abelian group $D$, since all $a$-orbits
on $H$ are infinite and elements have finite support. Thus $s$
still acts injectively on $A^+$.

Suppose further that $A$ is torsion-free over $\Z$ and that
$s$ acts injectively on each $A/pA$. Then $Q(A)$ is torsion-free.
Indeed if $px=s^j y$ in $A$, reduction modulo $p$ gives $y=py'$,
whence $x=s^j y'$. Thus $A^+/A$ is torsion-free and the displayed
sequence remains exact modulo $p$. On each end term modulo $p$
the action of $s$ is injective. Hence the additional hypotheses
persist under iteration.

Set $A_0=A$ and $A_{i+1}=A_i^+$. On the union $s$ acts
bijectively since division is possible at the next stage.
Any $R$-map from $A$ to a $U'$-module extends uniquely over
each pushout by the universal property of central localization
over $S$. Thus the union is $U'\otimes_R A$. Applied to $A=R$
this proves $R\subset U'$ with torsion-free quotient.

For the right module construction start with $A_0=R$ again.
Every $A_i$ is flat over $S$ on the right. This follows by
induction from the right module version of the displayed
sequence. The first term is flat by central localization and
the last term is induced from torsion-free abelian groups.
Thus $0\to A_i\to (A_i)_s\to Q(A_i)\to0$ is a flat resolution
over $S$. Inducing to $R$ gives flat dimension at most one for
each $A_{i+1}/A_i$. The long exact sequences of Tor and passage
to the filtered union give the same bound for the right
$R$-module $U'$. In fact $\operatorname{Tor}_1^R(U',A)=0$ for
every left $R$-module $A$ on which $s$ acts injectively.
In the flat resolution above, tensoring the first map over $S$
with $A$ amounts to tensoring $A\hookrightarrow A_s$ with the
flat right $S$-module $A_i$. Thus each induced quotient has
vanishing first Tor with $A$, and the assertion follows by
the same passage to the union.
Proposition~\ref{pd16:compression} now applies
with $V=U'$.
\end{proof}

One also recovers the analogue of \eqref{inv:shift} in degree
one for Tor. Put $\Delta_H=\ker(\Z[G/H]\to\Z)$. The elements
$[gH]-[H]$ with $gH\ne H$ form a basis freely permuted by $H$.
Thus $\Delta_H$ satisfies the additional hypotheses on $A$ in
the proof. By Shapiro's lemma
$\operatorname{Tor}_i^R(U',\Z[G/H])=H_i(H;U')=0$ for all
$i\ge0$, since the central element $a$ acts trivially on homology
and $a-1$ acts invertibly on the coefficients. It follows that
\[
             \operatorname{Tor}_1^R(U',\Z)
                   \cong U'\otimes_R\Delta_H
\]
contains $\Delta_H$ with torsion-free quotient.

\section[A fixed matrix in dimension three]{A fixed matrix for the general case in dimension three}
\label{pd17:section}

Let $G$ be an orientable $\PD_3$-group over every field. We return
to the generating tuple $(x_1,\ldots,x_d)$ of nonidentity elements
and the notation $R=\Z G$, $K,L,M,W_p$ of
Section~\ref{pd15:section}. Put $\delta=(x_i-1)_{i=1}^d$, written
as a column. To choose representatives modulo the columns $\delta t$
it suffices to adjoin a left inverse of $\delta$. To retain the
involution we also adjoin its adjoint.

Let $u=(u_1,\ldots,u_d)$ be a row and $v=(v_1,\ldots,v_d)^{\mathsf t}$
a column of indeterminates. Put
\[
 S_0=R\langle u_i\rangle/(u\delta-1),\qquad
 B=R\langle u_i,v_i\rangle/(u\delta-1,\delta^*v-1).
\]
Here the indeterminates are adjoined freely over $\Z$, with no
commutation relations with $R$. The star denotes transpose followed
by inversion on group elements. The involution on $R$ extends to
$B$ by $u_i^*=v_i$ and $v_i^*=u_i$. Thus a homomorphism of rings
with involution out of $B$ is specified by one on $R$ and the
choice of a left inverse of the image of $\delta$. Write
$B_{\Q}=\Q\otimes_{\Z}B$ and $B_r(p)=B/p^rB$.

\begin{result}\label{pd17:matrix}
The map $R\to B$ is a split injection of abelian groups. For
almost all primes $p$ the map $W_p\to B\otimes_R W_p$ is injective.
There is a matrix $D\in M_{2d,d}(B)$ such that
\[
\begin{aligned}
 \ker(D:B_{\Q}^d\longrightarrow B_{\Q}^{2d})&=0,\\
 \ker(D:B_r(p)^d\longrightarrow B_r(p)^{2d})
    &\cong\big((B\otimes_R W_p)[p^r]\big)^{\mathrm{op}}
\end{aligned}
\]
as right modules, the second assertion holding for almost all $p$
and all $r\ge1$. In both cases the kernel consists precisely of
the columns satisfying $Mz=0$ and $uz=0$. In particular, $G$ is an
orientable $\PD_3(\Z)$-group if and only if $D$ acts injectively
on columns over $B_1(p)$ for almost all $p$.
\end{result}

The two adjunctions have different uses. The first gives a filtration
as a right $R$-module. For the second we need a splitting over $\Z$
on the opposite side. We obtain it from the Schreier graph of a
cyclic subgroup.

\subsection{A normal form for adjoining a left inverse}

\begin{lemma}\label{pd17:normal}
Let $A$ be a ring and let $h$ be a column of length $d$ over $A$.
Suppose that $t\mapsto ht$ is injective and $Q=A^d/hA$ is free
abelian. For a row $w$ of indeterminates put
$A'=A\langle w_i\rangle/(wh-1)$. Then $A'$ is free as a left
$A$-module with $A$ as a summand. Let $F_n$ consist of sums of
words with at most $n$ occurrences of the $w_i$. As right
$A$-modules one has $F_0=A$ and
\[
 F_n/F_{n-1}\cong
 A\otimes_{\Z}Q^{\otimes(n-1)}\otimes_{\Z}Q\qquad(n\ge1),
\]
with $A$ acting only on the last $Q$. Tensor powers are over $\Z$.
\end{lemma}
\begin{proof}
Choose an additive section $j$ of the quotient map $\beta:A^d\to Q$.
Write $r=h\alpha(r)+j\beta(r)$ uniquely. On the left $A$-module
\[
 T=\bigoplus_{n\ge0}A\otimes_{\Z}Q^{\otimes n}
\]
define right multiplication by $t\in A$ in degree zero as usual
and in higher degrees by
\[
 (z\otimes q)\cdot t
   =z\cdot\alpha(j(q)t)+z\otimes\beta(j(q)t).
\]
This is additive in both tensor factors and commutes with the left
action. For $q'=\beta(j(q)t)$, decomposing $j(q)tt'$ gives
\[
 \alpha(j(q)tt')=\alpha(j(q)t)t'+\alpha(j(q')t'),\qquad
 \beta(j(q)tt')=\beta(j(q')t').
\]
Induction on the degree proves associativity. Since $\alpha j=0$
and $\beta j=1$, the action is unital.

For the standard columns $e_i$ set
$y\cdot w_i=y\cdot\alpha(e_i)+y\otimes\beta(e_i)$.
Decomposing $r=\sum_i e_i r_i$ gives
\[
 \sum_i (y\cdot w_i)\cdot r_i
     =y\cdot\alpha(r)+y\otimes\beta(r).
\]
Taking $r=h$ makes $T$ a right $A'$-module. The map
$A'\to T$, $b\mapsto 1\cdot b$, has inverse $\phi$ defined by
the inclusion in degree zero and
$\phi(z\otimes q)=\phi(z)w j(q)$. Indeed, the last identity with
$r=j(q)$ proves $1\cdot\phi(y)=y$ by induction. Conversely,
$w r=\alpha(r)+w j\beta(r)$ in $A'$ shows that $\phi$ respects
right multiplication by $t\in A$ and by $w_i$, so
$\phi(1\cdot b)=b$. These maps preserve the filtrations by word
length and tensor degree. The formula for right multiplication
in top degree gives the asserted quotients.
\end{proof}

\subsection{The opposite ring and a Schreier graph}

Set $a=x_1$ and $C=\langle a\rangle$. The group $G$ is torsion-free,
so $C$ is infinite cyclic. It has infinite index. Otherwise $\Q$
would be a summand of $\Q[G/C]$, of projective dimension at most
one by induction from $C$, contrary to $\operatorname{cd}_{\Q}G=3$.
Left multiplication by $a-1$ on $R$ is injective with free abelian
cokernel $\Z[C\backslash G]$. A left inverse over $\Z$ applied to
the first coordinate therefore splits $t\mapsto\delta t$ on $R$.
Thus $Q=R^d/\delta R$ is free abelian, and
Lemma~\ref{pd17:normal} applies to $S_0$.

\begin{lemma}\label{pd17:schreier}
Right multiplication by $a-1$ is injective with free abelian
cokernel on both $Q$ and $S_0$.
\end{lemma}
\begin{proof}
Apply the snake lemma to right multiplication by $a-1$ on
$0\to R\xrightarrow{\delta}R^d\to Q\to0$. Since $R^C=0$, one gets
\[
 0\to Q^C\to\Z[G/C]\xrightarrow{\delta}\Z[G/C]^d
       \to Q/Q(a-1)\to0.
\]
Use the graph with vertices $gC$ and an edge labelled $i$ from
$gC$ to $x_i^{-1}gC$ for each $i$. The middle map is the gradient
on finitely supported vertex functions. A function of zero gradient
is constant, hence zero by connectedness and infinitude.

On finitely supported edge functions take signed sums along finite
closed walks, and differences of signed sums along pairs of simple
rays from a fixed vertex. All these integer functionals vanish
on gradients of finitely supported functions. Conversely, if the
closed walk sums vanish, integration along paths gives a vertex
function with the prescribed gradient. It is constant on each
component left after deletion of the finitely many edges in the
support. There are finitely many components. Each infinite component
contains a ray by local finiteness, and a simple ray from the fixed
vertex can be chosen with a tail in that component. The differences
of ray sums show that the constants on all infinite components are
equal. Subtracting this common value gives a finitely supported
primitive.

Thus the cokernel embeds in a product of copies of $\Z$. It is
countable since $G$ is finitely generated. To see that it is free,
enumerate its elements and intersect the group with the rational
span of the first $j$ elements in the product of copies of $\Q$.
Finitely many coordinates separate that finite-dimensional span,
so each intersection is free abelian of finite rank. Successive
quotients are torsion-free and finitely generated. The inclusions
therefore split, proving freeness.

For $S_0$ the positive filtration quotients in
Lemma~\ref{pd17:normal} are direct sums of copies of $Q$ as right
$R$-modules. The assertion holds on $F_0=R$, with cokernel
$\Z[G/C]$. At each step the snake lemma gives injectivity on $F_n$
and an inclusion of successive cokernels with free abelian quotient.
These inclusions split over $\Z$, so the assertion passes to the
union.
\end{proof}

\begin{proposition}\label{pd17:extension}
The additive group of $B$ is free abelian with $R$ as a summand.
As a right $R$-module $B$ has projective dimension one. For every
left $R$-module $Y$ one has
\[
 Y^G=0\ \Longleftrightarrow\ \operatorname{Tor}_1^R(B,Y)=0
 \ \Longleftrightarrow\ (Y\to B\otimes_R Y)\ \text{is injective}.
\]
\end{proposition}
\begin{proof}
Right multiplication by $a^{-1}-1$ on $S_0$ has the same image
and kernel as right multiplication by $a-1$. By
Lemma~\ref{pd17:schreier} it splits over $\Z$. Use the first
coordinate again, now for the column with entries $x_i^{-1}-1$
in $S_0^{\mathrm{op}}$. Adjoining its left inverse gives
$B^{\mathrm{op}}$. By Lemma~\ref{pd17:normal}, $B$ is free as
a right $S_0$-module with $S_0$ as the summand generated by $1$.
The two applications of that lemma give the additive assertion.

The resolution $0\to R\xrightarrow{\delta}R^d\to Q\to0$ gives
$\operatorname{Tor}_1^R(Q,Y)=\ker(Y\xrightarrow{\delta}Y^d)=Y^G$.
If this group vanishes, the successive inclusions $F_{n-1}\to F_n$
remain injective after tensoring with $Y$, and
$\operatorname{Tor}_1^R(F_n,Y)=0$ for all $n$. Pass to the union
and then to the free right $S_0$-module $B$.

Conversely, if $0\ne y\in Y^G$, then
$1\otimes y=\sum_i u_i\otimes(x_i-1)y=0$. Moreover the sequence
$0\to F_0\to F_1\to R\otimes_{\Z}Q\to0$ gives
\[
 0\to\operatorname{Tor}_1^R(F_1,Y)\to R\otimes_{\Z}Y^G
      \longrightarrow Y,\qquad r\otimes t\longmapsto rt .
\]
Indeed, lift $R\otimes_{\Z}R^d\to R\otimes_{\Z}Q$ to $F_1$ by
$r\otimes e_i\mapsto r u_i$. On $R\otimes_{\Z}\delta R$ this lift
sends $r\otimes\delta s$ to $rs$, giving the indicated connecting
map. Its kernel contains $(a-1)\otimes y\ne0$. Since each subsequent
quotient $F_n/F_{n-1}$ has projective dimension at most one, this
kernel injects into $\operatorname{Tor}_1^R(S_0,Y)$, a summand of
$\operatorname{Tor}_1^R(B,Y)$. This proves the equivalences and,
on taking $Y=\Z$, shows that $B$ is not flat over $R$.

Resolve each $F_n/F_{n-1}$ in length one by taking a direct sum
of copies of the resolution of $Q$ above. Starting with $F_0=R$,
the horseshoe lemma gives compatible resolutions of the $F_n$ with degreewise split
inclusions. Their union still has projective terms, being in each
degree a direct sum of projectives. This gives the upper bound
for $S_0$ and hence for $B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pd17:matrix}]
Proposition~\ref{pd17:extension} verifies the hypotheses of
Proposition~\ref{pd16:compression} for $B$ and the row $u$.
This gives the injection, the matrix and the two kernel formulas.
For $r=1$ the kernel is nonzero precisely when $W_p\ne0$, outside
the same finite exceptional set. Apply Proposition~\ref{primary}
and Theorem~\ref{odd}\textup{(ii)}.
\end{proof}

\subsection{Solutions of degree at most one}

For $v_p,y_p$ as in \eqref{pd15:columns}, the column
$z_p=v_p-\delta(uv_p)$ satisfies $Mz_p=uz_p=0$ in $B_1(p)$.
Moreover $y_p z_p=y_p v_p\ne0$ since $\F G\to B_1(p)$ is injective.
The same bound on the degree in the new variables holds at every
power of almost every prime, even for solutions of the largest
possible order. Put $A_r=R/p^rR$.

\begin{proposition}\label{pd17:witness}
For almost every prime $p$ and all $r\ge1$ the kernel of $D$ on
$B_r(p)^d$ contains the right $A_r$-submodule
\[
 \{c-\delta(uc):c\in A_r^d,\ Mc=0\}\cong (W_p[p^r])^{\rm op}.
\]
This submodule has the same exponent as the kernel.
\end{proposition}
\begin{proof}
By Proposition~\ref{extcone} and the coefficient sequence for
multiplication by $p^r$ on $\Z_{(p)}G$,
\[
 \Hom_R(W_p,A_r)\cong
 \Ext^1_{\Z_{(p)}G}(W_p,\Z_{(p)}G)[p^r]
 \cong (W_p[p^r])^{\rm op}.
\]
Here $\Hom_R(W_p,\Z_{(p)}G)=0$, and maps into $A_r$ respect
localization at $p$. Pullback under $K\to K/L\to W_p$ identifies
this Hom group with the maps $K\to A_r$ vanishing on $L$, since
all other primary components map to zero.

We have $H^i(G;A_r)=0$ for $i=1,2$ by induction on $r$ using
$0\to A_{r-1}\xrightarrow{p}A_r\to\F G\to0$ for $r>1$.
Write $I$ for the augmentation ideal. By
$\Ext^1_R(I,A_r)=H^2(G;A_r)=0$, each such map on $K$ extends
along $0\to K\to R^d\to I\to0$ to a column $c$ with $Mc=0$.
The difference of two extensions factors through a map on $I$
which extends to $R$ by $H^1(G;A_r)=0$. Their columns thus differ
by $\delta t$ for some $t\in A_r$. It follows that $c-\delta(uc)$ is independent
of the extension and gives a right $A_r$-linear map into the
kernel. It agrees with $c$ on every row of $K$, and
$A_r\hookrightarrow B_r(p)$ by Theorem~\ref{pd17:matrix}. This
proves injectivity and the description of the image.

If $W_p$ has exponent $p^{e_p}$, the submodule has exponent
$p^{\min(r,e_p)}$, which also kills the whole kernel by
Theorem~\ref{pd17:matrix}.
\end{proof}

The solutions in Proposition~\ref{pd17:witness} use no $v_i$.
They give the same copy of $(W_p[p^r])^{\rm op}$ in the system
of Proposition~\ref{pd16:compression} for any $V$ there. Indeed
the chosen left inverse defines a map $B\to V$, and evaluation
on $K$ still separates the solutions since $A_r\to V_r(p)$ is
injective. The degree bound gives no bound on the supports of
the coefficients in $(\Z/p^r)G$.

\section[Supports and harmonic cocycles]{Supports of columns and harmonic cocycles}
\label{pd18:section}

Let $G$ be an orientable $\PD_3$-group over every field. Use the
generators $X=(x_1,\ldots,x_d)$ of Section~\ref{pd15:section}
and take the rows of $M$ to be
the chains of the closed words used to construct $Y$ in
Section~\ref{geo:section}. Thus $H_1(Y;\Z)=K/L$. We first
compare the support of a solution of the column equations with
the size of a rational filling. We then use the coefficients of
a solution modulo $p$ to define a unitary representation of the
free group on $X$.

\subsection{Minimum supports}

For a row or column $v$ over a group ring let $|v|_0$ count the
pairs consisting of a coordinate and a group element at which the
coefficient is nonzero. Put
\[
 d^0=\delta=(x_i-1)_{1\le i\le d}\quad\text{as a column},\qquad d^1=M.
\]
Use $B_{p,k}=(\Z/p^k\Z)G$ and $p^{e_p}=\exp W_p$ as in
Section~\ref{fx:section}. For $1\le j\le\min(k,e_p)$ let
$m_p(k,j)$ be the minimum of $|v|_0$ over columns in $B_{p,k}^d$
whose class in $\ker d^1/\operatorname{im}d^0$ has order $p^j$.
Let $A_p(k,j)$ be the minimum of
$N_p(F)=\#\{\sigma:F_\sigma\notin\Z_{(p)}\}$ over finite rational
two-chains $F$ in $Y$ subject to
\[
 p^k F\in C_2(Y;\Z),\qquad \partial F\in K,\qquad
 [\partial F]_p\ \text{has order }p^j\text{ in } W_p,
\]
where $[\cdot]_p$ denotes projection of the homology class to $W_p$.

\begin{proposition}\label{pd18:support}
For almost all $p$ and all $k,j$ as above, both minima exist and
\[
 C^{-1} A_p(k,j)\le m_p(k,j)\le C A_p(k,j),\qquad
 m_p(k,j)\ge c\lambda_p^2
       \frac{j\log p}{\lceil\log(2+j\log p)\rceil^2}.
\]
The constants $C\ge1$ and $c>0$ depend only on $X$ and the list
of closed words.
\end{proposition}

\begin{proof}
Use $C_p$ of Section~\ref{v:compare} with the prescribed cellular
chains through degree two. By the proof of Lemma~\ref{onlyW},
$H_2(C_p)=0$ and $H_1(C_p)=W_p$. The connecting map gives
\[
 H_2(C_p/p^k C_p)\ \xrightarrow{\ \cong\ }\ W_p[p^k],\qquad
 [\overline T]\longmapsto [p^{-k}\partial T]_p .
\]
Indeed a cycle $\overline T$ lifts to a finite integral two-chain
$T$ and $\partial T$ is divisible by $p^k$ over $\Z$. For
$F=p^{-k}T$ we have $N_p(F)=|\overline T|_0$. Conversely every
admissible $F$ gives such a cycle. Thus $A_p(k,j)$ is the least
support of a cycle representing a class of order $p^j$. Such a
class exists since $j\le\min(k,e_p)$.

Reduce the equivalence $J:C^\vee\to C$ of
Section~\ref{v:compare} and its homotopy inverse modulo $p^k$,
omitting the primes dividing $N$. In degree two they identify
the first cohomology $\ker d^1/\operatorname{im}d^0$, after
change of sides, with the homology just considered. The two
maps on representatives are given, up to the involution, by
fixed finite matrices over $\Z[1/N]G$. Each basis vector and
each of its translates therefore has image of uniformly bounded
support in either direction. Applying these maps to minimizing
representatives gives both comparisons. Now apply
\eqref{geo:bound} to a minimizing filling.
\end{proof}

In particular the columns in \eqref{pd15:columns} satisfy this
lower bound with $k=j=1$, since $y_p d^0=0$. More generally,
if $c-\delta(uc)$ in Proposition~\ref{pd17:witness} has order
$p^j$ at level $k$, then $|c|_0\ge m_p(k,j)$ for every such
representative $c$. Indeed the map $c\mapsto c-\delta(uc)$
identifies the column quotient with that submodule. The degree
bound in the new variables thus allows the supports of the
original columns to grow with $p$.

\subsection{A unitary representation}

Let $\mu$ be the uniform probability on the $2d$ formal letters
$x_i^{\pm1}$, and use the same symbol for its image in $G$.
Write $(\lambda(g)f)(x)=f(xg)$ for the right regular
representation on $\ell^2(G)$. A cocycle for a unitary
representation $\pi$ satisfies
$c(gh)=c(g)+\pi(g)c(h)$. It is harmonic if
$\sum_s\mu(s)c(s)=0$.

\begin{result}\label{pd18:harmonic}
If $G$ is not an orientable $\PD_3(\Z)$-group, there is a
unitary representation $\pi$ on a separable Hilbert space with
a harmonic cocycle $c$ normalized by $\sum_s\mu(s)\|c(s)\|^2=1$.
It represents a nonzero reduced cohomology class. Moreover,
\[
 \|\pi(\nu)\|\le\|\lambda(\nu)\|
 \quad\text{for every finitely supported }\nu:G\to[0,\infty).
\]
If $G$ is nonamenable, $\pi$ has no almost invariant unit
vectors and no nonzero finite-dimensional subrepresentation.
If $G$ has property~\textup{A}, then $\pi$ is weakly contained
in $\lambda$.
\end{result}

\begin{proof}
Choose an infinite set of primes with columns as in
\eqref{pd15:columns}. For a word $w$ in the free group $F(X)$
write $\bar w$ for its image in $G$ and put $b_p(w)=[w]v_p$.
Let $\theta_p(t)=\exp(2\pi i\widetilde t/p)$ for any integral
lift $\widetilde t$ of $t\in\F$. For $x\in G$ set
\[
 \alpha_p(x,w)=\theta_p\big(b_p(w)(x^{-1})\big),\qquad
 (\pi_p(w)f)(x)=\alpha_p(x,w)f(x\bar w),
\]
where $b_p(w)(x^{-1})$ means the coefficient at $x^{-1}$.
Since $b_p(uv)=b_p(u)+\bar u b_p(v)$, we have
$\alpha_p(x,uv)=\alpha_p(x,u)\alpha_p(x\bar u,v)$.
Thus $\pi_p$ is a unitary representation of $F(X)$ on $\ell^2(G)$.

For every fixed relation $w$ we have $\pi_p(w)=1$ for almost
all $p$, since an integral multiple of $[w]$ belongs to $L$.
For each $p$, however, some relation $w_p$ has
$\alpha_p(x,w_p)\ne1$ at some $x$. Indeed the chains of
relations generate $K$ and $y_pv_p\ne0$.

\smallskip\noindent\textit{Orthogonal projection.}
The formula for $\pi_p$ acts on all functions. Applied to the
constant function $\mathbf 1$ it gives a cocycle
$b'_p(w)=\pi_p(w)\mathbf 1-\mathbf 1$ with values in $\ell^2(G)$,
since $b_p(w)$ has finite support. Equip the space of cocycles
on $F(X)$ with the norm
\[
 \|a\|_\mu^2=\sum_s\mu(s)\|a(s)\|^2
             =d^{-1}\sum_{i=1}^d\|a(x_i)\|^2 .
\]
This is a Hilbert space since the values on the free generators
are arbitrary. Evaluation at $w$ has norm at most
$\sqrt d\,|w|$. Project $b'_p$ onto the orthogonal complement of
the closure of the coboundaries $w\mapsto\pi_p(w)u-u$,
$u\in\ell^2(G)$, and denote the projection by $c'_p$. At a
relation with $\pi_p(w)=1$, both $b'_p$ and all coboundaries
vanish, so $c'_p(w)=0$. Also, for each cocycle $a$,
\[
 \sum_s\mu(s)\langle a(s),\pi_p(s)u-u\rangle
   =-2\Big\langle\sum_s\mu(s)a(s),u\Big\rangle
\]
by symmetry and $a(s^{-1})=-\pi_p(s^{-1})a(s)$. Thus $c'_p$ is
harmonic.

\smallskip\noindent\textit{Nonvanishing.}
The $\mu$-walk on $G$ is transient. Indeed an infinite finitely
generated recurrent group is virtually $\Z$ or $\Z^2$
\cite{Woess}, whereas every finite-index subgroup of $G$ has
rational cohomological dimension three. Put $P=\lambda(\mu)$.
The sum
$B=\sum_{n\ge0}\langle P^n\delta_x,\delta_x\rangle$
is finite and independent of $x$. For $0<t<1$, Cauchy--Schwarz
applied with $(1-tP)^{1/2}$ and $(1-tP)^{-1/2}$ gives
\[
 |f(x)|^2\le\langle(1-tP)f,f\rangle
       \langle(1-tP)^{-1}\delta_x,\delta_x\rangle
 \le B\langle(1-tP)f,f\rangle .
\]
Letting $t$ tend to one gives
\[
 |f(x)|^2\le \tfrac12 B\sum_s\mu(s)\|\lambda(s)f-f\|_2^2
       \qquad(f\in\ell^2(G)).
\]

Fix $p$. If $c'_p=0$, there are $u_j\in\ell^2(G)$ such that
$F_j=\mathbf 1-u_j$ satisfies
$\|\pi_p(s)F_j-F_j\|_2\to0$ for every letter $s$. Telescoping
gives the same convergence for every fixed word, in particular
for $w_p$. At the point $x$ with $\alpha_p(x,w_p)\ne1$ this
implies $F_j(x)\to0$. On the other hand,
$f_j=|F_j|-1$ belongs to $\ell^2(G)$ since $|f_j|\le |u_j|$, and
\[
 |\lambda(s)f_j-f_j|\le|\pi_p(s)F_j-F_j|.
\]
The pointwise estimate just proved gives $|F_j(x)|\to1$, a
contradiction. This argument imposes no uniform bound on $|w_p|$.

\smallskip\noindent\textit{Passage to the group.}
Set $c_p=c'_p/\|c'_p\|_\mu$. Form the Hilbert space ultraproduct
of the spaces $\ell^2(G)$ along a nonprincipal ultrafilter on
our primes. Thus bounded families are identified when the
ultralimit of the norm of their difference is zero. Define
\[
 \pi(\bar w)=[\pi_p(w)],\qquad c(\bar w)=[c_p(w)] .
\]
The first formula denotes the operator acting coordinatewise.
The bound $\|c_p(w)\|\le\sqrt d\,|w|$ gives the second formula.
For a fixed relation the operators are eventually the identity
and the vectors eventually zero. Hence the formulas descend to
$G$ and give a unitary representation and a cocycle. Harmonicity
and normalization pass to the limit. The preceding orthogonality
identity applies to $G$ as well, so $c$ is nonzero modulo the
closure of the coboundaries. We may restrict to the closed span
of $\{c(g):g\in G\}$, which is invariant by the cocycle identity
and separable by countability.

Let $\sigma$ be any finite-dimensional unitary representation
of $G$. Choose a word $w_g$ for each $g$ in the support of
$\nu\ge0$. For a vector-valued function $f$ on $G$, unitarity
gives pointwise
\[
 \Big\|\sum_g\nu(g)\alpha_p(x,w_g)\sigma(g) f(xg)\Big\|
       \le \big(\lambda(\nu)\|f(\cdot)\|\big)(x).
\]
Taking $\ell^2$-norms and passing to the ultraproduct gives
$\|(\pi\otimes\sigma)(\nu)\|\le\|\lambda(\nu)\|$, since tensoring
with a fixed finite-dimensional space is a finite direct sum
on the underlying Hilbert spaces. Take $\sigma$ trivial for
the stated estimate. For $G$ nonamenable, Kesten's criterion
\cite{Woess} gives $\|\lambda(\mu)\|<1$, excluding almost
invariant unit vectors. A finite-dimensional subrepresentation
$\tau\ne0$ would give an invariant vector in
$\pi\otimes\bar\tau$ corresponding to the identity of $\tau$,
again impossible.

\smallskip\noindent\textit{Property~\textup{A}.}
We use the following formulation of property~A for the word
metric \cite{BO}. For each $D<\infty$ and $\epsilon>0$ there
are $R<\infty$ and unit vectors $\eta_x\in\ell^2(G)$ such that
\[
 \operatorname{supp}\eta_x\subset B(x,R),\qquad
 \|\eta_x-\eta_y\|_2<\epsilon\quad\text{if }d(x,y)\le D .
\]
Given $a=\sum_g a_g g\in\mathbb C G$, choose words $w_g$ for
its support and let $D$ bound their lengths. Put
$T_p=\sum_g a_g\pi_p(w_g)$ and let
$(Vf)(x,h)=f(x)\eta_x(h)$. Then $V$ is an isometry and
\[
 \|VT_pf-(T_p\otimes 1)Vf\|
       \le\epsilon\sum_g |a_g|\,\|f\|.
\]
Indeed the difference for one word has value
$\alpha_p(x,w_g)f(xg)(\eta_x(h)-\eta_{xg}(h))$ at $(x,h)$.

Fix $h$. The function $f_h=Vf(\cdot,h)$ is supported in
$B(h,R)$. For $x\in B(h,R+D)$ choose a shortest word $t_x$
from $h$ to $x$ and put $u_h(x)=\alpha_p(h,t_x)$, extending
$u_h$ by one elsewhere. Whenever $xg\in B(h,R)$, the word
$t_xw_gt_{xg}^{-1}$ is a relation of length at most $2(R+D)$.
There are only finitely many such words. For almost all $p$,
each has phase one at every vertex, with the same exceptional
set for all $h$. Consequently
\[
 \alpha_p(x,w_g)=\overline{u_h(x)}u_h(xg)
                  \qquad(xg\in B(h,R)).
\]
It follows that $T_pf_h=\overline{u_h}\lambda(a)(u_h f_h)$.
Squaring norms and summing over $h$ gives
$\|(T_p\otimes 1)Vf\|\le\|\lambda(a)\|\|f\|$. Thus
$\|T_p\|\le\|\lambda(a)\|+\epsilon\sum_g|a_g|$ for almost all
$p$. Passing to the ultraproduct and letting $\epsilon$ tend to
zero gives $\|\pi(a)\|\le\|\lambda(a)\|$ for every
$a\in\mathbb C G$, as required.
\end{proof}

For the $\mu$-walk $Z_n$ starting at the identity one has
$\mathbb E\|c(Z_n)\|^2=n$. Indeed the increment of $c(Z_n)$ is
$\pi(Z_n)c(s)$ for an independent letter $s$ of law $\mu$.
Its conditional mean is zero and its conditional mean square
norm is one.

\subsection{The first Laplacian}

\begin{proposition}\label{pd18:gap}
Suppose $G$ has property~\textup{A}. If for some $\gamma>0$
the operator on $\ell^2(G)^d$ satisfies
\[
 \Delta_1=\lambda\big(d^0(d^0)^*+(d^1)^*d^1\big)\ \ge\ \gamma I ,
\]
then $G$ is an orientable $\PD_3(\Z)$-group.
\end{proposition}

\begin{proof}
Otherwise take $\pi,c$ from Theorem~\ref{pd18:harmonic}. By weak
containment, $\pi$ extends to the reduced group $C^*$-algebra.
The matrix extension preserves positivity, so the same lower
bound holds with $\pi$ in place of $\lambda$. Set
$\xi=(c(x_i))_i$ as a column. For a row $[w]$ of $M$,
$\pi([w])\xi=c(\bar w)=0$ by the cocycle identity. Moreover,
\[
 \pi(d^0)^*\xi
 =\sum_i(\pi(x_i^{-1})-1)c(x_i)
 =-\sum_i\big(c(x_i^{-1})+c(x_i)\big)=0 .
\]
Thus $\xi$ lies in the kernel of the resulting operator, whereas
$\|\xi\|^2=d$.
\end{proof}

The lower bound concerns the whole spectrum. Triviality of the
kernel in the regular representation alone would allow zero to
be a limit point of the spectrum. Weak containment need not
realize $c$ in the regular representation.

\section[Finite subgroups in local approximations]
 {Finite subgroups in local approximations and the first
 \texorpdfstring{$L^2$}{L2}-Betti number}\label{pd19:section}

We assume in this section that $G$ is an orientable $\PD_3$-group
over every field. We retain $C,M,W_p$ from
Section~\ref{sec:compare} and include all primes in the definition
$\mathcal P=\{p:W_p\ne0\}$. Fix $0\ne c\in H_3(G;\Z)$ and put
\[
 \beta=b_1^{(2)}(G),\qquad
 \Z_{(p)}c=p^{h_p}H_3(G;\Z_{(p)}).
\]
Here $\beta$ is the von Neumann dimension of the first reduced
homology of the rational resolution evaluated in the regular
representation. The integers $h_p\ge0$ are defined by
Theorem~\ref{odd}(i) and Proposition~\ref{cdform}. Changing $c$
affects only finitely many $h_p$.

We use the $K$-theoretic Farrell--Jones assembly map for the
family of virtually cyclic subgroups, with nonconnective
$K$-theory in all degrees. For a ring $T$ the assembly hypothesis
on $\Gamma$ means that
\[
 \underset{\Gamma/V\in\operatorname{Or}_{\rm VC}(\Gamma)}
           {\operatorname{hocolim}}\,\mathbf K(TV)
 \longrightarrow \mathbf K(T\Gamma)
\]
is an equivalence, in the orbit category notation of
\cite[Section~8 and (10.2)]{Luc}. The coefficient spectrum at
$\Gamma/V$ is written using the stabilizer $V$. The maps to the
point are given by induction.

The local embeddings are those of Section~\ref{sec:two}. The
targets may vary with the finite subset. By using the sofic
approximation of each target on that subset with errors tending
to zero, one obtains a sofic approximation of $G$ itself.
The assembly hypotheses below concern the targets. No
torsion-free subgroup of finite index in a target is required.

\begin{result}\label{pd19:height}
Suppose that for some integer $b\ge1$ the group $G$ is locally
embeddable into countable sofic groups $\Gamma$ such that
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item every finite subgroup of $\Gamma$ has order at most $b$,
\item $\Gamma$ satisfies the assembly hypothesis for $\Q$ and
every $\Z_{(p)}$.
\end{enumerate}
If $\beta\in\Q$ or the heights $h_p$ are bounded, then $G$ is
an orientable $\PD_3(\Z)$-group. In particular, the latter
condition holds if $H_3(G;\Z)$ is cyclic.

More precisely, put $m=2\operatorname{lcm}(1,\ldots,b)$.
If integral duality fails, then $\beta$ is irrational,
$\mathcal P$ is infinite and differs from $\{p:h_p>0\}$ by
a finite set, and $h_p\to\infty$ along $\mathcal P$. Moreover,
\[
 \sum_{p\in\mathcal P}
     \big(\lceil m h_p\beta\rceil-m h_p\beta\big)\log p<\infty .
\]
\end{result}

For $b=1$ the argument below gives integral duality without
a condition on $\beta$ or the heights. In general we replace
the equality of Lemma~\ref{sofscale} by a bound on denominators.
The bound is independent of the group $\Gamma$, the size of
the complex and the sofic approximation.

\subsection{Induction from virtually cyclic subgroups}

Write $A=\Z_{(p)}$ and $k=\F$. For a group $J$ let
$\mathcal D_p(J)$ be the full subcategory of perfect $AJ$-complexes
which become contractible over $\Q J$. We use the stable $\infty$-category
of perfect complexes, represented up to homotopy by bounded
complexes of finitely generated projectives. Thus $K_0$ has
the relation $[Y]=[X]+[Z]$ for every triangle $X\to Y\to Z\to X[1]$.
Put
\[
 \mathcal K_p(J)=\operatorname{fib}
     \big(\mathbf K(AJ)\longrightarrow\mathbf K(\Q J)\big).
\]
Nonconnective localization \cite[Section~9]{BGT} gives, naturally
for induction,
\[
                  K_0(\mathcal D_p(J))\cong\pi_0\mathcal K_p(J).
\]
Indeed, rationalization inverts $p$ on the morphism groups between
perfect complexes, as one sees from their finite Hom complexes.
Its kernel is closed under retracts. The cone of multiplication
by $p$ lies in this kernel, and on any object of the kernel a
power of $p$ is null-homotopic by clearing the denominators of
a contraction. Thus the Verdier quotient inverts $p$ and has the
universal property of that localization. Its image is fully
faithful in the rational perfect category, also on all shifts,
and contains $\Q J$. Passing to the idempotent completion gives
all perfect $\Q J$-complexes. This proves the localization
assertion without any Noetherian hypothesis on $AJ$.

\begin{lemma}\label{pd19:generate}
Suppose that $\Gamma$ satisfies the assembly hypothesis for $A$
and $\Q$, and that $p$ is odd and divides the order of no finite
subgroup of $\Gamma$. Then $K_0(\mathcal D_p(\Gamma))$ is generated
by the classes induced from finitely generated projective
$kV$-modules, for virtually cyclic $V\le\Gamma$. Such a module
is placed in degree zero and resolved over $AV$ before induction.
\end{lemma}

\begin{proof}
If $V$ is finite, take $C=1$. Otherwise $V$ has a finite normal
subgroup $H$ with $V/H$ infinite cyclic or infinite dihedral.
To recall the argument, take a normal infinite cyclic subgroup
$N$ of finite index by intersecting conjugates. Its centralizer
$V^+$ has index at most two. Transfer $V^+\to N$ is equivariant
under conjugation by $V$ and on $N$ is the $[V^+:N]$th power
map. Indeed, for a transversal $t$ of $V^+/N$ write
$x t=t' n_t$ and take $\prod_t n_t$. Permutation of the cosets
gives multiplicativity and independence of the transversal.
Its kernel $H$ intersects $N$ trivially and hence is finite.
An element outside $V^+$ acts by inversion on $V^+/H$ and
fixes its own square, so has square in $H$. This proves the
assertion. Now let $C$ be generated by a lift of a generator
of the translation subgroup of $V/H$.

In all cases $q=[V:C]$ is prime to $p$. For infinite $V$ it is
$|H|$ or $2|H|$. For $T=A,\Q,k$ the ring $TV$ is left and
right Noetherian, being finite free on both sides over $TC$.
It has finite global dimension. In fact any left $TV$-module
$X$ is a summand of $TV\otimes_{TC}X$ by the section of multiplication
\[
 x\longmapsto q^{-1}\sum_{tC\in V/C} t\otimes t^{-1}x .
\]
The summands are independent of the representatives and permuted
equivariantly. The ring $TC$ is $T$ or a Laurent polynomial ring
in one variable over $T$, of global dimension at most two.
Induce a resolution of the restriction of $X$ and take the
summand. The right module argument is identical.

The negative $K$-groups of these regular Noetherian rings vanish
\cite[Chapter~III, Section~4]{Weibel}. Also
$K_0(AV)\to K_0(\Q V)$ is surjective. In a finitely generated
projective $\Q V$-module take the $AV$-span of a finite generating
set. This module has a finite resolution by finitely generated
projectives over $AV$, and rationalization recovers the given
module. The exact sequence of the fiber shows that
$\pi_i\mathcal K_p(V)=0$ for $i<0$.

For degree zero take an object of $\mathcal D_p(V)$. Its homology
modules are finitely generated and killed by a power of $p$.
These modules and all terms and quotients of their filtrations
by powers of $p$ are perfect over $AV$. Truncating by homology
degrees and then using the filtrations expresses its class as
an integral combination of classes of finitely generated
$kV$-modules. A finite projective resolution over $kV$ gives
the desired generators at $V$.

Finally, homotopy colimits of spectra preserve fiber sequences.
Applying both assembly hypotheses and taking fibers gives
\[
 \mathcal K_p(\Gamma)\simeq
 \underset{\Gamma/V\in\operatorname{Or}_{\rm VC}(\Gamma)}
           {\operatorname{hocolim}}\,\mathcal K_p(V).
\]
For a diagram of connective spectra the zeroth homotopy group
of its homotopy colimit is the colimit of the zeroth groups.
Indeed the simplicial replacement contributes in degree zero
only the generators at objects and the relations at arrows.
The induction maps therefore generate the asserted group.
\end{proof}

\subsection{The denominator of the normalized length}

Let $\tau=(\tau_i)$ be a sofic approximation of $\Gamma$ of
degrees $d_i$. Fix a nonprincipal ultrafilter $\omega$.
The evaluation in $\mathcal B_p$ of Section~\ref{sec:sof} gives
a homomorphism
\[
 \chi_{\tau,p}:K_0(\mathcal D_p(\Gamma))\longrightarrow\mathbb R,
 \qquad [D]\longmapsto\sum_j(-1)^j L_p(H_j(\tau D)).
\]
Indeed evaluation on projectives is additive and preserves
chain homotopies and mapping cones. Clearing denominators of
a rational contraction bounds the exponent of the evaluated
homology. Additivity now follows from the homology sequence and
Lemma~\ref{normlen}.

For a generator in Lemma~\ref{pd19:generate} represented by
an idempotent matrix $E$ over $kV$, its value is
\[
          \lim_\omega \frac{\operatorname{rank}_k\tau_i(E)}{d_i}.
\]
To see this, take the two-term resolution of a finite free
$kV$-module with differential $p$ on free $AV$-modules. Lift $E$
arbitrarily to the same matrix on both terms. Its square differs
from it by $p$ times a matrix and hence by a null-homotopic
map. In the perfect category its summand represents the given
projective $kV$-module, as the projection on degree zero homology
is $E$. After induction and evaluation the free resolution has
only degree zero homology, given by reduction modulo $p$.
Taking the image of the projected endomorphism there gives the
formula by exactness in $\mathcal B_p$.

\begin{lemma}\label{pd19:scale}
Let $\Gamma$ be a countable sofic group satisfying
\textup{(i)} and \textup{(ii)} of Theorem~\ref{pd19:height}
for the given bound $b$, and put $m=2\operatorname{lcm}(1,\ldots,b)$.
For $p>2b$ and every $D\in\mathcal D_p(\Gamma)$ one has
$m\chi_{\tau,p}(D)\in\Z$. If $b=1$ then
$\chi_{\tau,p}(D)=\chi_1(D)$, the length index after augmentation.
\end{lemma}

\begin{proof}
Consider any $u$ by $v$ matrix $E$ over $kV$, acting on rows
by right multiplication. Let $S$ be the union of the supports
of its entries together with $1$. For a finite nonempty
$F\subset V$ let $r(F)$ be the dimension over $k$ of the image
of rows supported in $F$. We claim that
\[
 \frac{r(F)}{|FS|}\ \le\
 \alpha:=\lim_\omega\frac{\operatorname{rank}_k\tau_i(E)}{d_i}
 \ \le\ \frac{r(F)}{|F|}.
\]
Write the permutations on the right. At all but $o(d_i)$ points
$x$ the values $xg$ for $g\in FS$ are distinct and
$x(fs)=(xf)s$ for $f\in F$, $s\in S$. At each such point the
rows indexed by $xF$ in the $u$ input coordinates have rank
$r(F)$, with all output supported in $xFS$.

Choose a basis of rows from the full matrix. The rows at any
good $xF$ contain at most $r(F)$ of these. Summing with
multiplicity over all $x$ counts each basis row $|F|$ times,
since each $f$ acts by a permutation. The bad points contribute
at most $o(d_i)u|F|$. This gives the upper bound. Next choose
a basis of columns from the full matrix. Projection onto the
corresponding coordinates is injective on the row space.
Thus the columns at a good $xFS$ contain at least $r(F)$ basis
columns. Each is counted $|FS|$ times in the full sum. This
proves the lower bound.

For finite $V$, take $F=V$ to get $\alpha=r(V)/|V|$. For infinite
$V$, use $C=\langle t\rangle$ of index $q$ as in
Lemma~\ref{pd19:generate}. Fix representatives $v_1,\ldots,v_q$
of $C\backslash V$ and put
\[
               F_n=\{t^jv_l:|j|\le n,\ 1\le l\le q\}.
\]
Write the map as a matrix over $kC=k[t,t^{-1}]$ using the $v_l$
as a left basis, and let $a'$ be its rank over $k(t)$.
Choose $a'$ independent rows. Their translates by $t^j$ for
$|j|\le n$ are independent over $k$. Conversely, projection onto
$a'$ suitable coordinates is injective on the row space over
$k(t)$. Write $v_l s=t^i v_{l'}$ for $s\in S$ and take $c_0$
bounding all $|i|$. All output powers of $t$ lie between
$-n-c_0$ and $n+c_0$, so
\[
          (2n+1)a'\le r(F_n)\le(2n+2c_0+1)a'.
\]
The same bound on powers gives $|F_n S|/|F_n|\to1$. Thus
$\alpha=a'/q$. Both in the finite and in the infinite case
the denominator divides $m$. The induction lemma proves the
first assertion.

For $b=1$ the subgroups $V$ are trivial or infinite cyclic.
A projective $kV$-module as above is then free. The calculated
rank is its free rank, which is also the length obtained by
augmentation of the resolution with differential $p$. Additivity
proves the equality on all classes.
\end{proof}

\subsection{Passage to the limit at a fixed prime}

We separate the two limit arguments for use with congruence
quotients as well. Let $E_i$ be increasing finite symmetric sets
exhausting $G$, with $1\in E_i$. Suppose
$\eta_i:E_i\to\Gamma_i$ are local embeddings into countable
sofic groups. Choose for each $\Gamma_i$ a sofic approximation
$\tau^{(i)}$ and a nonprincipal ultrafilter $\omega_i$. On a
fixed matrix over $\Q G$ denote by $R_i$ the normalized rational
rank after transport by $\eta_i$ and evaluation at
$\tau^{(i)}$, taking the inner limit along $\omega_i$.
The rank of a fixed matrix is thus defined for all large $i$.

\begin{lemma}\label{pd19:rank}
For every fixed rational group ring matrix, $R_i$ tends to
the von Neumann dimension of the closure of the image in the
regular representation. In particular, on the transported common
complex $C$ the difference $\sigma_i$ of the normalized ranks
of homology in degrees zero and one tends to $-\beta$. The same
conclusions hold for the regular representations of $Q_i=G/G_i$
if the $G_i$ are decreasing normal subgroups of finite index
with trivial intersection.
\end{lemma}

\begin{proof}
Clear denominators. For an integral matrix with $u$ rows take
the normalized singular value measures of the finite evaluations,
including the zero eigenvalues on the input side. Their mass is
$u$ and their supports lie in $[0,B]$, where $B\ge1$ depends only
on the absolute coefficient sum. For each fixed even moment,
the trace computation of Proposition~\ref{spc:bound} uses only
finitely many products and inverses. Once $E_i$ contains the
factors and intermediate products, the inner limit of this
moment equals the corresponding regular moment on $G$.
Approximation by polynomials in $x^2$ gives convergence of the
iterated integrals against continuous functions.

For each finite matrix the product of its positive singular
values is at least one by Cauchy--Binet applied to the minors
of maximal rank. Thus for $0<\epsilon<1$ the normalized mass of
$(0,\epsilon]$ is at most $u\log B/|\log\epsilon|$, uniformly
in both indices. Approximating the indicator of zero by
$\max(1-x/\epsilon,0)$ now gives convergence of the masses at
zero, hence of the ranks. Apply this to the idempotents defining
the terms of $C$ and to the differentials extended by zero on
the complementary summands. The homology rank is the rank of
the term less the two adjacent ranks. The rational complex is a
resolution and $G$ is infinite, so its zeroth $L^2$-Betti number
vanishes. This gives the asserted limit. For the finite quotients
each fixed finite subset injects eventually and one uses the
regular permutation matrices directly in the same calculation.
\end{proof}

\begin{lemma}\label{pd19:limit}
Suppose $\sigma_i\to-\beta$. Assume that for some fixed positive
integer $m$ and for all but finitely many $p\in\mathcal P$ there
are real numbers $\ell_{i,p}$ for all sufficiently large $i$
such that
\[
 m(\ell_{i,p}-h_p\sigma_i)\in\Z,\qquad
 \ell_{i,p}\ge 1/s_p .
\]
Here $s_p$ is as in Proposition~\ref{sum}. Suppose also that
for each finite set $F$ of these primes and all sufficiently
large $i$ depending on $F$,
\[
                    \sum_{p\in F}\ell_{i,p}\log p\le a\log C_0 .
\]
Then the conclusions of Theorem~\ref{pd19:height} hold with
this $m$.
\end{lemma}

\begin{proof}
Suppose integral duality fails. By Proposition~\ref{primary},
$\mathcal P$ is infinite. The upper bound for singletons permits
a diagonal subsequence along which $\ell_{i,p}\to\ell_p$ for
each of the indicated primes. Since $\Z$ is closed, we obtain
\[
 m(\ell_p+h_p\beta)\in\Z,\qquad
 \ell_p\ge 1/s_p>0,\qquad
 \sum_p\ell_p\log p\le a\log C_0 ,
\]
the last inequality by taking finite subsums first.
In particular $\ell_p\to0$. If $d\beta\in\Z$ for some positive
integer $d$, then $dm\ell_p$ is a positive integer, a
contradiction. For each fixed integer $h\ge0$ the positive
elements of $m^{-1}\Z-h\beta$ have a positive minimum.
Consequently $h_p\to\infty$ along $\mathcal P$. Conversely,
if $W_p=0$, then $a_p=0$ by Proposition~\ref{extcone}, hence
$h_p=0$ outside a finite set. Finally, once $0<m\ell_p<1$,
\[
                 m\ell_p=\lceil mh_p\beta\rceil-mh_p\beta .
\]
Summation proves the required convergence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pd19:height}]
Take local embeddings $\eta_i$ as above with targets satisfying
the two hypotheses. For each finite set $F$ of primes in
$\mathcal P$ discard primes $p\le2b$, the exceptions of
Section~\ref{sec:two} and those where $a_p\ne h_p$. This
excludes a fixed finite set by Proposition~\ref{extcone}.
For all large $i$ the finite identities listed before
Theorem~\ref{localmodels} hold after transport for every remaining
$p\in F$. Write $D_{i,p}$ for the transported comparison cone,
$f_{i,p}$ for the transported map and
\[
       \ell_{i,p}=L_p\big(\ker H_1(\tau^{(i)}f_{i,p})\big).
\]
The transported contraction puts $D_{i,p}$ in
$\mathcal D_p(\Gamma_i)$. Use the same approximation and
ultrafilter for all $p$ at index $i$.

The comparison preceding \eqref{sofb}, with $r=1$, gives
\[
      \chi_{\tau^{(i)},p}(D_{i,p})=\ell_{i,p}-h_p\sigma_i .
\]
Indeed \eqref{rowrel} gives the isomorphism on cohomology
through degree one, and \eqref{degreef} identifies the two
higher homology maps up to isomorphisms with multiplication
by $\delta_p$. This calculation precedes the use of
Lemma~\ref{sofscale}. The two bounds following \eqref{sofb}
likewise use only \eqref{localtest} and the common matrix $M$.
The evaluated product of support $s_p$ gives the lower bound
$1/s_p$, and the nonzero Smith factors of the same integral
matrix at all primes give
$\sum_{p\in F}\ell_{i,p}\log p\le a\log C_0$, with the omitted
primes removed from $F$. Lemma~\ref{pd19:scale} supplies the
integrality and Lemma~\ref{pd19:rank} the rank limit.
Lemma~\ref{pd19:limit} proves the theorem.
\end{proof}

When $b=1$, Lemma~\ref{pd19:scale} gives the augmentation
equality used in \eqref{sofb}. Thus for any two nonexceptional
primes $p_0,p\in\mathcal P$ and all sufficiently large $i$,
\[
 \ell_{i,u}=h_u(\sigma_i-\sigma_G)
 \quad(u=p_0,p),\qquad \sigma_G=1-b_1(G;\Q).
\]
Both heights are positive. Fixing $p_0$ gives
$1/(s_{p_0}h_{p_0})\le\sigma_i-\sigma_G\le a\log C_0/\log p$.
Hence $\mathcal P$ is finite and Proposition~\ref{primary}
gives integral duality.

\section{Congruence quotients in positive characteristic}\label{pd20:section}

Let $G$ be an orientable $\PD_3$-group over every field. We return
to the specialization argument of Section~\ref{v14:linear}. Here
we allow several parameters. We shall preserve a prescribed
finite quotient under specialization and control the images in
it of finite subgroups of the specialized group.

Let $\kappa$ be a finite field of characteristic $\ell$ and let
\[
 A_0=\kappa[t_1,\ldots,t_s,1/h],\qquad
 h(0)\ne0,\quad \mathfrak m=(t_1,\ldots,t_s),\qquad s\ge1.
\]
Suppose that $G\le\mathrm{GL}_d(A_0)$ and that the image of $G$
modulo $\mathfrak m$ is trivial. Write $G_n$ and $Q_n$ for the
kernel and image of reduction modulo $\mathfrak m^n$, respectively.
Then
\[
 K_\infty=\varprojlim_n Q_n
   =\overline G\ \le\ \mathrm{GL}_d(\kappa[[t_1,\ldots,t_s]]).
\]
The successive congruence quotients embed in the additive groups
of matrices over $\mathfrak m^n/\mathfrak m^{n+1}$. Thus each
$Q_n$ is a finite $\ell$-group. A nonzero entry of $g-1$ has
finite order of vanishing at the origin, so $\bigcap_nG_n=1$.

Every finitely generated linear group in positive characteristic
admits such a representation after passage to a finite-index
subgroup. Indeed, take the field generated by the entries of
generating matrices and their inverses. Restrict scalars to the
rational function field on a transcendence basis and clear the
finitely many denominators. After a finite extension of the
constant field, translate a point at which their product does not
vanish to the origin. Take the kernel of evaluation there. A
finite coefficient field would give a finite group, excluded here.
The finite-index argument at the end of Section~\ref{v:torsion}
applies. The numerical invariants below refer to the group in
the chosen representation, after this passage if necessary.

\begin{result}\label{pd20:linear}
Let $G$ be as above. The following conditions on its congruence
closure give criteria for integral duality.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item If $K_\infty$ has a torsion-free open subgroup, then $G$ is
an orientable $\PD_3(\Z)$-group.
\item If the finite subgroups of $K_\infty$ have orders at most
$b$, all the conclusions of Theorem~\ref{pd19:height} hold with
this $b$. In particular, rationality of $\beta=b_1^{(2)}(G)$
or boundedness of the heights $h_p$ suffices for integral duality.
If integral duality fails, then in addition
\[
 v_\ell(h_p)\longrightarrow\infty
 \qquad(p\in\mathcal P,\ p\longrightarrow\infty).
\]
Here $\mathcal P=\{p:W_p\ne0\}$, and $v_\ell$ is applied to
the positive integer $h_p$ for all sufficiently large
$p\in\mathcal P$.
\end{enumerate}
\end{result}

The closure is taken in this representation. Neither the
abstract profinite completion nor torsion-freeness of all the
one-variable specializations is required.

\subsection{A relative index at a finite quotient}

Let $\Gamma$ satisfy the two assembly isomorphisms of
Lemma~\ref{pd19:generate} for $A=\Z_{(p)}$ and $\Q$, where $p$ is
odd and does not divide the order of any finite subgroup of
$\Gamma$. Given $\rho:\Gamma\twoheadrightarrow Q$ with $Q$ finite,
put
\[
 \chi_{Q,p}(D)=\sum_j(-1)^j\operatorname{length}_A
     H_j(A[Q]\otimes_{A\Gamma}D),\qquad D\in\mathcal D_p(\Gamma).
\]
This defines an additive function on the relative group. Indeed,
the terms after evaluation are finite projective over $A$ and
the rational contraction persists. Additivity follows from the
homology sequence of a triangle.

\begin{lemma}\label{pd20:index}
Suppose $|\rho(H)|\le b$ for each finite $H\le\Gamma$. Put
$m=2\operatorname{lcm}(1,\ldots,b)$. Then
\[
                  m\,\chi_{Q,p}(D)/|Q|\in\Z .
\]
If $\rho$ kills every finite subgroup, then
$\chi_{Q,p}(D)=|Q|\chi_{1,p}(D)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{pd19:generate} it suffices to evaluate a class
induced from a finitely generated projective $kV$-module $U$,
where $k=\F$ and $V$ is virtually cyclic. Write
$J=\ker(\rho|_V)$ and use subscripts for coinvariants.
For $kV$ itself the resolution by multiplication by $p$ evaluates
to a complex with sole homology $k[Q]$ in degree zero. Taking the
idempotent summand defining $U$ gives $k[Q]\otimes_{kV}U$.
Decomposing $Q$ into cosets of $\rho(V)$ gives
\begin{equation}\label{pd20:coinv}
       \frac{\chi_{Q,p}}{|Q|}=\frac{\dim_k U_J}{|\rho(V)|}
       \quad\text{on this class}.
\end{equation}
This proves both assertions for $V$ finite.

For infinite $V$ choose $H\triangleleft V$ finite with $V/H$
infinite cyclic or infinite dihedral. Passing to $V/(H\cap J)$
and $U_{H\cap J}$ preserves \eqref{pd20:coinv} and the value at
the trivial quotient. The new module is still projective, since
coinvariants take a finite free module to a finite free module
over the quotient and preserve splittings. With this replacement
$H$ embeds in $Q$, so $|H|\le b$, and $J$ embeds in $V/H$ as a
normal subgroup of finite index. If its image contains a
reflection, the quotient by that image has order at most two,
since that reflection and a suitable second reflection generate the infinite
dihedral group. Hence $[V:J]$ divides $2|H|$.

Otherwise $J$ is infinite cyclic. Let $C$ be generated by a lift
of a generator of the translation subgroup of $V/H$ (of $V/H$
itself in the cyclic case). Restriction of $U$ to $kJ$ and to
$kC$ gives finite free modules since both rings are Laurent
polynomial rings in one variable over $k$. Comparing ranks
$a_J,a_C$ after restriction to $J\cap C$ gives
\[
 \frac{\dim_k U_J}{|\rho(V)|}
       =\frac{a_J}{[V:J]}=\frac{a_C}{[V:C]} .
\]
Here $[V:C]$ is $|H|$ or $2|H|$, proving the divisibility.

Finally suppose every finite subgroup has trivial image. After
the above replacement $H=1$. For $V$ cyclic the last equality
with $C=V$ gives $\dim_k U_V$. In the dihedral case both
reflection generators lift to elements of finite order in the
original group, since their squares belong to the original
finite kernel. Thus $\rho(V)=1$, and again the value is
$\dim_k U_V$, as required.
\end{proof}

\subsection{Specialization preserving a congruence quotient}

\begin{lemma}\label{pd20:arc}
Suppose the orders of finite subgroups of $K_\infty$ are at most
$b$. For each $n$ there is a specialization $t_i\mapsto T^{w_i}$
giving epimorphisms
\[
 G\longrightarrow\Gamma\longrightarrow Q_n,\qquad
          \Gamma\le\mathrm{GL}_d(\kappa(T)),
\]
whose composite is reduction modulo $\mathfrak m^n$. Every finite
subgroup of $\Gamma$ is an $\ell$-group and has image of order
at most $b$ in $Q_n$.
\end{lemma}

\begin{proof}
Let $L$ be the least power of $\ell$ at least $d$. First choose
$r\ge n$ such that every subgroup of $Q_r$ of exponent dividing
$L$ has image of order at most $b$ in $Q_n$. If this fails,
choose counterexamples at arbitrarily large levels. By passing
to a diagonal subsequence, their projections to each fixed level
are eventually constant. These stable images form an inverse
system of finite groups with surjective transition maps. Its
limit is a subgroup of $K_\infty$ of exponent dividing $L$ with
more than $b$ images at level $n$. Choose $b+1$ elements with
distinct images. They generate a finitely generated torsion
linear group over the fraction field of $\kappa[[t_1,\ldots,t_s]]$,
hence a finite group by the theorem on periodic linear groups
\cite{Wehr}. This contradicts the bound.

Choose integers $N>r$ and $B>rN^{s-1}$ and put $w_i=B+N^{i-1}$.
The map $\theta:A_0\to\kappa(T)$ given by the indicated
substitution has $\ker\theta\subseteq\mathfrak m^r$. Indeed, the
weights of monomials of degree less than $r$ are distinct since $B$
separates different degrees, and base $N$ expansion separates
monomials of a given degree. All these weights are less than
$rB$, whereas terms of degree at least $r$ have weight at least
$rB$. Thus a polynomial in the kernel has no terms of degree
less than $r$. Localization preserves this assertion since
$\theta(h)(0)\ne0$.

With $\Gamma=\theta(G)$ we obtain
$G\twoheadrightarrow\Gamma\twoheadrightarrow Q_r
\twoheadrightarrow Q_n$. The entries are regular at $T=0$ and
$\Gamma$ is trivial modulo $T$. Every finite subgroup injects
under reduction modulo some power of $T$ and hence is an
$\ell$-group. Each element $X$ in it is unipotent, so
$X^L-1=(X-1)^L=0$. The image of each finite subgroup in $Q_r$ thus has
exponent dividing $L$. Apply the choice of $r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pd20:linear}]
For part \textup{(i)}, replace $G$ by its intersection with
the given open subgroup. This is of finite index and the new
closure is torsion-free, since open subgroups are closed. We
may therefore take $b=1$ in Lemma~\ref{pd20:arc}. In part
\textup{(ii)} take $b$ as given.

Fix $n$ and use the group $\Gamma$ of that lemma. It satisfies
the Farrell--Jones conjecture by
\cite[Theorem~8.12(i)(f), (ii)(a)]{Luc}. Omit $2,\ell$ and
the finite exceptional sets of Section~\ref{sec:two} and
Proposition~\ref{extcone}. For every remaining $p$ extend the
comparison cone $D_p$ of Section~\ref{v:compare} along
$G\to\Gamma$. Its terms remain finite projective and its rational
contracting homotopy is preserved. Evaluating on $Q_n$ or on
the trivial group gives the same complexes as evaluation directly
from $G$. This uses one homomorphism for all these primes, and
no exactness assertion about the specialized resolution.

Write $q_n=|Q_n|$, $\sigma_n=1-b_1(G_n;\Q)$,
$\sigma_0=1-b_1(G;\Q)$ and $l_{n,p}=\ell_{G_n,p}$ as in
Lemma~\ref{length}. By \eqref{lenform} and $a_p=h_p$ the
two indices are $l_{n,p}-h_p\sigma_n$ and $-h_p\sigma_0$,
respectively. For each fixed $n$, $l_{n,p}=0$ for almost all $p$.
For a fixed nonexceptional $p\in\mathcal P$, however, the tower
eventually separates the support of a detecting product of
size $s_p$. Then
\begin{equation}\label{pd20:budget}
 \frac{l_{n,p}}{q_n}\ge\frac1{s_p},\qquad
 \sum_{u\in F}\frac{l_{n,u}}{q_n}\log u\le a\log C_0
\end{equation}
for every finite set $F$ of nonexceptional primes. Indeed, the
translates of the product span a space of dimension at least
$q_n/s_p$ in the image of the kernel, as in the proof of
\eqref{twobound}. The upper bound is \eqref{twobound} for the
matrix on $Q_n$. Its proof uses only the minor estimate and
requires no separation of supports at the other primes in $F$.

In part \textup{(i)} the equality in Lemma~\ref{pd20:index}
gives
\[
             l_{n,p}=h_p(\sigma_n-q_n\sigma_0).
\]
If $\mathcal P$ were infinite, \eqref{pd20:budget} would give
$h_p>0$ at infinitely many primes. For any fixed $n$ choose
one such nonexceptional prime with $l_{n,p}=0$. It follows that
$\sigma_n=q_n\sigma_0$ at every level, contradicting the lower
bound in \eqref{pd20:budget}. Proposition~\ref{primary} now gives
integral duality for this subgroup and hence for the original
group by Section~\ref{v:torsion}.

For part \textup{(ii)} Lemma~\ref{pd20:index} yields
\begin{equation}\label{pd20:integer}
       \frac{m}{q_n}\big(l_{n,p}-h_p\sigma_n\big)\in\Z .
\end{equation}
By Lemma~\ref{pd19:rank} on the residual chain,
$\sigma_n/q_n\to-\beta$. Apply Lemma~\ref{pd19:limit} to
$\sigma_n/q_n$ and $l_{n,p}/q_n$ using \eqref{pd20:budget}
and \eqref{pd20:integer}. This gives the conclusions of
Theorem~\ref{pd19:height}.

If duality fails, $\beta$ is irrational. In lowest terms
$\sigma_n/q_n$ has denominator $\ell^{d_n}$ with $d_n\to\infty$,
since a bounded-denominator subsequence could not converge to an
irrational number. For fixed $n$ we have $l_{n,p}=0$ for almost
all $p$, so \eqref{pd20:integer} gives
$v_\ell(h_p)\ge d_n-v_\ell(m)$ for all sufficiently large
$p\in\mathcal P$. Taking $n$ arbitrarily large proves the
last assertion.
\end{proof}

\section*{The remaining uniformity problem}\label{pd20:open}

For an orientable $\PD_3$-group over every field, the local
duality statements of Theorem~\ref{odd} hold without additional
hypotheses. The question is whether the columns in
\eqref{pd15:columns} can occur at infinitely many primes. In
Theorem~\ref{pd17:matrix} the matrix $D$ is fixed, and the
exceptional set in the kernel formula is independent of the
power of $p$. The underlying abelian group of its source need
not be finitely generated. Even on a free abelian group the map
\[
 \bigoplus_p\Z e_p\longrightarrow\bigoplus_p\Z e_p,\qquad
                      e_p\longmapsto p e_p
\]
is an isomorphism after rationalization and has nonzero kernel
modulo every prime. This example only concerns abelian groups.
A proof by reduction of $D$ must use further information about
the ring or the duality complex.

\newpage
\noindent\textit{Completion at a single prime.}
In the notation of
Theorem~\ref{pd17:matrix}, let $K_{p,k}$ be the kernel modulo
$p^k$. For almost every $p$ we have
\[
 \varprojlim_k K_{p,k}=0,\qquad
 K_{p,1}\ne0\ \Longleftrightarrow\ W_p\ne0 .
\]
Indeed the map $K_{p,k+e_p}\to K_{p,k}$ is zero by the
connecting map calculation after Proposition~\ref{pd16:compression}.
Thus injectivity on the completed free modules, by itself, cannot
detect the individual obstruction. Under \eqref{inv:simple} the
same distinction holds for the two coefficients of
Theorem~\ref{pd16:pair}.

The estimates in Section~\ref{pd18:section} force the supports
of detecting columns to grow. They give no uniform upper bound.
The index argument in Section~\ref{pd20:section} uses a bound
on orders of finite subgroups in the closure. A bound on the
orders of individual unipotent matrices would not suffice for
that argument. For example, matrices $1+fE_{12}$ with $f$ in a
finite-dimensional $\mathbb F_\ell$-subspace of
$T\kappa[T]$ form elementary abelian groups of arbitrarily large
order in the ambient congruence group. We do not know whether
$\mathcal P$ is always finite in dimension three.

\medskip

\noindent\textit{Acknowledgment.}
Written comments on the earlier manuscript supplied the
product criteria in Propositions~\ref{prd:finite}
and~\ref{prd:criterion}, the degree $r$ calculation for prime
powers in Proposition~\ref{prd:primary}, the criterion of
Proposition~\ref{prd:fixed}, the cyclic top homology case of
Proposition~\ref{lcp:cap}, Proposition~\ref{lcp:bounded},
the cyclic top homology case for normal
covers in Proposition~\ref{lcp:covers}, and the arguments on pro-$p$
completions and torsion in Propositions~\ref{prf:free}
and~\ref{prf:exp}. The same comments gave the extension of
Proposition~\ref{fwhd} to higher dimensions and the spectral
estimate with $1/s_{p,k}$ in Proposition~\ref{spc:bound}
together with its application to amenable groups.
Further written comments on an earlier version suggested
the example in Section~\ref{sec:allrings} and the observation
on invariants following Proposition~\ref{fx:fixed}. They supplied
the weaker filling hypothesis in Proposition~\ref{geo:filling}
and the finite presentation criterion in
Proposition~\ref{inv:factor}, including the vanishing of
composites and its proof. The arguments in
Sections~\ref{pd15:section}--\ref{pd20:section} draw on the
Chinese research note \emph{Integral Poincar\'e duality for
groups in dimension three} (Problem~21.70). We have combined the changes of rings
in a single proposition and included the comparison of
solutions at different prime powers.

\medskip
\noindent\textit{Declaration on the use of AI.}
The authors used OpenAI Codex to assist with examples, proof
development and checking, literature review, editing and
\LaTeX{} preparation. This work included the coefficient ring
criterion, cap products, sofic approximations, free submodules,
rational fillings, abelian extensions, fixed classes and inversion
of group ring elements. In revising the paper Codex also helped
assess the arguments, extend the calculations for abelian
extensions and lower layers, recast the proof of the lifting
criterion and check the additional arguments on fillings and
finite presentation supplied in the written comments.
Codex also assisted in translating and integrating the research
note, checking the arguments on left orders, changes of rings,
harmonic cocycles and finite quotients, and developing the
prime-power calculations in Sections~\ref{pd16:section}
and~\ref{pd17:section}.
The authors take responsibility for the mathematical
arguments, references and final text.

\end{document}